%% file: main.tex
\RequirePackage{fix-cm}
\documentclass[a4paper,11pt]{article}
\input{style}
\begin{document}
\fontsize{10.3}{13.5}\selectfont
\input{introduction}
\input{tasks}
\input{results}
\input{integrable}
\input{typical}
\input{recovery}
\input{complexity}
\input{extension}
\input{general}
\input{conjectures}
\input{discussion}
\input{references}
\clearpage
\appendix
\renewcommand{\thesubsection}{\thesection.\arabic{subsection}}
\begingroup
\input{charges}
\endgroup
\clearpage
\begingroup
\input{transfer}
\endgroup
\clearpage
\input{reduction}
\input{selection}
\input{segments}
\input{encoding}
\clearpage
\begingroup
\input{spectral}
\input{readout}
\endgroup
\clearpage
\input{wall}
\input{obstruction}
\clearpage
\input{colour}
\input{counting}
\clearpage
\input{fragmentation}
\end{document}

%% file: style.tex
\usepackage[a4paper,left=30mm,right=30mm,top=30mm,bottom=28mm,
            headheight=15pt,headsep=15pt,footskip=31pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}

\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{graphicx,tikz,booktabs,array,tabularx,xcolor,needspace,fancyhdr,enumitem}
\usepackage[unicode,hidelinks,bookmarksnumbered,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\newcommand{\romanface}{\rmfamily}
\colorlet{teal}{black}
\hypersetup{pdftitle={the computational meaning of quantum integrability},
  pdfsubject={Precision complexity of thermodynamic quantities in quantum spin chains},pdfauthor={},pdflang=en}
\setlist{leftmargin=2.3em,topsep=2pt,itemsep=2pt,partopsep=0pt,parsep=0pt}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[R]{\romanface\small\thepage}}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-17pt}{8pt}{\normalfont\fontsize{12}{16}\selectfont\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-12pt}{5pt}{\normalfont\fontsize{11}{16}\selectfont\bfseries}}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}{-8pt}{3pt}{\normalfont\fontsize{10.3}{13.5}\selectfont\bfseries}}
\renewcommand\@seccntformat[1]{\csname the#1\endcsname.\enspace}
\makeatother
\allowdisplaybreaks[1]
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\field}{p_{\downarrow}}

\newcommand{\namerefsec}[1]{Section~\ref{#1}}
\newcommand{\lead}[1]{\par\addvspace{5pt}\Needspace{3\baselineskip}\noindent{\bfseries #1.}\enspace\ignorespaces}
\newcommand{\answer}[2]{\par\Needspace{5\baselineskip}\medskip\noindent{\bfseries #1}\quad #2\par\smallskip}
\newcommand{\csec}[2]{\hyperlink{ch#1}{C.#1\enspace #2}}
\newcommand{\subh}[1]{\subsubsection*{#1}}
\newcommand{\emphjp}[1]{\emph{#1}}
\newcommand{\bnote}[1]{\par\smallskip\noindent #1\par\smallskip}
\newcommand{\chaptertitle}[4]{%
  \Needspace{8\baselineskip}\hypertarget{ch#1}{}\subsection{#3}\label{red:#1}%
  \markboth{C.#1.\enspace #3}{}}
\newcommand{\topic}[1]{\par\Needspace{4\baselineskip}\subsubsection*{#1}}
\newcommand{\point}[2]{\par\begingroup\setlength{\leftskip}{1.85em}\noindent
  \llap{\makebox[1.85em][l]{\bfseries #1}}#2\par\endgroup}
\newsavebox{\formbox}
\newlength{\formwidth}
\newcommand{\formula}[2]{\par\nobreak\begingroup
  \setlength{\formwidth}{\linewidth}
  \if\relax\detokenize{#1}\relax\else\addtolength{\formwidth}{-43pt}\fi
  \sbox{\formbox}{$\displaystyle #2$}
  \vspace{2.6pt}\noindent\makebox[\linewidth][c]{%
  \ifdim\wd\formbox>\formwidth\typeout{EQSCALE \the\inputlineno: \the\wd\formbox}%
  \resizebox{\formwidth}{!}{\usebox{\formbox}}\else\usebox{\formbox}\fi}%
  \if\relax\detokenize{#1}\relax\else\llap{\small(\thesubsection.#1)}\fi
  \par\vspace{2.6pt}\endgroup}

\newcounter{mainresult}
\renewcommand{\themainresult}{\Alph{mainresult}}
\newcounter{paperresult}[section]
\renewcommand{\thepaperresult}{\thesection.\arabic{paperresult}}

\newcommand{\mainresultitem}[3]{%
  \par\Needspace{7\baselineskip}\refstepcounter{mainresult}\label{#1}%
  \answer{Main Theorem~\themainresult (#2)}{#3}}
\newcommand{\resultitem}[4]{%
  \par\Needspace{6\baselineskip}\refstepcounter{paperresult}\label{#2}%
  \answer{#1~\thepaperresult (#3)}{#4}}
\newcommand{\resultref}[2]{\hyperref[#2]{#1~\ref*{#2}}}
\newcommand{\mainA}{\resultref{Main Theorem}{thm:integrable}}
\newcommand{\mainB}{\resultref{Main Theorem}{thm:hard}}

%% file: introduction.tex
\thispagestyle{plain}
\pdfbookmark[1]{the computational meaning of quantum integrability}{opening}
\noindent{\romanface\bfseries\fontsize{17}{21}\selectfont
the computational meaning of quantum integrability\par}
\bigskip
\noindent\textbf{Abstract.}\quad
Which computations does integrability make easier in one-dimensional quantum spin systems? We show how integrability can reduce the cost of computing the free energy density and finite-temperature correlation functions in the thermodynamic limit.

We consider nearest-neighbor spin-$1/2$ chains invariant under translations and spatial reflection. For each chain, we fix the Hamiltonian and a positive rational inverse temperature. For every known integrable model in this class, we give classical algorithms that compute the free energy density and the reduced Gibbs state on any fixed interval to accuracy $\varepsilon$ in time polynomial in $\log(1/\varepsilon)$. Under a complexity-theoretic assumption, we show that for almost every nonintegrable model in the same class, neither task admits such an algorithm. This hardness persists even for the magnetization of a single spin.
\par

\bigskip
\begingroup
\noindent{\bfseries Contents}\par\nobreak\smallskip
\fontsize{9.8}{12.5}\selectfont
\newcommand{\contentsrow}[2]{%
  \noindent\hyperref[#1]{#2}\nobreak\enspace\dotfill\enspace
  \hyperref[#1]{\pageref*{#1}}\par}
\newcommand{\mainsectionrow}[1]{%
  \contentsrow{sec:#1}{\makebox[1.65em][l]{\ref*{sec:#1}}\nameref*{sec:#1}}}
\mainsectionrow{intro}
\mainsectionrow{tasks}
\mainsectionrow{statements}
\mainsectionrow{integrable}
\mainsectionrow{typical}
\mainsectionrow{general}
\mainsectionrow{conj}
\mainsectionrow{discussion}
\contentsrow{sec:bibliography}{References}
\contentsrow{app:charges}{Appendices A--G}
\endgroup

\section{Introduction}\label{sec:intro}
\subsection{What is solvable in a quantum integrable system?}\label{sec:solvability}

Quantum integrable systems are often described as “exactly solvable models.” But what, precisely, can we solve? Can we find all the energy eigenvalues and eigenstates? Predict the time evolution from a given initial state? Or calculate physical quantities in thermal equilibrium? Surprisingly, although so many quantum systems have been “solved exactly,” there is still no consensus on the sense in which quantum integrable systems are solvable \cite{cauxMossel}.

One might define a model as solvable if it admits a Bethe ansatz solution or can be constructed from an $R$-matrix satisfying the Yang--Baxter equation. Such a definition leaves something to be desired. If a completely different method yielded an equally concise solution for another model, we would surely want to call that model exactly solvable too. A definition of solvability should be independent of the method used to solve the model \cite{linksParadox}.

Yet given enough time and memory, we can in principle diagonalize the Hamiltonian of any finite quantum spin system, compute its equilibrium properties, and predict its time evolution to arbitrary accuracy. In this sense every finite model is solvable.

A natural way to distinguish models is to ask how much information we need to represent a solution and how much time we need to compute it. How do these requirements grow with the size of the system or the precision we demand? Their rates of growth allow us to compare models independently of the speed of any particular computer.
Computational complexity theory thus provides a natural framework for defining what it means for a quantum system to be solvable.

\subsection{Which computational problem should we choose?}\label{sec:question}

Computational complexity theory makes precise what it means for a problem to be easy. We still have to decide which computations we expect to be easy in a quantum integrable system.
An obvious candidate is the eigenvalue problem for the Hamiltonian. In the spin-$1/2$ XXZ chain of length $L$, for instance, the Bethe ansatz describes each Bethe eigenstate by just $O(L)$ parameters \cite{xxzstates,baxterCompleteness}.

Suppose we wish to list all the energy eigenvalues. Since their number, counted with multiplicity, grows exponentially with system size, it is natural to allow polynomial time per eigenvalue.
Yet with unrestricted workspace, one can enumerate the eigenvalues with polynomial delay even for some spin chains with no nontrivial local conserved quantities (\namerefsec{sec:enum}). Conversely, under a complexity-theoretic assumption, there are integrable systems for which no choice of quantum numbers allows us to compute the eigenvalue corresponding to a given label in polynomial time (\namerefsec{sec:index}).

Requiring only that we be able to find the ground state would be too weak a criterion. The AKLT model, widely regarded as nonintegrable, has a remarkably simple exact ground state \cite{aklt,parkLee,akltcharges}.

Predicting time evolution is another natural candidate. In classical mechanics, Liouville--Arnold integrability allows one to solve the equations of motion by quadratures \cite[Sec.~49]{arnold}. One might reasonably expect a corresponding computational advantage in quantum integrable systems.

Start from a product state, let the system evolve, and ask for the probability of a particular outcome of a single-site measurement. If the evolution time grows at most polynomially with system size, the decision problem with a constant promise gap belongs to BQP, since a quantum computer can simulate the evolution \cite{simulation}.
In fact, the problem can be BQP-complete, meaning that it is as hard as any decision problem a quantum computer can solve efficiently. Consider the uniform nearest-neighbor chain with ten states per site constructed by Nagaj and Wocjan \cite{nw}. Choose the readout time uniformly from a prescribed interval. The corresponding decision problem for the time-averaged measurement probability is BQP-complete even when the Hamiltonian is fixed.

\Needspace{6\baselineskip}
One might hope that the situation is different for integrable systems and that predicting their dynamics can never be BQP-complete.

Rather inconveniently, the model we just cited is itself integrable.
Indeed, as we show in \namerefsec{sec:nw}, a regular $R$-matrix satisfying the Yang--Baxter equation generates the two-site interaction of the Nagaj--Wocjan Hamiltonian.

These examples illustrate the difficulty of choosing a computational problem that captures the solvability of quantum integrable systems.
Fortunately, physics offers a natural candidate. Computing equilibrium properties at positive temperature takes into account contributions from the ground state all the way up to highly excited states, without requiring us to specify individual eigenstates or choose an initial state.

\subsection{Computing physical quantities in the thermodynamic limit}\label{sec:thermo}

Our first object of study is the free energy density in the thermodynamic limit,
\[
 f(\beta)=-\lim_{L\to\infty}\frac{1}{\beta L}\log\Tr e^{-\beta H_L},
\]
where $H_L$ is the Hamiltonian of a quantum spin chain of length $L$ and $\beta>0$ is the inverse temperature.

The free energy density has several attractive features as a measure of solvability. In the zero-temperature limit it reduces to the ground-state energy density. As the temperature rises, it reflects contributions from excited states over a wider range of energies. One of the striking features of the Bethe ansatz is its unified treatment of states across the spectrum. It is natural to look for a manifestation of this solvability in the calculation of the free energy density.

Moreover, if we stack two chains of the same length without coupling them, their partition functions multiply. Thus
\begin{equation}\label{eq:add}
 f_\beta(H\otimes I+I\otimes K)=f_\beta(H)+f_\beta(K).
\end{equation}
If we can compute the contribution of the added chain $K$ efficiently on its own, it is easy both to form the sum and to recover the contribution of the original chain from it. By the variational principle, a boundary term $B$ changes the finite-chain free energy per site by at most $\|B\|/L$. The thermodynamic limit thus isolates a bulk property independent of the choice of boundary conditions.

Our second problem concerns finite-temperature correlation functions. More precisely, for any fixed finite interval $I$ of the infinite chain, we compute the reduced density matrix $\rho_I(\beta)$ of the Gibbs state. This is equivalent to computing all equal-time correlation functions within $I$.

In the thermodynamic limit, the chain length $L$ is no longer a parameter. If we fix the Hamiltonian and temperature as well, the free energy density is just a single real number. We therefore study how the computation time grows as we ask for more accurate answers. We write the allowed error as $\varepsilon=2^{-s}$ and call $s$ the number of bits of precision. Earlier work on ground-state energy densities in two dimensions also treats the complexity of a thermodynamic limit for a fixed model as a function of precision \cite{watsonCubitt,aharonovIrani}.

We can now state our central question.
\begin{quote}
Fix the Hamiltonian and temperature of a one-dimensional quantum spin system and take the thermodynamic limit. Does the ability to compute the free energy density and finite-temperature correlation functions in time polynomial in the number of bits of precision characterize quantum integrability?
\end{quote}

\subsection{Previous work on the free energy density and thermal correlations}

Physicists have long studied how to compute thermodynamic quantities and finite-temperature correlation functions in one-dimensional quantum spin systems, both integrable and nonintegrable.

Powerful methods for integrable systems include the thermodynamic Bethe ansatz (TBA) and the quantum transfer matrix (QTM) method \cite{takahashiSuzuki,suzukiInoue,klumper,tba}. For the spin-$1/2$ XXZ chain, Takahashi reduced the calculation of the free energy density in the thermodynamic limit to a nonlinear integral equation for a single unknown function \cite{takahashiSingle}. Shiroishi and Takahashi used this equation to obtain high-temperature expansions of the specific heat and magnetic susceptibility of the isotropic Heisenberg chain through order 100 \cite{highT}.

For finite-temperature correlations, Göhmann, Klümper, and Seel expressed a generating function for XXZ correlations as a multiple integral \cite{gks} and proposed an integral formula for the reduced density matrix of any finite interval \cite{gksDensity}. Göhmann, Hasenclever, and Seel proved the formula \cite{ghsDensity}. At the isotropic point, Tsuboi used it to obtain high-temperature expansions of short-range correlations \cite{tsuboiHT}. Aufgebauer and Klümper showed how to determine finite-temperature correlations in the Heisenberg chain from discrete functional equations \cite{aufgebauer}.

Numerical methods have also been developed for nonintegrable systems. As early as 1998, Maisinger and Schollwöck applied the density matrix renormalization group (DMRG) to a transfer matrix to compute thermodynamic quantities for a Heisenberg chain with next-nearest-neighbor interactions directly in the thermodynamic limit \cite{maisinger}.

Recent work in quantum information theory gives explicit bounds on running time as a function of accuracy for general one-dimensional systems, including nonintegrable ones. Assuming exponential decay of correlations, Kuwahara and Saito gave a classical algorithm for computing the free energy per site of a chain of length $L$ at fixed positive temperature to accuracy $\varepsilon$ in time $L\,\poly(1/\varepsilon)$ \cite{ksFinite}.

Fawzi, Fawzi, and Scalet used a finite-dimensional approximation of the noncommutative transfer operator introduced by Araki in 1969 \cite{araki}. For translation-invariant finite-range quantum spin chains, their classical algorithm computes both the free energy density and the reduced Gibbs state on any fixed interval in the thermodynamic limit in time $\exp(O(s/\log s))$ \cite[Theorem~1.1 and Corollary~3.3]{ffs}. Scalet subsequently improved the bound for the free energy density to $\exp(O(\sqrt{s}\log s))$ \cite[Theorem~1]{scalet}.

Thus, for both problems, the running time can be made subexponential in the number of bits of precision, irrespective of integrability. How integrability affects the complexity of these problems has remained unclear.

\subsection{Our results}\label{sec:overview}

We study nearest-neighbor spin-$1/2$ chains invariant under translations and spatial reflection. We fix the Hamiltonian and a positive rational inverse temperature and take the thermodynamic limit.
The three known integrable families in this class are the XXZ chain in a longitudinal field, the XYZ chain at zero field, and the XY chain in a transverse field. For every model in these families, we give classical algorithms that compute the free energy density and the reduced Gibbs state on any fixed interval in time polynomial in $s$ (\mainA{}).

Assuming $\mathrm{NE}\not\subseteq\mathrm{BPE}$, we show that for almost every nonintegrable system in this class, neither task admits such an algorithm (\mainB{}).
The hardness result holds even if we allow a different algorithm for each Hamiltonian and ask only for the magnetization of a single spin.

These results give a complexity-theoretic basis for the long-standing physical intuition that quantum integrable systems are “exactly solvable.”

%% file: tasks.tex
\section{Choosing a computational task to characterize solvability}\label{sec:tasks}
To characterize the solvability of quantum integrable systems in terms of computational complexity, we must first decide which computational task to study.
For several natural choices, we construct models in which familiar mathematical criteria for quantum integrability and the ability to perform the task efficiently do not coincide.

\subsection{The eigenvalue problem for the Hamiltonian}\label{sec:finite}
One of the most natural interpretations of solvability in a quantum integrable system is the ability to find all eigenvalues and eigenstates of the Hamiltonian.
We begin with the simpler problem of finding all the eigenvalues.

In this section we place the same finite-dimensional space $\mathbb C^d$ at each site of a one-dimensional chain and fix a Hermitian matrix $h$ acting on two adjacent sites.
We assume that its entries are algebraic numbers.
Consider first the spectrum of the periodic chain $H_L=\sum_{i=1}^L h_{i,i+1}$ with $L+1\equiv1$.
Writing down all $d^L$ eigenvalues, counted with multiplicity, already takes exponential time.
We therefore ask how much time it takes to obtain one eigenvalue. There are at least two ways to formulate this question.

The inputs are the chain length and the requested precision, encoded in unary as $1^L$ and $1^s$, respectively.
In both tasks below, we require a one-to-one correspondence between the $d^L$ outputs and the true eigenvalues, counted with multiplicity, with error at most $2^{-s}$ for each pair.

\begin{enumerate}[label=(\roman*)]
\item \emphjp{Enumeration.} Output the values in any order, allowing at most $\poly(L,s)$ time before the first output, between successive outputs, and from the last output until the algorithm halts.
\item \emphjp{Specifying the quantum numbers.} Given an additional input $z\in\{0,\ldots,d-1\}^L$, return one value in $\poly(L,s)$ time.
It suffices that the outputs satisfy the condition above as $z$ ranges over all labels. We impose no rule such as ordering by energy.
\end{enumerate}

See \cite{delay} for the notion of delay in enumeration and \cite{sommaSolvability} for a definition of solvability in terms of the efficient computation of individual eigenpairs.
In both tasks we count bit operations on a deterministic classical machine.
An algorithm for (ii) gives one for (i) by running through the labels in order.
An enumeration algorithm alone, however, takes exponential time to reach the last output.

The examples below allow arbitrary finite local dimension, whereas our main theorems concern spin-$1/2$ chains.
In this section, Yang--Baxter integrability means that a regular $R$-matrix of difference form generates the two-site interaction.

\Needspace{8\baselineskip}
\subsection{Enumerating the entire spectrum}\label{sec:enum}

\resultitem{Proposition}{prop:enum}{Enumeration in a chain without nontrivial local conserved quantities}{
For sufficiently large fixed $d$, there exists a uniform nearest-neighbor periodic chain that satisfies (i) and has the following property.
For $L\ge8$, the only conserved quantities expressible as sums of terms supported individually on at most $\lfloor L/2\rfloor$ consecutive sites are linear combinations of $I,H_L$.
The terms may depend on position. The enumeration algorithm may use unrestricted working space.}

The key to this result is degeneracy.
Suppose we know before starting the computation that zero is an eigenvalue of very high multiplicity.
An algorithm can then output zeros repeatedly while computing the remaining eigenvalues between outputs.
If the multiplicity is large enough, the delay between outputs can be polynomial even when the remaining eigenvalues take exponential time to compute.

\lead{Construction of the model}
Label the basis at each site by $d$ colors and set
\[
 F=\sum_{a,b}|a\rangle\langle b|,\qquad
 B=\sum_{a,b}|aa\rangle\langle bb|+\sum_a|aa\rangle\langle aa|,\qquad
 (2d+1)H_L=\sum_i(B_{i,i+1}+F_i).
\]
This chain has at most $(1+L^2)64^L$ distinct energies.
Crucially, this bound is independent of the number of colors $d$.
In Appendix~\ref{app:colors} we show that for some constant $C$ independent of $d$, we can tabulate approximations to all distinct levels and their exact multiplicities in time $C^L\poly(L,s,\log d)$.
We also prove the claim about conserved quantities there.

\lead{Multiplicity of the zero eigenvalue}
Divide the sites of the ring into three groups with adjacent sites in different groups and assign disjoint sets of $\lfloor d/3\rfloor$ colors to the three groups.
At each site take the subspace of vectors supported on its assigned colors whose components sum to zero.
Both $F_i$ and $B_{i,i+1}$ vanish on the tensor product of these subspaces.
Thus we have $M=(\lfloor d/3\rfloor-1)^L$ zeros available from the outset.

\lead{Enumeration algorithm}
Fix $d$ so that $\lfloor d/3\rfloor-1>C$.
The table takes at most $M Q(L,s)$ steps to compute for some fixed polynomial $Q$.
Output one zero every $Q(L,s)$ steps. Once the table is ready, subtract the number of zeros already output from the multiplicity of zero and output the remaining values in sequence.
We can identify zero as the smallest eigenvalue of a positive semidefinite matrix.
The preprocessing time includes arranging the table in output order, with one value and its multiplicity per row, and returning to the first row.
This gives polynomial delay throughout, including the time to the first output and the time to halt.

\Needspace{8\baselineskip}
\subsection{Computing one eigenvalue from its quantum numbers}\label{sec:index}

In the previous example, the algorithm used the time between successive copies of one eigenvalue to compute the others.
Task (ii) rules out this strategy. We now encounter the opposite problem.

\resultitem{Proposition}{prop:index}{Boundary conditions and quantum-number labels}{
There exists a fixed Yang--Baxter integrable interaction for which task (ii) can be solved in polynomial time on an open chain but, assuming $\mathsf{NP}\ne\mathsf{PSPACE}$, admits no polynomial-time algorithm on a periodic chain.
The algorithm is free to choose how to assign the quantum numbers.}

Adding a single bond between the ends of an open chain can make it hard to compute an eigenvalue from its quantum numbers.
This difference arises from a unitary transformation that acts on the internal degrees of freedom whenever two particles of different species exchange positions.

\lead{Particle exchange and internal degrees of freedom}
Take the single-site space to be $X\oplus Y$ and let $U$ be a unitary from $X\otimes Y$ to $Y\otimes X$.
Define $J_U$ to act on pairs of different species by $U$ or $U^\dagger$ according to their order and to vanish on pairs of the same species.
With $P_X$ the projection onto $X$, set
\[
 h(b,t)=b(P_X\otimes I+I\otimes P_X)+tJ_U .
\]
For now take $b=37/35$ and $t=12/35$, so that $b^2-t^2=1$ and $b>3t$.

\lead{A regular solution}
Let $P$ be the full swap and write $R(u)=P\check R(u)$.
Following the XXC model \cite{xxc}, take $\check R(u)$ to be $e^{bu}a_\pm(u)I$ on $X\otimes X$ and $Y\otimes Y$, respectively, and $e^{bu}(I+c(u)J_U)$ on the direct sum of the two mixed-species spaces, where
\[
 a_\pm(u)=\cosh u\pm b\sinh u,\qquad c(u)=t\sinh u.
\]
Then $\check R(0)=I$ and $\check R'(0)=h(b,t)$.
When both species occur on three sites, the configurations form a path as the position of the minority species varies.
Transporting an internal basis along the two edges of this path makes the exchange on each edge the identity on the internal space.
Up to a common scalar, in the order $XXY,XYX,YXX$, the matrix of $\check R_{12}$ is
$\left(\begin{smallmatrix}a&0&0\\0&1&c\\0&c&1\end{smallmatrix}\right)$,
and that of $\check R_{23}$ is obtained by reversing both the row and column order.
Here $a$ is the function corresponding to the majority species.
For $w=u+v$ we have
\[
 a(u)a(v)=a(w)+c(u)c(v),\qquad a(u)c(w)=a(w)c(u)+c(v)
\]
and the same identities with $u,v$ interchanged.
Substitution gives
\[
 \check R_{12}(u)\check R_{23}(w)\check R_{12}(v)
 =\check R_{23}(v)\check R_{12}(w)\check R_{23}(u).
\]
If all three sites carry the same species, both sides act by the same scalar. Thus there is no restriction on the choice of $U$.

\lead{Open chains and rings}
On an open chain let $r$ be the number of copies of $X$.
Sort the configuration into $X^rY^{L-r}$ by successively exchanging $YX$ for $XY$.
Any two exchanges available at the same step act on disjoint sites and hence commute.
Induction on the number of inversions therefore shows that the product of unitaries associated with sorting is independent of the path.
Similar changes of basis appear in the spectral analysis of open XXC chains \cite{openXXC}, in hopping models with internal degrees of freedom \cite{kumarOpen}, and in the elimination of unitaries along paths in a graph \cite{unitaryGraph}.
Once we identify the internal spaces of the configurations by means of this product, every bond acts trivially on the internal degrees of freedom.
What remains is a free-fermion system whose one-particle matrix is $t$ times the adjacency matrix of the path plus a diagonal matrix whose entry at each vertex is $b$ times its degree.

We need only interpret the positions of the $X$ symbols in the label as the indices of occupied modes and sum their one-particle energies.
The choices of colors give $(\dim X)^r(\dim Y)^{L-r}$ internal states for each set of modes.
Since the one-particle matrix is rational and symmetric, we can compute its inertia after subtracting a threshold times the identity, using elimination by congruence over the rationals.
Bisection then approximates each eigenvalue to within $2^{-s}/L$. The minors have polynomial bit length.

On a ring, a particle can travel all the way back to its starting point without recovering its original internal state.
Indeed, after the same change of basis as on the open chain, an exchange across the last bond still acts on the internal degrees of freedom.
In particular, with only one $X$, write $S$ for its right shift. The Hamiltonian is then $2bI+t(S+S^\dagger)$.
In Appendix~\ref{app:labels} we choose a permutation $U$ with phases so that the cycles of this shift encode the truth of quantified Boolean formulas.
If a polynomial-time algorithm for task (ii) existed, a label yielding the specified level would serve as a witness verifiable in polynomial time for a $\mathsf{PSPACE}$-complete problem.
This argument gives no lower bound for enumeration in arbitrary order.

\Needspace{8\baselineskip}
\subsection{Predicting time evolution}\label{sec:nw}
In the preceding construction, we were free to choose the unitary $U$ acting on the internal degrees of freedom when two particles exchange positions. Every such choice preserves Yang--Baxter integrability.
The same mechanism occurs in the model that Nagaj and Wocjan \cite{nw} constructed to implement universal quantum computation by Hamiltonian time evolution.

\lead{A decision problem for measurement probabilities}
On an open chain, take the initial state to be a computational basis product state $|x\rangle$ and fix a projector $Q$ on the output site.
Assume that the entries of the projector are also algebraic numbers.
For a time chosen uniformly from $[0,T]$, the measurement probability is
\[
 \bar p=\frac{1}{T}\int_0^T
 \langle x|e^{iH_L t}Qe^{-iH_L t}|x\rangle\,dt .
\]
Given the promise that either $\bar p\ge 1/2+\delta$ or $\bar p\le 1/2-\delta$, distinguish the two cases.
Here $\delta>0$ is constant, and $T$ is polynomially bounded in $L$ and can be approximated efficiently.
The derivative of the integrand is bounded in absolute value by $2\|H_L\|=O(L)$.
Thus we can choose uniformly from polynomially many equally spaced times, simulate the time evolution on a quantum computer, and measure.
Independent repetitions of the entire trial, including the choice of time, reduce the error probability to at most $1/3$.

In the chain of local dimension~10 introduced by Nagaj and Wocjan \cite[Sec.~II]{nw}, one can encode a quantum circuit and its input in the initial product state.
Symbols representing gates move to the left, and the computation is complete once sufficiently many have passed a designated point.
Their positions correspond to occupied sites in a free-fermion system.

In Appendix~\ref{app:readout} we use the one-body density matrix to bound the probability of completion directly.
With the readout time chosen uniformly from $[0,T]$ for a suitable $T=O(L)$, this probability satisfies $p_{\rm done}>19/24$.
The program states of completed and incomplete configurations are orthogonal.
Taking $0$ as the accepting output and $Q=(I+Z)/2$ on the output qubit, we obtain, for a circuit with error probability at most $1/3$,
\[
 \bar p\ge \tfrac23 p_{\rm done}\ge\tfrac{19}{36}\quad\text{(yes instances)},\qquad
 \bar p\le 1-\tfrac23 p_{\rm done}\le\tfrac{17}{36}\quad\text{(no instances)}.
\]
Thus the decision problem above is BQP-complete for $\delta=1/36$.
This result does not cover a fixed readout time or periodic boundary conditions.

If predicting the dynamics of a model is this hard, what can we compute in thermal equilibrium?

\resultitem{Proposition}{prop:nw}{Integrability and thermal equilibrium of the Nagaj--Wocjan chain}{
A regular $R$-matrix of difference form on the full local space generates the two-site interaction of the Nagaj--Wocjan chain of local dimension~10.
At any fixed positive rational inverse temperature, the free energy density and the reduced Gibbs state on any fixed interval in the thermodynamic limit can be computed on a classical computer in time polynomial in the number of bits of precision required.}

\lead{Integrability on the full local space}
Nagaj and Wocjan use a free-fermion representation on the computational subspace.
Here we examine the two-site interaction itself before choosing an initial state for the computation.
Write $a,p$ for the blank and the pointer, respectively.
Each symbol carries one data qubit, so the spaces
\[
 X=\operatorname{span}\{a,p\}\otimes\mathbb C^2,\qquad
 Y=\operatorname{span}\{W,S,I\}\otimes\mathbb C^2
\]
have dimensions $4$ and $6$, respectively.
Writing the program symbols first, followed by the data in site order, we can express the transition in \cite[Eqs.~(10) and~(11)]{nw} as
\[
 U=\sum_{g\in\{W,S,I\}}\bigl(|ga\rangle\langle ag|\otimes I_4
                  +|gp\rangle\langle pg|\otimes U_g\bigr),
\]
where $U_g$ is the two-qubit gate corresponding to the symbol $g$.
Then $U$ is a unitary from $X\otimes Y$ to $Y\otimes X$, and the interaction is $h(0,-1)=-J_U$.
Writing $P_{=},P_{\ne}$ for the projections onto pairs of the same and of different species, respectively, set
\[
 \check R(u)=\cos u\,P_{=}+P_{\ne}-\sin u\,J_U .
\]
Taking $a_\pm(u)=\cos u$ and $c(u)=-\sin u$ in the three-site calculation of the preceding subsection gives the same addition formulas, with $\check R(0)=I$ and $\check R'(0)=-J_U$.
The sorting transformation for the open chain also applies unchanged.
In the sorted basis, however, the observable for a data qubit depends on the product of gates for each configuration. The change of basis alone therefore does not yield an efficient classical algorithm for the measurement probability.

\lead{Thermal equilibrium for the same interaction}
For the partition function, this difficulty disappears because the trace is invariant under unitary transformations.
In the sorted basis of the open chain, the subspace with $r$ copies of $X$ has weight $4^r6^{L-r}$.
The one-particle energies are $-2\cos(\pi j/(L+1))$ for $1\le j\le L$.
For each mode we add the weight $6$ for an empty mode to the weight $4e^{2\beta\cos(\pi j/(L+1))}$ for an occupied mode. The product of these sums over all modes gives the partition function.
It follows that
\[
 f_\beta=-\frac{1}{\pi\beta}\int_0^\pi \log(6+4e^{2\beta\cos\theta})\,d\theta .
\]

The sorting transformation also gives the reduced state on a fixed interval.
Write $H_{\rm bin}$ for the Hamiltonian of the binary chain obtained by making each species one-dimensional, and $N_X$ for the number of copies of $X$.
Normalize $\exp[-\beta H_{\rm bin}+\log(4/6)N_X]$ to a state and denote its restriction to the interval by $\sigma_k$.
For a word $u$ of species labels on the interval with $r$ copies of $X$, let $W_u$ be the unitary that maps the internal space of the sorted word to that of $u$.
If $u,v$ contain the same number of copies of $X$, the corresponding block of the reduced state of the physical chain is
\[
 (\rho_k)_{u,v}=(\sigma_k)_{u,v}\frac{W_u W_v^\dagger}{4^r6^{k-r}}.
\]
Otherwise the block vanishes.
Indeed, with the word outside the interval fixed, we can transform $v$ into $u$ by exchanges entirely within the interval.
By path independence, the partial trace over the exterior simply multiplies by the number of exterior color assignments, leaving the number of interior color assignments in the denominator.
Taking the limit in the bulk of the open chain gives the infinite-chain state by uniqueness at positive temperature \cite{araki,bluhm}.

For the binary chain, summing over the sine modes of the open chain and taking the limit gives the bulk two-point function
\[
 \langle c_i^\dagger c_j\rangle
 =\int_{-\pi}^{\pi}\frac{e^{i(i-j)\theta}}{1+(6/4)e^{-2\beta\cos\theta}}\,
 \frac{d\theta}{2\pi}.
\]
For number-conserving matrix elements on the interval, the Jordan--Wigner strings outside the interval cancel, and Wick's theorem reduces the calculation to a fixed number of two-point functions \cite{peschelMatrix}.
For fixed positive rational $\beta$, both integrands are periodic and analytic in a strip of fixed width about the real axis.
The integrand in the free energy formula is even, so we can write the integral as half the integral over a full period.
In an average over $n$ equally spaced points, only Fourier modes with indices divisible by $n$ survive, and the sum of all terms other than the constant term is $e^{-\Omega(n)}$.
It therefore suffices to evaluate the integrands at $O(s)$ points to $s+O(\log s)$ bits each, giving polynomial bit time for both tasks.

The Nagaj--Wocjan model is particularly instructive in light of the results of this section.
Consider the seemingly simple task of computing the probability of a particular outcome when measuring a single spin.
For a given initial state, the decision problem for this probability, averaged over the readout time, can be BQP-complete.
In thermal equilibrium on the infinite chain with the same interaction, we can efficiently compute the probability of the very same outcome to arbitrary precision.

To understand which computations integrability makes easier, we must therefore choose the task carefully.
In the following sections we focus on computing the free energy density and finite-temperature correlation functions in the thermodynamic limit.

%% file: results.tex
\Needspace{9\baselineskip}
\section{Problem setting and main results}\label{sec:statements}

\subsection{Formulation of the computational problems}

Consider a translation-invariant quantum spin chain with a copy of $\mathbb C^d$ at each site. Let $h$ be a Hermitian operator acting on $r$ consecutive sites. With periodic boundary conditions, the Hamiltonian is
\[
 H_L=\sum_{i=1}^{L}\tau_i(h),
\]
where $\tau_i$ denotes translation by $i$ sites.

Write $\beta>0$ for the inverse temperature and $Z_L=\Tr e^{-\beta H_L}$ for the partition function. The quantities we wish to compute are the free energy density in the thermodynamic limit,
\begin{equation}\label{eq:f}
 f_\beta(h)=-\frac{1}{\beta}\lim_{L\to\infty}\frac{1}{L}\log Z_L,
\end{equation}
and the reduced Gibbs state on an interval of any fixed length $k$,
\begin{equation}\label{eq:rho}
 \rho_k(h,\beta)=\lim_{L\to\infty}\Tr_{[1,k]^c}\frac{e^{-\beta H_L}}{Z_L}.
\end{equation}
We will often use the dimensionless pressure
\[
 p_\beta(h)=-\beta f_\beta(h).
\]
Here $\log$ denotes the natural logarithm. Araki's results \cite{araki} imply that these thermodynamic limits exist and are real-analytic functions of the interaction parameters.

For fixed $k$, computing $\rho_k$ has the same computational complexity as computing all equal-time correlation functions within the interval. In a spin-$1/2$ system, for instance, the expectation values of all Pauli strings on the interval determine $\rho_k$.

\subh{The two computational problems}
Fix the Hamiltonian and the inverse temperature. We allow any positive rational value of $\beta$. The input is the required number of bits of precision, given in unary as $1^s$. We consider the following two problems.

\begin{enumerate}[label=(\roman*)]
\item \emph{Free energy density.} Output a dyadic rational $\widetilde f$ satisfying
\[
 |\widetilde f-f_\beta(h)|\le 2^{-s}.
\]
\item \emph{Finite-temperature correlation functions.} For any fixed positive integer $k$, output a matrix $\widetilde\rho_k$ in which the real and imaginary parts of each entry are dyadic rationals. The matrix must satisfy
\[
 \|\widetilde\rho_k-\rho_k(h,\beta)\|_1\le 2^{-s}.
\]
\end{enumerate}
Here $\|\cdot\|_1$ denotes the trace norm. We call a problem \emph{easy} if a deterministic classical algorithm solves it in time polynomial in $s$. We measure time in bit operations.

Both the algorithm itself and the polynomial bounding its running time may depend on the Hamiltonian, the inverse temperature, and the length of the interval.

\subh{Relation to Hamiltonian complexity}
In Hamiltonian complexity, the Hamiltonian itself is often part of the input, as in the local Hamiltonian problem. This formulation allows one to study the complexity of algorithms that apply to every Hamiltonian in a given class.

Physicists also ask how hard it is to compute physical quantities for a single, fixed Hamiltonian. In the study of quantum integrable systems, a long-standing approach is to identify mathematical structures specific to a model and exploit them to compute its physical properties.

Several authors have studied computational complexity for individual Hamiltonians. Gottesman and Irani \cite{gottesmanIrani} established hardness for the ground-state energy problem in a translation-invariant one-dimensional quantum system with a fixed local interaction and only the system size as input. Watson and Cubitt \cite{watsonCubitt} and, independently, Aharonov and Irani \cite{aharonovIrani} established hardness for the ground-state energy density in the thermodynamic limit of two-dimensional systems, with a fixed Hamiltonian and only the requested precision as input.

All three results concern ground-state energies. Here we study the free energy density and correlation functions at positive temperature. We are particularly interested in how the computational complexity intrinsic to an individual Hamiltonian relates to its mathematical structure.

\subh{Real coefficients}
For rational or algebraic coefficients, the usual model of bit computation suffices. We also want to study hardness for almost every model in a continuously parametrized family.

This raises a difficulty. Almost every real number is uncomputable. The thermodynamic quantities might therefore be hard to compute simply because the coefficients of the Hamiltonian are themselves uncomputable.

We give the algorithm an oracle that allows it to read any binary digit of each coefficient. More precisely, for each real coordinate $v\in(-1,1)$, a query consisting of a positive integer $j$ written in binary returns the $j$th digit after the binary point of $(1+v)/2$. When two expansions are possible, we take the one ending in zeros. The time spent writing queries counts toward the running time. For a fixed coefficient outside this interval, first divide it by a fixed power of two that puts it in $(-1,1)$.

We can now ask whether equilibrium quantities remain hard to compute even with direct access to the bits of the Hamiltonian coefficients.

\subsection{Polynomial-time algorithms for integrable systems}

We now consider nearest-neighbor spin-$1/2$ chains invariant under translations and spatial reflection. Up to an additive constant, their Hamiltonians take the form
\begin{equation}\label{eq:spin}
 H_L=\sum_i \bigl(\boldsymbol\sigma_i^{\mathsf T}J\boldsymbol\sigma_{i+1}
                  +\boldsymbol h^{\mathsf T}\boldsymbol\sigma_i\bigr),
\end{equation}
where $\boldsymbol\sigma=(X,Y,Z)^{\mathsf T}$ is the vector of Pauli matrices, $J$ is a real symmetric $3\times3$ matrix and $\boldsymbol h\in\mathbb R^3$ is a uniform magnetic field.

Up to a global rotation in spin space, all known integrable systems in this class fall into the three families in Table~\ref{tab:models}.

\begin{table}[ht]
\centering\small
\caption{Known integrable models among reflection-symmetric nearest-neighbor spin-$1/2$ chains.}\label{tab:models}
\renewcommand{\arraystretch}{1.35}
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Model & Summand in the Hamiltonian\\
\midrule
XXZ chain in a longitudinal field & $J_x(X_iX_{i+1}+Y_iY_{i+1})+J_z Z_iZ_{i+1}+h Z_i$\\
XYZ chain at zero field & $J_xX_iX_{i+1}+J_yY_iY_{i+1}+J_z Z_iZ_{i+1}$\\
XY chain in a transverse field & $J_xX_iX_{i+1}+J_yY_iY_{i+1}+h Z_i$\\
\bottomrule
\end{tabularx}
\end{table}

We allow any of the couplings to vanish. For instance, the classical Ising chain is the special case $J_x=0$ of the XXZ chain in a longitudinal field.

Moreover, a recent classification of local conserved quantities \cite{classificationShort,classification} shows that every model in this class with a nontrivial local conserved quantity belongs to one of these three families. Here a local conserved quantity is nontrivial if its length exceeds that of the Hamiltonian itself (\namerefsec{sec:conventional}).

Our first main result is that we can efficiently compute the free energy density and finite-temperature correlation functions for all these models.

\mainresultitem{thm:integrable}{Efficient computation for integrable systems}{
For the XXZ chain in a longitudinal field, the XYZ chain at zero field, and the XY chain in a transverse field, both of the following problems are easy at any fixed positive rational inverse temperature $\beta$.
\begin{enumerate}[label=(\roman*)]
\item Compute the free energy density $f_\beta$ in the thermodynamic limit.
\item Compute the reduced Gibbs state $\rho_k$ on any fixed finite interval.
\end{enumerate}
In particular, if each coefficient of the Hamiltonian can be approximated in time polynomial in the requested number of bits of precision, both problems can be solved in polynomial time without a real-number oracle.}

For a fixed model, we impose no bound on the coupling strengths or the degree of anisotropy. The result holds even at arbitrarily low positive temperatures. The constants in the running time bound may depend on the couplings, the fields, the inverse temperature, and the interval length. Appendix~\ref{app:transfer-cost} gives a uniform bound for inputs with a common upper bound on the magnitudes of the couplings and fields.

We prove \mainA{} in \namerefsec{sec:integrable}.

\subsection{Computational hardness for nonintegrable systems}

Can we perform the same computations efficiently for nonintegrable systems?

The six independent entries of the real symmetric matrix $J$ and the three components of the field $\boldsymbol h$ give nine real parameters specifying the Hamiltonian in \eqref{eq:spin}. We take these as independent coordinates on the parameter space
\[
 \Omega=(-1,1)^9.
\]

The three families of integrable models described in the preceding subsection occupy a set of Lebesgue measure zero in this space. The classification of local conserved quantities also implies that almost every Hamiltonian has no nontrivial local conserved quantity. Indeed, consider the open set of full measure on which $J$ is nonsingular, its eigenvalues have pairwise distinct absolute values, and the field is nonzero. No global spin rotation can bring any of these Hamiltonians into one of the forms in Table~\ref{tab:models}.

To state the hardness result, we introduce two complexity classes. On inputs of length $n$, $\mathrm{NE}$ is the class of decision problems solvable in time $2^{O(n)}$ on a nondeterministic machine. The class $\mathrm{BPE}$ consists of decision problems solvable in the same time on a randomized machine with error probability at most $1/3$.

Our second main result is as follows.

\mainresultitem{thm:hard}{Computational hardness for nonintegrable systems}{
Assume $\mathrm{NE}\not\subseteq\mathrm{BPE}$. For any fixed positive rational inverse temperature $\beta$ and almost every Hamiltonian in $\Omega$, neither of the following problems is easy.
\begin{enumerate}[label=(\roman*)]
\item Compute the free energy density $f_\beta$ in the thermodynamic limit.
\item Compute the reduced Gibbs state $\rho_k$ on any fixed finite interval.
\end{enumerate}
Even computing the magnetization of a single spin,
\[
 \langle Z_i\rangle_\beta=\Tr(Z\rho_1),
\]
is not easy. These conclusions hold in the sense of both Lebesgue measure and Baire category.}

In other words, the set of Hamiltonians for which all these hardness statements hold simultaneously has full measure and is residual. A set is residual if its complement is meager, that is, a countable union of sets whose closures have empty interior.

To see what this means, fix a nonintegrable Hamiltonian and consider its free energy density. We are free to exploit any mathematical structure peculiar to that Hamiltonian. We may even use an entirely different algorithm for each Hamiltonian. Yet for almost every nonintegrable system, we cannot compute this one real number, the free energy density, in time polynomial in the requested number of bits of precision.

A stronger complexity assumption yields a quantitative lower bound on the running time. Specifically, suppose that for some $c>0$,
\[
 \mathrm{NE}\not\subseteq\mathrm{BPTIME}(2^{2^{cn}}).
\]
Then there is a $\delta>0$ such that, in the same sense as in \mainB{}, none of the problems in that theorem admits an algorithm running in time $2^{O(s^\delta)}$.

We prove \mainB{} in \namerefsec{sec:typical}.

\subsection{Extensions and outline of the proofs}

In the two main theorems, we restricted attention to reflection-symmetric nearest-neighbor spin-$1/2$ chains in order to compare the computational complexity of integrable and nonintegrable systems. Several of our results extend to wider classes of models.

First, we have classified the nearest-neighbor spin-$1/2$ chains with nontrivial local conserved quantities without assuming reflection symmetry. We obtain the same conclusion as in \mainA{} for all of them. We give the classification in Appendix~\ref{app:charges} and the corresponding algorithms in \namerefsec{sec:integrable} and Appendix~\ref{app:transfer}.

To compute the global spin rotation, we can exploit the fact that the model is fixed. The rank of the symmetric part of the coupling matrix, the multiplicities of its eigenvalues, and a choice of independent columns of each spectral projection constitute a finite amount of information that we can build into the machine. The gaps between distinct eigenvalues have a fixed positive lower bound. We can therefore approximate the spectral projections and orthonormalize the chosen columns. If the antisymmetric part is nonzero, we first find its axis. This procedure never requires us to decide equality between unknown real numbers.

We show in \namerefsec{sec:extend} that \mainB{} also holds when we drop reflection symmetry and when we allow any finite local Hilbert space dimension $d\ge2$.

The \emph{high-temperature expansion}, a familiar tool in statistical mechanics, plays a central role in the proofs of both main theorems.

In \namerefsec{sec:integrable} we exploit mathematical structures specific to integrable systems to compute the coefficients of the high-temperature expansion in time polynomial in the order of the expansion. Analyticity of thermodynamic quantities in one-dimensional quantum systems then gives efficient algorithms at the prescribed temperature.

In \namerefsec{sec:typical} we show how to encode the answer to a counting problem in the coefficients of the high-temperature expansion of a quantum spin chain. To derive \mainB{}, we show that if we could efficiently compute thermodynamic quantities for sufficiently many Hamiltonians, we could also recover these coefficients efficiently.

We start with the five-parameter family obtained by adding magnetic fields in two directions to the zero-field XYZ chain. Write $XX=X\otimes X$ and similarly for other products, and take $Z|1\rangle=-|1\rangle$. At inverse temperature $\beta=1$, the two-site interaction and the one-site measurement probability are
\begin{align}
 h&=J_xXX+J_yYY+J_zZZ+b_x(XI+IX)+b_z(ZI+IZ),\label{eq:five}\\
 \field&=\Tr\bigl(\rho_1\,|1\rangle\langle1|\bigr)=(1-\langle Z\rangle)/2.\label{eq:one}
\end{align}
The field components in the periodic sum are $2b_x,2b_z$. For this family we work on the open set $\|h\|<1$, equipped with Lebesgue measure and the relative topology. We state the reduction of a counting problem to computing the expansion coefficients of the pressure at the origin in \namerefsec{sec:cost} and prove it in Appendix~\ref{app:red}. At any other fixed positive rational inverse temperature $\beta$, dividing each pressure coefficient of total degree $j$ by $\beta^j$ yields the same coefficient as at $\beta=1$.

%% file: integrable.tex
\Needspace{11\baselineskip}
\section{Polynomial-time algorithms for integrable systems}\label{sec:integrable}

\subsection{How far must we carry the high-temperature expansion?}

Consider the isotropic spin-$1/2$ Heisenberg chain with nearest-neighbor interactions.
Bühler, Elstner and Uhrig \cite{buehlerHT} used a linked-cluster expansion to compute the high-temperature series for the specific heat and magnetic susceptibility through order~24.
Shiroishi and Takahashi \cite{highT} subsequently used Takahashi's integral equation, discussed in the introduction, to extend both series to order~100.

How many terms of the high-temperature expansion do we need to compute the free energy density or a correlation function at a given temperature to $s$ bits of precision?
How does the time needed to compute the coefficients grow with the order of the expansion?
We begin with the question of truncation.

Of course, if the desired inverse temperature $\beta$ lies outside the disk of convergence of the high-temperature expansion, there is no guarantee that summing more terms will give the correct value.
In one dimension, however, systems with finite-range interactions undergo no phase transition at positive temperature.
We can therefore use the high-temperature expansion to obtain a Taylor expansion at a slightly lower temperature and repeat the procedure until we reach the desired temperature.

\resultitem{Theorem}{thm:series}{Reduction to the computation of high-temperature coefficients}{
Let $b$ denote the inverse temperature and fix a target value $\beta>0$.
Suppose that, for the expansions at $b=0$ of the pressure $p_b$ and the reduced state $\rho_k(b)$ with $k$ fixed, we can compute the coefficients through order $m$ in time polynomial in $m$ and the number of bits of precision required.
Then both tasks are easy at $b=\beta$.}

Indeed, $p_b$ and each entry of $\rho_k(b)$ are holomorphic in a complex neighborhood of the real interval $[0,\beta]$ \cite{araki}.
Thus the radius of convergence has a common positive lower bound $R$ for all expansion centers in this interval.
We move the center by at most $R/8$ at a time, halving the order of truncation at each step.
For instance, starting with the coefficients through order $m$, we can compute the coefficients at the next center through order $\lfloor m/2\rfloor$ with error $O(2^{-m/2})$ when we measure distances in units of $R$ (Appendix~B.2).

The key point is that the number of shifts of the expansion center is independent of the requested precision.
It therefore suffices to start with the coefficients through order $m=O(s+1)$ at $O(s+1)$ bits of precision.
The constants in these bounds can grow as the temperature decreases or the interaction becomes stronger.

So far we have made no use of integrability. How does it help us compute the high-temperature coefficients?

Consider, for example, the coefficient of order $m$ in the pressure of a nearest-neighbor chain.
When we take the logarithm of the partition function, contributions from two or more disjoint regions cancel, leaving only contributions from at most $m$ consecutive bonds.
Thus the coefficient of the same order in the difference of the log partition functions of two open chains of lengths $m+1$ and $m$ gives the desired thermodynamic-limit coefficient (Eq.~\eqref{eq:linked}).
This is a particularly simple instance of the linked-cluster expansion \cite{rojasChain,swLinked} in one dimension.

Sometimes even shorter chains suffice.
For example, by studying how each cluster's contribution to the susceptibility depends on the length of the chain, Bühler and coauthors obtained coefficients through order~24 from open chains with at most 18 bonds \cite[Sec.~IV]{buehlerHT}.
For spin~$1/2$, however, the Hamiltonian of a chain of length $m+1$ already has dimension $2^{m+1}$.
Reducing the thermodynamic limit to a finite chain thus leaves open whether we can compute the coefficients in time polynomial in the order of the expansion.

\subsection{Commuting chains and free fermions}

For some of the models in Table~\ref{tab:models}, it is simpler to compute the desired quantities directly at any positive temperature.
For example, for a chain with interaction $cZZ$ and field $hZ$, set
$T_{ab}=\exp[-\beta(cab+h(a+b)/2)]$ for adjacent spins $a,b\in\{-1,1\}$.
The pressure is the logarithm of the largest eigenvalue of $T$.
Placing the corresponding eigenvector at both ends of a fixed interval also gives the probability of each spin configuration on that interval.

For the XY chain in a transverse field, the Jordan--Wigner transformation reduces the problem to one of free fermions, even in the presence of the antisymmetric coupling $D(XY-YX)$.
For instance, in the number-conserving case with one-particle energy $\epsilon(q)$, the one-particle correlation matrix is
\[
 C_{ij}=\int_{-\pi}^{\pi}
 \frac{e^{\mathrm i(i-j)q}}{1+\exp(\beta\epsilon(q))}\,\frac{dq}{2\pi}.
\]
The integrand is holomorphic in a strip of fixed width about the real axis, so its Fourier coefficients decay exponentially.
When we replace the integral by an average over $N$ equally spaced points, only Fourier modes whose indices are nonzero multiples of $N$ contribute to the error.
Thus $N=O(s+1)$ suffices.
Even in the presence of pair creation, working directly with a two-by-two matrix function avoids the need to choose eigenvectors at level crossings.
Wick's rule then gives the spin correlation functions on a fixed interval from the one-particle correlation matrix (see Appendix~B.1, which also treats the pressure).

We can also remove the antisymmetric coupling in a chain of XXZ type by rotating each site of the open chain about the $Z$ axis, increasing the angle by a fixed increment from one site to the next.
On a periodic chain the one remaining bond has no effect on the pressure in the thermodynamic limit.
To recover the local state, we need only undo the rotations within the interval of interest.
We are thus left with the XXZ chain in a longitudinal field and the XYZ chain at zero field.

\subsection{High-temperature expansions for the XXZ and XYZ chains}

To what order have high-temperature expansions of correlation functions been computed?
For example, Tsuboi \cite[Eq.~(3.10)]{tsuboiHT} used the multiple-integral representation of the reduced density matrix discussed in the introduction to compute the series for the third-neighbor correlation $\langle Z_i Z_{i+3}\rangle$ through order~25 in the isotropic Heisenberg chain at zero field.

If we are interested only in the free energy density, we might expect to dispense with the reduced density matrix altogether.
In the algorithms for the XXZ and XYZ chains that follow, however, even the calculation of the free energy density benefits from knowing the two-site state.
Let $h$ denote the interaction per bond, including the field.
The thermodynamic identity
\[
 \frac{\partial p_b}{\partial b}=-\Tr\bigl(h\rho_2(b)\bigr)
\]
shows that to compute the coefficient of order $r$ in the pressure it suffices to know the two-site state through order $r-1$.
Conversely, the method we now describe allows us to use the coefficient of order $r$ in the pressure to compute the two-site state through that same order $r$.

\lead{A product of transfer matrices}
Let $U(u)$ denote the transfer matrix of the six- or eight-vertex model with the translation at the regular point factored out.
In the formal expansion
\[
                 \log U(u)=u A_1+u^2 A_2+\cdots
\]
the interaction term in the Hamiltonian comes from $A_1$.
Since transfer matrices at different values of $u$ commute, $A_2,A_3,\ldots$ are also conserved quantities.

In their calculation of the thermal conductivity of the XXZ chain, Klümper and Sakai \cite[Sec.~3]{klumperSakai} multiplied transfer matrices with slightly shifted spectral parameters to construct a partition function involving both the Hamiltonian and the heat current.
Fagotti and Essler \cite[Eq.~(4.8)]{fagottiEssler} expressed the choice of conserved quantities and their coefficients in a generalized Gibbs ensemble as conditions on the power sums of these shifts.

We need only $A_1$.
Moreover, terms beyond the desired order of the high-temperature expansion can be left untouched.
A product of finitely many transfer matrices therefore suffices.

For example, to work through second order, take $x_\pm=(1\pm\mathrm i)b/2$.
Then $x_++x_-=b$ and $x_+^2+x_-^2=0$, so
\[
 \log\big(U(x_+)U(x_-)\big)=b A_1+O(b^3).
\]
In general, set $M=m+1$ and choose $\xi_j$ so that $\prod_{j=1}^M(1-\xi_j z)$ equals the Taylor polynomial of $e^{-bgz}$ through degree $M$ in $z$.
Comparing logarithms gives $\sum_j\xi_j=bg$, and all power sums of orders $2$ through $M$ vanish.
Thus, with $g$ chosen to normalize the couplings appropriately, multiplying $\prod_j U(-\xi_j)$ by the commuting field factor gives $e^{-bH_L}$ through the desired order up to a known scalar factor (Eq.~(B.7)).

\lead{The quantum transfer matrix}
Reading the product vertically across the lattice, we find one copy of the same quantum transfer matrix for each of the $L$ sites.
Thus in the thermodynamic limit we need only the eigenvalue that continues from the largest eigenvalue at $b=0$, together with its left and right eigenvectors (see also \cite{rigorous} on the quantum transfer matrix at high temperatures).

Write $u$ for the spectral parameter and $\Lambda(u)$ for this eigenvalue.
Leave the physical spins on $j$ consecutive sites untraced and take the matrix element between the left and right eigenvectors.
Denote the resulting matrix of dimension $2^j$ by $F_j(u_1,\ldots,u_j)$.
Then through order $m$ in $b$ we have
\[
 p_b=\log\Lambda(0)+bgc,\qquad
 \rho_j(b)=\frac{F_j(0,\ldots,0)}{\Lambda(0)^j}.
\]
Here $gc$ is a known scalar arising from the logarithmic derivative of the transfer matrix (Eqs.~(B.5) and~(B.9)).

Since the quantum transfer matrix has dimension $2^{2M}$, direct diagonalization would again take time exponential in the order of the high-temperature expansion.
We never construct this matrix. Instead we determine $\Lambda$ and the $F_j$ in succession from the relations they satisfy.

\lead{The number of points needed to determine a function}
In their calculation of finite-temperature correlations in the isotropic Heisenberg chain, Aufgebauer and Klümper \cite[Sec.~3]{aufgebauer} observed that the reduced density matrix satisfies functional equations at special values of the spectral parameter.
When the rows of the lattice carry distinct spectral parameters, each of these values gives a node at which the equations hold.
By identifying the rational form of each entry of the density matrix, they showed that the relations at these finitely many nodes, together with the behavior at infinity, uniquely determine each rational function.

For the isotropic Heisenberg chain, every entry of the $R$-matrix is a rational function of $u$.
Once we know the degrees of the numerator and denominator of an entry, we can determine it uniquely from its values and derivatives at finitely many points.
The $R$-matrix of the XYZ chain involves elliptic functions, but here it helps that we need only the coefficients of the high-temperature expansion.

Indeed, set $J_i(\lambda)=1+\lambda(J_i-1)$ and expand about the isotropic point $\lambda=0$, keeping the field fixed.
In Appendix~B we write $\lambda$ as $s$.
The coefficients of $b^r$ in the pressure and the reduced density matrix are themselves polynomials of degree at most $r$ in the couplings.
Thus, once we have expanded these physical quantities through order $\lambda^r$, setting $\lambda=1$ gives the desired coefficients exactly.
This procedure allows us to use rational interpolation for both the XXZ and XYZ chains.

In our setting there is a difficulty. Of the $2M$ nodes, $M$ are $\xi_1,\ldots,\xi_M$ and the remaining $M$ all equal $1$ (Eq.~(B.8)).
At $b=0$ all the $\xi_j$ also coincide at $0$.
However large we take $M$, we seem to have relations at only two points.

We first move the nodes apart, combine the relations at the distinct nodes into polynomial congruences, and then move the nodes back.
For example, in the limit as all the $\xi_j$ tend to zero, divisibility by $\prod_{j=1}^M(u-\xi_j)$ forces the limiting polynomial and its first $M-1$ derivatives to vanish at $u=0$.
In this way a node of multiplicity $M$ still supplies $M$ conditions.

Let us see why these conditions suffice.
We compute the coefficients of $b^r\lambda^t$ in increasing order of $r+t$, proceeding at each order in the sequence $\Lambda,F_1,F_2,\ldots$.
Fix all coefficients already computed and suppose there are two solutions for the coefficient we now seek.
As we show in Sections~B.3--B.6, their difference, as a function of one spectral variable $u$, must have the form
\[
          \frac{P(u)}{(u^2-1/4)^M},\qquad
 \deg P\leq\begin{cases}2M&\text{for }\Lambda,\\2M-1&\text{for each entry of }F_j.\end{cases}
\]
For the eigenvalue we use the fusion relation, and for the local matrix elements we use the partial trace and a discrete functional equation.
In either case, $P$ has a zero of multiplicity at least $M$ at each of $u=\pm1$ (Appendix~B.7).

Thus $P$ vanishes identically for $F_j$.
For $\Lambda$, however, the degree bound is higher by one, leaving open the possibility that $P(u)=C(u^2-1)^M$.
The thermodynamic identity at the start of this subsection determines this one constant.
Indeed, at $b=0$ we have $\Lambda(0)=2$, and for $r\ge1$ we already know the right-hand side of
\[
              r[b^r]p_b=-\Tr\bigl(h[b^{r-1}]\rho_2(b)\bigr).
\]
This determines the corresponding coefficient of $\Lambda(0)$.
Once we have $\Lambda$, we compute $F_1,F_2$ in succession at the same order, obtaining the coefficients of $\rho_2$ needed at the next order.

For each of the remaining $j-1$ variables of $F_j$, we need only $O(m)$ interpolation points.
Since $j$ is at most $\max(k,2)$, both the total number of points and the size of the linear system at each point are polynomially bounded in $m$.
The same holds for the bit lengths of the rational numbers arising in intermediate calculations (Appendix~\ref{app:transfer-cost}).
This gives algorithms for all the models in Table~\ref{tab:models} and proves \mainA{}.
Combining these algorithms with the necessary conditions in Appendix~\ref{app:charges} gives the same conclusion for nearest-neighbor spin-$1/2$ chains with nontrivial local conserved quantities even without reflection symmetry.

%% file: typical.tex
\section{Computational hardness for typical Hamiltonians}\label{sec:typical}

For the XYZ chain at zero field, we were able to compute the coefficients of the high-temperature expansion efficiently by exploiting the relations satisfied by the transfer matrix. Let us now add magnetic fields in the $X$ and $Z$ directions, as in \eqref{eq:five}. The method of the preceding section no longer applies, but this alone tells us nothing about the difficulty of the computation.

Interestingly, the high-temperature expansion proves useful here too, this time in establishing computational hardness. Even with the inverse temperature fixed at $1$, we can multiply the entire interaction by $t$ to obtain
\[
                              p_1(th)=p_t(h).
\]
Thus, if we collect the terms of total degree $j$ in the Taylor expansion of the pressure in the five variables $J_x,J_y,J_z,b_x,b_z$, we obtain precisely the coefficient of order $j$ in the high-temperature expansion. From the coefficients of these polynomials we shall read off the number of paths along which a branching computation accepts its input. In fact, the computations for which we can count accepting paths in this way include every nondeterministic polynomial-time computation whose input is a string of $1$'s.

There is a difficulty here. Suppose we could efficiently compute the free energy density of one particular model in \eqref{eq:five} to as many digits as we pleased. How would we obtain the Taylor coefficients in five variables? In \mainB{} we fix a single model. Even the slightest change in $J_x$ might call for an entirely different algorithm.

\subsection{From a fixed model to variable couplings}

The hardness of computing partition functions for randomly chosen interactions has also been studied in spin glasses.
For the Sherrington--Kirkpatrick model with finite-precision weights, Gamarnik and Kızıldağ \cite[Theorem~2.1]{gamarnikSK} showed how to use interpolation to solve worst-case instances given an algorithm that computes the partition function exactly on an inverse-polynomial fraction of random inputs.
There the number of randomly chosen couplings grows with the number of spins.

In our case, just five real numbers specify the interaction on the entire infinite chain.
We even allow a different algorithm for each model.
Suppose that the models for which the free energy density is easy to compute form a set of positive measure.
Since there are only countably many finite programs, one program must work on a set of positive measure.

We can find a small box in which the fraction of models for which this program works correctly is arbitrarily close to $1$. If it worked at every point of the box, we could use analytic continuation, much as we did to vary the temperature in the preceding section, to compute the free energy density even for models far outside the box. The difficulty is that some answers may be wrong, and we cannot tell which ones.

The same problem arises for the magnetization of a single spin and, more generally, for any physical quantity that is real analytic in the interaction. In what follows we make an affine change of the independent coordinates to obtain the cube $D=[0,1]^\nu$ and take $\Omega$ to be a nonempty open subset of its interior. Let $g$ be a real-valued function that is real analytic in a neighborhood of $D$, and let $T(s)\ge s$ be a nondecreasing, time-constructible function. Write $E_g(T)$ for the set of points of $\Omega$ at which we can approximate $g$ in time $O(T(s))$ in the sense of \namerefsec{sec:statements}. For a matrix output of fixed dimension, we can apply the same argument to each entry.

\resultitem{Lemma}{lem:uniform}{From pointwise algorithms to a uniform algorithm}{
If $E_g(T)$ has positive measure, there is a uniform randomized algorithm that, given any explicitly specified $B$-bit dyadic point $a\in D$, approximates $g(a)$ to within $2^{-s}$ with probability at least $2/3$. For some fixed $C,c$, its worst-case running time is at most
\begin{equation}\label{eq:clock}
                   \bigl(B+s+T(\lceil C(s+1)\rceil)\bigr)^c .
\end{equation}
If $E_g(T)$ is nonmeager, we can take the uniform algorithm to be deterministic.
Conversely, a uniform algorithm with this running time gives pointwise deterministic algorithms with a time bound of the same form, at almost every point if the uniform algorithm is randomized and at every point if it is deterministic. In this direction we take $B=O(s+1)$ and may increase $C,c$.}

\lead{Proof}
We give each machine a time limit equal to an integer multiple of $T(s)$ and return a default value if the machine exceeds its time limit or produces an output in the wrong format. At any fixed precision, success is determined by the answers to finitely many bit queries and a comparison with a continuous function. Thus the set of points at which the machine gives the correct answer at every precision is Borel. If $E_g(T)$ has positive measure, then, as argued above, one machine has a success set $S$ of positive measure. By the Lebesgue density theorem, we can choose a dyadic cube $Q$ with
$|Q\setminus S|\le10^{-4}|Q|$. Enlarge it slightly to $Q^+\subset\Omega$ with
$|Q^+\setminus Q|\le10^{-4}|Q|$. These choices do not depend on the requested precision.

On the line joining the target point $a$ to a point $r$ chosen in $Q$, consider the function
\[
                    G(t)=g(a+t(r-a)).
\]
It suffices to find the values of $G$ near $t=1$ and analytically continue it to $t=0$. Let us first see how much precision we need on the first short interval.

By compactness, we can choose a radius $R>0$ and a uniform bound $M$ for $G$ on all complex disks of radius $R$ centered in $[0,1]$. Choose a sufficiently small dyadic length $\ell$. Given two adjacent intervals of length $\ell$, we can use $j+1$ equally spaced samples on one interval to approximate $G$ on the other by interpolation with error at most
\[
                  2M4^{-j-1}+(4e)^j\eta ,
\]
where $\eta$ bounds the error at the nodes. On the circle of radius $R$ centered at the common endpoint, each factor in the product in the interpolation remainder is at most $2\ell/(R-\ell)$ in absolute value. The sum of the absolute values of the interpolation basis polynomials is at most $(2j)^j2^j/j!\le(4e)^j$. Working backward from the target accuracy to choose the precision and degree, we need only multiply the number of bits by a constant and add a constant at each step. The number of intervals is fixed. Thus, to obtain $G(0)$, it suffices to find a polynomial that agrees with $G$ to within $2^{-m}$ on $[1-\ell,1]$ for some $m=O(s+1)$. In what follows we take the lower bound on $m$ as large as necessary.

\lead{Choosing the line}
If we choose $r$ at random, we can expect the machine to give correct answers for most of the points we sample on the line near $r$. More precisely, let $s'=32m+3$ and choose $r$ uniformly from the dyadic grid in $Q$ with $4s'$ bits per coordinate. Set
\[
 u_i=\frac{i+1/2}{4m},\qquad t_i=1-\ell+\ell u_i,\qquad
 x_i=a+t_i(r-a),\qquad 0\le i<4m .
\]
Replace each $x_i$ by a point $x_i'$ obtained by keeping only the first $2s'$ bits of each coordinate and filling in the rest with independent fair bits. For sufficiently small $\ell$, we have $x'_i\in Q^+$, and the marginal density of each sample is bounded by
$|Q|^{-1}(1/t_i+2^{-2s'})^\nu\le 2/|Q|$.
Indeed, the preimage of a box of side $2^{-2s'}$ contains at most $2^{2s'}/t_i+1$ grid points in each coordinate direction. Thus the machine errs on each sample with probability at most $4\cdot10^{-4}$. By Markov's inequality the probability of more than $m$ wrong answers is at most $0.0016$. We have made no use of independence between samples.

Let $H(u)=G(1-\ell+\ell u)$ and $\eta_0=2^{-32m}$. By a uniform bound on the first derivatives, whenever the machine answers correctly, its output $y_i$ differs from $H(u_i)$ by at most $2^{-s'}+O(2^{-2s'})\le\eta_0$. By choosing $\ell$ sufficiently small at the outset, we can also arrange that a Taylor polynomial $W$ of degree at most $m$ satisfies $\|H-W\|_{[0,1]}\le\eta_0$.

\lead{Interpolation in the presence of wrong answers}
Suppose for a moment that at most $m$ answers are wrong and that $y_i=W(u_i)$ holds exactly at all remaining points. Multiplying by a polynomial $E$ of degree $m$ that vanishes at every point where the answer is wrong, we have $E(u_i)y_i=(EW)(u_i)$ at every point. Thus, by treating the coefficients of $E$ and $P=EW$ simultaneously as unknowns, we can dispense with identifying the wrong answers in advance.

In fact, even correct samples are subject to roundoff and to the error of truncating the Taylor series.
The problem of recovering a polynomial in the presence of both small errors and completely wrong answers also arises in the study of average-case hardness in quantum computation.
Bouland and coauthors \cite[Theorem~7]{bfllRobust} used an NP oracle to extrapolate a polynomial's value.
Quek \cite[Theorem~12]{quekRobust} recovered values at many sample points by solving two linear programs.

For our $4m$ samples with spacing $1/(4m)$, the factor multiplying the sampling error in Quek's bound is $(40m)^{8m}$.
With this bound, even $32m$ bits of sample precision would not guarantee a single correct bit in the recovered values.
We exploit the equal spacing of the nodes to limit the loss of precision to $O(m)$ bits.

We choose a monic polynomial $E$ of degree $m$ and a polynomial $P$ of degree at most $2m$ to minimize
\begin{equation}\label{eq:fit}
     \sum_i |P(u_i)-E(u_i)y_i|^2+\eta_0^2\|\operatorname{coeff}E\|_2^2 .
\end{equation}
Take $E_0$ to have a root at each node with a wrong answer and all remaining roots at zero. Substituting $E_0$ and $P_0=E_0W$ shows that the square root of the minimum is at most $8^m\eta_0$. Indeed, $\|E_0\|_{[0,1]}\le1$, and the sum of the absolute values of its coefficients is at most $2^m$. For a minimizer we then have $\|\operatorname{coeff}E\|_2\le8^m$, so $|P-EW|\le64^m\eta_0$ at every node with a correct answer.

For $q=m,2m$ and any $q+1$ grid points, the sum of the reciprocals of the absolute values of the Lagrange denominators is at most $(8m)^q/q!\le128^m$. Since at least $3m$ samples are correct, we have
$\|P-EW\|_{[0,1]}\le2^{13m}\eta_0$.
Moreover, at most $m$ nodes satisfy $|E|<2^{-8m}$. If there were $m+1$ such nodes, interpolating $E$ at them would give a leading coefficient of absolute value less than $1$. Thus, interpolating $P/E$ at any $m+1$ nodes with $|E|\ge2^{-8m}$ gives an approximation to $H$ with error at most $2^{28m}\eta_0+\eta_0\le2^{-m}$.

The quadratic part of \eqref{eq:fit} is positive definite. For it to vanish on a difference of two pairs of polynomials, the regularization term forces the difference in $E$ to vanish, and the values at the $4m$ nodes then force the difference in $P$ to vanish. We can solve the normal equations over the rationals. Bounds on the minors show that the intermediate bit lengths are polynomial in the input length. When the machine queries a bit far out in the expansion of a coordinate, we record the index in binary. For each sample and coordinate, we generate a random bit only on the first query at that index and reuse it on subsequent queries. There is no need to scan up to the numerical value of the index. Even a sequential search of the table fits within \eqref{eq:clock}.

\lead{The nonmeager case}
If $E_g(T)$ is nonmeager, some machine has a success set that is dense in an open box. In fact, the machine gives correct answers at every point of this box. If it failed at some point at some precision, continuity would give a small open box throughout which the finitely many bits read by the machine remain unchanged and the error exceeds the tolerance. At dyadic boundaries we can use a half-open box extending to the right. Fix a dyadic point $r$ in the interior of the original box and take the first short interval inside it. Ordinary interpolation at equally spaced nodes now suffices.

Even if the nodes for deterministic interpolation are not dyadic, we can compute the first $O(s+1)$ bits by rational division and round to dyadic points inside the box. We allow a margin in the node precision required for interpolation to account for the bound on the first derivatives.

\lead{From a uniform algorithm back to the original problem}
If the algorithm that takes the couplings as input is deterministic, we need only read the first $s+O(1)$ bits of each coordinate of the fixed model and round the input. But can we still compute deterministically for a fixed model if the algorithm we obtained is randomized?

We can use the bits discarded in rounding the input as random bits \cite{bennettGill}. Consider first the uniform measure on $D$. Even after we fix the initial bits, the subsequent bits of the first coordinate are independent and fair. By repeating the computation and taking the median, we reduce the probability of error at precision $s$ to at most $2^{-s-2}$. Since the sum of the error probabilities is finite, at almost every point the algorithm fails at only finitely many precisions. At each such point, fix $s_0$ beyond the last failure and always request $\max(s,s_0)$ bits. Finally, restrict to $\Omega$.\hfill$\square$

The transformation in \eqref{eq:clock} preserves polynomial and quasipolynomial time bounds, as well as bounds of the form $2^{O(s^\alpha)}$ for any fixed positive rational $\alpha$. Bounding the constants and degrees in the time bounds from above by integers and taking a countable union, we see that for each time class, the set of points admitting an algorithm in that class has full measure if it has positive measure and contains every point if it is nonmeager. We have not obtained a uniform deterministic algorithm for all points from the assumption of positive measure.

\subsection{Computing the high-temperature coefficients exactly}\label{sec:coeff}

We have now seen that if the pressure is easy to compute for sufficiently many models, we can compute it while varying the five couplings freely. However far we carry this computation, it gives us only approximations. The number of accepting paths we wish to find is an integer, and even a difference of one matters. Fortunately, apart from the constant term, all coefficients in the high-temperature expansion of the pressure in \eqref{eq:five} are rational, and we can bound their denominators in advance.

To see this, let us derive the relation between two open chains used in the preceding section. Write $V$ for the interaction in the exponent, so $V=-h$ at inverse temperature $1$. For a nearest-neighbor chain of fixed local dimension $d$, let $Z_l^{\rm o}=\Tr\exp(\sum_{i<l} V_{i,i+1})$. The brackets $[j]$ denote the homogeneous part of degree $j$ in all the variables. For the pressure $P$ we have
\begin{equation}\label{eq:linked}
             [j]P=[j]\bigl(\log Z_{j+1}^{\rm o}-\log Z_j^{\rm o}\bigr)
                    \qquad (j\ge1).
\end{equation}
Indeed, multiply the interaction on each bond by an independent variable and expand. If two groups of bonds have disjoint supports, the normalized trace factors into two parts and the mixed terms disappear upon taking the logarithm. Thus the terms of degree $j$ involve only products of operators using $b\le j$ consecutive bonds. There are $j+1-b$ ways to place such a product on an open chain of length $j+1$ and $j-b$ ways on one of length $j$. Taking the difference leaves exactly one copy, which is the contribution per site on a sufficiently long periodic chain.

\lead{Interchanging the series and the limit}
Work in a small complex neighborhood in which $q=e^{\|V\|}-1<1/10$. Let $a_m$ be the sum of the normalized traces of all terms that use every bond of an open chain of length $m$ at least once. We have $a_1=1$, and estimating separately for each set of bond multiplicities gives $|a_m|\le q^{m-1}$. Cutting at the first unused bond gives $z_l=Z_l^{\rm o}/d^l=\sum_{m=1}^{l}a_mz_{l-m}$, with $z_0=1$. By induction, $|z_l/z_{l-1}-1|\le\sum_{b\ge1}(2q)^b<1/2$. For each ratio choose the branch of the logarithm that vanishes at the origin. Summing these logarithms and dividing by $l$ gives a uniformly bounded family of holomorphic functions. Coefficientwise convergence and Cauchy's estimates allow us to interchange the limit and the series on a small polydisk. The same argument applies to insertions of fixed range after grouping sites into blocks.

By \eqref{eq:linked}, even after taking the thermodynamic limit, we can compute each order using only sums and products of finitely many matrix elements. In particular, no division by the chain length remains. The next lemma gives the resulting bound on the denominators and the precision needed to determine the coefficients uniquely from approximate values.

\resultitem{Lemma}{lem:recover}{Denominators of the high-temperature coefficients and the required precision}{
Suppose that the matrices multiplying the coordinates in the nearest-neighbor interaction density have entries in $D_1^{-1}\mathbb Z[i]$. Express the single-site probability as a first derivative by adding a field coupled to the corresponding projector, and include the denominator of this field in $D_1$. With $J=N+1$, the denominators of the coefficients through degree $N$ of the pressure (excluding its constant term) and of the single-site probability all divide
\[
                       Q_J=(D_1d^2)^J(J!)^2 .
\]
Thus, given uniform evaluation to $O(N\log(N+2))$ bits near the origin, we can recover the table of coefficients exactly with polynomially many queries.}

\lead{Proof}
A product of $j$ bond operators involves at most $2j$ sites, so the denominators of the degree-$j$ coefficients of the normalized trace divide $(D_1d^2)^j j!$. In a product of $b$ factors in the expansion of the logarithm, $\prod_i j_i!$ divides $j!$, and a second factor of $j!$ accounts for $1/b$. There is no division by the chain length in \eqref{eq:linked}. Since the interaction density is Hermitian for real values of the coordinates, the imaginary parts cancel. Differentiating with respect to the field merely multiplies the coefficients by integers.

Thus it suffices to find each coefficient to within $1/(3Q_J)$, multiply by $Q_J$ and round to the nearest integer. We first subtract the constant term $\log d$ of the pressure. Given a lower bound $R_0$ on the radius of analyticity at the origin, choose a small dyadic number $a>0$ such that $(4e)^\nu a/R_0<1/4$. On each axis, place $l+1$ equally spaced points in $[0,a]$, where $l$ is a power of two. On the complex disk of radius $a$, the sum of the absolute values of the Lagrange basis polynomials is at most $(4e)^l$. Combining the remainder from truncating the Taylor series at degree $l$ in each variable with the sampling error $\eta$, we obtain by Cauchy's estimates an error of at most
\[
                 a^{-N}\bigl(O(4^{-l})+(4e)^{\nu l}\eta\bigr)
\]
in each coefficient of total degree at most $N$. We can make this less than $1/(3Q_J)$ with $l,\log_2(1/\eta)=O(N+\log Q_J+1)$. In the randomized case, we bound the probability of failure at one or more nodes by $1/3$. Since the number of variables is fixed, the cost is polynomial, including interpolation over the rationals.\hfill$\square$

Conversely, given the high-temperature coefficients, we can use the Taylor expansion on the first short interval and then interpolate repeatedly as in the proof of \resultref{Lemma}{lem:uniform}. In this direction, coefficients through order $O(s+1)$ suffice.

%% file: recovery.tex
\subsection{Computing the free energy density from the magnetization of a single spin}\label{sec:recover}

So far we have assumed that the free energy density is easy to compute. What if all we can easily compute is the probability $\field$ of finding a single spin down when we measure it in the $Z$ direction?

For example, if we retain only $J_zZZ$ in \eqref{eq:five}, we have
\[
             \field=\frac12,\qquad f_1=-\log(2\cosh J_z).
\]
Whatever the value of $J_z$, no measurement on a single spin can distinguish this chain from one with no interaction at all. Nevertheless, within the five-parameter family, the models for which $\field$ is easy to compute coincide with those for which $f_1$ is easy to compute, up to an exceptional set that is both of measure zero and meager. The same holds for the computation of $\rho_1$ and $\rho_2$ (\resultref{Theorem}{thm:equiv}). This conclusion requires no complexity-theoretic assumption.

Sinclair and Srivastava \cite{sinclairSrivastava} showed how to recover the partition function from the magnetization for the ferromagnetic Ising model on a finite connected graph.
Assigning a factor $z$ to every up spin makes the partition function $Z(z)$ a polynomial in $z$.
The mean number of up spins is then $zZ'(z)/Z(z)$.
They proved that the numerator and denominator have no common zero.
Thus we can vary the field, evaluate this mean, and interpolate it as a rational function. The denominator gives $Z(z)$ up to a constant factor.
The constant is easy to determine because only one configuration contributes to $Z(0)$, namely the one in which every spin points down.

For finite quantum systems, Bravyi, Chowdhury, Gosset and Wocjan \cite[Theorem~3]{bravyiPartition} showed that estimating the partition function to a given relative error and estimating the thermal expectation of a local Pauli operator to a given additive error reduce to one another in polynomial time.
The local Hamiltonian and the Pauli observable are part of the input, and the error tolerances are inverse polynomials in the system size.

We fix a single model and always measure one spin along the same axis.
How, then, can we vary the field and compute the magnetization as in the Ising example?
The key is that we are studying the size of the set of models for which the calculation is efficient.
If the set of models for which $\field$ is easy to compute has positive measure, \resultref{Lemma}{lem:uniform} gives us a single randomized algorithm that evaluates $\field$ as we vary the field.
We can therefore find the change in the free energy density by integrating
\[
 \frac{\partial f_1}{\partial b_z}=2\langle Z\rangle=2(1-2\field)
\]
with respect to $b_z$. This leaves us with the free energy density at $b_z=0$ as a constant of integration. The field in the $X$ direction is still present.

In fact, we can determine this constant by interchanging the $X$ and $Z$ axes to bring both fields to zero and then applying \mainA{} to the XYZ chain at zero field. As we shall see later, this method requires less precision. We can, however, determine the constant of integration from the response to a field in just one direction, without invoking any method for solving integrable systems. Let us show this first.

\subsubsection{The fully polarized state and the constant of integration}

Let $n=|1\rangle\langle1|$ and $G_L=\sum_i n_i$, and let $V_L$ be the periodic sum of a two-site density $V$. With $aG_L+tV_L$ in the exponent, set
\[
 P(a,t)=\lim_{L\to\infty}\frac1L\log\Tr e^{aG_L+tV_L},\quad
 F_m(a)=[t^m]P(a,t),\quad g_m(a)=[t^m]\partial_a P(a,t).
\]
Here $g_m$ is a coefficient of the measurement probability. For $V=-h$, adding $aG_L$ amounts to adding the known scalar $aL/2$ and replacing $t b_z$ by $t b_z+a/4$ in \eqref{eq:five}. Thus we can evaluate the measurement probability within the same five-parameter family.

We seek the first term on the right-hand side of
\[
                      F_m(a)=F_m(0)+\int_0^a g_m(v)\,dv .
\]
In the Ising example, we used the weight of a fully aligned configuration to fix the overall normalization of the partition function.
In the quantum system, too, there is just one state in which every spin is in $|0\rangle$.
Its interaction energy per bond is simply the two-site matrix element $\langle00|V|00\rangle$.
We would like to use this observation to fix the constant of integration.

The interaction can now flip spins. Even if all the spins start and end in $|0\rangle$, how can we exclude terms in which a spin flips along the way?

At fixed order $m$ in $t$, multiplying $F_m(a)$ by a suitable factor gives a polynomial in $a$ and $e^a$. Moreover, one particular coefficient of this polynomial receives contributions only from the fully polarized state, with no spin flipping even at an intermediate step. The operator $\mathcal L_m$ in the following formula extracts this coefficient by differentiation at $a=0$.
Thus we can use the fully polarized state without ever computing the magnetization in a strong field.

\resultitem{Lemma}{lem:polar}{Determining the constant of integration with a field in one direction}{
For $m\ge1$, let
\begin{align*}
 D_m(a)&=a^m(1+e^a)^{2m},&
 \mathcal L_m&=\partial_a^m\prod_{j=1}^{2m}(\partial_a-j)^{m+1},\\
 C_m&=m!\bigl((2m)!\bigr)^{m+1},&
 c_m&=\mathbf1_{\{m=1\}}\langle00|V|00\rangle .
\end{align*}
Then we have the identity
\begin{equation}\label{eq:restore}
 \boxed{\displaystyle
 F_m(0)=c_m-\frac{1}{C_m}
   \left.\mathcal L_m\left[D_m(a)\int_0^a g_m(v)\,dv\right]\right|_{a=0}.}
\end{equation}
Thus, given the coefficients of $\field$ at the origin through total degree $2m^2+3m-1$, we can compute the degree-$m$ homogeneous part of the pressure in polynomial bit time.}

\lead{Proof}
First fix $a$ and expand in $t$. With only the external field present, the Gibbs state is a product state, so only connected sets of bonds contribute to the logarithm. Indeed, in the joint expansion in $a,t$, no number of one-body terms can bridge a gap where a bond is missing. Thus, as in \eqref{eq:linked}, two open chains of lengths $m+1$ and $m$ suffice to determine $F_m$. We include the full one-body term even at the two ends of each open chain. This identity holds at each order and hence, by analyticity, as an identity of functions of $a$ near the origin.

On an open chain of length $l$, fix an ordered sequence of $j$ bonds contributing to $t^j$. When we expand this product in the computational basis, the trace selects only those paths that return to the initial spin configuration \cite{henSeries,barashElements}. Writing $z=e^a$, we get a factor $1+z$ from the trace over each unused site, which cancels upon division by the unperturbed partition function. Let $b\le 2j$ be the number of sites used by these bonds. The product of matrix elements along each path is multiplied by
\begin{equation}\label{eq:res}
       (1+z)^{-b}\frac{1}{2\pi i}
       \oint\frac{e^\zeta\,d\zeta}{\prod_{\nu=0}^j(\zeta-aq_\nu)},
             \qquad q_\nu\in\{0,\ldots,b\},
\end{equation}
where $q_\nu$ counts the ones on these sites and the contour encloses all the poles. This expression follows by expanding the resolvent in $t$ in Cauchy's integral formula for the matrix exponential. There is no need for $G_L$ and $V_L$ to commute.

For $a\ne0$, make the change of variables $\zeta=a x$. Each residue takes the form of $a^{-j}e^{a q}$ times a polynomial in $a$ of degree at most $j$. A term in $a^j$ requires a pole of multiplicity $j+1$, so all the $q_\nu$ must be equal. Since the degrees of the factors in each product in the logarithmic expansion sum to $m$, we have
\begin{equation}\label{eq:module}
                D_m(a)F_m(a)=\sum_{q=0}^{2m}e^{qa}A_q(a),\qquad \deg A_q\le m .
\end{equation}
Indeed, the numbers of sites used by the factors sum to at most $2m$. Even after we include the extra powers of $(1+z)$ needed to clear denominators, the degree in $z$ is at most $2m$. By holomorphy the identity extends to $a=0$, where there is an apparent pole.

Now consider $[a^m]A_0$. To obtain the constant term in $z$ we must have $q=0$ in each factor, and to obtain the highest power of $a$ as well we must have $q_\nu=0$ in every intermediate state. Thus, before and after each operation, all the sites used must be in state zero. Retaining just these contributions in the partition function of the chain of length $l$ gives the series
$\exp(t(l-1)\langle00|V|00\rangle)$. Taking logarithms and forming the difference for the two open chains gives $[a^m]A_0=c_m$. In particular, a term involving even a single virtual spin flip makes no contribution to this coefficient.

Finally, applying $\partial_a-q$ once to $e^{qa}A_q(a)$ gives $e^{qa}A'_q(a)$. Applying it $m+1$ times therefore annihilates the term. The operator $\mathcal L_m$ annihilates all terms with $q>0$ in \eqref{eq:module}, leaving only the coefficient of the highest power of $a$ for $q=0$, multiplied by $C_m$. Similarly, $\mathcal L_m D_m=C_m$. Substituting $F_m(a)=F_m(0)+\int_0^a g_m(v)\,dv$ gives \eqref{eq:restore}. The operator has order $2m^2+3m$, and $D_m$ has a zero of order $m$ at the origin. Thus we need $g_m$ only through degree $2m^2+2m-1$ in $a$. Adding the degree $m$ in $t$ gives the stated total degree. The integers that arise when we form the product have bit length $O(m^2\log(m+2))$. Using the denominators from \resultref{Lemma}{lem:recover} and the integer denominators from integration, we can carry out the entire coefficient comparison in a fixed number of variables in polynomial bit time.\hfill$\square$

\lead{What we learn about the pressure at zero field}
Returning to our opening example, let $V=ZZ$. The zero-field pressure is $\log(2\cosh t)$, so $F_1(0)=0$ and $F_2(0)=1/2$. On the other hand, spin-flip symmetry gives $g_2(0)=0$. In fact, writing $x=\tanh(a/2)$, we find that in the product state with only the external field present, the variance of a single bond is $1-x^4$ and the covariance of two adjacent bonds is $x^2-x^4$. Hence
\[
 F_2(a)=\tfrac12(1-x^4)+(x^2-x^4),\qquad
 g_2(a)=\tfrac12 a+O(a^3).
\]
Even a slight change in the field makes $g_2$ nonzero. It is this response that allows us to recover $1/2$ from \eqref{eq:restore}. If instead $V=I$, we have $g_1=0$ whatever field we apply, yet $F_1(0)=1$. This is the simplest example showing why the term $c_m$ is indispensable.

\lead{A noncommuting example}
Take $V=2XX-YY+3ZZ+XI+IX-ZI-IZ$. Here $[G_L,V_L]\ne0$. On an open chain, we compute the matrix powers in the expansions of $\Tr e^{aG+tV}$ and $\Tr(G e^{aG+tV})$ directly and divide the latter series by the former. Substituting the difference between the results for lengths $m+1$ and $m$ into \eqref{eq:restore} gives the following rational numbers.
\[
\begin{array}{c|rrrrr}
 m&1&2&3&4&5\\
 \text{Highest power of }a\text{ needed in }g_m&3&11&23&39&59\\
 F_m(0)&0&11&26&53/6&-712/3
\end{array}
\]
Each column agrees with the direct expansion of $\log Z$ at $a=0$.

\lead{Why uniqueness of the polarized state matters}
The same identity applies to a Hamiltonian density of local dimension $d$ and range $r$ if we take $n=I-|0\rangle\langle0|$. Replace $D_m$ by $a^m(1+(d-1)e^a)^{rm}$, replace $2m$ by $rm$ in $\mathcal L_m,C_m$, and take the matrix element in $c_m$ in the all-zero state on $r$ sites. Indeed, $j$ terms use at most $rj$ sites, and $q_\nu$ in \eqref{eq:res} now counts the nonzero symbols. A connected support has length at most $(r-1)m+1$, so we can take the difference between an open chain of that length and another that is one site shorter (the empty chain has partition function $1$). Since $rm(m+1)$ is even, the sign of $C_m$ is unchanged. If the kernel of $n$ is two-dimensional, however, paths passing through different states in the kernel also survive at the highest degree. For example, with $n=\operatorname{diag}(0,0,1)$ and $V=\operatorname{diag}(1,-1,0)$, the zero eigenspace alone contributes $\log\cosh t$, so the prescription $c_2=0$ fails at second order.

\Needspace{9\baselineskip}
\subsubsection{One- and two-site correlation functions}

\resultitem{Theorem}{thm:equiv}{Equivalence of the four tasks for typical models}{
For the family \eqref{eq:five}, associate with each of the four tasks
\[
                  f_1,\qquad \field,\qquad \rho_1,\qquad \rho_2
\]
the set of points at which that task is easy. The symmetric difference of any two of these sets has measure zero and is meager. Each set has either measure zero or full measure, and each is either meager or contains every point. The same statements hold if polynomial time is replaced by quasipolynomial time $2^{(\log(s+2))^{O(1)}}$.}

\lead{Proof}
Suppose one of the four tasks is easy on a set of positive measure or on a nonmeager set. By \resultref{Lemma}{lem:uniform}, we obtain a uniform algorithm, randomized in the former case and deterministic in the latter. Given $\rho_1$ or $\rho_2$, we can obtain $\field$ by a single-site measurement after taking a partial trace if necessary. From $\field$, \resultref{Lemma}{lem:recover} and \resultref{Lemma}{lem:polar} give the coefficients of the pressure, and analytic continuation then gives $f_1$.

Conversely, from $f_1$ we obtain $\field$ by using $\partial_{b_z} f_1=2\langle Z\rangle$. We can now use the same algorithm at two nearby field strengths, so it suffices to take a difference quotient as in \eqref{eq:derivative}. Since the Hamiltonian is real, $\langle Y\rangle=0$. Applying a Hadamard transformation to every spin interchanges $X$ and $Z$ while keeping us within the five-parameter family. Thus uniform computation of $\field$ also gives $\rho_1$.

Since the Hamiltonian is real and invariant under spatial reflection, we need to determine only six two-site components besides the normalization,
\[
                   XX,\quad YY,\quad ZZ,\quad XI,\quad ZI,\quad XZ .
\]
The five partial derivatives of $f_1$ give the first five components. There is no coupling for $XZ$ in \eqref{eq:five}, but the free energy density is invariant under a common rotation of all spins. Taking the term linear in $\theta$ for an infinitesimal rotation $X\mapsto X+\theta Z$, $Z\mapsto Z-\theta X$ gives
\begin{equation}\label{eq:ward}
       (J_x-J_z)\langle XZ\rangle+b_x\langle Z\rangle-b_z\langle X\rangle=0 .
\end{equation}
Let $\eta=2^{-s-c}$. If $|J_x-J_z|<\eta$, shift $J_x$ alone by $2\eta$ in a direction that keeps us inside the cube. The new difference has magnitude at least $\eta$, and the local expectation values change by $O(\eta)$. Thus $2s+O(1)$ bits suffice to evaluate the numerator when solving for $\langle XZ\rangle$. At the boundary of the cube we can use inward difference quotients.

All these computations preserve polynomial and quasipolynomial running times. For a randomized algorithm, we amplify the success probability of each query and then bound the probability of any error among the polynomially many queries. By the converse in \resultref{Lemma}{lem:uniform}, all four tasks are easy almost everywhere if the original set has positive measure, and everywhere if it is nonmeager.\hfill$\square$

\subsubsection{Comparing the exponents in the running times}

To obtain the term of order $m$ in the pressure using \eqref{eq:restore}, we needed the expansion of the magnetization through order $2m^2+3m-1$. This difference is immaterial as long as we are asking about polynomial-time computability. But if, for instance, we want to know which tasks can be performed in time $2^{O(\sqrt{s})}$, an increase from $s$ to $s^2$ in the required number of bits makes a considerable difference.

Fix a task $g$. At each point, take the infimum of the positive rational exponents $\alpha$ for which the task can be performed in time $2^{O(s^\alpha)}$. Applying \resultref{Lemma}{lem:uniform} to all rational exponents, we see that this infimum is constant almost everywhere. Denote its almost sure value by $\alpha_g$. By \resultref{Theorem}{thm:upper}, $\alpha_g\le1/2$. In the same way, define the exponent $\alpha_{\rm XYZ}$ for the pressure as a function of the three couplings of the XYZ chain at zero field. Then
\begin{equation}\label{eq:exponents}
 \alpha_{\field}=\alpha_{\rho_1},\qquad
 \alpha_{\rho_2}=\alpha_f=\max(\alpha_{\field},\alpha_{\rm XYZ}).
\end{equation}
Indeed, given a uniform algorithm for evaluating $f_1$, we can both set the fields to zero and differentiate with respect to them.

In the other direction we compute the zero-field free energy density separately and vary the fields in the two directions simultaneously. In fact, with $J=(J_x,J_y,J_z)$, we have
\begin{align*}
 f_1(h)&=-\log 2+\int_0^1\Tr(h\rho_2(th))\,dt,\\
 f_1(J,b_x,b_z)&=f_1(J,0,0)+2\int_0^1
    (b_x\langle X\rangle+b_z\langle Z\rangle)_{(J,tb_x,tb_z)}\,dt .
\end{align*}
In the first identity we vary the entire interaction, and in the second we vary only the fields. To evaluate the integrals it suffices to integrate interpolating polynomials of degree $O(s+1)$ on the same fixed number of short intervals as in \resultref{Lemma}{lem:uniform}. The sum of the absolute values of the interpolation weights is at most $2^{O(s+1)}$, so we need only $O(s+1)$ bits at the nodes. The precision required in \eqref{eq:ward} is likewise linear in $s$. This proves \eqref{eq:exponents}.

For the XYZ chain at zero field, \mainA{} gives $\alpha_{\rm XYZ}=0$. Thus the exponents for all four tasks coincide. An infimum of zero for the exponent does not by itself imply polynomial-time computability.

%% file: complexity.tex
\subsection{The high-temperature expansion and counting problems}\label{sec:cost}

\subsubsection{Counting accepting paths}

Expanding the partition function $\Tr e^{-H}$ brings in traces of the form $\Tr H^j$. In the computational basis, for $j\ge1$ we have
\[
 \Tr H^j=\sum_{\sigma_0,\ldots,\sigma_{j-1}}\,
 \prod_{\ell=0}^{j-1}\langle\sigma_{\ell+1}|H|\sigma_\ell\rangle,
 \qquad \sigma_j=\sigma_0 .
\]
This is the sum of the weights of all closed walks of length $j$ in the space of spin configurations.

Suppose now that each configuration represents the state of a computation at some stage, and that each matrix element represents one step of that computation. Suppose further that we arrange for the computation to return to the starting state if and only if it accepts. We can then find the number of accepting computations by counting closed walks that pass through the starting state.

The constraints on this construction are severe. Each site carries spin $1/2$, and precisely the same interaction acts on every bond. Moreover, we are free to choose only five coefficients in \eqref{eq:five}. How complicated a computation can we represent with so little freedom?

Let $\#\mathrm P_1$ be the class of functions that count the accepting paths of nondeterministic polynomial-time machines on input $1^m$.
For example, consider counting the binary strings of length $m$ that satisfy a given condition.
If we can test the condition on any given string in polynomial time, this counting problem belongs to $\#\mathrm P_1$. Choosing one bit at each branch gives exactly one path for each string.

Goldsmith, Ogihara and Rothe \cite[Theorem~3.4]{tallyCensus} showed that if these counts can be computed in deterministic time polynomial in $m$ for every polynomial-time test, then every function in $\#\mathrm P_1$ can be computed in deterministic polynomial time.
We find this entire class in the high-temperature expansion in five variables.
In Appendix~\ref{app:red} we prove the following result.

\answer{Reduction R (recovering unary counts from coefficients in five variables)}{
Fix any nondeterministic polynomial-time machine $V$ on unary input. There are constants $C_V,A_V$ such that, given $1^m$ and the table of Taylor coefficients of the pressure $p_1$ in \eqref{eq:five} at the origin, from degree one through total degree $\lceil C_V(m+2)^{A_V}\rceil$, we can output the number of accepting paths of $V$ on this input in deterministic bit time polynomial in $m$.}

In particular, there is no need to design a different interaction for each input. We need only go to higher orders in the same five-variable expansion. Moreover, the coefficients supplied here form a finite list of rational numbers. The reduction uses neither a probability distribution over models nor the binary expansions of the couplings.

\lead{Paths through the starting state}
Let us first look a little more closely at how to extract the number of accepting paths, assuming we already have a matrix representing one step of the desired computation. At each site of an open chain, record a tape symbol and, where appropriate, the state of the head. Write $V(z)$ for the one-step matrix, multiplying only the weight of the transition that starts the computation by a variable $z$. Let $\mathcal P$ be the subspace with the prescribed end symbols and a prescribed number of heads. The closed paths contributing to $[z]\Tr_{\mathcal P}V(z)^j$ are precisely those on which the computation starts exactly once.

There is a unique way to cut such a path just before the computation starts. In the trace, however, we get the same contribution whichever of the $j$ positions along the path we take as the starting point. Thus, if $T(m)$ bounds the number of steps in one computation, the number of accepting paths is
\[
                  \sum_{j=1}^{T(m)}\frac1j[z]\Tr_{\mathcal P} V(z)^j .
\]
To restrict to $\mathcal P$, we use polynomials in diagonal operators that count symbols and heads. Erasing the tape at the beginning and at the end prevents us from counting the same computation several times because of differences in the contents of cells that were never read (\csec{18}{The verifier}).

\lead{Representing the symbols of a computation by spin configurations}
Even if we can write only $0$ or $1$ at each site, we can represent as many distinct symbols as we like by distinguishing, for instance, the lengths of runs of consecutive $1$'s. The problem is to read and write the symbols so represented using only the local operations available in the original Hamiltonian.

For a spin configuration on a periodic chain, let $G$ count the occurrences of $1$ and $M$ the occurrences of $01$. In a configuration containing both $0$ and $1$, $M$ is the number of runs of $1$'s. On a ring there are also $M$ occurrences of $10$, so we can express $G$ and $M$ as linear combinations of sums of $Z$ and $ZZ$ and a constant. Thus we can take $aG-bM$ as the diagonal part of the exponent. For this part alone the transfer matrix is
\[
                     \begin{pmatrix}1&e^a\\e^{-b}&e^a\end{pmatrix}.
\]

In the thermodynamic limit the pressure is the logarithm of just one of the two eigenvalues. Yet if we keep the number of insertions of off-diagonal terms finite, we can express the corrections to the pressure in a field obtained by adjoining just the square root of the discriminant. Changing the sign of the square root then recovers the information corresponding to the other root as well (\csec{4}{Two external fields}). We perform this operation on expressions reconstructed from finitely many coefficients.

Next, select the terms that preserve $M$ and describe configurations by the lengths of the runs of $1$'s and $0$'s. In this description, flipping a single spin moves the boundary between adjacent runs. In \csec{5}{Run lengths} through \csec{9}{Eliminating short runs}, we combine such moves to extract a matrix that exchanges two adjacent runs whose lengths differ by $2$. For instance, moving the boundary between runs of lengths $d,d+2$ two sites to the right changes the lengths to $d+2,d$.

We exploit these exchanges and the way the coefficients change when we vary the run lengths. We first pass to a chain in which a site can flip only when both its neighbors are empty and then to a computation on an open chain with a periodic magnetic field (\csec{10}{A chain of lengths} through \csec{15}{Open chains}). Finally, by using three runs to represent one symbol, we can realize an arbitrary matrix acting on two adjacent symbols (\csec{16}{Representing symbols} and \csec{17}{Two-site matrices}). The rules for rewriting a tape symbol and moving the head one cell are represented by just such matrices.

At each stage we need the traces of powers of a matrix up to a prescribed order. We substitute complex numbers along the way only after extracting the coefficients from the real symmetric interaction. Once we fix the verifier, both the alphabet size and the number of stages in the construction are fixed. Thus, even after we work backward from the order required at the final stage, the order of the expansion we need at the outset is bounded by a polynomial in $m$.

\subsubsection{A necessary and sufficient condition for counting to be easy}

We have seen that if the free energy density is easy to compute on a set of models of positive measure, we can solve every counting problem in $\#\mathrm P_1$ in randomized polynomial time. In fact, the converse holds as well. This time we need only treat the number of closed paths through spin configurations as a counting problem in its own right.

Write $\mathrm{FP}$ for the class of functions computable in deterministic polynomial time and $\mathrm{FBPP}$ for the class of functions that admit a randomized algorithm running in worst-case polynomial time and returning the correct value with probability at least $2/3$ on every input. The output we require for a counting problem is an integer exactly equal to the number of accepting paths.

\resultitem{Proposition}{prop:threshold}{The threshold for counting}{
For each task $g=f_1,\field,\rho_k$, write $E_g$ for the set of points at which it is easy. Using Reduction R, we have
\begin{align}
 |E_g|>0&\ \Longleftrightarrow\
       \#\mathrm P_1\subseteq\mathrm{FBPP}
       \ \Longleftrightarrow\ |\Omega\setminus E_g|=0,\label{eq:measure}\\
 E_g\text{ is nonmeager}&\ \Longleftrightarrow\
       \#\mathrm P_1\subseteq\mathrm{FP}
       \ \Longleftrightarrow\ E_g=\Omega .\label{eq:category}
\end{align}
Only the implications from the left to the middle require Reduction R.}

\lead{Proof}
If $E_g$ has positive measure, \resultref{Lemma}{lem:uniform} and \resultref{Lemma}{lem:recover} give us the coefficients at the origin in uniform randomized polynomial time. Starting from $\rho_k$, we first take a partial trace. From $\field$, we use \resultref{Lemma}{lem:polar} to recover the pressure coefficients. The order required for Reduction R remains polynomial in the length of the unary input. If $E_g$ is nonmeager, the same proof works deterministically.

Conversely, assign a variable to each matrix unit, using the same variable for that unit on every bond of an open chain, and compute the coefficients of $\Tr(\sum_e V_e)^j$. Guess the initial basis string and, at each step, a bond and a matrix unit. Accept the paths that use each unit the prescribed number of times and return to the original string. Giving each choice a unique fixed-width encoding and rejecting unused codes makes the number of accepting paths exactly the desired coefficient. A fixed number of integers specifies the chain length, the degree and the multiplicities. We can therefore encode the tuple as a unary input whose length is bounded by a polynomial in the largest integer. A single $\#\mathrm P_1$ function thus suffices.

We substitute the signs and complex entries afterward and compute the logarithms in \eqref{eq:linked} as formal series. For a reduced Gibbs state on an interval of fixed width, we add a field of fixed width, group sites into blocks and take a first derivative. We need the high-temperature expansion through order $O(s+1)$, and both the bit lengths of the counts and the number of queries are polynomial. In the randomized case, amplification ensures simultaneous success for all coefficients with high probability. The conclusion follows from the converse in \resultref{Lemma}{lem:uniform}.\hfill$\square$

\subsubsection{Complexity assumptions and the running times they rule out}

The assumption $\mathrm{NE}\not\subseteq\mathrm{BPE}$ in \mainB{} concerns decision problems on binary inputs. Let us see how it relates to counting problems on unary inputs.

Fix a language in $\mathrm{NE}$. Given an input $x$ of length $n$, prepend a $1$ and take the integer $m=\operatorname{int}(1x)$ with this binary expansion. Since $2^n\le m<2^{n+1}$, we can recover $x$ from $1^m$ and run the original machine in time polynomial in the length of the unary input. We can decide the original problem by finding the number of accepting paths on this unary input and testing whether it is positive. In particular, time polynomial in the unary input length $m$ is $2^{O(n)}$ when measured in terms of the original input length. Thus $\#\mathrm P_1\subseteq\mathrm{FBPP}$ implies $\mathrm{NE}\subseteq\mathrm{BPE}$. For this decision problem we need only the existence test provided by Reduction R.

We can quantify the resulting time bound. If the set of points at which $g$ can be approximated in time $T(s)$ has positive measure, the uniform randomized running time for this fixed language is at most
\begin{equation}\label{eq:cost}
             2^{O(n)}\Bigl(1+T\bigl(\lceil K(n+1)2^{a n}\rceil\bigr)\Bigr)^b .
\end{equation}
Indeed, both the order required by Reduction R and the order needed after applying \resultref{Lemma}{lem:polar} are polynomial in $m$. \resultref{Lemma}{lem:recover} introduces one more logarithmic factor, and \resultref{Lemma}{lem:uniform} increases the required precision by only a constant factor. Thus we can choose $a$ in advance from the original language and its verifier, independently of the approximation machine whose success set has positive measure. The constants $K,b$ may depend on that machine. This order of choices matters in the third row of the following table. The classes $\mathrm{NEXP},\mathrm{BPEXP}$ in the table are obtained from $\mathrm{NE},\mathrm{BPE}$, respectively, by relaxing the time bound to $2^{n^{O(1)}}$.

\begin{center}\small
\renewcommand{\arraystretch}{1.33}
\begin{tabularx}{\linewidth}{@{}Xl@{}}
\toprule
Complexity-class separation & Time bound ruled out at typical points\\
\midrule
$\mathrm{NE}\not\subseteq\mathrm{BPE}$ & $s^{O(1)}$\\
$\mathrm{NEXP}\not\subseteq\mathrm{BPEXP}$ & $2^{(\log(s+2))^{O(1)}}$\\
$\mathrm{NE}\not\subseteq\mathrm{BPTIME}(2^{2^{cn}})$ for some $c>0$
    & $2^{O(s^\delta)}$ for some $\delta>0$\\
\bottomrule
\end{tabularx}
\end{center}

The first row follows by direct substitution in \eqref{eq:cost}. For the second row, the proposed running time would first give $\mathrm{NE}\subseteq\mathrm{BPEXP}$. Given a nondeterministic machine running in time $2^{n^d}$, pad its input to length $O(n^d+n+1)$ using a self-delimiting encoding and zeros. The padded problem belongs to $\mathrm{NE}$, and the resulting randomized algorithm still runs in exponential time when measured in terms of the original input length.

For the third row, fix a language that, by assumption, cannot be decided in the indicated randomized time, and choose $0<\delta<\min(1/2,c/a)$. The base-two logarithm of the bound in \eqref{eq:cost} is $O(n+1)+O((n+1)^\delta 2^{a\delta n})=o(2^{cn})$, a contradiction. In the nonmeager case we obtain the same contradiction, since in this case we even obtain a deterministic algorithm. Taking the smaller of the two values of $\delta$ for $f_1$ and $\field$, we can use it for all fixed widths by taking partial traces. Taking the union of the countably many exceptional sets proves the part of \mainB{} concerning the five-parameter family.

Together, the third row and \resultref{Theorem}{thm:upper} place the running time between stretched exponentials in $s=\log_2(1/\varepsilon)$. More precisely, the lower bound means that for every machine that gives correct answers at all precisions and every $K>0$, the running time exceeds $2^{Ks^\delta}$ at infinitely many precisions. It implies neither a lower bound at every sufficiently high precision nor a match between the exponents.

%% file: extension.tex
\subsection{All reflection-symmetric interactions and arbitrary local dimension}\label{sec:extend}

We have seen that, under our complexity assumptions, computation is typically hard in the five-parameter family. This family is contained in the nine-parameter family of reflection-symmetric nearest-neighbor spin-$1/2$ chains. Within the nine-parameter family, however, the entire five-parameter family has measure zero and is meager. Inclusion alone cannot even rule out the possibility that computation is hard for every model in the five-parameter family and easy for every other model.

Once again we use \resultref{Lemma}{lem:uniform}. If computation is easy for sufficiently many models in the nine-parameter family, we obtain a single algorithm that allows us to vary all nine parameters freely. We can then set the four extra parameters to zero and use this algorithm on the five-parameter family. The same argument applies without reflection symmetry. We can also lift the restriction to spin $1/2$.

\resultitem{Corollary}{cor:dimension}{Arbitrary fixed local dimension}{
For each $d\ge2$, take either the full space of two-site Hermitian matrices for nearest-neighbor interactions or the subspace of matrices invariant under interchange of the two sites. Choose coordinates for the real and imaginary parts of the independent matrix entries using a rational basis, and consider any open box in which each coordinate lies in $(-1,1)$. Assume $\mathrm{NE}\not\subseteq\mathrm{BPE}$. There is a residual set of full measure on which neither the free energy density nor the expectation of the projector onto a single local basis vector specified in advance is easy to compute. On this same set, the reduced Gibbs state is also hard to compute for every fixed interval width. The conclusion of \mainB{} under the stronger running-time assumption also holds.}

\lead{Proof}
First let $d=2$. Suppose that one of the tasks is easy on a set of positive measure in the larger space. By \resultref{Lemma}{lem:uniform}, we obtain a uniform randomized algorithm that works at explicitly specified dyadic points. In the nonmeager case the algorithm is deterministic. Analyticity holds in a neighborhood of any compact box in the real coordinates. Even if the box we originally chose does not contain the origin, we can start the interpolation in \resultref{Lemma}{lem:uniform} inside that box and continue to a neighborhood of the origin. For the sampling step we use the binary coordinates of the original box unchanged.

With this uniform algorithm we set all coefficients other than those in \eqref{eq:five} to zero. By making a rational linear substitution in the table of coefficients recovered by \resultref{Lemma}{lem:recover}, we avoid having to translate bit queries between two coordinate systems. From $\rho_k$ we obtain the single-site probability, and from that probability we recover the pressure coefficients by \resultref{Lemma}{lem:polar}. We can now apply Reduction R and the argument above for passing to unary input. This proves \mainB{} for the nine- and twelve-parameter families as well.

\lead{Eliminating unused levels}
For $d>2$, we wish to retain just two levels at each site. However high we make the energies of the other levels, they still contribute at positive temperature. Yet at each order of the high-temperature expansion, we can make their contribution exactly zero in finitely many steps.

Reorder the local basis so that the prescribed projector corresponds to the second basis state. Let $P$ project onto the span of the first two basis states and write $D=I-P$. Extend $h$ in \eqref{eq:five} by zero outside the range of $P\otimes P$ to obtain $\widetilde h$, and take the exponent to be
\[
 -t\sum_i\widetilde h_{i,i+1}+a\sum_i D_i .
\]
Each $D_i$ commutes with every term. Write $z=e^a$ and $q(z)=2+(d-2)z$. Let $A_n(z)$ denote either the coefficient of $t^n$ in the pressure ($n\ge1$) or the coefficient of $t^n$ in the expectation of the single-site projector onto the second basis state in the range of $P$ ($n\ge0$). Then
\begin{equation}\label{eq:activity}
 q(z)^{2n+1} A_n(z)\quad\text{is a polynomial in $z$ of degree at most $2n+1$.}
\end{equation}

Indeed, at $t=0$ we have a product state with single-site state $(P+zD)/q(z)$. A product of $j$ bond operators involves at most $2j+1$ sites even with the projector included, and the unused sites drop out by normalization. Even after expanding the logarithm or the quotient, the factors in each product have total degree $n$ and the projector is inserted at most once. Bringing the terms to a common denominator gives the degree bound in \eqref{eq:activity}. Since only connected contributions survive, we can perform this computation at any fixed order on a sufficiently long finite chain.

It remains to set the weight $z$ of the unused levels to zero. So far we know the expansion coefficients at $a=0$, that is, at $z=1$. Since the left-hand side of \eqref{eq:activity} is a polynomial, its expansion about this point through order $2n+1$ determines it completely. Specifically, substitute $a=\log(1+w)$, multiply by $q(1+w)^{2n+1}$ and retain terms through $w^{2n+1}$. Evaluate the resulting polynomial at $w=-1$ and divide by $2^{2n+1}$. This procedure uses only finitely many coefficients at $a=0$. We never substitute $w=-1$ into the logarithmic series. At $z=0$ each site is restricted to two levels, and we recover precisely the coefficients of the five-parameter family considered above. For instance, at $n=0$ the projection probability $1/q(z)$ reduces to $1/2$.

The required total degree is at most $3n+1$ and the number of variables is fixed. Both the coefficient recovery in \resultref{Lemma}{lem:recover} and the formal substitutions therefore take polynomial time in the bit model. Thus the required precision remains polynomial in the length of the unary input. Removing the countably many exceptional sets, one for each width, proves the corollary.\hfill$\square$

%% file: general.tex
\section{An upper bound on complexity for general one-dimensional quantum systems}\label{sec:general}

Under the complexity-theoretic assumption of the preceding section, polynomial time is insufficient to compute the thermal equilibrium quantities of interest for almost every model.
How much time, then, would suffice to compute them for every model?

Even a direct calculation of the high-temperature coefficients using the matrices for open chains of length $O(s)$ takes only $2^{O(s)}$ time.
As we saw in the introduction, Fawzi, Fawzi, and Scalet gave an algorithm that runs in time $\exp(O(s/\log s))$ for both tasks, and Scalet improved this bound to $\exp(O(\sqrt{s}\log s))$ for the free energy density \cite{ffs,scalet}.
Without assuming integrability, we obtain the following upper bound for both tasks.

\resultitem{Theorem}{thm:upper}{Upper bound for general one-dimensional chains}{
Fix $d,r,k,\beta$ and an upper bound on the norm of the local term.
If the real and imaginary parts of its entries are rational and have total description length $B$, then both $f_\beta$ and $\rho_k$ can be computed in deterministic bit time
\begin{equation}\label{eq:upper}
                 \poly(B+s)\,2^{O(\sqrt{s})}.
\end{equation}
For a fixed model, if we have access to the bits of its coupling constants, $2^{O(\sqrt{s})}$ time suffices.}

This bound grows more slowly than any positive power of $1/\varepsilon$.
For integrable systems, \mainA{} gives a stronger bound that is polynomial in $\log(1/\varepsilon)$.

\subsection{Partition functions of two open chains}

In Eq.~\eqref{eq:linked}, we took the difference between the logarithms of the partition functions of two open chains whose lengths differ by one. Up to a certain order, this gave the exact high-temperature coefficients in the thermodynamic limit.
We now compute this difference directly at the desired temperature.

Scalet \cite{scalet} used this approach to compute the free energy density in the thermodynamic limit.
He first proved exponential convergence of the ratio of the two open-chain partition functions as the chain length grows.
He then used the algorithm of Kuwahara, Alhambra and Anshu \cite[Theorem~3]{kaaGibbs} to approximate $e^{-\beta H}$ on each chain by a matrix product operator and took its trace to obtain the partition function.

We use Scalet's estimate directly to choose the chain lengths.
The speedup comes from how we compute the two partition functions once these lengths are fixed.

Group the sites into blocks of $r$ and assign each term to the leftmost block it meets.
This reduces the fixed-range case to the nearest-neighbor case.
At the end we divide the free energy per block by $r$. We again write $d$ for the local dimension.
On an open chain let $V_e=-\beta h_e$, with $\|V_e\|\le J$ for a fixed bound $J>0$, and set $Z_L^{\rm o}=\Tr\exp(\sum_{e=1}^{L-1}V_e)$.
After absorbing the normalization of the interaction into the inverse temperature if necessary, we apply Scalet's lemma \cite[Lemma~1]{scalet} to obtain
\[
 \left|\frac{Z_{l+1}^{\rm o}}{Z_l^{\rm o}}-e^{-\beta f_\beta}\right|\le C e^{-l/\xi}.
\]
Moreover, since the new bond term introduced by adding one site has norm at most $J$, the ratio of partition functions lies in $[de^{-J},de^J]$.
Thus it suffices to take $l=\lceil c_0(s+1)\rceil$ and compute the two partition functions for $L=l,l+1$ to relative error $2^{-s-c_1}$.

\lead{Where to cut the chain}
We need only the trace of $e^{-\beta H}$. Expanding the exponential and taking the trace term by term gives
\[
 Z_L^{\rm o}=\sum_{j=0}^{\infty}\frac{1}{j!}
       \sum_{e_1,\ldots,e_j=1}^{L-1}\Tr(V_{e_1}\cdots V_{e_j}).
\]
Each term is specified by a sequence of bond indices $e_1\cdots e_j$, which we call a word.
If bond $e$ never occurs in a word, we can compute the trace for that term by cutting the chain at $e$ and taking the traces on the two sides separately.
If it occurs just once, we can decompose $V_e$ into a sum of tensor products of operators acting on the left and right sites and match the choice of summand on the two sides.
We would therefore like to cut the chain at bonds that occur as few times as possible.

A bond absent from one word, however, may occur many times in another.
We therefore allow the positions of the cuts to vary from word to word.
Writing out all the words would itself take too long.
The key to the calculation below is to specify the cuts uniquely for each word while summing the contributions of many words with the same cuts at once.

\lead{Truncating the expansion}
Divide the bonds into groups of $b=\Theta(\sqrt{s+1})$ consecutive bonds, taking $b$ to be a power of two.
Treat any remaining bonds at the end as a single shorter group and let $G$ be the total number of groups.
Keep only words in which the total number of occurrences of bonds from each group is at most
\[
                    K=\left\lceil c_2(s+1)/\log_2(s+2)\right\rceil .
\]
Then each group of $b$ bonds contains at least one bond that occurs at most $K/b$ times.

Let us estimate the contribution of the terms discarded by this restriction.
If bond $e$ occurs $m_e$ times, there are $j!/\prod_e m_e!$ ways to order the $j=\sum_e m_e$ operators.
Including the factor $1/j!$ from the exponential series, the sum of the norms of these terms is bounded by $\prod_e J^{m_e}/m_e!$.
The upper tail of the Poisson distribution therefore bounds the absolute value of the discarded contribution to the trace by
\begin{equation}\label{eq:poisson}
   d^L e^{J(L-1)}G\left(\frac{eJb}{K+1}\right)^{K+1}.
\end{equation}
Indeed, use $e^t=(K+1)/(Jb)>1$ in the moment-generating function of a Poisson random variable of mean $\nu\le Jb$ and sum over the groups.
We have $Z_L^{\rm o}\ge d^L e^{-J(L-1)}$ and
$\log((K+1)/(eJb))=\tfrac12\log s-O(\log\log s)$.
Thus, once we have chosen $c_0$, we can make the relative error at most $2^{-s-c_1}$ by taking $c_2$ sufficiently large.
We handle the finitely many small values of $s$ by computing to higher precision.

\subsection{Operator ordering and interpolation}

Operators acting on adjacent bonds need not commute.
For example, if $V_e=Z_eX_{e+1}$, the words $1,2,1,2$ and $1,1,2,2$ give traces of opposite signs even though they use the two bonds equally often.
Thus even after specifying how often each bond occurs, we must still account for the order in which the operators are multiplied.

Every word we have kept has length at most $Q=GK$.
For each integer $u=1,\ldots,Q+1$, compute
\[
 F_u=\Tr\left[\left(\prod_{e=1}^{L-1}(I+V_e/u)\right)^u\right]_{\le K}.
\]
The bond indices in the product increase from left to right, and the brackets indicate that we impose the preceding restriction on each group after expanding the product.
Let us call one copy of $\prod_{e=1}^{L-1}(I+V_e/u)$ a row.
Within a row the indices of the selected bonds increase strictly from left to right.

For example, the word $1,2,1$ cannot fit in a single row.
With two nonempty rows we can write it as $(1,2)(1)$, and with three as $(1)(2)(1)$.
Since we may choose which of the $u$ rows to use, its weight is
\[
                     \frac{1}{u^3}\left\{\binom u2+\binom u3\right\}.
\]
As a polynomial in $1/u$, this has constant term $1/3!$, precisely the weight in the original exponential series.

In general, for a word of length $j>0$, let $a_i$ count the ways to split it into $i$ nonempty contiguous pieces, each strictly increasing.
Its weight is $u^{-j}\sum_i a_i\binom ui$. Since $a_j=1$, the constant term of this polynomial in $1/u$ is $1/j!$.
The word has length at most $Q$, so the degree of the polynomial is also at most $Q$.
Thus the truncated partition function equals the value at zero of the Lagrange interpolating polynomial in $1/u$, namely
\begin{equation}\label{eq:lag}
              \sum_{u=1}^{Q+1}
              \frac{(-1)^{Q+1-u} u^Q}{(u-1)!(Q+1-u)!}\, F_u .
\end{equation}
Since we imposed the same restriction for every $u$, there is no need to multiply the error bound in Eq.~\eqref{eq:poisson} by the sum of the absolute values of the interpolation weights.

\subsection{Choosing the cuts separately for each word}

The idea of cutting a chain at a bond that occurs infrequently appears in the proof of the one-dimensional area law by Arad, Kitaev, Landau and Vazirani \cite[proof of Lemma~4.2]{aklv}.
They grouped the words in the expansion of a power of the Hamiltonian by the number of occurrences of each bond and bounded the operator Schmidt rank by splitting the words at a bond of low multiplicity.

We cut the chain in much the same way, with one complication.
Suppose, for example, that three bonds in a group are absent from a word.
Any of the three cuts simplifies the calculation, but adding the three contributions would count the same term three times.
We therefore prescribe a rule for choosing the cut.
When we combine the two sides of the calculation, we must be able to verify with very little information that the cut obeys the rule.

Using matrix units, decompose $V_e/u=\sum_{a=1}^{\chi}X_{e,a}\otimes Y_{e,a}$.
Here $\chi$ is constant, and we reserve the label $0$ for the identity.
For each bond, record the label chosen in each of the $u$ rows. We call the resulting sequence the history of the bond.
Once we fix the histories, the product at each site in each row has the $Y$ factor from the bond on the left followed by the $X$ factor from the bond on the right.
Beyond either end of the chain we use label $0$ in every row.

\lead{Choosing a unique cut}
In each group of $b$ bonds, compare the total counts in the left and right halves and proceed to the half with the smaller total.
In case of a tie, go left. Repeat until only one bond remains.
For example, suppose the counts are
\[
                         (3,0,1,2\,|\,1,1,0,2).
\]
We first take the right half, with total $4$. The next comparison gives a tie, so we take its left half $(1,1)$.
Going left once more, we select the fifth bond from the start.
In this example we choose a bond that occurs once even though two bonds never occur at all.
In fact, we need not find the minimum.
At each step, the total count on the chosen side is at most half the previous total, so the final bond necessarily occurs at most $K/b$ times.

\lead{Information passed across a cut}
To combine the calculations on the two sides of a cut, we record three pieces of information.
\begin{enumerate}[label=(\roman*)]
 \item The position of the selected bond.
 \item The total count in the half we set aside at each step.
 \item The history of the selected bond.
\end{enumerate}
The history tells us how often the selected bond occurs.
Starting from this count and adding the counts in (ii) one at a time in reverse order, we can check both that the choice of cut obeys the rule and that the total count for the group is at most $K$.

To record the history at the cut, we need at most $K/b$ row indices and the label chosen in each of those rows.
Each row index takes $O(\log(s+2))$ bits, but since $K/b=O(\sqrt{s}/\log s)$, the total is only $O(\sqrt{s})$ bits.
Indeed, the number $S$ of possible records at a single cut satisfies
\begin{align*}
 S&\le b(K+1)^{\log_2 b}\sum_{j=0}^{\min(u,\lfloor K/b\rfloor)}\binom uj\chi^j,\\*
 \log S&=O\bigl(\log^2(s+2)+(K/b)\log(s+2)\bigr)=O(\sqrt{s}).
\end{align*}

\lead{Summing between cuts}
Fix the records just described for two neighboring groups.
The operators on the bonds at the cuts have already been split into left and right factors, and each half-interval whose count we recorded lies entirely on one side of its cut.
Between the two cuts there are $O(b)$ sites to consider, and we need at most $2\log_2 b$ counters.
Add one more counter for any short group at the end.

We proceed one row at a time, combining terms with the same counts so far.
More precisely, initialize the matrix for the all-zero counter vector to the identity and all other matrices to zero.
At each step, enumerate only the internal labels for the current row, multiply on the right by the tensor product of the single-site products, and add the matrices with the same updated counters.
Discard any term that exceeds a prescribed count.
Finally, take the trace of the component with the specified counts, summing over counts up to $K$ for the short group at the end.

Arrange the resulting values in a matrix whose rows and columns are indexed by the records at the left and right cuts, respectively.
Multiplying these matrices in order from one end of the chain gives $F_u$.
Indeed, fixing the histories of all bonds uniquely determines the sequence of cuts.
Conversely, if the records agree between adjacent intervals, both the count restriction and the selection rule hold.
The matrix dimensions and the number of choices enumerated in a single row are $2^{O(b)}$, the number of counter vectors is at most $(K+1)^{2\log_2 b+1}$, and $u,Q,L$ are polynomially bounded in $s$.
Thus $2^{O(\sqrt{s})}$ arithmetic operations suffice.

\lead{Bit lengths in rational arithmetic}
At each position in each row, put a matrix unit on one side and entries with a common denominator on the other.
The denominator of any partial product divides the product of the denominators at the positions used so far.
The logarithms of both the total number of histories and the number of terms in the entrywise expansion of the matrix products are $\poly(s)$.
The logarithm of the absolute value of each term is also bounded above by $\poly(B+s)$.
Thus, by keeping track of common denominators, we can use integers of polynomial bit length throughout, including in Eq.~\eqref{eq:lag}.
We can evaluate the logarithm of the positive partition function by binary range reduction and the series for $\operatorname{arctanh}$.

\subsection{From the free energy density to finite-temperature correlation functions}\label{sec:derivative}

In Section~\ref{sec:recover} we integrated the magnetization of one spin with respect to the magnetic field and determined the constant of integration separately to obtain the free energy density.
We now proceed in the opposite direction and differentiate the free energy density to obtain correlation functions.

Fawzi, Fawzi, and Scalet \cite[Appendix~B]{ffs} computed the thermal expectation of any Hermitian operator on two adjacent spins from the change in the free energy density under a small perturbation of the interaction.
For correlations involving more spins, we can group several sites into a single block.
We can use this method directly because the algorithm derived above for the free energy density still applies after the perturbation.

Let $A$ be a fixed Hermitian matrix on $k$ sites and write $F_A(t)$ for the free energy density in the thermodynamic limit of the chain obtained by adding $t\sum_i\tau_i(A)$ to the Hamiltonian.
On a finite ring, we differentiate the matrix exponential and use cyclicity of the trace to see that the derivative of the free energy per site is the expectation of $A$.
The free energy per site on each finite ring is concave in $t$, so the derivative lies between the left and right difference quotients.
Since the limiting function is real analytic, first taking the ring length to infinity and then letting the step size tend to zero gives
\begin{equation}\label{eq:derivative}
                         F_A'(0)=\Tr(A\rho_k).
\end{equation}
This argument does not require $H$ and $A$ to commute.

On a closed bounded set of real parameters, the second derivative of $F_A$ is uniformly bounded.
It suffices to use a difference quotient with step size $2^{-s-c}$ and evaluate the two free energy densities to $2s+O(1)$ bits of precision.
This roughly doubles the required number of bits but leaves the running-time bound in \eqref{eq:upper} unchanged.
To accommodate the added interaction, we group up to $k$ sites into a block if necessary, even if the original interaction is nearest-neighbor.
We recover $\rho_k$ from a fixed number of components in a Hermitian basis and use the equivalence of norms in finite dimensions to control the error.
With bit access to the coefficients, the first-derivative bound allows us to round the input to $O(s+1)$ bits.
This proves \resultref{Theorem}{thm:upper}.

An efficient method for computing the free energy density of a particular model may cease to work under even a slight change in the interaction.
In that case, whether we can compute the correlation functions of the model just as efficiently remains a separate question.

%% file: conjectures.tex
\section{Toward a computational characterization of quantum integrability}\label{sec:conj}

We began by asking what it means for a quantum integrable system to be “exactly solvable.” Our results suggest a conjectural answer.

\subsection{Conventional characterizations of quantum integrability}\label{sec:conventional}

Many mathematical definitions of quantum integrability have been proposed over the years \cite{cauxMossel}. Two are widely used for one-dimensional quantum spin systems. One rests on the Yang--Baxter equation, the other on the existence of local conserved quantities. We consider translation-invariant one-dimensional quantum spin systems with finite-range interactions and finite-dimensional local Hilbert spaces.

\lead{Yang--Baxter integrability $\mathcal Y$}
If necessary, group $b$ adjacent sites into a single site. We fix $b$ independently of the chain length and write $V=(\mathbb C^d)^{\otimes b}$ for the single-site space after blocking. Suppose that a matrix $R(u,v)$ on $V\otimes V$, analytic in a neighborhood of the origin, satisfies the Yang--Baxter equation
\[
 R_{12}(u,v)R_{13}(u,w)R_{23}(v,w)
 =R_{23}(v,w)R_{13}(u,w)R_{12}(u,v)
\]
and the regularity condition $R(u,u)=P$, where $P$ interchanges the two sites. Take the auxiliary space $a$ to be another copy of $V$. Let $\mathcal Y$ be the set of models for which the logarithmic derivative of the transfer matrix constructed from this $R$-matrix gives the Hamiltonian up to an overall factor and an additive constant. More precisely, we require that for all sufficiently large $N$, with the same $R$ and the same constant $\alpha\ne0$, we have
\begin{equation}\label{eq:fund}
 T_N(u)=\Tr_a R_{aN}(u,0)\cdots R_{a1}(u,0),\qquad
 T_N(0)^{-1}T_N'(0)=\alpha H_{bN}+c_N I .
\end{equation}
We do not assume that $R(u,v)$ depends only on the difference $u-v$.

\lead{Existence of a nontrivial local conserved quantity $\mathcal L$}
Another characteristic of quantum integrable systems is the existence of infinitely many independent local conserved quantities. If an operator $Q_L$ can be written as a sum of operators, each acting on $k$ consecutive sites, we call the smallest such $k$ the length of $Q_L$ and denote it by $\ell(Q_L)$. We allow each term to depend on its position. In this paper we call a local conserved quantity nontrivial if it is longer than the Hamiltonian itself. For a Hamiltonian of length two, for example, any conserved quantity of length three or more qualifies.

For reflection-symmetric nearest-neighbor spin-$1/2$ chains \cite{classificationShort,classification} and for isotropic nearest-neighbor chains of arbitrary spin \cite{isotropic}, the existence of even one nontrivial local conserved quantity is equivalent to the existence of arbitrarily long local conserved quantities. We therefore require just one. More precisely, let $\mathcal L$ be the set of models for which there is a fixed integer $k$ such that on arbitrarily large periodic chains there exists a Hermitian operator $Q_L$ satisfying
\[
 [H_L,Q_L]=0,\qquad \ell(H_L)<\ell(Q_L)=k .
\]
We measure lengths on the original chain before blocking.

\subsection{A conjecture on the computational characterization of quantum integrability}\label{sec:mainconjecture}

How do these two characterizations relate to the complexity of computing equilibrium quantities?

From now on we restrict attention to models in which each component of the interaction can be approximated in time polynomial in the number of bits of precision. We measure time in the usual classical bit model, without an oracle for arbitrary bits of the couplings. We fix the inverse temperature at $\beta=1$. We can reduce any positive rational inverse temperature to this case by rescaling the Hamiltonian. Let $\mathcal F$ be the set of models for which a classical computer can compute the free energy density in the thermodynamic limit in time polynomial in the number of bits of precision. Let $\mathcal G$ be the set of models for which the same holds for the reduced Gibbs state on any fixed interval. We allow a different algorithm and a different polynomial for each interval length.

\Needspace{8\baselineskip}
\phantomsection\label{conj:main}
\answer{Main Conjecture (A computational characterization of quantum integrability)}{
The following inclusions hold for one-dimensional quantum spin systems.
\begin{equation}\label{eq:conjecture}
 \boxed{\begin{aligned}
 \mathcal Y &\subseteq\mathcal F\subseteq\mathcal L,\\
 \mathcal Y &\subseteq\mathcal G\subseteq\mathcal L.
 \end{aligned}}
\end{equation}
}

The conjecture contains two assertions linking integrability to solvability.

\lead{(I) Yang--Baxter integrability makes both tasks easy}
The two inclusions on the left say that $\mathcal Y\subseteq\mathcal F\cap\mathcal G$. \mainA{} establishes that both tasks are easy for the XXZ chain in a longitudinal field, the XYZ chain at zero field, and the XY chain in a transverse field. In treating the interacting chains in \namerefsec{sec:integrable}, we used functional equations for the transfer matrix that follow from the Yang--Baxter equation to limit the number of coefficients we had to determine at each order of the high-temperature expansion.

The Nagaj--Wocjan chain of \namerefsec{sec:nw} is another interesting example. The decision problem for a single-site measurement probability averaged over the readout time is BQP-complete even for product initial states. Yet we can efficiently compute both the free energy density and finite-temperature correlation functions for the same interaction (\resultref{Proposition}{prop:nw}). To prove the first half of the conjecture, we still need to show how the structure in \eqref{eq:fund} leads to efficient algorithms for computing these equilibrium quantities for any local dimension.

\lead{(II) If either task is easy, a nontrivial local conserved quantity exists}
Together, the two inclusions on the right say that $\mathcal F\cup\mathcal G\subseteq\mathcal L$. The contrapositive says that for any model with no nontrivial local conserved quantity, both the free energy density and finite-temperature correlation functions are hard to compute.

A substantial gap remains between \mainB{} and the conjecture. In \mainB{} we showed, under a complexity-theoretic assumption, that both tasks are hard for almost every model in the class considered there, even with access to individual bits of the real coefficients. Yet the set of Hamiltonians whose interaction components can be approximated in polynomial time is at most countable and hence has measure zero. Within the parameter space of \mainB{}, all the Hamiltonians covered by the conjecture could therefore lie in the exceptional set.

Consider, for example, the Ising chain in a tilted field,
\[
 H_L=-\frac14\sum_{i=1}^{L}(Z_i Z_{i+1}+X_i+Z_i).
\]
By a result of Chiba \cite{chibaIsing}, this model has no nontrivial local conserved quantity. Thus, if the conjecture is correct, we cannot compute the free energy density of this Hamiltonian at $\beta=1$ in time polynomial in the number of bits of precision.

With both the Hamiltonian and the temperature fixed, the challenge is to prove that a single, explicitly specified real number is hard to compute. We cannot use the familiar method of proving hardness by tailoring the Hamiltonian to the input of a computational problem. Moreover, if $\#\mathrm P_1\subseteq\mathrm{FP}$, the closed-walk counting argument of \namerefsec{sec:cost} would make both tasks easy for this model as well. This too illustrates the strength of the claim for a fixed model.

\lead{Consequences for reflection-symmetric nearest-neighbor spin-$1/2$ chains}
In this class, the classification by local conserved quantities \cite{classificationShort,classification} and the construction of regular $R$-matrices \cite[Secs.~II and VII]{operatorGrowth} give $\mathcal L\subseteq\mathcal Y$. For the XXZ chain in a longitudinal field, it is important that we allow $R$-matrices of two variables without restricting them to difference form. Conversely, allowing blocks of any fixed width adds no new models to $\mathcal Y$. Indeed, a single-site operator on the original chain remains local after blocking, and the upper bound on operator growth implied by a regular transfer matrix is incompatible with the lower bound for chains outside the classification \cite[Proposition~1 and Theorem~B]{operatorGrowth}.

Thus, within this class, the Main Conjecture implies
\[
 \boxed{\mathcal Y=\mathcal F=\mathcal G=\mathcal L}.
\]
The two conventional characterizations and the two computational characterizations proposed in this paper would all coincide. We already have $\mathcal L\subseteq\mathcal F\cap\mathcal G$ by \mainA{}. The part that still depends on the conjecture is $\mathcal F\cup\mathcal G\subseteq\mathcal L$.

\subsection{Two counterexamples concerning solvability}\label{sec:separations}

Once we allow higher local dimensions, the four sets need not coincide. The following examples show how the two computational criteria can differ from Yang--Baxter integrability and from each other.

\resultitem{Proposition}{prop:outside}{A solvable model without a regular transfer matrix}{
There exists a translation-invariant nearest-neighbor quantum spin chain of local dimension $3$ with
$H\in(\mathcal F\cap\mathcal G)\setminus\mathcal Y$.}

In this model, immobile particles act as walls, dividing the chain into independent intervals. Free fermions describe the motion within each interval. Moreover, a generating function in one variable allows us to sum efficiently over the exponentially many configurations of walls. Reflection at the walls, however, is incompatible with the constraints on propagation imposed by a regular transfer matrix. In Appendix~\ref{sec:wall} we show that the model in \eqref{eq:wall} cannot satisfy \eqref{eq:fund} even if we allow any fixed number of sites to be grouped into a block.

Next, if we can compute the free energy density efficiently, can we also compute finite-temperature correlation functions efficiently? As we saw in \namerefsec{sec:general}, the thermal average of a local observable can be obtained by differentiating the free energy density with respect to a suitable external field. But the ability to compute the free energy density efficiently for one Hamiltonian gives us no guarantee that we can do the same after adding even a very small external field.

\resultitem{Proposition}{prop:localhard}{A separation between the free energy density and the local state}{
If $\#\mathrm P_1\not\subseteq\mathrm{FP}$, then $\mathcal F\setminus\mathcal G\ne\varnothing$.}

In Appendix~\ref{app:colour} we construct two models whose energy spectra, including multiplicities, coincide on every finite open chain. They have the same free energy density, which we can compute efficiently. For a certain single-site observable, we can efficiently compute its thermal average in one model. Under the stated complexity assumption, no efficient algorithm can compute the same average in the other model. The contributions of two colors cancel in the partition function but add when we measure the difference between the colors. Whether the reverse inclusion $\mathcal G\subseteq\mathcal F$ holds remains open.

\subsection{Relation to Hilbert space fragmentation}\label{sec:hsf}

In both examples, the wall positions are conserved. The Hilbert space therefore splits into exponentially many subspaces, each invariant under time evolution. This phenomenon is known as Hilbert space fragmentation.

Moudgalya and Motrunich \cite{fragmentation} characterized fragmentation using the algebra of operators that commute with every member of a specified set of local terms. This formulation is independent of the choice of computational basis, but it depends on the decomposition into local terms. Our interest here is in the solvability of individual Hamiltonians. We therefore fix the local tensor product structure and adopt a condition that depends neither on a decomposition into local terms nor on a prescribed basis. Intuitively, we require that the combined outcomes of local measurements distinguish exponentially many dynamically independent subspaces. Let $\mathcal D$ denote the set of models that exhibit fragmentation in this sense. We give the precise definition in Appendix~\ref{app:fragmentation}.

In every example we know where the free energy density is easy to compute and a regular transfer matrix can be ruled out, the Hilbert space is fragmented. For models without fragmentation, we suspect that we can strengthen the Main Conjecture to
\[
 (\mathcal F\cap\mathcal G)\setminus\mathcal D=\mathcal Y\setminus\mathcal D .
\]

The connection with Hokkyo's injectivity condition \cite[Eq.~(4)]{hokkyo} is also of interest. For a nearest-neighbor interaction, the condition requires that any single-site operator commuting with the purely two-body part of the interaction be a scalar multiple of the identity. The requirement applies at both ends of the bond. In both constructions of the preceding subsection, the single-site projector onto a wall commutes with every bond term, so the condition fails. Injectivity is compatible with fragmentation. For example, the Nagaj--Wocjan interaction of \namerefsec{sec:nw} satisfies injectivity at both ends and gives a fragmented chain under periodic boundary conditions (Appendix~\ref{app:nw-fragmentation}). This chain has a regular transfer matrix. It remains open whether counterexamples like those of the preceding subsection exist under the injectivity condition.

%% file: discussion.tex
\section{Conclusions and outlook}\label{sec:discussion}

Quantum integrable systems are often called “exactly solvable models.” We have drawn on computational complexity theory to give a precise meaning to this familiar description.

We began by asking which computations we should require to be easy. Enumerating all energy eigenvalues, computing an eigenvalue from its quantum numbers, and predicting time evolution all seem natural candidates. Yet each has drawbacks as a criterion for solvability. For example, even in some chains with no nontrivial local conserved quantities, one can enumerate the eigenvalues with only a short delay between successive outputs. Conversely, the Nagaj--Wocjan chain is Yang--Baxter integrable, yet the decision problem for a single-site measurement probability averaged over the readout time is BQP-complete.

We therefore turned to the computation of the free energy density and finite-temperature correlation functions in the thermodynamic limit. Among nearest-neighbor spin-$1/2$ chains invariant under translations and spatial reflection, we showed that for every known integrable system these quantities can be computed in time polynomial in the number of bits of precision (\mainA{}). Under a complexity-theoretic assumption, we showed that for almost every nonintegrable system in the same class, no such efficient computation is possible (\mainB{}). This hardness persists even for the magnetization of a single spin.

The high-temperature expansion, a familiar tool in statistical mechanics, plays an essential role in both proofs. For the XYZ chain at zero field, for instance, functional equations for the transfer matrix allow us to compute the expansion coefficients efficiently. Yet once we add magnetic fields in two directions to this chain, we can extract the answer to a counting problem on a unary input from the coefficients of a high-temperature expansion in just five variables.

We also obtained a general upper bound for one-dimensional quantum spin systems with finite-range interactions, regardless of integrability. For a fixed model and inverse temperature, given access to the bits of the couplings, we can compute the free energy density and the reduced Gibbs state on any fixed interval in time $2^{O(\sqrt{s})}$ to within $2^{-s}$ (\resultref{Theorem}{thm:upper}).

These results motivated the \hyperref[conj:main]{Main Conjecture} in \namerefsec{sec:conj}, which proposes a computational characterization of quantum integrability. For integrable systems, the challenge is to turn a general regular $R$-matrix into an efficient algorithm for computing equilibrium quantities. From the standpoint of computational complexity, a universal principle may underlie the many exact methods developed for individual models.

For nonintegrable systems, an immediate challenge is to prove computational hardness for a single, explicitly specified Hamiltonian. We must also clarify the mathematical relationship between this hardness and the absence of nontrivial local conserved quantities. Under a complexity-theoretic assumption, we showed that both properties hold simultaneously for almost every reflection-symmetric nearest-neighbor spin-$1/2$ chain. How the two properties are related remains open.

Research on quantum integrable systems has traditionally asked which mathematical structures make a model exactly solvable. Our work raises a complementary question.

What mathematical structure must a quantum many-body system possess if it can be solved efficiently?

We hope that, through this question, computational complexity theory will offer a fresh perspective on quantum integrability.

\Needspace{12\baselineskip}
\phantomsection\addcontentsline{toc}{section}{Human and AI contributions}
\section*{Human and AI contributions}
Mizuki Sanatani, the human contributor to this study, worked with ChatGPT (GPT-6.3 Astra, OpenAI) to identify the computational advantage conferred by quantum integrability.

Much of the research focused on deciding which computational problems should be easy for a quantum system to qualify as solvable. The human contributor set the direction of the research, selected the computational tasks, established criteria for assessing them, evaluated the results, formulated the conjectures, and provided guidance on the structure and writing of the paper.

The AI derived the mathematical results, constructed the models, developed the algorithms, devised the proofs, surveyed the literature, drafted the manuscript, and wrote and ran code to check the calculations. Codex (OpenAI) was also used to revise and typeset the manuscript.

The human contributor reviewed the overall structure of the manuscript and contributed to the writing of Sections 1, 3, 7, and 8. The human contributor understands some of the ideas underlying the proofs but has not verified the proofs themselves.

\Needspace{7\baselineskip}
\phantomsection\addcontentsline{toc}{section}{Acknowledgments}
\section*{Acknowledgments}
This work grew out of discussions at a joint meeting of the JST ERATO (JPMJER2302) and Transformative Research Areas (B) projects in March 2025. The human contributor is deeply grateful to Takahiro Sagawa for first proposing the problem of characterizing quantum integrability and nonintegrability in terms of computational complexity, and to Naoto Shiraishi, Jun Takahashi, and Ryu Hayakawa for helpful discussions.

This work was supported by JSPS KAKENHI Grant Number JP25KJ0815.

%% file: references.tex
\clearpage
\renewcommand{\refname}{References}
\phantomsection\label{sec:bibliography}\addcontentsline{toc}{section}{References}
\markboth{References}{}
\begingroup
\romanface\fontsize{10.2}{12.5}\selectfont

\endgroup

%% file: charges.tex
\section{From local conserved quantities to normal forms}\label{app:charges}
\noindent Without assuming reflection symmetry, we derive constraints on the coupling and field imposed by the existence of a local conserved quantity.
The thermodynamic calculation requires only these necessary conditions. Section~A.1 reduces the component of maximal support length to a two-site tensor.
Section~A.2 treats the case in which the left and right images together span the whole space. Section~A.3 deals with a common plane, and Sections~A.4 and~A.5 with rank one.
Section~A.6 derives the conditions of Section~A.2 directly at arbitrary support length.
\par
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\newcommand{\s}{\boldsymbol{\sigma}}
\newcommand{\tr}{\operatorname{tr}}\newcommand{\cof}{\operatorname{cof}}
\newcommand{\rk}{\operatorname{rank}}\newcommand{\im}{\operatorname{im}}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\La}{\mathcal L}\newcommand{\Ra}{\mathcal R}
\newcommand{\br}[2]{\langle #1,#2\rangle}
\newcommand{\Id}{\mathbf 1}
\newcommand{\e}{\mathbf e}
\newcommand{\dd}{\boldsymbol d}
\newcommand{\hh}{\boldsymbol h}
\newcommand{\diag}{\operatorname{diag}}
Consider a periodic chain with a real matrix $J\in\R^{3\times3}$ and a uniform field $\hh\in\R^3$. Write $\s=(X,Y,Z)\T$ for the Pauli matrices, take $N\ge6$, and read indices modulo~$N$. We use the decomposition
\begin{equation*}
 H=\sum_{j=1}^N(\s_j\T J\s_{j+1}+\hh\T\s_j),\qquad
 J=S-\Omega(\dd),\quad S=S\T,\quad \Omega(v)x=v\times x .
 \tag{A.1}
\end{equation*}
The antisymmetric term is $\dd\cdot(\s_j\times\s_{j+1})$. A conserved quantity is an operator $Q$ satisfying $[H,Q]=0$. For each Pauli string with a nonzero coefficient, take the shortest contiguous interval containing its support. The support length of the operator is the largest of these interval lengths. The coefficients may depend on the site. The only change from the setting of \cite{classification} is that we drop the assumption $J=J\T$.
\resultitem{Proposition}{prop:asymmetric}{Necessary conditions for asymmetric couplings}{Suppose $\dd\ne0$. If there exists even one conserved quantity of support length $3\le k\le\lfloor N/2\rfloor$, then a global spin rotation taking $\dd$ to $D\e_z$ puts the coupling and field into one of the following forms. Here $D\ne0$ and all unlisted components vanish.
\[
\begin{array}{ll}
\text{\textsf{F}}\quad\text{Planar (free fermions)} &
 J=\begin{pmatrix}a& D&0\\-D&b&0\\0&0&0\end{pmatrix},
 \quad \hh=(0,0,r)\T ,\\[17pt]
\text{\textsf{B}}\quad\text{Axial (XXZ with a DM term)} &
 J=\begin{pmatrix}a&D&0\\-D&a&0\\0&0&c\end{pmatrix},
 \quad c\ne0,\quad \hh=(0,0,r)\T .
\end{array}
\]
Appendix~B treats the thermodynamics of both types.}
\emphjp{Coordinate-free test}\quad Set $n=\dd/|\dd|,\ P=I_3-nn\T$. The union of the two types is characterized by
\[
 P\hh=0,\quad PSn=0,\qquad
 \bigl[\, n\T Sn=0\quad\text{or}\quad PSP=\tfrac12\tr(PSP)P\,\bigr].
 \tag{A.2}
\]
When $PSn=0$, a rotation that diagonalizes the planar block of $S$ gives the normal forms above.
\subh{Including symmetric couplings}
For $\dd=0$, the classification in \cite{classification} applies directly. In the principal-axis basis, rank three gives the XYZ chain at zero field or the XXZ chain (including XXX) with a field along the symmetry axis. Rank two gives the XY chain with a field normal to the plane. Rank one gives the Ising chain in a transverse or longitudinal field, and rank zero gives free spins. Each of these fields may vanish.
\subsection{Decomposing the commutator by support length}
Expand the operator in Pauli strings. On an interval of length $k$ both end factors must be nonidentity, but the identity $I$ is allowed in the interior. Identify $x\cdot\s$ with $x\in\C^3$ and use the commutator identities
\[
 \br{A}{B}=\frac{[A,B]}{2i},\qquad
 \br{x}{y}=x\times y,\qquad
 \br{x\otimes y}{u\otimes v}
 =(x\times u)\otimes I\,(y\cdot v)+(x\cdot u)\, I\otimes(y\times v).
 \tag{A.3}
\]
Extend the vector products by complex bilinearity. Since $H$ is translation invariant, we may decompose $Q$ into translation eigencomponents and choose one with a nonzero part of maximal length. Write its length-$k$ density starting at $i$ as $z^i q_k$. We have $z^N=1$ and do not assume $z=1$.
\subh{Maps extending the two ends}
Write $J=\sum_\nu a_\nu b_\nu\T$ and identify matrices with two-site tensors. Define the maps acting on the left and right ends, respectively, by
\[
 \La x=\sum_\nu a_\nu\otimes(b_\nu\times x),\qquad
 \Ra y=\sum_\nu(y\times a_\nu)\otimes b_\nu
 \tag{A.4}
\]
They act as the identity on all other sites. Taking the sign at the right end into account, we find that the length-$(k+1)$ part of $\br{H}{Q}$ vanishes precisely when
\[
                       z\La q_k=\Ra q_k . \tag{A.5}
\]
Even for $N=2k$, an extended string has at least one nonidentity site besides its endpoints. Of the two semicircles joining the diametrically opposite endpoints, only one contains the string, so coefficient comparison remains valid.
\subh{Reducing the length by one}
If $\rk J\ge2$, both $\La$ and $\Ra$ are injective. For example, $\La x=0$ forces $x$ to be parallel to two independent directions in $\im J\T$. The maps $\La$ and $\Ra$ commute on inputs of length at least two.
For $k\ge3$, the first and last pairs of sites in the output of (A.5) are disjoint. Hence the intersection of the images of $\La$ and $\Ra$ is the image of $\La\Ra$. To see this, decompose the two-site space at each end into the corresponding image and a complement. By injectivity, we can write $q_k=\Ra q_{k-1}'$ and cancel $\Ra$ to obtain $z\La q_{k-1}'=\Ra q_{k-1}'$. Iteration gives
\[
             q_k=\Ra^{k-2}M,\qquad z\La M=\Ra M,\qquad M\ne0 .\tag{A.6}
\]
Here $M$ is a two-site matrix and need not be the two-site component of the conserved quantity itself. This argument corresponds to the case analysis in Proposition~6 of \cite{hokkyo}.
\subh{Two subspaces}
Let $U=\im J,\ V=\im J\T$. Projecting the left end of (A.6) onto the quotient by $U$ and using injectivity at the right end gives $\im M\subset U$. Similarly, $\im M\T\subset V$. The next two sections distinguish the case $U+V=\R^3$ from the case in which $U=V$ is a plane.
\bnote{\emphjp{Why distinguish ranks?}\quad In the first case, the only possibilities for $M$ in (A.6) are multiples of $J$. In the second, several two-site candidates generally remain. At rank one the maps in (A.4) themselves have nontrivial kernels, so we must reexamine the component of maximal length.}

\subsection{Full rank or distinct left and right planes}
Suppose $\rk J\ge2$ and $U+V=\R^3$. We complexify $U,V$ as needed.
\subh{Uniqueness of the component of maximal length}
Contracting both ends of $z\La M=\Ra M$ with arbitrary vectors gives the identity below for linear maps $A:V\to V,\ B:U\to U$, defined by the last two equations.
\[
 (Ax)\times y=x\times(By),\qquad x\in V,\ y\in U,\qquad
 A(J\T u)=M\T u,\quad B(Jv)=zMv .
 \tag{A.7}
\]
The image inclusions in the preceding section ensure that the maps are well defined. Taking the dot product of both sides with $x$ shows that $x,Ax,y$ are linearly dependent for every $y\in U$. If $U$ is the whole space, $Ax\parallel x$ follows immediately. If $U$ is a plane, it follows for $x\notin U$. This polynomial identity extends to all $x$, so $A$ is a scalar multiple of the identity. Since $V$ has dimension at least two, $B$ acts by the same scalar. Thus $M\propto J$ and $z=1$. The same proof also gives
\[
                \La M_1=\Ra M_2\ \Longrightarrow\ M_1=M_2\in\C J . \tag{A.8}
\]
Indeed, projecting the ends now gives $\im M_1\T\subset V,\ \im M_2\subset U$. The same triple-product argument works with the codomains of the maps in (A.7) enlarged to $\C^3$.
\subh{A necessary condition on three sites}
We have verified injectivity at both ends and shown that the purely two-site quantities whose commutators produce no length-three terms lie in $\C H_2$, where $H_2=\sum_j\s_j\T J\s_{j+1}$. Thus Theorem~1 of Hokkyo \cite{hokkyo} applies. If there is a conserved quantity of length $k$, there is a quantity of length three whose commutator with $H$ has length at most two. By (A.6), its component of maximal length is, up to a scalar,
\[
 T_3=\La J=\Ra J
 =\sum_{\mu,\nu}a_\mu\otimes(b_\mu\times a_\nu)\otimes b_\nu .
 \tag{A.9}
\]
This component survives averaging over translations. By (A.3), the coefficients of three-site strings with $I$ in the middle give
\[
                  2(CJ-JC)=0,\qquad C=\cof J . \tag{A.10}
\]
Here $C$ is the untransposed cofactor matrix, with $C_{ij}=\tfrac12\epsilon_{iab}\epsilon_{jcd}J_{ac}J_{bd}$ (summation over repeated indices). The commutators with the left and right bonds give $2CJ$ and $-2JC$, respectively. Neither the field nor corrections of length at most two can produce $I$ in the middle. Section~A.6 also gives a direct calculation at arbitrary length.
\subh{Consequences of the matrix condition}
At rank two, $C\propto l r\T$ with $J\T l=Jr=0$. Multiplying $CJ=JC$ on the left by $l\T$ gives $r\T J=0$, hence $U=V$, a contradiction. At rank three, substituting $C=(\det J)J^{-\mathsf T}$ into $CJ=JC$ gives $JJ\T=J\T J$. Setting $D_h=[\Omega(\hh),J]$, we obtain from the components with nonidentity factors on all three sites
\[
             (\La+\Ra)D_h+(\La-\Ra)M'=0
\]
because the field acts as a derivation on the two copies of $J$ in (A.9). By (A.8), $D_h=0$. Normality is equivalent to $[S,\Omega(\dd)]=0$, which for $\dd\ne0$ gives $S=\diag(a,a,c)$. The antisymmetric part of $D_h=0$ forces $\hh\parallel\dd$, leaving only type~B.

\subsection{Planar rank-two couplings in an arbitrary field}
If $U=V$ is the $xy$ plane, write $J=J_0\oplus0$ with $\det J_0\ne0$. Set $F=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$, $A=J_0F$, and $B=FJ_0$. For an in-plane vector $x$ we have
\[
 \La x=Ax\otimes Z,\quad\Ra x=Z\otimes B\T x,\quad
 \La Z=-A,\quad \Ra Z=-B .
\]
The right-hand sides of the last two identities are two-site tensors. By (A.6), with $m=k-2\ge1$,
\[
 q_k=\sum_{\alpha,\beta=x,y}M_{\alpha\beta}\,
 \sigma^\alpha Z^{\otimes m}\sigma^\beta,\qquad
                       z A M=M B . \tag{A.11}
\]
From now on $M$ denotes the matrix of endpoint coefficients at length $k$. Set $\hh=(h_x,h_y,r)\T$ and $w=F(h_x,h_y)\T$. The field sends $Z$ to $w$ and gives an in-plane vector $x$ a $Z$ component $-w\T x$.
\subh{Replacing one interior factor by an in-plane factor}
By (A.3), only the field and extensions of $q_{k-1}$ at either end contribute to length-$k$ terms with nonidentity factors at every site. Denote the coefficients of $Z^{\otimes m}\sigma^\beta$ and $\sigma^\alpha Z^{\otimes m}$ in $q_{k-1}$ by the row $u\T$ and the column $v$, respectively. Strings of length $k$ whose only in-plane factor is at the right or left end give
\[
       u\T=-w\T M B^{-1},\qquad v=(z A)^{-1}M w .\tag{A.12}
\]
For $1\le j\le m-1$, let $N_j^\beta$ be the coefficient matrix in $q_{k-1}$ for strings with both ends in the plane, $\sigma^\beta$ at interior position $j$, and $Z$ elsewhere. Reading off the same pattern at length $k$ gives, for $j=1,\ldots,m$,
\[
 0=w_\beta M+
 \begin{cases}
  -z A\e_\beta u\T & j=1,\\
  z A N_{j-1}^\beta & j>1
 \end{cases}
 +
 \begin{cases}
 -N_j^\beta B & j<m,\\
 v\e_\beta\T B & j=m .
 \end{cases} \tag{A.13}
\]
When $m=1$, use both endpoint formulas once. Multiply each equation on the left by $(zA)^{-j}$ and on the right by $B^j$, then sum. All intermediate $N_j^\beta$ cancel. Substitution of (A.11) and (A.12) yields
\[
          m w_\beta M+\e_\beta w\T M+
             M B^{-(m+1)}w\e_\beta\T B^{m+1}=0 .
\]
Multiply by $w_\beta$, sum over $\beta$, and multiply on the right by $B^{-(m+1)}$. With $X_0=M B^{-(m+1)}$ we obtain
\[
                  m|w|^2 X_0+ww\T X_0+X_0ww\T=0 .\tag{A.14}
\]
Taking the Frobenius inner product with $X_0$ gives $m|w|^2\|X_0\|^2+\|w\T X_0\|^2+\|X_0w\|^2=0$. Since $X_0\ne0$, we must have $w=0$. This rules out an in-plane field component for every $z$, whether or not $J_0$ is diagonalizable.
\bnote{\emphjp{Interpreting (A.13)}\quad If we try to cancel a term in which the field changes one interior $Z$ by extending a shorter string, the same unknown coefficient also occurs at the neighboring position. Once powers of $A,B$ align the bases at both ends, this coefficient occurs twice with opposite signs and cancels. The two remaining endpoint equations give the two positive semidefinite contributions in (A.14).}

\subsection{Terms that extend at neither end for nonparallel rank-one couplings}
By choosing the overall energy scale appropriately, we can write an asymmetric rank-one coupling as $J=ab\T$, where $|a|=|b|=1$ and $s=|a\times b|>0$. Set $A=a\cdot\s,\ B=b\cdot\s$, $Z=(a\times b)\cdot\s/s$, and $c=a\cdot b$, and write the field term as $p A+q B+r Z$. In this section and the next, $A,B$ are single-site operators.
\subh{Two forms of the component of maximal length}
We have $\ker\La=\C B$ and $\ker\Ra=\C A$. Reducing the output of (A.5) modulo $\C A$ at the left end and modulo $\C B$ at the right end restricts the input endpoints to $(A,B)$ and $(B,A)$. Indeed, in the basis $A,B,Z$, if the first factor differs from $A$ the last must be $A$, and if the last differs from $B$ the first must be $B$. The pair $(B,A)$ admits no extension at either end. For $(A,B)$ the interior tensor $T$ satisfies $z Z\otimes T=T\otimes Z$. Thus, with $m=k-2$,
\[
 q_k=\lambda A Z^{\otimes m} B+B W A,\qquad
                 \lambda\ne0\ \Longrightarrow\ z=1 . \tag{A.15}
\]
Juxtaposition denotes the tensor product over distinct sites. The operator $W$ on the $m$ interior sites is arbitrary and may contain identity factors.
\subh{Endpoint anticommutators and the open chain}
Project the length-$k$ part of the commutator modulo $A$ on the left and $B$ on the right. The extensions of shorter components and the contribution of the first term in (A.15) vanish. Let $m\ge1$ and denote the open-chain Hamiltonian on the interior alone by $H_m^{\rm op}$. The coefficients of $Z\cdots A,\ B\cdots Z,\ B\cdots A$ give, respectively,
\[
 \frac{\{B_1,W\}}{2}=-pW,\qquad
 \frac{\{A_m,W\}}{2}=-qW,\qquad [H_m^{\rm op},W]=0 .\tag{A.16}
\]
For example, the leftmost bond produces $s Z\otimes\{B_1,W\}/2$. The contributions $rc/s,-rc/s$ of the $r$ term in the field to $B\cdots A$ at the two ends cancel. We have relabeled the interior sites $1,\ldots,m$.
\subh{Fields for which a projector survives}
Suppose $p\ne0$. The eigenvalues of the anticommutator map are $0,\pm1$. Hence $W\ne0$ requires $p=\pm1$ and $W=P_{-p}^{B}\otimes W'$, where $P_t^B=(I+tB)/2$. Take the off-diagonal blocks of $[H_m^{\rm op},W]=0$ in the eigenbasis of $B_1$. The off-diagonal entries of $A$ and $Z$ have magnitudes $s$ and $1$, respectively, with relative phase $\pm i$. This gives
\[
           \bigl(pI+B_2\ \pm i(r/s)I\bigr)W'=0 \tag{A.17}
\]
and the corresponding equation with the conjugate coefficient acting from the right. Omit $B_2$ for $m=1$. The coefficient is invertible if $r\ne0$. If $r=0$, the rows and columns of $W'$ are likewise supported on the eigenspace $B_2=-p$. Then $A_1(pI+B_2)$ annihilates $W$ from both sides, leaving $[H_{m-1}^{\rm op},W']=0$. Iterating this argument up to the last site contradicts $p\ne0$. The same argument from the right shows that $(p,q)\ne(0,0)$ implies $W=0$.

\subsection{Eliminating the remaining rank-one coefficients}
\subh{An in-plane field forces the longest component to vanish}
If $(p,q)\ne(0,0)$, the preceding section gives $q_k=A Z^{\otimes m} B$ after normalization, with $z=1$. Choose the independent in-plane directions $U=b\times\e_z,\ V=\e_z\times a$, where $\e_z=(a\times b)/s$. Again we identify directions with single-site operators. The field sends $Z$ to $qU-pV$.
Consider the length-$k$ strings with no identity factors. Let $b_0$ be the coefficient of $Z^{\otimes m}B$ in $q_{k-1}$. The equation for $Z^{\otimes(m+1)}B$ is $-sq+sb_0=0$. Next, for $1\le j<m$, set
\[
 b_j=\text{coefficient of } A Z^{\otimes(j-1)} U Z^{\otimes(m-1-j)}B
 \text{ in } q_{k-1}.
\]
Use the basis $(U,V)$ for interior in-plane factors and $(A,B,Z)$ at the ends. The length-$k$ strings with $U$ at interior position $j$ and $Z$ at all other interior positions give
\[
 \begin{cases}
  q+b_0+s b_1=0,&j=1<m,\\
  q-s b_{j-1}+s b_j=0,&1< j<m,\\
  q-s b_{m-1}=0,&j=m>1 .
 \end{cases}\tag{A.18}
\]
For $m=1$ the only equation is $q+b_0=0$. Indeed, $\La Z=A U$ and $\Ra Z=V B$, so a right extension cannot produce $U$ at the last interior position. Also $\La A=-s A Z,\ \Ra B=-s Z B$. Summing the equations gives $(m+1)q=0$. Reflecting the chain and interchanging $A,B$ gives $(m+1)p=0$ as well, contradicting the assumption. This proves necessity for asymmetric couplings of every rank.
\subsection{Direct derivation at arbitrary support length}
For this problem the following calculation also verifies the reduction to three sites used in Section~A.2. Suppose $U+V=\R^3$ and $\rk J\ge2$. By (A.6) and (A.7), $z=1$ and we may normalize the longest component to $T_k=\Ra^{k-2}J$. This tensor is obtained by placing $J$ on each bond and taking the cross product from left to right wherever adjacent bonds overlap.
\subh{Strings with exactly one identity factor}
Let $[P]_0=\sum_{a,b}P_{ab}\,\sigma^a\otimes I\otimes\sigma^b$. Consider the part of length $k$ whose only $I$ is at position $j$. Let $V_j$ denote the part of the length-$(k-1)$ correction whose only $I$ is at position $j$, and set $V_1=V_{k-1}=0$. For $2\le j\le k-1$ we have
\[
 0=\La V_{j-1}-\Ra V_j+
 \La^{j-2}\Ra^{k-1-j}
   \bigl[(1+\delta_{j,2})CJ-(1+\delta_{j,k-1})JC\bigr]_0 . \tag{A.19}
\]
To derive this identity, consider the commutator with the bond to the left of $I$. Contract the component $J_{fd}$ of this bond with $J_{ab}$ at the same position in $T_k$. Writing $u$ for the next index in the cross product gives
\[
       \sum_{b,d}J_{fd}J_{ab}\epsilon_{bud}
                    =\sum_t\epsilon_{fat} C_{tu}.
\]
At the left endpoint, $\sum_{f,a}\epsilon_{fat}\e_f\times\e_a=2\e_t$. At an interior site with incoming vector $v$ from the left,
$\sum_{f,a}\epsilon_{fat}\e_f\times(v\times\e_a)=v\times\e_t$.
This accounts for the factor $1+\delta_{j,2}$. For the right bond, reflection with $J\mapsto J\T$ reverses the order of the cross product, giving the minus sign and the factor $1+\delta_{j,k-1}$.
\par
Apply $\La^{k-1-j}\Ra^{j-2}$ to (A.19) and sum over $j$. The terms containing $V_j$ cancel, leaving
\[
          (k-1)\La^{k-3}\Ra^{k-3}[CJ-JC]_0=0 .
\]
These operations act on formal tensors, so there is no need to lengthen the chain. Injectivity gives (A.10).
\subh{Strings without identity factors}
By (A.3), a two-site commutator always produces an identity factor. The field replaces $J$ by $D_h$ on one bond at a time. If $V$ denotes the part of the length-$(k-1)$ correction with no identity factors, then
\[
      (\La-\Ra)V=-\sum_{p=0}^{k-2}\La^p\Ra^{k-2-p}D_h .
\]
Since $\La,\Ra$ commute, the right-hand side equals $-(k-1)\Ra^{k-2} D_h$ modulo the image of $(\La-\Ra)$. Thus $(\La-\Ra)W=\Ra^{k-2}D_h$ has a solution. For inputs of length at least three, $\La W\in\im\Ra$, so the intersection argument in Section~A.1 lets us write $W=\Ra W'$ and cancel $\Ra$. We eventually obtain $\La W_2=\Ra(W_2+D_h)$, whence $D_h=0$ by (A.8). This gives an independent derivation of the necessary conditions for conserved quantities of greater support length.

%% file: transfer.tex
\section{Computing high-temperature coefficients on a fixed interval}\label{app:transfer}
\noindent In this appendix only, $n$ denotes the number of bits of precision, $\ell$ the window width, and $m$ the order of the high-temperature expansion.
The formal variable $s$ deforms the couplings away from the isotropic point, and $b$ denotes inverse temperature.
Section~B.1 treats commuting chains, free particles, and local rotations. Section~B.2 gives an analytic continuation argument common to all models.
Sections~B.3--B.8 show how to generate the coefficients for the interacting XYZ chain and the XXZ chain in a field.
\par
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\newcommand{\s}{\boldsymbol{\sigma}}
\newcommand{\tr}{\operatorname{tr}}\newcommand{\cof}{\operatorname{cof}}
\newcommand{\rk}{\operatorname{rank}}\newcommand{\im}{\operatorname{im}}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\La}{\mathcal L}\newcommand{\Ra}{\mathcal R}
\newcommand{\br}[2]{\langle #1,#2\rangle}
\newcommand{\Id}{\mathbf 1}
\newcommand{\e}{\mathbf e}
\newcommand{\dd}{\boldsymbol d}
\newcommand{\hh}{\boldsymbol h}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ii}{\mathrm i}
\newcommand{\bta}{\beta}
\newcommand{\sig}{\sigma}
\newcommand{\pol}{\operatorname{poly}}
\newcommand{\Res}{\operatorname{Res}}

\newcommand{\PP}{\operatorname{pp}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\cH}{\mathcal H}
\newcommand{\cM}{\mathcal M}
\newcommand{\cV}{\mathcal V}
\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cA}{\mathcal A}
\newcommand{\cC}{\mathcal C}
\newcommand{\cB}{\mathcal B}
\newcommand{\cT}{\mathcal T}
\newcommand{\cP}{\mathcal P}
\newcommand{\pa}{\partial}
\newcommand{\eps}{\varepsilon}
\newcommand{\dx}{\mathrm d}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\HS}{\mathrm{HS}}
\vspace{5pt}
Let $H_L$ be the Hamiltonian of a periodic chain of length $L$, and let $B$ be a fixed interval of $\ell$ consecutive sites. Using natural logarithms, define the pressure, free energy density, and reduced Gibbs state by
\[
 p(b)=\lim_{L\to\infty}\frac1L\log\Tr e^{-bH_L},\qquad
 f(\beta)=-\frac{p(\beta)}{\beta},\qquad
 \rho_B(\beta)=\lim_{L\to\infty}\frac{\Tr_{B^c}e^{-\beta H_L}}{\Tr e^{-\beta H_L}}.
 \tag{B.1}
\]
\subsection{Directly tractable models and the DM term}
\subh{Commuting models}
Let $H=\sum_j(JZ_jZ_{j+1}+hZ_j)$ and, for $s,t=\pm1$, set
$T_{st}=\exp[-\beta(Jst+h(s+t)/2)]$. Let $\lambda$ be the largest eigenvalue of this transfer matrix and $v$ the corresponding normalized positive eigenvector. Then
\[
 f=-\beta^{-1}\log\lambda,\qquad
 \Pr(s_1,\ldots,s_\ell)=
 \lambda^{1-\ell}v_{s_1}v_{s_\ell}\prod_{j<\ell}T_{s_j s_{j+1}} .
\]
These probabilities form the diagonal of the reduced Gibbs state, with all other entries zero. The case $J=0$ includes free spins. At fixed temperature the leading eigenvalue is simple, and a constant number of elementary function evaluations and arithmetic operations at $O(n+1)$ bits of precision suffice.
\subh{Planar couplings and a perpendicular field}
Consider an arbitrary real $2\times2$ coupling between the $X,Y$ components and a field $hZ$. This includes XY with a DM term, the degenerate rank-one case, and the transverse-field Ising chain. On the open chain, setting $\gamma_j=(\prod_{i<j} Z_i)(X_j,Y_j)\T$ gives $H=(\ii/4)\gamma\T A\gamma$ with $A$ real, antisymmetric, and block tridiagonal. Writing $J_0$ for the coupling and $F=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$, we have $A_{jj}=-2h F,\ A_{j,j+1}=2FJ_0$. With the infinite-chain symbol $B(q)=\ii[A_{00}+A_{01}e^{\ii q}-A_{01}\T e^{-\ii q}]$ we obtain
\[
 \begin{split}
 p(\beta)&=\frac12\int_{-\pi}^{\pi}\tr\log\!\left(2\cosh\frac{\beta B(q)}2\right)\frac{\dx q}{2\pi},\\
 \Gamma_{0j}&=\int_{-\pi}^{\pi}e^{-\ii jq}\,\ii\tanh\!\left(\frac{\beta B(q)}2\right)\frac{\dx q}{2\pi},
 \qquad \Gamma_{ab}=\tfrac{\ii}{2}\langle[\gamma_a,\gamma_b]\rangle .
 \end{split}\tag{B.2}
\]
An orthogonal transformation reducing the real antisymmetric matrix to two-dimensional blocks gives the partition function and covariance of each mode. Uniform polynomial approximation reduces the problem to taking the thermodynamic limit for products of banded matrices. Pauli strings of odd parity have zero expectation. For even parity, the Jordan--Wigner strings extending to the left of the interval cancel, and Wick's rule reduces the expectation to a Pfaffian of fixed size.
\par
On the real axis $B(q)$ is bounded and Hermitian. Both matrix functions are holomorphic and bounded in some strip $|\Im q|<a$. For instance, one can use the functional calculus on a common contour enclosing all spectra for real $q$ and excluding the zeros of $\cosh(\beta z/2)$. The periodic trapezoidal rule with $m$ points has error $O(e^{-a' m})$ for $0<a'<a$. Thus $m=O(n)$ suffices, even with eigenvalue crossings or zero modes. Each function value can also be computed in polynomial bit time. For example, on the real axis evaluate exponentials by their Taylor series, compute $\tanh$ using a bounded matrix inverse, and evaluate the trace of the logarithm as the logarithm of a positive determinant.
\subh{XXZ with a DM term}
Add $hZ$ to $J(XX+YY)+D(XY-YX)+J_zZZ$. Write $J+\ii D=R e^{\ii\phi}$ and form $U H U^\dagger$ with $U_j=e^{\ii j\phi Z/2}$. On an open chain this gives XXZ with transverse coupling $R$. On a periodic chain the seam involves just one bounded bond and contributes $O(1/L)$ to the pressure. By uniqueness of the one-dimensional Gibbs state \cite{bluhm}, the local limit agrees with that in the bulk of the open chain. Transform back on the interval to obtain $U_B^\dagger\rho_B^{\rm XXZ}U_B$. Global $Z$-rotation symmetry leaves the choice of phase origin arbitrary.

\subsection{Reduction to high-temperature coefficients}
\subh{Analytic continuation to finite temperature}
For one-dimensional translation-invariant interactions of finite range, Araki \cite{araki} proved that the pressure and the expectation of any fixed local operator are real analytic in the interaction. Both are therefore holomorphic in a complex neighborhood of $b\in[0,\beta]$. By compactness we can choose $R>0$ and a common bound $M_0$ valid on every disk of radius $R$ centered on this real interval. These constants are independent of precision. For a fixed compact set, we can choose a rational lower bound on the radius and a rational upper bound on the absolute values of the functions once and for all.
\bnote{\emphjp{Reduction}\quad If the Taylor coefficients of $p(b)$ and $\rho_B(b)$ at $b=0$ through order $m$ can be computed in $\pol(m)$ bit time, both outputs in (B.1) can be obtained in $\pol(n)$ bit time.}
\par
Divide the real interval into a constant number of steps of length at most $R/8$. Use the expansion through order $m$ at the current center and retain terms through order $\lfloor m/2\rfloor$ at the next. Writing $c_j$ for the coefficients in the dimensionless variable scaled by $R$ and $\delta R$ for the step, we translate the coefficients by
\[
      c'_k=\sum_{j\ge k}\binom{j}{k} c_j\delta^{j-k},\qquad |\delta|\le1/8 .
\]
For $k\le m/2$, the error from omitting $j>m$ is bounded by $M_0\sum_{j>m}2^j8^{-j+m/2}=O(M_0 2^{-m/2})$. A single step amplifies coefficient errors by at most $(1-|\delta|)^{-k-1}\le(8/7)^{m/2+1}$. Since the truncation order decreases geometrically, the truncation error remains exponentially small even after amplification by all subsequent steps. For a fixed number of steps, an initial order $m=O(n+1)$ and $O(n+1)$ working bits suffice if the implicit constants are large enough.
\subh{Local density matrices and norms}
Expand $\rho_B=2^{-\ell}\sum_P\langle P\rangle P$ over the Pauli strings $P$ on the interval. An error of at most $\eps/(4\cdot4^\ell)$ in each expectation gives trace-norm error at most $\eps/4$. Take the Hermitian part, replace any negative eigenvalues by zero, and divide by the trace. The trace of the discarded negative part is bounded by the initial error, so a constant safety factor suffices. In practice one may instead add a small known multiple of the identity and renormalize.
\subh{The remaining task}
Regard the coefficients of $H$ as formal variables. Apart from the constant term $\log 2$ of the pressure, each coefficient of $b^r$ is a homogeneous polynomial of degree $r$ in the couplings and the field. This follows from the exponential series and normalization on a finite chain. Even in the thermodynamic limit, each fixed order depends only on finite connected intervals. Indeed, when the supports in a mixed derivative split into two disjoint groups, the normalized trace factorizes, and taking the logarithm or normalizing cancels the disconnected terms. Thus no terms wrap around the chain when $L>2(r+\ell+1)$. The connected expansion in \namerefsec{sec:coeff} justifies interchanging coefficient extraction and the limit near the origin.

\subsection{XYZ and XXZ near the isotropic point}
The remaining models are $J_xXX+J_yYY+J_zZZ$ at zero field and the case $J_x=J_y$ with an added field $hZ$. Write $X,Y,Z$ as $\sigma_1,\sigma_2,\sigma_3$, respectively. Hereafter $P$ denotes the two-site swap.
\subh{Normalization of the eight-vertex model}
Solve $S(0)=0,\ S'(t)=\sqrt{(1-xS^2)(1-yS^2)}$ on the branch with $S'(0)=1$, and set
\[
 \begin{gathered}
 W_1=\frac1S,\quad W_2=\frac{\sqrt{1-xS^2}}S,\quad
 W_3=\frac{\sqrt{1-yS^2}}S,\\
 R(u)=\frac12\left(I+\sum_{j=1}^3
 \frac{W_j(u+1/2)}{W_j(1/2)}\sigma_j\otimes\sigma_j\right).
 \end{gathered}\tag{B.3}
\]
Writing $S(t)=\operatorname{sn}(\sqrt y\,t\mid x/y)/\sqrt y$ identifies (B.3) with Baxter's elliptic $R$-matrix \cite{zabrodin} normalized to have a constant identity component. Indeed, the three ratios are a permutation of the quotients $\theta_{2,3,4}/\theta_1$ normalized at $t=1/2$. Thus the matrix satisfies the Yang--Baxter equation in difference form. The case $x=0$ gives the six-vertex model, and $x=y=0$ gives $R_*(u)=(uI+P)/(2u+1)$. With $\nu_a(A)=Y_a A^{t_a}Y_a$ we have
\[
 R(0)=P,\quad R(u-1)=\nu_a(R(-u)),\quad R(u)R(-u)=\varphi(u)I,\quad
 \varphi_*(u)=\frac{1-u^2}{1-4u^2}. \tag{B.4}
\]
Crossing follows from the oddness of the $W_j$. To obtain unitarity, use the arguments $u,0,-u$ in the Yang--Baxter equation.
Moving the middle factor $P_{13}$ to the right gives $R_{12}(u)R_{12}(-u)=R_{23}(-u)R_{23}(u)$.
The common operator acts only on site~2, and the left-hand side is invariant under interchange of sites~1 and~2. It must therefore be scalar.
We can compute $\varphi$ as one quarter of the trace of the product.
\subh{Reaching the target couplings by a formal deformation}
Setting $d_j=W_j'(1/2)/W_j(1/2)$ gives
\[
 PR'(0)=c I+\sum_j a_j\sigma_j\otimes\sigma_j,\qquad
 c=\frac14\sum_jd_j,\qquad a_j=\frac{2d_j-\sum_i d_i}4 .\tag{B.5}
\]
At the isotropic point $a_j=1/2$. The differential equation gives $W_1=t^{-1}+(x+y)t/6+\cdots$. For $W_2,W_3$, replace $x+y$ in the linear correction by $-2x+y,\ x-2y$, respectively. Thus
$a_2-a_1=-x/4+O((x,y)^2)$ and $a_3-a_1=-y/4+O((x,y)^2)$.
\par
Set $J_j(s)=1+s(J_j-1)$ and solve $g a_j=J_j(s)$ for the formal series $g(s),x(s),y(s)$ starting at $(2,0,0)$. The linear part above is invertible, so it suffices to solve the same three-variable linear system at each order. For XXZ we may set $x=0$ and keep the field $h$ fixed. If two axes of the zero-field XYZ model have equal couplings, we can permute the axes and treat it as XXZ.
\par
We seek the coefficient of $b^r$. By Section~B.2 this coefficient in each physical quantity has degree at most $r$ in $s$. Computing through $s^r$ and setting $s=1$ therefore recovers it exactly. \emphjp{The elliptic functions themselves need no analytic continuation to $s=1$.}

\subsection{Matching a prescribed order with finitely many transfer matrices}
References \cite{klumperSakai,fagottiEssler} give examples of using shifts of transfer matrices to select higher conserved quantities. Here we retain the first-order term and cancel all higher-order terms up to a prescribed cutoff. For a target order $m\ge1$, set $M=m+1$, let $\xi_1,\ldots,\xi_M$ be the roots of $Q_b$ below, and set $\xi_{M+j}=1$ for $1\le j\le M$.
\[
 Q_b(t)=\sum_{j=0}^M\frac{(-bg)^j}{j!}t^{M-j},\qquad
 D_b(t)=Q_b(t)(t-1)^M .\tag{B.6}
\]
Since $\prod_{j=1}^M(1-\xi_j z)$ is the degree-$M$ truncation of $e^{-bgz}$, comparing logarithms gives $\sum_{j=1}^M\xi_j=bg$ and $\sum_{j=1}^M\xi_j^a=0$ for $2\le a\le M$. Each root is a constant times $bg$. We need not compute the roots numerically.
\subh{Matching coefficients in the horizontal direction}
Let $\tau_L(u)=\Tr_a R_{1a}(u)\cdots R_{La}(u)$. Then $\tau_L(0)$ is a cyclic shift, and reversing the product using (B.4) gives $\tau_L(-1)=\tau_L(0)^{-1}$. Set $U_L(u)=\tau_L(u)\tau_L(-1)$. Regularity gives $U_L(0)=I$ and $U_L'(0)=\sum_j(PR'(0))_{j,j+1}$. Transfer matrices at different $u$ commute. Applying the power sums above to each term of the formal logarithm yields
\[
 e^{-bh\sum Z_j}\prod_{j=1}^M U_L(-\xi_j)
 = e^{-b[H_L(s)+Lgc I]}+O(b^{M+1}) . \tag{B.7}
\]
Here $H_L(s)$ has couplings $J_j(s)$ and field $h$. We use a field only when $J_x=J_y$, so commutativity is preserved. Equation (B.7) is an identity between coefficients for each finite $L$, so we need no error bound uniform in $L$.
\subh{Thermodynamic limit in the vertical direction}
Let $K=e^{-bh Z}$. On the space $\cH_Q$ of $2M$ auxiliary sites define
\[
 \cM_a(u)=K_a\prod_{j=1}^{M}
       R_{a,j}(u-\xi_j)R_{a,M+j}(u-1),\qquad T(u)=\Tr_a\cM_a(u).\tag{B.8}
\]
The product is ordered from left to right by increasing $j$. The operator $\Tr_Q\prod_{j=1}^L\cM_j(0)$ is exactly the left-hand side of (B.7). The Yang--Baxter equation and $[R,K\otimes K]=0$ imply $[T(u),T(v)]=0$.
\par
At $b=0$, $\Tr T(0)^L=2^L$ for every sufficiently large $L$. Thus the only nonzero eigenvalue is $2$, and it is simple. Moreover, the product of singlets on the pairs $(j,M+j)$ is a common right eigenvector. Crossing and unitarity give the corresponding eigenvalue $2\varphi(u)^M$. Denote this eigenvalue branch by $\Lambda(u)$ and the left and right eigenvectors by $\langle l|,|r\rangle$, normalized by $\langle l|r\rangle=1$. Then
\[
 F_d(u_1,\ldots,u_d)=\langle l|\cM_1(u_1)\cdots\cM_d(u_d)|r\rangle,\quad
 p=\log\Lambda(0)+bgc,\qquad \rho_d=\frac{F_d(0,\ldots,0)}{\Lambda(0)^d}.\tag{B.9}
\]
The last two identities hold through order $b^m$. For each fixed $M$, in a small neighborhood of $b=0$ the moduli of the remaining eigenvalues of $T(0)$ are bounded by a fixed fraction of $|\Lambda(0)|$ strictly less than one. Thus $T(0)^L/\Lambda(0)^L$ converges locally uniformly to $|r\rangle\langle l|$, and we may take the limit coefficient by coefficient in (B.7). The matrices of dimension $2^{2M}$ enter only the proof below. The algorithm never constructs them.

\subsection{Two identities at the nodes}
Following \cite{aufgebauer}, we use discrete functional equations. We derive the identities needed here from (B.3). First perturb the $2M$ nodes $\xi_j$ independently into general position. Write $\langle A\rangle=\langle l|A|r\rangle$.
\subh{Fusion relation}
For products of transfer matrices at special values of the spectral parameter, see also \cite{caoXYZ,niccoliTerras} on the eight-vertex model.

Set $u=\xi_j$. By the Yang--Baxter equation, we can interchange adjacent factors by a similarity transformation acting only on the auxiliary space. The transformation uses the $R$-matrix between the two auxiliary sites and is invertible in general position. Since $\Lambda,F_d$ are unchanged, we may move the site $q$ in question to the far right. Denoting the product of the remaining factors (including $K_a$) by $A_a$, we have
\[
 \begin{split}
 \cM_a(u)&=A_aP_{aq}=P_{aq}A_q,\\
 \cM_a(u-1)&=\delta(u)\,\nu_a(A_a^{-1})(I-P_{aq})
             =\delta(u)\,A_q^{-1}(I-P_{aq}),\\
 \delta(u)&=\prod_{i=1}^{2M}\varphi(u-\xi_i).
 \end{split}\tag{B.10}
\]
Indeed, use (B.4) and $\nu(K^{-1})=K$. The map $\nu_a$ reverses the order of factors that act on distinct sites apart from $a$. The last equality for $\cM_a(u-1)$ follows because $I-P$ is twice the singlet projector. Taking partial traces gives $T(u)=A_q,\ T(u-1)=\delta(u)A_q^{-1}$. Hence
\[
 \boxed{\ \Lambda(u)\Lambda(u-1)=\delta(u)\pmod {D_b(u)}\ }.\tag{B.11}
\]
At the same time we obtain $\cM_a(u)|r\rangle=\Lambda(u)P_{aq}|r\rangle$ and
$\langle l|\cM_a(u-1)=\Lambda(u-1)\langle l|(I-P_{aq})$.
\subh{An identity for the local matrices}
Fix $d-1$ variables $v=(v_1,\ldots,v_{d-1})$ and let $a$ be the last physical site. Abbreviate $F(t)=F_d(v,t)$. Write $F^{\rm first}(t)$ for the expectation obtained by moving $\cM_a(t)$ to the front of the product while retaining the original order of the tensor legs. The exchange relation gives
\[
 \begin{split}
 F^{\rm first}(t)&=\cC_t[F(t)]=S_t^{-1}F(t)S_t,\qquad
 S_t=R_{a,d-1}(t-v_{d-1})\cdots R_{a1}(t-v_1).
 \end{split}\tag{B.12}
\]
At $u=\xi_j$, use the same ordering as above and factor $\prod_{i<d}\cM_i(v_i)=\cV W$, where $W=\prod_{i<d}R_{iq}(v_i-u)$ and $\cV$ acts on neither $a$ nor $q$. With $E_{ij}^q$ the matrix units at $q$, set $B_{ij}=\langle\cV E_{ij}^q\rangle$. For $D=\sum D_{ij}\otimes E_{ij}^q$, define
\[
 \mathcal L_D(B)=\sum_{ij}(B_{ij}\otimes I_a)D_{ij},\qquad
 \cX_u=\mathcal L_{WP_{aq}},\quad \cY_u=\mathcal L_{(I-P_{aq})W} .\tag{B.13}
\]
Applying (B.10) to the right and left eigenvectors gives $F(u)=\Lambda(u)\cX_u(B)$ and
$F^{\rm first}(u-1)=\Lambda(u-1)\cY_u(B)$. Eliminating $B$ yields
\[
 \boxed{\ \Lambda(u)\cC_{u-1}[F(u-1)]
     =\Lambda(u-1)\cY_u\cX_u^{-1}[F(u)]\pmod {D_b(u)}\ }. \tag{B.14}
\]

\subsubsection*{Repeated nodes and the variables used in the calculation}
\subh{Where invertibility is needed}
Both $\cX_u$ and $\cY_u$ are square matrices of size $4^d$. At the isotropic point, for either $u=0$ or $u=1$, letting all the $v_i$ tend to $+\infty$ along the real axis gives $W\to 2^{1-d} I$. Thus, up to a constant factor,
\[
 \cX_u(B)\ \longrightarrow\ \sum_{ij}B_{ij}\otimes E_{ji},\qquad
 \cY_u(B)\ \longrightarrow\ \sum_{ij}B_{ij}\otimes(\delta_{ij}I-E_{ji}).
\]
Both limits are invertible, and $S_{u-1}$ also approaches an invertible scalar matrix. For fixed $d$, all required inverses therefore exist throughout $v_i\ge V_d$ for a sufficiently large constant $V_d$. For example, $R_*(z)-I/2=(P-I/2)/(2z+1)$ gives a perturbation bound. In practice one can choose an integer grid, check invertibility at each point by rational arithmetic, and shift the grid to the right if necessary. The $v_i$ may coincide.
\subh{Meaning of the congruences}
The polynomial $D_b$ in (B.6) has repeated roots. At $b=0$ the nodes coalesce into two groups of $M$ nodes each, one at $0$ and the other at $1$. Comparing values alone at coincident nodes would lose information, so we use (B.11) and (B.14) as \emphjp{congruences that retain multiplicities}.
\par
Indeed, the eigenprojection defined using the original ordering in (B.8) is holomorphic as the independent nodes vary near the base point, since the eigenvalue $2$ of $T(0)$ is simple there. Thus the difference $G(u)$ between the two sides of either (B.11) or (B.14) is jointly holomorphic in $u$ and the node positions for $u$ in either of two small disks. The similarity transformations interchanging nodes may themselves become singular in the limit. Let $\mathcal C$ be the sum of the two boundary circles. The remainder is the polynomial of degree at most $2M-1$ given by
\[
  \frac{1}{2\pi\ii}\oint_{\mathcal C}
       \frac{G(z)}{D_b(z)}\,\frac{D_b(z)-D_b(u)}{z-u}\,\dx z .
\]
While the nodes vary independently, interpret $D_b(t)$ as $\prod_i(t-\xi_i)$. The remainder vanishes in general position and hence, by continuity, also at repeated roots. This guarantees that the derivatives of $G$ vanish at each root through the required order.
\subh{Computing without the roots}
Truncate the coefficients by imposing $b^{m+1}=s^{m+1}=0$. Remainders of rational functions in $u$ can be computed by ordinary modular inversion if their denominators at the base point are coprime to $u^M(u-1)^M$. In (B.11), $\delta(u)$ is the determinant of the matrix of multiplication by $\varphi(u-t)$ on the quotient ring $\C[t]/D_b(t)$ in $t$. Repeated roots merely repeat diagonal entries in triangular form, so the product formula still holds. The denominator of $\varphi_*$ is nonzero at $0,\pm1$, and the determinant can be computed without division even when the numerator vanishes.
\bnote{We also use $\Tr_a F_d(v,u)=\Lambda(u)F_{d-1}(v)$ with $F_0=1$. This follows by applying the trace of the last factor $\cM_a(u)$ to the right eigenvector.}

\subsection{Determining the polynomial part from the principal parts}
We count the degrees of freedom of functions satisfying (B.11) and (B.14). For fixed $v$, consider $\Lambda(u)$ and the Pauli components on the last leg of $F_d(v,u)$. The partial trace determines the identity component. In the coefficient extracted by $[b^r]$, the only possible poles, up to periods, are at $z=\pm1/2$, each of order at most $M+r$. Indeed, multiplying (B.8) by $D_b(u+1/2)$ gives a function holomorphic near both points, and the nodes move by $O(b)$.
\subh{Generic elliptic parameters at zero field}
Under the two fundamental periods of $S^2$, the functions $W_1,W_2,W_3$ are periodic up to signs. Their three sign patterns define distinct nontrivial characters whose multiplication follows the rule for Pauli matrices up to phase. In a fundamental domain each $W_i$ has only a simple pole at the origin with residue~1. These properties also follow from the representation by $\theta_{2,3,4}/\theta_1$. Expanding the product in (B.8) shows that the $\sigma_i$ component on the last leg has the same character as $W_i$, while $\Lambda$ is periodic.
\par
Define $W_0$ locally by $W_0'=-W_1^2,\ W_0(t)=1/t+O(t)$. As a primitive of a differential with zero residues it is single-valued and changes only by additive constants under shifts by periods. For component $i$, replace each principal-part term $c_{z,l}(u-z)^{-l}$ by
\[
   c_{z,l} E_{i,l}(u-z),\qquad
   E_{i,l}(t)=\frac{(-\pa_t)^{l-1}W_i(t)}{(l-1)!}\tag{B.15}
\]
and sum. Use $i=0$ for $\Lambda$. For a periodic component the residues sum to zero, so the additive constants cancel. Subtracting this sum from the original component gives an entire function with periodic, hence bounded, modulus. It is therefore constant. For a nontrivial character the constant vanishes.
\par
The differential equation in (B.3) gives, for $i=0,1,2,3$,
\[
 W_i(t)=\frac1t+\sum_{a\ge1}p_{ia}(x,y)t^{2a-1},
 \qquad p_{ia}\ \text{a homogeneous polynomial of degree $a$}.\tag{B.16}
\]
Since $x,y=O(s)$, the entire polynomial part contributed by (B.15) at $[b^rs^k]$ can be computed from principal parts of lower order in $s$. Only $\Lambda$ retains an arbitrary constant. The argument applies for generic small $s\ne0$. The principal parts extend holomorphically to $s=0$ by integration over fixed small circles, so the result also holds for formal series.
\subh{The six-vertex case in a field}
When $x=0$, $W_1=W_2=\sqrt y\csc(\sqrt y\,t)$ and $W_3=W_0=\sqrt y\cot(\sqrt y\,t)$. The $X,Y$ components are antiperiodic and vanish as $\Im(\sqrt y\,u)\to\pm\infty$. The $Z$ component and $\Lambda$ are periodic with equal limits at the two ends. This is because $|r\rangle$ lies in the subspace of zero total auxiliary magnetization $\sum_{j\in Q} Z_j=0$, as follows from the product of singlets at $b=0$, commutativity, and simplicity of the eigenvalue.

\subsubsection*{Field contributions and preparation for reconstruction}
\subh{Constants in the six-vertex model}
At the two ends the $X,Y$ coefficients of each $R$ tend to zero and the $Z\otimes Z$ coefficient tends to $\mp\ii\tan(\sqrt y/2)/2$. Since there are $M$ auxiliary spins of each orientation, (B.8) acts on the right eigenvector as
\[
 \cM_a(u)|r\rangle\ \longrightarrow\ C_M K_a |r\rangle,\qquad
 C_M=2^{-2M}(1+\tan^2(\sqrt y/2))^M .
\]
Thus the residues of each periodic component sum to zero, and the sum in (B.15) vanishes at both ends. This follows from the residue theorem on a rectangle spanning one period strip and the limits of $\cot$ at the two ends. Subtraction leaves an entire function bounded on the period strip. The constant to add to the $Z$ component on the last leg of $F_d$ is
\[
       C_M\,\tfrac12\Tr(ZK)\,F_{d-1}(v). \tag{B.17}
\]
The $X,Y$ components have no constant term. We determine the constant in $\Lambda$ in the next section. The same result holds for $y=0$ by the rational limit. The argument also applies to XXZ at zero field. Whenever two target couplings $J_i$ coincide, we choose the corresponding axes as $X,Y$, which covers all degeneracies.
\subh{Representing the unknowns by simple rational functions}
Assign $b^rs^k$ weight $w=r+k$ and process $0\le r,k\le m$ in increasing order of weight. At each weight first compute $\Lambda$, then $F_1,\dots,F_{d_{\max}}$ in order, where $d_{\max}=\max(2,\ell)$. The base point is
\[
 \Lambda_*(u)=2\varphi_*(u)^M,\qquad
 F_{d,*}(u_1,\ldots,u_d)=\left(\prod_{i=1}^d\varphi_*(u_i)^M\right)I.
 \tag{B.18}
\]
This formula follows by applying (B.8) to the product of singlets.
\par
When determining a single coefficient $[b^rs^k]$, we already know the terms of pole order greater than $M$. Indeed, set the principal parts of the product of $D_b(u+1/2)$ with the desired function to zero. All terms of $D_b(u+1/2)$ except $D_0(u+1/2)=(u^2-1/4)^M$ have positive degree in $b$, so the required contributions follow from lower orders. Thus, after removing the polynomial part fixed by (B.15)--(B.17) and the higher-order pole terms, the difference between two candidates has the form
\[
              \Delta(u)=\frac{P(u)}{(u^2-1/4)^M},\qquad
  \deg P\le\begin{cases}2M &\text{for $\Lambda$},\\
                    2M-1 &\text{for $F_d$}.\end{cases} \tag{B.19}
\]
The second bound applies componentwise. The partial trace determines the identity component, and $F_{d-1}$ in (B.17) is already known. The coefficient of $u^{2M}$ in $P$ accommodates the remaining additive constant in $\Lambda$.
\bnote{At this stage only $M$ pole coefficients at each of the two points and, for $\Lambda$, one constant remain unknown. The calculation requires no numerical evaluation of elliptic periods.}

\subsection{Uniqueness and linear equations at each order}
Take the difference between two candidates at weight $w>0$. The known terms cancel. Only the base-point values at $b=s=0$ enter, both for the coefficients multiplying the unknowns and for the modulus used to compute remainders. At each stage the finite matrix in (B.8) guarantees existence, so once we prove uniqueness we can recover the solution by solving a linear system.
\subh{Determining the eigenvalue}
Taking the difference in (B.11) gives
\[
 \Lambda_*(u)\Delta(u-1)+\Lambda_*(u-1)\Delta(u)
          =0\pmod{u^M(u-1)^M}. \tag{B.20}
\]
We have $\Lambda_*(0)=2$, and $\Lambda_*$ has zeros of order exactly $M$ at $\pm1$. Reading (B.20) near $u=0$ shows that $\Delta$ has a zero of order at least $M$ at $-1$. Reading it near $u=1$ gives the same conclusion at $+1$. By (B.19), $P$ must be a constant multiple of $(u^2-1)^M$.
\par
The remaining value comes from $\Lambda(0)$. For $r=0$, $\Lambda(0)=2$ is independent of $s$. For $r\ge1$, (B.9) and differentiation of the pressure give
\[
 \pa_b\log\Lambda(0)=
 -\Tr\left[\rho_2(b)\left(\sum_j J_j(s)\,\sigma_j\otimes\sigma_j
                      +h Z\otimes I+gc I\right)\right],\tag{B.21}
\]
which we use at order $b^{r-1}s^k$. The right-hand side is determined by the coefficients of $\rho_2$ already computed. Thus $\Delta(0)=0$ and $P=0$. This normalization is why we need $F_2$.
\subh{Determining the local matrices}
Taking the difference in (B.14) and marking the maps at the base point with a star gives
\[
 \Lambda_*(u)\cC_{*,u-1}[\Delta(u-1)]
   =\Lambda_*(u-1)\cY_{*,u}\cX_{*,u}^{-1}[\Delta(u)]
         \pmod{u^M(u-1)^M} . \tag{B.22}
\]
For the $v$ chosen in Section~B.5, the map on the left is invertible at $u=0$ and the map on the right at $u=1$. Hence every component of $\Delta$ has zeros of order at least $M$ at both $-1$ and $+1$. Now $\deg P\le 2M-1$, so all components vanish.
\subh{Returning all variables to zero}
We need not use (B.22) directly at $v_i=0$. By (B.8) and (B.16), in each variable $t$ the coefficient $[b^rs^k]F_d$ is a rational function with denominator $(t^2-1/4)^{M+r}$ and numerator degree at most $2(M+r)+2k$. Indeed, each order in $s$ increases the degree at infinity by at most two, and differentiation due to node shifts does not increase it. Choose $6m+3$ integers for each variable other than $u$, clear denominators, and interpolate on the Cartesian grid to obtain $F_d(0,\ldots,0)$. We can supply this value to (B.9) and (B.21) at each weight.

\subsection{Bit complexity and algorithm}\label{app:transfer-cost}
\subh{Procedure and operation count}
\emphjp{1.}\quad Choose the order $m$ required in Section~B.2 and put $M=m+1$. Construct $g,x,y$ from Section~B.3 and the expansions (B.16). Retain polynomials through degree $m$ in each of $b,s$ separately.\par
\emphjp{2.}\quad Prepare the integer grid of Section~B.5 and initialize with (B.18). At each weight compute the unknown coefficients in (B.19) in sequence. Use (B.11) and (B.21) for $\Lambda$, and the partial trace and (B.14) for $F_d$. At each stage substitute the known coefficients and extract the terms linear in the unknowns at the desired order. When computing remainders at the nodes, always include the lower-order corrections to the varying modulus $D_b$ itself.\par
\emphjp{3.}\quad Interpolate from the grid and set $s=1$ only after returning to the physical quantities in (B.9). The constant term $\log 2$ of $\log\Lambda(0)$ may be added at the end. Apply Section~B.2 to the resulting Taylor coefficients to evaluate $p(\beta)$ and $\rho_B(\beta)$.
\par
There are $O(m^2)$ combinations of weights and orders. For each $d$ the grid has $O(m)^{d-1}$ points, and each linear system has $O(4^d m)$ unknowns. If there are redundant equations, select independent rows. The multiplication matrix of Section~B.5 has size $2M$, and the quotient ring has polynomial dimension. Laurent expansion in the spectral variables, remainder computation, determinants, and interpolation all require only polynomially many arithmetic operations in $m$. For example, a division-free characteristic polynomial algorithm suffices for determinants.
\subh{Bounding integer bit lengths}
First consider rational inputs and compute exactly over the Gaussian rationals. The numbers used at the origin have polynomial bit length. In particular, we can construct (B.16) by comparing coefficients in the differential equation for $S$. Alternatively, use $W_i'=-W_jW_k$ for distinct indices, obtained from $S'=W_2W_3 S^2$. Beyond the linear correction, each order requires only inversion of a small integer matrix. The series $g,x,y$ also use a Jacobian of constant size. Grid points take $O(\log(m+1))$ bits, and powers at the base point, interpolation matrices, and remainder computations use numbers of polynomial bit length. Bounds on minors also give polynomial bit lengths for the entries of the inverse coefficient matrices in the systems corresponding to (B.20) and (B.22).
\par
We can also control denominator growth under iteration. Treating the results of the base-point operations and the inverse coefficient matrices as constants, expand each coefficient into sums of products. At each product node, the sum of the positive weights of its children is at most the weight of the node. References at the same weight are confined to earlier stages. The expansion tree of one product term has at most $2m$ leaves of positive weight and polynomial depth. For factors of weight zero we use known base-point values, multiplying only polynomially many such factors in each determinant, interpolation, or series product. Thus each product term contains polynomially many factors, and the number of terms is at most $\exp(\pol(m))$. A common denominator is obtained by taking the product of the denominators of polynomially many constants and raising it to a polynomially bounded power. These bounds also apply to intermediate results, so reducing fractions as we go gives polynomial bit time.
\bnote{\emphjp{Summary}\quad Generating the coefficients costs $\pol(m)$, and Section~B.2 shows that $m=O_{\beta,H,\ell}(n+1)$ suffices. Thus for each model in normal form, the bit complexity of both outputs is $\pol(\log(1/\eps))$.}

\subh{Approximate inputs and uniformity}
For the uniform time bounds below, assume a common upper bound on the absolute values of all couplings and fields, independent of the input length.
This allows a uniform choice of the width of the strip of holomorphy in Section~B.1 and of the radius of analytic continuation in Section~B.2. The condition holds automatically for a fixed model.
For real coefficients, use the same rounded value for equal transverse couplings and preserve any zero-field condition.
To avoid a separate case in the eight-vertex calculation when two couplings coincide, one may move to a rational point by applying distinct small perturbations to the three couplings.
Analyticity of the physical quantities gives uniform control of input rounding. In particular, on a closed cube in the three zero-field variables, both the number of disks for analytic continuation and the bounds on them can be chosen uniformly.
The linear systems arising from coefficient comparison at the isotropic point involve no division by differences of target couplings. The running time is therefore independent of the gap between two nearly equal couplings.
Undoing the global rotation requires multiplying only a fixed number of factors. Thus, for an explicitly given $B$-bit rational normal form, the upper bound is
$\operatorname{poly}(B+n)$. For a fixed computable normal form, add the cost of obtaining each coefficient to $O(n+1)$ bits of precision.

%% file: reduction.tex
\section{Reducing counting to pressure coefficients in five variables}\label{app:red}
\noindent This appendix gives the construction underlying Reduction~R in the main text.
The proofs of \mainA{}, \resultref{Theorem}{thm:equiv}, and \resultref{Theorem}{thm:upper} do not rely on this reduction.
Section and equation numbers are local. For instance, within C.7, \S3 and (4) refer to C.7.3 and (C.7.4), respectively.
Notation changes from stage to stage. In particular, from C.6 onward, $d$ also denotes an interval length. The physical local dimension of the original model remains~2 throughout.

\chaptertitle{1}{01}{Input, output, and outline of the reduction}{}
\lead{Starting point}
Our input consists of the Taylor coefficients of the pressure at the origin, from degree one through a specified degree, for the two-site density
$J_xXX+J_yYY+J_zZZ+b_x(XI+IX)+b_z(ZI+IZ)$.
The coefficients are rational, and their number is polynomial in the degree. The quantity we ultimately extract is the number of accepting paths of a single unary verifier.
Each stage must supply coefficients up to the degree and precision required by the next stage, at a cost polynomial in both parameters.

\lead{The roles of the two fields}
Reflection symmetry prevents us from choosing all the weights of one-unit and two-unit moves independently.
In Sections C.4--C.9 we handle this constraint by choosing the order in which we fix the diagonal quantities.
\point{1}{\hyperlink{ch4}{C.4\enspace Two fields.} We include both $G=\#1,\ M=\#10=\#01$ in the diagonal field from the outset. One root of the transfer equation survives in the thermodynamic-limit coefficients. Algebraic conjugation recovers the other. We first select the terms that preserve $M$ and then expand within the spectral clusters of $G$.}
\point{2}{\hyperlink{ch5}{C.5\enspace Run lengths.} Subtract one from the lengths of the alternating runs of ones and zeros to obtain $x_i,y_i$. One-unit moves generate the motion of isolated spins, and two-unit moves give rise to a commutator that detects contact. Cutting the ring at stationary pairs $11$ yields long-time moments while preserving the required perturbation order.}
\point{3}{\hyperlink{ch6}{C.6\enspace Short intervals and singular values.} We use $x_i=1$ as separators, place one particle in each long interval, and add empty short intervals. Moving two units from different starting points can give the same result, leading to cancellation. The short intervals are empty at low energies, which bounds the distance over which cancellation can persist.}
\point{4}{\hyperlink{ch7}{C.7\enspace Third and fourth orders.} The third-order compression to the target space is scalar. The fourth-order compression is the sum of a known scalar and a term that exchanges lengths differing by two. Its exchange coefficient is $-1/4$ times the squared overlap of the lowest modes.}
\point{5}{\hyperlink{ch8}{C.8\enspace Trace filtering.} To work with the auxiliary variable $\xi$ at finite order, we use a Schur decomposition to bound the number of eigenvalues with small real part. We filter with $z^m\exp\{-L_0(z^2+\mathrm i z/8)\}$ and return to $\xi=0$ only on the subspace needed at second order.}
\point{6}{\hyperlink{ch9}{C.9\enspace Removing the short intervals.} We correct for multiplicities in the trace on the physical ring and use polynomial dependence on the number of short intervals to recover the value at zero. This gives exactly the intermediate matrix in \hyperlink{ch10}{C.10, \S3 on the chain of lengths}, including all modes.}
We then apply the \hyperlink{ch11}{interpolation at integer lengths in C.11}. For symbols in different groups, a difference of one allows us to introduce a diagonal term. Within a group, a difference of two gives an exchange. We select alternating \hyperlink{ch12}{cells of lengths two and three in C.12} and use the \hyperlink{ch13}{second-order weights in C.13} and \hyperlink{ch14}{third-order flips in C.14} to construct a chain in which a site can flip only when both neighbors are empty. Starting with \hyperlink{ch15}{an open chain with a periodic field in C.15}, we \hyperlink{ch16}{realize one letter with three intervals in C.16}, \hyperlink{ch17}{compress to an arbitrary two-site matrix in C.17}, and \hyperlink{ch18}{run the verifier on a finite open chain in C.18}. The projections use \hyperlink{ch3}{the lemma on selecting from finitely many eigenvalues in C.3}.\par
Fixing the verifier determines the alphabet, the period, the numbers of groups and independent variables, and the number of compression stages. Working backward from the last stage, we find that the required chain lengths, degrees, and bit lengths grow at most polynomially at each stage, and the number of stages is constant. We never enumerate the entries of the exponentially large intermediate matrices. The resulting polynomial has extremely high degree, and we make no claim of practical efficiency.\par

\chaptertitle{2}{02}{Coefficient tables and backward resource estimates}{}
\lead{Signs and normalization}
By the connected expansion in \namerefsec{sec:coeff}, the coefficients of positive degree $j$ come from the difference of the log partition functions on open chains of $j+1$ and $j$ sites.
Equivalently, we can divide the log partition function on a ring of $N>2j+2$ sites by $N$.
We take as variables the quantities entering the exponent of the partition function with a positive sign, splitting each one-site term equally between the left and right factors.
Adding a scalar multiple of the identity changes only the linear term of the pressure. Substituting complex values into a polynomial obtained from a real symmetric density entails no assumption of thermal equilibrium for a non-Hermitian input.

\lead{Quantities requiring polynomial bounds}
We first fix the verifier in C.18. The tape length, time bound, and degree of the start marker can then all be bounded by polynomials in the unary input length.
Working backward from C.17 to C.15, we see that the number of auxiliary letters and the period used for encoding are constant.
Sections C.12--C.14 use count tables and inclusion--exclusion for short intervals. The dimension of the interpolation grid in C.10--C.11 and the exponents setting the inverse-length scale depend only on the alphabet.
In C.6--C.9 we choose the long intervals before specifying the number of short intervals and the degree of the filter polynomial.
Finally, in C.4--C.5 we translate the required insertion order into a Taylor degree at the origin.
At each stage we compute traces of powers and polynomially many of their coefficients. We never need to store bases for the large eigenspaces.
We begin with the projection procedure for known candidate eigenvalues and then give the construction in order from the physical model to the machine.

%% file: selection.tex
\chaptertitle{3}{03}{Eigenvalue selection and compression}{Setup and general lemmas}
We give a procedure for passing from traces of powers of one matrix to traces of powers of another without outputting all the entries. We distinguish the finite but exponentially large matrices used to define the construction from the quantities actually computed.\par
\topic{C.3.1\quad Isolating a spectral cluster}
Over a field of characteristic zero, let\par
\formula{}{
A(w)=A_0+wA_1+w^2 A_2+\cdots
}
Assume that $A_0$ is diagonalizable and that we know a set $\mathcal L$ of distinct candidates containing all its eigenvalues. Some candidates may lie outside the spectrum. Choose $a\in\mathcal L$. The following conditions determine a unique polynomial $p_{a,k}$.\par
\formula{}{
\deg p_{a,k}< (k+1)|\mathcal L|,\qquad
 p_{a,k}(z)=\mathbf1_{a=b}\pmod{(z-b)^{k+1}}\quad (b\in\mathcal L).
}
For example, take $q(z)=\prod_{b\ne a}(z-b)^{k+1}$. Then $p_{a,k}$ is the product of $q(z)$ and the degree-$k$ Taylor polynomial of $1/q(z)$ at $a$.\par
Formal power series allow us to block-diagonalize $A(w)$ according to the eigenvalues of $A_0$. Indeed, apply successive similarity transformations by $I+w^n S_n$ in increasing order of $n$. For distinct eigenvalues $a,b$, we can cancel the remaining off-diagonal block of order $n$ by adding $a-b$ times the corresponding block of $S_n$. On each block with constant term $bI$ we have $p_{a,k}(A(w))=\mathbf1_{a=b}I+O(w^{k+1})$. Thus for any polynomial $F$,\par
\formula{1}{
[w^{\le k}]\operatorname{Tr}\bigl(p_{a,k}(A(w))F(A(w))\bigr)
          =[w^{\le k}]\operatorname{Tr}F(A^{(a)}(w)) .
}
Here $A^{(a)}$ denotes the matrix of the chosen cluster. To compute the left-hand side, traces of powers through $\deg F+(k+1)|\mathcal L|-1$ suffice. The same holds if the coefficients of $F$ are series in nonnegative powers of $w$. We have made no assumption that the new block is diagonalizable.\par
If $A^{(a)}=aI+w^r C+O(w^{r+1})$, take $F(z)=(z-a)^j$ and $k=rj$. The coefficient of $w^{rj}$ gives $\operatorname{Tr} C^j$. To obtain $l$ further orders after dividing the shifted block by $w^r$, take $k=rj+l$. If the new leading matrix $C$ satisfies the same hypothesis on candidate eigenvalues, we can apply (1) again. For example, to extract the $m$th power at third order via the second-order cluster, take $k=m$ in that cluster. If there are $l_2$ second-order candidates, it suffices to compute the traces of the $j$th powers in the first cluster through $w^{2j+m}$ for all $j\le m+(m+1)l_2-1$.\par
For several variables, multiply all of them by a common formal parameter in (1) and truncate by total degree.
For example, to extract the coefficient of $u^jv^a$ for $0\le a\le b$, take $k=j+b$.
With $\ell$ candidates and $\deg F=j$, write the resulting upper bound on the power required as
\formula{}{
 H(j,k,\ell)=j+(k+1)\ell-1 .
}
Adding the orders needed in different variables will be important for the two successive cluster selections in \hyperlink{ch16}{C.16}.\par
\topic{C.3.2\quad Compression formulas}
Let $P$ be the spectral projection for $a$, set $\bar P=I-P$, and write\par
\formula{}{
R=\bar P(a I-A_0)^{-1}_{\bar P}\bar P
}
Represent the invariant subspace of the selected cluster as a graph whose $P$ component is the identity and whose complementary component is $X=wX_1+w^2X_2+\cdots$. Then\par
\formula{}{
A(P+X)=(P+X)A^{(a)},\qquad A^{(a)}=PA(P+X).
}
The domain on the right is restricted to the range of $P$. It follows that $X_1=RA_1P$ and $X_2=R(A_2P+A_1X_1-X_1PA_1P)$. The coefficients of $A^{(a)}$ are\par
\formula{2}{
\begin{aligned}
 C_1&=PA_1P,\\
 C_2&=PA_2P+PA_1RA_1P,\\
 C_3&=PA_3P+PA_2RA_1P+PA_1RA_2P\\
    &\quad+PA_1RA_1RA_1P-PA_1R^2A_1P\, C_1 .
 \end{aligned}
}
In particular, if $C_1=0$ and $A$ is linear in $w$, only paths of exactly three steps contribute at third order. The graph argument holds even for nonnormal $A_0$ if $a$ is semisimple and separated from the spectrum on the complement. In \hyperlink{ch8}{C.8 on trace filtering}, the number of candidates on the complement is unknown, so we replace (1) by a contour estimate and use (2) unchanged.\par
\topic{C.3.3\quad Signed sums and specialization}
Formula (1) is linear in the traces of powers. Even when only a weighted sum of traces for several matrices is available, a common candidate set and common scalar transformations yield the corresponding sum with the same weights. We use this fact for inclusion--exclusion after removing the \hyperlink{ch12}{duplicated symbols in C.12}. There is no need to diagonalize a collection of matrices with negative weights.\par
To avoid eigenvalue collisions, we sometimes start with independent variables and impose relations only on the expressions obtained after selecting a cluster. Two procedures must be distinguished.\par
\point{1}{If we know that applying the selection conditions first gives a polynomial, we clear denominators to recover that polynomial and substitute the desired values. We apply this procedure to the independent parameters in \hyperlink{ch16}{C.16 on the characteristic polynomial of the auxiliary interval}.}
\point{2}{If we retain the selected cluster as a rational function, we prove that the denominators in the {\bfseries representation after selection} are nonzero. For instance, in \hyperlink{ch14}{C.14 on third-order flips}, the denominators of the first cluster are sums of actual mismatches. If other denominators introduced in intermediate steps vanish, we can approach the specialization from a generic point along an auxiliary variable $\epsilon$ and take the constant term. It suffices to allow for orders of vanishing up to the degree of the polynomial obtained by clearing denominators. We do not select the cluster again.}
\topic{C.3.4\quad Bit complexity}
In the applications of (1) in this appendix, let $n$ denote the length parameter of the matrix. Each candidate is a sum of a constant number of local values multiplied by counts of size $O(n)$. The number $l$ of candidates is polynomially bounded, and the number of variables is fixed. If $k,j,l$ and the degrees and bit lengths of the numerators and denominators of the supplied traces are polynomially bounded, we can evaluate (1) in polynomial bit time. Indeed, for each difference $a-b$, the power $2k+1$ suffices to clear its occurrences in the denominators in the computation of $p_{a,k}$. Even fully expanded, the coefficients have only polynomially many monomials. Their bit lengths are bounded in terms of the number of factors and the logarithm of the number of summands. Over an algebraic extension of fixed degree we do the same with a fixed number of components.\par
When dividing formal series along a line, we bound the loss of precision by the sum of the orders of vanishing of the denominator factors. For example, in \hyperlink{ch13}{C.13 on second-order weights}, the coefficients through order three distinguish all candidates, and a single generic line works for all candidates. For a sum of polynomially many rational functions, we can use a common denominator. The number of compression and projection stages is independent of the input length of the verification problem. When we use dynamic programming to build longer chains from shorter ones, the traces of powers are again integers or fractions with factorial denominators. Projections are never nested to a depth proportional to the chain length.\par
\chaptertitle{4}{04}{Separating the two external fields}{A reflection-symmetric two-state construction}
\topic{C.4.1\quad The real interactions used in the construction}
Let $X,Y_{\rm P},Z$ be the Pauli matrices and $n=|1\rangle\langle 1|=(I-Z)/2$. Sum the interactions over a ring of $N$ sites, using the sign with which they enter the {\bfseries exponent} of the partition function. We need only the following five sums.\par
\formula{1}{
\begin{aligned}
 G&=\sum n_i,\quad M=\tfrac14\sum(I-Z_iZ_{i+1}),\\
 T&=\sum (|10\rangle\langle01|+|01\rangle\langle10|)_{i,i+1},\\
 F+D&=\sum X_i,\qquad F=\sum |1\rangle\langle0|_i,\quad D=F^{\mathsf T},\\
 P+P^{\mathsf T}&=\sum(|11\rangle\langle00|+|00\rangle\langle11|)_{i,i+1},
 \qquad P=\sum|11\rangle\langle00|_{i,i+1}.
\end{aligned}
}
Split the one-site terms equally between the two sites. The density of $T$ is $(XX+Y_{\rm P}Y_{\rm P})/2$, and that of the last sum is $(XX-Y_{\rm P}Y_{\rm P})/2$. All five densities are real symmetric and commute with the swap of the two sites. The operator $G$ counts ones, and $M$ counts occurrences of $10$, equivalently those of $01$. Even the oriented count gives the same operator on the ring as the reflection-symmetric sum above. Since the coefficient of the identity is known, the five terms $XX,Y_{\rm P}Y_{\rm P},ZZ,X,Z$ give access to (1).\par
Give the three off-diagonal terms independent markers, let $V$ be their marked sum, and set\par
\formula{}{
Z_N=\operatorname{Tr}\exp(aG-bM+V),\qquad z=e^a,\quad w=e^{-b}.
}
We call the degree in $V$ the insertion order. \par\noindent{\bfseries Lemma.} From the sequence of Taylor polynomials of the pressure at the origin, we can recover $Z_N$ through insertion order $J$ for $N>100(J+2)$ as a polynomial in $z,w$ with coefficients rational in $a,b$, keeping these variables separate. The required Taylor degree at the origin and the bit complexity are polynomial in $N,J$. We prove this in \S\S2--4. We do not require either $G$ or $M$ to commute with the insertions.\par
\topic{C.4.2\quad Connecting finite rings to the thermodynamic limit}
In a closed walk on basis words, mark as cuts all sites that never lie in the support of any local term of $V$ used in the walk. At positive insertion order $j$, consecutive cuts are at distance $\ell\le 2j+1$. Fix the endpoint letters $u,v$. Define the entries $W_\ell(u,v)$ of a two-by-two matrix by summing walks that act only in the interior, use all $\ell-1$ interior sites, and return to their initial state. For the contribution of $G$ we exclude the left endpoint and include the right. For $M$ we count occurrences of $10$ on the $\ell$ bonds in the interval. Summing over all interleavings of the action times in distinct intervals gives the product of the time-ordered integrals for the individual intervals. The exponential weight of the diagonal terms also factors over intervals at each time.\par
Thus, dividing by the number of cuts to correct for multiplicity and restoring the $N$ choices of location for a distinguished cut, we obtain through insertion order $J$\par
\formula{}{
W_1=\begin{pmatrix}1&z\\w&z\end{pmatrix},\qquad
 D_*(y)=\det\Big(I-\sum_{\ell\ge1} y^\ell W_\ell\Big),\qquad
 Z_N=N[y^N]\{-\log D_*(y)\}.
}
The last equality uses the generating function for traces of matrix powers. Write the determinant in the absence of insertions as\par
\formula{}{
1-(1+z)y+z(1-w)y^2=(1-ry)(1-sy),\qquad
 r,s=(1+z\pm\sqrt\Delta)/2,\quad \Delta=(1-z)^2+4zw
}
For generic $a,b$, extend the two reciprocal roots in insertion order to $\Lambda_r,\Lambda_s$, respectively. Then\par
\formula{}{
D_*(y)=(1-y\Lambda_r)(1-y\Lambda_s) C(y).
}
At order zero, $C=1$. At order $j>0$, the $y$-degree of $D_*$ is at most $2j+2$. After subtracting the known lower-order products, we divide a polynomial vanishing at both roots by the order-zero determinant. Thus $C$ has $y$-degree at most $2j$ at this order, and the same bound holds for $\log C$. If $N>2J$, then $[y^N]\log C(y)=0$, so\par
\formula{2}{
Z_N=\Lambda_r^N+\Lambda_s^N
}
holds to the required order. At the origin $r=2$ and $s=0$. The simple root at $y=1/r$ gives $\Lambda_r$ analytically near the origin. We handle the smaller reciprocal root at a generic point before specializing its coefficients to the origin.\par
The coefficients of the pressure at positive insertion orders equal the corresponding coefficients of $\log\Lambda_r$. We verify this using only coefficients at the origin. As $a,b$ approach zero together along a generic line, the insertion coefficients of $\Lambda_s$ have at most finite-order poles at each fixed order, and the order-zero term $s$ vanishes. Hence for $N$ sufficiently large in (2), the contribution of the smaller reciprocal root vanishes through any prescribed finite degree. On the other hand, for a sufficiently long ring the coefficients at that degree agree with the thermodynamic limit by \hyperlink{ch2}{the connected coefficient formula in C.2}. Equality of all homogeneous coefficients along generic lines proves the assertion.\par
\topic{C.4.3\quad Uniqueness from finitely many coefficients at the origin}
We use a resolvent expansion in place of the time integrals. If $a g_i-b m_i$ are the successive diagonal values along a walk, the factor multiplying the product of local matrix elements is\par
\formula{}{
\frac1{2\pi\mathrm i}\int
 \frac{e^\zeta\,d\zeta}{\prod_{i=0}^j(\zeta-a g_i+b m_i)}
}
The contour encloses all poles. Taking residues on an interval gives exponential factors $z^{g_i}w^{m_i}$ with $0\le g_i,m_i\le 2J+1$. The denominators are products of differences between distinct diagonal values, with at most $j$ factors in each term even after differentiation at repeated poles.\par
Treat the variables as independent and set\par
\formula{}{
L=\prod_{\substack{|u|,|v|\le 2J+2\\(u,v)\ne(0,0)}}(ua-vb),
 \qquad d_0=100(J+2)^4,\qquad \mathcal D=(r(r-s)L)^{d_0}.
}
In the recurrence obtained by substituting $\Lambda_r^{-1}=1/r+\delta$ into $D_*$, each vertex contributes one division by $s-r$ and powers of $1/r$ of exponent at most $2J+2$. There are at most $J$ positive-order vertices. Vertices of insertion order zero are binary branchings from $\delta^2$, so there are at most $J-1$ of them. The same estimate applies to products of positive-order terms in $\log\Lambda_r=\log r-\log(1+r\delta)$ by summing their orders. Hence every coefficient $p_j$ of positive insertion order satisfies\par
\formula{3}{
\mathcal D p_j=A+K\sqrt\Delta
}
where $A,K\in\mathbb Q[a,b,z,w]$ have degree in each variable at most, for instance, $D_0=100d_0(4J+6)^2$. We treat each insertion multi-index separately in $p_j$. This generous bound includes the cost of replacing even powers of the radical by powers of $\Delta$.\par
In the actual Taylor expansion, however, $a,b$ and $z,w$ are dependent. A polynomial $U(a,b,z,w)$ of degree at most $D$ in each variable is uniquely determined, after substituting $z=e^a,w=e^{-b}$, by coefficients through degree $(D+1)^2-1$ in {\bfseries each} of $a,b$. Indeed, in $a$ the basis functions $a^i e^{ka}$ are linearly independent solutions of the differential equation with operator $\prod_{k=0}^D(\partial_a-k)^{D+1}$. Apply the same argument in $b$ and take the tensor product.\par
If an expression involving a radical as on the right of (3) vanishes through high order, its product with its conjugate, $A^2-\Delta K^2$, vanishes through that order as well. Thus vanishing through the degrees above with $D=2D_0+2$ implies that this polynomial is identically zero. Since $\Delta$ is linear in $w$, it is not a square in the rational function field, so $A=K=0$. We can expand $\sqrt\Delta$ with value 2 at the origin. Hence comparing coefficients in (3) after multiplying the series at the origin gives a polynomial-size rational linear system with an injective coefficient map. Vanishing of the denominator at the origin poses no difficulty because we only multiply by it.\par
\topic{C.4.4\quad Recovering the finite ring}
If we start from one-site probabilities, we first recover the pressure coefficients by \namerefsec{sec:recover}. At this stage the constants of integration are fixed.
We now have the positive-order terms of $\log\Lambda_r$. Starting with $\Lambda_r=r$ at insertion order zero, reconstruct its power series and apply $\sqrt\Delta\mapsto-\sqrt\Delta$ to obtain $\Lambda_s$. This works because the same continuation rule applies to both roots. The radical cancels in (2), and the original walk representation shows that the result is a polynomial in $z,w$. If necessary, clear denominators and use polynomial division.\par
We never enumerate the unknown $W_\ell$. The number of variables is fixed, and the Taylor degree at the origin, the size of the linear system, and the degrees of the stored polynomials are polynomially bounded. The denominators of Taylor coefficients, including factorials and powers of two, have polynomial bit length. After clearing denominators in the linear system, we can use bit bounds on its minors. Products used to compute roots, logarithms, and exponentials require at most as many factors as the total degree of the coefficient, and the powers in (2) require $N$ factors. Products of these counts also bound the exponents in the common denominators. This proves the bit-complexity assertion of the lemma.\par
\topic{C.4.5\quad Selecting $M$ first and $G$ second}
After making $z,w$ independent, extract $b^0$ at $b=\infty$. In the residue formula for divided differences, a walk visiting distinct values of $m_i$ has at least one denominator factor growing with $b$. If all $m_i$ are equal, there is no dependence on $b$ apart from $w^{m_i}$. Thus $[w^M b^0]$ gives\par
\formula{}{
\operatorname{Tr}_{M}\exp(aG+V_{M})
}
where $V_M$ restricts each insertion to its $M$-preserving part. The operator $V_M$ need not preserve $G$, and we continue to write $e^{ag}$ as $z^g$.\par
We henceforth omit the subscript indicating restriction to $M$. From this point on, $s$ denotes a new expansion variable, replacing its earlier use for the smaller reciprocal root of the transfer equation. Let $U$ be a linear combination of $F+D,P+P^{\mathsf T}$ and let $V_2$ be a multiple of $T$. Set\par
\formula{}{
V_M=a(sU+s^2 V_2)
}
Use a near-identity similarity transformation to block-diagonalize $G+sU+s^2 V_2$ according to the eigenvalues $g$ of $G$. Write the matrix of each cluster as\par
\formula{}{
g I+s^2 K(s),\qquad K(s)=K_2+s K_3+s^2 K_4+\cdots
}
The first-order term vanishes because $U$ changes $G$. The formal similarity transformation of \hyperlink{ch3}{C.3 on projection and compression} suffices. At each order in $s$, the exponential is a sum of terms $e^{ag}$ times polynomials in $a$. Agreement with the divided-difference representation also follows from the linear independence of the $e^{ag}$ over rational functions. Thus\par
\formula{4}{
[s^k]\operatorname{Tr}_{g,M} K(s)^l
  =l!\,[z^g w^M b^0 a^l s^{2l+k}]\, Z_N .
}
On the right, perform the operations in the order described above, making the substitution in $Z_N$ {\bfseries only after recovering the polynomial from the coefficients at the origin}. The required insertion order is at most $2l+k$. We first apply (4) to a sufficiently long ring. The \hyperlink{ch5}{second cutting procedure in C.5} handles large $l$ on short rings.\par
\chaptertitle{5}{05}{Run lengths and stationary separators}{A reflection-symmetric two-state construction}
\topic{C.5.1\quad Why use run lengths?}
For fixed $G,M$, set $A=\#00=N-G-M,\ B=\#11=G-M$. Then $N=A+B+2M$. Following the order in \hyperlink{ch4}{C.4, \S5 on the two fields}, we {\bfseries first impose conservation of $M$ alone} and retain the notation $F,D,P,P^{\mathsf T},T$ for the resulting operators. In a word with $M>0$, mark the start of a run of ones and denote its physical position by $q\in\mathbb Z/N\mathbb Z$. Starting there, write the word as\par
\formula{}{
1^{1+x_0}0^{1+y_0}\,1^{1+x_1}0^{1+y_1}\cdots
       1^{1+x_{M-1}}0^{1+y_{M-1}},\quad
       \sum x_i=B,\quad\sum y_i=A
}
We call each position in the alternating sequence $x_0,y_0,x_1,y_1,\ldots$ a slot.\par
\point{$\bullet$}{$F$ moves one unit from a $y$ slot to an adjacent $x$ slot. The reverse move is $D$. The operator $P$ moves two units together in the same direction, and $P^{\mathsf T}$ reverses this move.}
\point{$\bullet$}{Write $T=T_0+T_1$. The operator $T_0$ moves one unit between neighboring $y$ slots across $x_i=0$, and $T_1$ moves one unit between neighboring $x$ slots across $y_i=0$. All moves have weight one whenever the source has enough units. There are no square-root factors from occupation numbers.}
Indeed, flipping a single spin or a pair of spins preserves $M$ precisely when the two outside letters differ, and an exchange of $01$ and $10$ preserves $M$ precisely when the outside letters agree. No run disappears. Moving $c$ units to the right across the boundary between $y_{M-1}$ and $x_0$ changes $q$ by $-c$, and moving them to the left changes it by $+c$. For a move by two slots, count crossings of the intervening boundaries by the same rule. This specifies how the mark moves. Mapping each original word to the sum of its $M$ equally weighted markings times $1/\sqrt M$ gives an isometry. Each transition and its reverse transport the markings bijectively, so the isometry intertwines both the action and its adjoint. Thus lower bounds on norms in the enlarged space apply in the original space. For traces of powers, we check the multiplicities of closed walks separately.\par
Set $h=B-\#\{i:x_i>0\},\ Q=A-\#\{i:y_i>0\}$. Then\par
\formula{1}{
Y=\#010-\#101=A-B+h-Q,\quad
       [D,F]=2Y+T_0-T_1,\quad J=[P^{\mathsf T},P].
}
The diagonal of $J$ is $2(\#\{y_i\ge2\}-\#\{x_i\ge2\})$. Its off-diagonal terms move two $y$ units across $x_i<2$ or, with a minus sign, two $x$ units across $y_i<2$. Both commutators follow by separating round trips along one edge from products on edges sharing a single endpoint. For example, a process that moves $c$ units from a $y$ slot into an $x$ slot and then out to a different $y$ slot cancels when $x\ge c$, since the two moves are then possible in reverse order. Disjoint edges always cancel. For $M=1$, the same rules apply if we distinguish the left and right edges and track the changes in $q$. For constant words with $M=0$, we set all these terms to zero.\par
In particular, $J$ does not mix the sectors $h=0$ and $h>0$. On $h=0$, $P^{\mathsf T}$ cannot act first, so $J=P^{\mathsf T}P\ge0$ and this operator preserves every $x_i$. The sum of absolute values in each row of $J$ is at most $4(A+h)$, since $\#\{x_i\ge2\}\le h$. As $J$ is real symmetric,\par
\formula{2}{
|\langle u,Ju\rangle|\le4\langle u,(A+h)u\rangle .
}
\topic{C.5.2\quad Second order in the large one-site field expansion}
Take $t,\xi$ as independent variables and set\par
\formula{}{
f=\mathrm i\sqrt{(1-t)/2},\quad p=(1+\mathrm i)\xi,\quad
 \alpha=(1+t)/2,\quad U=f(F+D)+p(P+P^{\mathsf T}),\quad V_2=\alpha T .
}
Use $G+sU+s^2V_2$ from \hyperlink{ch4}{C.4, equation (4)}. A process raising $G$ by one has denominator $-1$, and one raising it by two has denominator $-2$. The reverse processes have denominators $1,2$, respectively. Hence\par
\formula{3}{
\begin{aligned}
 K_2 &= \alpha T-f^2[D,F]-\tfrac12 p^2 J\\
     &=T_0+(1-t)Y+tT_1-\mathrm i\,\xi^2 J .                       
 \end{aligned}
}
{\bfseries This is where reflection symmetry imposes a constraint.} Fixing the ratio of the coefficients of $T_0,T_1$ also fixes the coefficient of $Y$. We cannot vary $Y$ independently. We therefore use $J$, arising from the pair flips between $00$ and $11$. We eliminate $\xi$ after filtering.\par
\topic{C.5.3\quad Local expansion and a second cutting procedure}
We choose the constant $\nu$ later. Fix a branch of the square root and set $s=t\sqrt\nu$. The coefficients of $K(s)$ depend on the choice of basis within the block, but the traces of its powers are invariant. We first use the following local similarity transformation to all orders.\par
Decompose terms according to their change in $G$, so that $[G,W_j]=j W_j$. If the current coefficient of $s^n$ is $\sum_j W_j$, take\par
\formula{}{
S_n=-\sum_{j\ne0} W_j/j,\quad
             H\longmapsto e^{-s^n S_n}H e^{s^n S_n}
}
Since $[G,S_n]=-\sum_{j\ne0}W_j$, the transformed operator preserves $G$ through order $n$. Changes in $G$ add under commutators, and an innermost commutator with $G$ acts by scalar multiplication. Thus $K_n$ is a sum of nested commutators of local terms of total weight $n$, counting $U$ with weight one and $V_2$ with weight two. Commutators with disjoint supports vanish. Each initial term involves at most four physical letters, including those needed to check its conditions. Hence $K_n$ is a sum of terms supported on at most $3n+1$ letters. In run-length slots, each move of $U$ is supported on two adjacent slots and each move of $T$ on three. The same induction thus gives a bound of $n+1$ slots. The additive shifts of $q$ commute with one another and leave this bound unchanged.\par
We need the following range of orders.\par
\formula{4}{
\boxed{\ [t^k\xi^j]\operatorname{Tr}_{B,A,M} K(t\sqrt\nu)^l
       \quad\text{is available for all }l\text{ if }\ B>30(k+j)+10.\ }
}
Indeed, the term of total degree zero in $(t,\xi)$ is $T_0+Y$. The operator $T_0$ connects only $0100$ and $0010$, and $Y$ merely counts $010$ and $101$ with opposite signs. These terms leave $11$ in place and cannot act across its two ones. For a term of total degree $u\ge1$, we have $n\le u+2$, and its support meets at most $3(u+2)+2\le11u$ occurrences of $11$ in the initial word.\par
Cut between the two sites of every initial pair $11$ in which neither site was touched by a positive-degree action. Reading a site merely to check a condition counts as touching it. The sites on both sides of a cut stay fixed at one, and the remaining conditions and closure of the walk can be checked within each interval. In particular, the strings above show that a degree-zero action cannot cross a cut. Consecutive cuts may enclose a single letter. Give the initial pairs $11,00,10,01$ weights $x,y,z,1$, respectively, assigning a cut pair $11$ to the interval on its left. Let $W$ sum the weights of a single interval in $e^{\lambda K}$. Each internal $11$ is touched at least once at positive degree, so\par
\formula{}{
W=xW_0(y,z,\lambda)+\sum_{k+j>0}t^k\xi^j W_{kj},\quad
 \deg_x W_{kj}\le1+11(k+j),\quad W_0(0,0,\lambda)=1.
}
The factorial denominators in the $\lambda$ expansion automatically sum over the interleavings of actions in distinct intervals. Dividing by the number of cuts gives\par
\formula{}{
\frac1N[t^k\xi^j]\operatorname{Tr}_{B,A,M} e^{\lambda K}
       =[x^B y^A z^M t^k\xi^j]\{-\log(1-W)\}.
}
Continue the simple root by writing $1-W=(1-x\Lambda)C(x)$. At order zero, $\Lambda=W_0,\ C=1$. Polynomial division by $1-xW_0$ bounds the $x$-degree of the coefficient of $t^k\xi^j$ in $C$ by $11(k+j)$, and the same bound holds for $\log C$. Thus the right-hand side is\par
\formula{5}{
\frac1B[y^A z^M t^k\xi^j]\Lambda^B .
}
Take $B'>1000(l+k+j+2)$ and use \hyperlink{ch4}{C.4, equation (4)} to obtain $\Lambda^{B'}$ through the required degree in each variable. Take the $B'$th root with constant term one, use the desired $B$ in (5), and finally multiply by $l!$. As in the earlier cutting argument, no enumeration of intervals is necessary. The condition on $B$ also ensures that the required local expansion does not wrap around the ring. For the coefficients we may use an algebraic extension of fixed degree and the formal variable $\sqrt\nu$. Up to the truncation order, denominators from factorials, integer powers, and binomial expansions all have polynomial bit length.\par
\topic{C.5.4\quad An analytic choice of basis}
After using (4) for the finite-order computation, we change basis to estimate norms. Assume $|\xi|,|t|\le1/4$. First carry out the local transformations above through $S_4$. We have $\|U\|+\|V_2\|\le CN$ and, for fixed $j\le4$, $\|S_j\|\le C_j N^j$. Indeed, the changes in $G$ in these terms have magnitude at most $2j$, and we can extract each component by taking the corresponding Fourier coefficient of the conjugation by $e^{i\theta G}$.\par
Take $|s|\le c/N$ with $c$ sufficiently small. Use the resolvent series on circles of radius $1/2$ centered at the original eigenvalues of $G$ and apply the finitely many similarity transformations above. Each transformed cluster projection still differs in norm from the original orthogonal projection by less than $1/4$. Its range can be represented as a graph over the range of that orthogonal projection. By \hyperlink{ch3}{C.3, projection formula (2)}, the block in this basis is holomorphic with norm at most $CN$. The transformed terms coupling distinct $G$ sectors start at $s^5$, so the block agrees with the local expansion through fourth order. Dividing by $s^2$ and applying Cauchy's estimate gives, for $|s|\le c/(2N)$,\par
\formula{6}{
\|K(s)-K_2(t,\xi)\|\le C N^4 |s| .
}
This change of basis preserves the traces of powers and leaves $K_2,K_3,K_4$ unchanged. For $\nu=0$ we use $K_2$ directly.\par
\topic{C.5.5\quad Alternating signs}
From now on, take $N$ even. A tilde denotes conjugation by the diagonal matrix that multiplies each basis word by $(-1)^{\sum i n_i}$. Both $T_0,T_1$ change sign. Since $P$ and $P^{\mathsf T}$ both change sign, $J$ is unchanged. Diagonal terms are invariant. We study the matrix\par
\formula{}{
H(t,\xi)=\widetilde K(t\sqrt\nu)-(1-t)(A-B)I+(2A-E_*)I
                                           -t\sqrt\nu\,c_3(\xi)I .
}
The scalars $E_*$ and $c_3$ are specified in \hyperlink{ch6}{C.6 on choosing the target space} and \hyperlink{ch7}{C.7 on third-order compression}, respectively. We subtract all scalars only after completing the second cutting procedure.\par
\formula{7}{
\begin{aligned}
 H_0(\xi)&=L-Q+h-E_* I-\mathrm i \xi^2 J,\qquad L=2A I-T_0,\\
 H_1(\xi)&=-T_1-h+Q+\sqrt\nu\,(\widetilde K_3(0,\xi)-c_3(\xi)I),\\
 H_2(0)&=\nu\,\widetilde K_4(0,0),\qquad H(t,\xi)=\sum_{r\ge0}t^r H_r(\xi).
\end{aligned}
}
The first-order diagonal term is $-h+Q$, the coefficient of $t$ in $(1-t)(Y-A+B)=(1-t)(h-Q)$. The last formula uses $K_3(t,0)=0$. At third order the odd changes in $G$ from $F,D$ alone cannot sum to zero.\par
\chaptertitle{6}{06}{Short intervals and a lower bound on singular values}{A reflection-symmetric two-state construction}
\topic{C.6.1\quad Which parameters are fixed and which grow?}
In this section $d$ is an integer denoting an interval length. The physical local dimension remains two throughout. Let $m$ be the power ultimately required. Take $n\ge1000(m+1)$ long intervals. We may increase their number arbitrarily by adding inert symbols as in \hyperlink{ch10}{C.10, \S5 on the chain of lengths}. Fix the number $q$ of types of long intervals. Let the offsets $p_i$ be integers differing pairwise by at least two, with multiplicities $n_i$ satisfying $\sum_i n_i=n$. Set\par
\formula{}{
\begin{aligned}
 K_0&=100+n+\sum_i(|p_i|+1),\quad R\ge K_0^{100(q+2)},\quad d_i=R+p_i,\\
 C&=\sum_i n_i(d_i-2),\quad A=n,\quad B=n+b,\quad M=B+C,\\
 N&=A+B+2M=2\sum_i n_i d_i+3b .
 \end{aligned}
}
From now on, $b$ is the even {\bfseries number of short intervals} we add. The external field formerly denoted by $b$ is no longer used. The integer $R$ is polynomially bounded. Take $S$ to be an integer at least $100+K_0+R+C$ plus the required bit precision. For this section $b>4C+10$ suffices. After fixing $S$, we choose $b$ to be a sufficiently large polynomial in $S$. The gaps below are independent of $b$.\par
Recall that $h=B-\#\{i:x_i>0\}$. If $h=0$, each $x_i$ is zero or one. We call a positive $x$ slot a separator. If the indices of consecutive separators differ by $\ell\ge1$, there are $\ell$ slots of type $y$ between them. Let $a$ be the number of $y$ units in this interval and set $d=\ell+a$. The same description applies when $h>0$. If we take a separator as the origin and use its physical coordinate in place of $q$, that coordinate is unchanged by $T_0$.\par
List the positions of the $a$ units in the interval, with repetitions, as $1\le i_1\le\cdots\le i_a\le\ell$ and map them to $j_k=i_k+k-1$. This gives a bijection with sets of $a$ distinct points in $1,\ldots,d-1$, under which $T_0$ moves a particle to an empty neighboring site. Now $Q$ counts adjacent pairs of particles. The operator $L=2A I-T_0$ is the graph Laplacian plus the diagonal count of forbidden moves, so\par
\formula{}{
L\ge 2Q .
}
On an interval an eigenbasis of $L$ consists of exterior products of distinct one-particle modes, with eigenvalues equal to the sums of their energies. This follows because nearest-neighbor moves preserve the order of the particles. Write\par
\formula{}{
\phi_{d,j}(k)=\sqrt{2/d}\sin(\pi j k/d),\qquad
 e_j(d)=2-2\cos(\pi j/d),\quad e(d)=e_1(d),\quad E_*=\sum_i n_i e(d_i)
}
The mode indices satisfy $1\le j\le d-1$. An empty interval has energy zero.\par
The {\bfseries target space $\Pi$} is spanned by the states with $h=0$ in which, for each $i$, there are $n_i$ intervals with $d=d_i,\ a=1$ in their lowest mode, and the remaining $b$ intervals have $a=0,\ell=1$. We include all orders and all physical positions. Here $Q$ vanishes, neither $P$ nor $P^{\mathsf T}$ can act, and $J$ vanishes. Thus $H_0(\xi)$ in \hyperlink{ch5}{C.5, equation (7) for run lengths} is zero on $\Pi$ and has zero matrix elements between $\Pi$ and its complement.\par
\topic{C.6.2\quad Multiple occupancy of separators and intervals with at most one particle}
Set $p_*=210+2q$ and $g=S^{-p_*}$. We will prove\par
\formula{1}{
\boxed{\ \xi\in[S^{-10},2S^{-10}],\quad u\perp\Pi
             \ \Longrightarrow\ \|H_0(\xi)u\|\ge g\|u\|.\ }
}
In the $h>0$ sector, the real part is $h+L-Q-E_*\ge1-E_*$. In the $h=0$ sector, $J$ and $Q$ vanish on the subspace where every interval has $a\le1$. This subspace is invariant under $L$, so its orthogonal complement is also invariant.\par
If $a\le1$ on every interval, exactly $n$ intervals are occupied and their lengths $d$ sum to\par
\formula{}{
\sum_i n_i d_i-\sum_{\rm empty}(\ell-1)
}
For each interval, $\ell\le C+1,\ d\le C+1+n\le 2nR$. The key identity is $\sum(\ell-1)=C$. Put $D=\sum_i n_i d_i/n$. The function $e$ is decreasing and strictly convex for $x\ge2$. Its tangent at $D$ gives an extra cost of at least $-e'(D)\ge c/R^3$ if the sum of lengths falls short by at least one. The deviation from the tangent at the target lengths totals $O(K_0^3/R^4)$.\par
If the sums agree, any eigenvalue different from the target is separated from it by at least $R^{-2q-4}$. We give the main steps. On $[2,2nR]$, $e''\ge c/(nR)^4$. For an eigenvalue within $R^{-4}$ of $E_*$, each $d=R+p$ satisfies $|p|\le K_0^6$. Higher modes then cost at least $c/R^2$ and cannot occur. In the expansion of $e(R+p)$ in $1/R$, the coefficient of $R^{-r-2}$ is a polynomial of degree $r$ in $p$ with leading term $\pi^2(-1)^r(r+1)p^r$. If all power sums of orders zero through $2q$ agree, then $\sum_p\prod_i(p-p_i)^2=0$, and the Vandermonde matrix shows that the multisets of lengths coincide. The first nonzero difference of power sums is an integer. For the above choice of $R$, the subsequent terms total less than half the magnitude of the first differing term.\par
\topic{C.6.3\quad Bounding cancellation in pair flips}
It remains to treat the sector with $h=0$ and $a\ge2$ on at least one interval. Although $J=P^{\mathsf T}P$ is nonnegative here, moves of two units from different sources to the same destination may cancel. We bound this cancellation at a cost independent of $b$.\par
Suppose that a unit vector in this sector satisfies $\|H_0(\xi)u\|<S^{-200}$. The imaginary part of the inner product with $u$ and the \hyperlink{ch5}{row-sum bound in C.5} give\par
\formula{}{
\|Pu\|\le S^{-90},\quad
 \|Ju\|\le\sqrt{4A}\|Pu\|,\quad
 \|(L-Q-E_*)u\|\le S^{-88}.
}
The subspace with a $y$ unit in some interval of length $\ell=1$ is invariant under $L-Q$. That interval alone incurs a cost of $2a-(a-1)=a+1$. Let $u_0$ be the vector obtained by removing this component. Then\par
\formula{}{
\|u-u_0\|\le 2 S^{-88},\qquad \|P u_0\|\le S^{-86}.
}
In the space with $M$ choices of mark, fix the sequence of $x$ slots. Let $v_i$ be the vector obtained from $u_0$ by removing two units from $y_i$, assigning zero to a component with too few units. All $v_i$ lie in the same space of configurations of the remaining $A-2$ units and the physical coordinate. After $P$ acts, exactly one slot has $x_j\ge2$, uniquely identifying both the destination $j$ and the original $x$ sequence. Only moves from $y_{j-1}$ and $y_j$ can produce the same output. Thus the norm of this component of $P u_0$ can be written as\par
\formula{}{
\|v_{j-1}+U_j v_j\|
}
Here $U_j$ is unitary, either a translation of the physical coordinate or the identity. Slots in intervals with $\ell=1$ have $v_i=0$. The total number of slots belonging to intervals with $\ell\ge2$ is $\sum_{\ell\ge2}\ell\le 2C$, so the ring contains at least one slot with $v_i=0$. Starting there, apply the triangle inequality successively and use Cauchy--Schwarz on each consecutive sequence of nonzero vectors. Summing also over the different $x$ sequences gives\par
\formula{2}{
\sum_i\|v_i\|^2\le(2C+1)^2\|Pu_0\|^2,\qquad
      \|Qu_0\|^2\le A^2\sum_i\|v_i\|^2 .
}
The second inequality follows because each word on which $Q$ is nonzero has at least one removable pair, and removal is injective for fixed $i$. Hence $\|Qu\|\le S^{-82}$ and $\|(L-E_*)u\|\le S^{-81}$.\par
\topic{C.6.4\quad Isolating two particles at low energy}
Let $W$ be the orthogonal spectral projection of $L$ onto $[E_*-R^{-8},E_*+R^{-8}]$. On the subspace with some interval satisfying $a\ge2$, we use the bound\par
\formula{3}{
W Q W\ge R^{-15} W
}
This estimate uses $n$ as an upper bound on the particle number and $2nR$ as an upper bound on the interval length. We explain why increasing $b$ leaves it unchanged.\par
We can choose an eigenbasis of $L$ with fixed $x$, fixed particle numbers on each interval, and a fixed physical coordinate of a stationary separator. Each occupied mode in the window satisfies $j/d\le C_1\sqrt n/R,\ j\le K_0^3$. The operator $Q$ is a sum of diagonal terms testing whether two adjacent sites are occupied. In the exterior-product basis it changes at most two modes in a single interval. If two pairs of modes have the same sums of squares and fourth powers, the sum and product of the two squares are determined, so the pairs coincide. A change of one mode is also detected by the sum of squares. Thus any change produces a difference in one of the first two terms of\par
\formula{}{
e_j(d)=\pi^2 j^2/d^2-\pi^4 j^4/(12d^4)+O(j^6/d^6)
}
Since $R/(C_1\sqrt n)\le d\le2nR$ and $R$ satisfies the stated lower bound, the difference exceeds $2R^{-8}$ even after including the remaining terms. Hence $W Q W$ is diagonal in this basis.\par
Using just one occupied pair $j<l$ in the same interval and the adjacent sites $1,2$ gives the following lower bound for the diagonal entry.\par
\formula{}{
\left|\frac4d\sin(\pi j/d)\sin(\pi l/d)
                  \{\cos(\pi l/d)-\cos(\pi j/d)\}\right|^2\ge R^{-15}.
}
The left-hand side is the squared determinant for removing the two particles. Small-angle lower bounds for the sines and the cosine difference give at least $c d^{-10}$, and the upper bound on the interval length gives the last inequality. This proves (3).\par
On the other hand, \S3 gives $\|(1-W)u\|\le R^8 S^{-81}$. Thus $\|WQWu\|\le S^{-82}+A R^8 S^{-81}$, contradicting (3). An empty window would also contradict $\|u\|=1$. This proves (1). The argument requires only the smallest singular value on the complement at the origin and uses no pairwise spacing bound for the full spectrum.\par
\chaptertitle{7}{07}{The third-order scalar and fourth-order exchange}{A reflection-symmetric two-state construction}
\topic{C.7.1\quad Allowed moves of separators}

\begin{center}
\begin{tikzpicture}[x=.86cm,y=.84cm, font=\small]
\foreach \pos/\height/\widthA/\widthB in {5/1.9/5/7,7/0/7/5}{
  \begin{scope}[shift={(0,\height)}]
  \draw[black!65,thin] (0,0)--(12,0);
  \foreach \origin/\width in {0/\widthA,\pos/\widthB}{
    \draw[black,thick,domain=0:\width,samples=50,smooth]
      plot ({\origin+\x},{1.18*sqrt(2/\width)*sin(180*\x/\width)});
    \pgfmathtruncatemacro{\lastslot}{\width-1}
    \foreach \j in {1,...,\lastslot}{
      \draw[black!60,thin] (\origin+\j,0) -- (\origin+\j,{1.18*sqrt(2/\width)*sin(180*\j/\width)});
      \fill[black] (\origin+\j,{1.18*sqrt(2/\width)*sin(180*\j/\width)}) circle(1.5pt);}
    \node[above] at (\origin+.5*\width,.78) {$d=\width$};}
  \foreach \xx in {0,12} \draw[black,thick] (\xx,-.12)--(\xx,.32);
  \draw[black,ultra thick] (\pos,-.12)--(\pos,.32);
  \end{scope}}
\draw[->,black,thick,densely dashed] (5,1.68) -- (7,.43) node[midway,above right] {$+2$};
\end{tikzpicture}\par
{\small Figure 1.\enspace Exchange of two values of the length variable $d$. The dots represent $\sqrt{2/d}\sin(\pi j/d)$.
The horizontal axis gives the mode coordinate. Distances on the physical lattice are twice as large.}\end{center}

A physical basis state of the \hyperlink{ch6}{target space in C.6} specifies the positions of the separators and the type of each interval, with a single $y$ unit in the positive lowest mode on each long interval. Each separator is at the start of a run with $x_i=1$. The physical distance to the next separator is $2\ell+1+a$, hence $2d$ for a long interval and three for a short interval.\par
The allowed values of $\ell$ are $1,d_1-1,\ldots,d_q-1$. Distinct values differ by at least two. Since even the multiset of lengths is fixed, shifting a single separator by one $x$ slot cannot return us to the target space. Moving two distinct separators by one step each also changes the length of an interval at the edge of the moving region by one. The only allowed change of total displacement at most two is to move a single separator by two, exchanging two long intervals whose lengths differ by two.\par
This count requires at least three separators. With only two, moving both by one in the same direction can preserve the lengths, and moving them by one in opposite directions can exchange lengths differing by two. We have recorded a counterexample with just two separators and checks for three or more. Here $n\ge1000(m+1)$.\par
The same count applies if two units temporarily occupy the same $x$ slot. Fix a mark outside the support of the local action and match the initial and final $x$ units in order. A third-order term spans at most four slots, including at most two neighboring $x$ slots. A fourth-order term spans at most five slots, including at most three consecutive $x$ slots. In both the initial and final configurations, each $x$ is zero or one, and the total number of units is unchanged. Thus at third order at most one unit moves by one, and at fourth order the total displacement is at most two. Two applications of $T_1$ actually move units one step at a time, so the sum of the distances under the order-preserving matching is also at most two.\par
\topic{C.7.2\quad Third order}
In the notation of \hyperlink{ch5}{C.5 on run lengths},\par
\formula{1}{
K_3=f^2p\left\{\tfrac12(D^2P+PD^2)-DPD+
                    \left(\tfrac12(D^2P+PD^2)-DPD\right)^{\mathsf T}\right\}.
}
Indeed, the changes in $G$ can sum to zero only for permutations of $+2,-1,-1$ or of $-2,+1,+1$. When the step of magnitude two occurs first, second, or third, the reciprocals of the products of the intermediate differences in $G$ are $1/2,-1,1/2$, respectively. A product of $V_2$ and $U$ cannot return to the initial sector. Within the cluster, the basis obtained from \hyperlink{ch3}{C.3, graph formula (2)} differs from that of the local expansion by $I+O(s^2)$, since the first-order similarity transformation acts only between distinct clusters. Thus the same formula applies through third order.\par
Compression by $\Pi$ on both sides eliminates terms with $P$ or $P^{\mathsf T}$ at either end. In $DPD$, the first move must take a unit from an $x$ slot to an adjacent $y$ slot already holding one unit. If $P$ then returns two units to the same $x$ slot, the final $D$ must move a unit out of that slot. If instead $P$ sends two units to the opposite $x$ slot, a multiple occupation remains at the end unless that slot was originally empty. Even then, the original $x$ unit has moved to a neighboring $x$ slot, which is forbidden. When the two units return to the original $x$ slot, changing the interval to which the $y$ unit belongs would give incorrect particle counts. Hence there is exactly one process that restores the original word for each adjacent occupied pair $x,y$. The transpose gives the same contribution. Conjugation by the sign matrix leaves the diagonal unchanged. Thus at $t=0$,\par
\formula{2}{
\Pi \widetilde K_3(0,\xi)\Pi=c_3(\xi)\Pi,\qquad
 c_3(\xi)=-2 f(0)^2p\sum_i n_i\,2\phi_{d_i,1}(1)^2 .
}
A single step of $T_1$ also drops out by \S1, and $h=Q=0$. Hence the first-order compression of $H_1$ in \hyperlink{ch5}{C.5, equation (7) for run lengths} is zero.\par
\topic{C.7.3\quad Local calculation of the fourth-order coefficients}
Set $\xi=t=0$. Write $S'=D-F,\ R'=D+F$ and denote the component with zero change in $G$ by $[\ ]_0$. Expand $e^{-s f S'}(G+s f R'+s^2 T/2)e^{s f S'}$. Since $[G,S']=-R'$ and $[R',S']=-2[D,F]$, all second-order terms preserve $G$ and no third-order term does. Eliminating the third-order terms has no effect at fourth order. Using $f^2=-1/2$ gives\par
\formula{3}{
\begin{aligned}
 K_4(0,0)
   &= -\tfrac1{16}\left[\,[\,[2T+[D,F],S'],S']\,\right]_0,\\
 16K_4(0,0)
   &= C'(DF+FD)+(DF+FD)C'-2(DC'F+FC'D),\quad C'=2T+DF-FD .
 \end{aligned}
}
For example, the coefficient of the double commutator $[[T,S'],S']$ is $f^2/4=-1/8$, and that of $[[[D,F],S'],S']$ is $-f^4/4=-1/16$.\par
Let $z_i$ be the occupations of the alternating slots, with $x$ at even positions and $y$ at odd positions. Assume $z_i\in\{0,1\}$ initially and finally. We list only the required entries of $16K_4$ {\bfseries before} applying the alternating signs. An arrow denotes a move of one unit from an occupied slot to an empty slot. Reverse the indices for the opposite direction.\par
\par\Needspace{7\baselineskip}\begingroup\small\renewcommand{\arraystretch}{1.36}\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.44\linewidth}>{\raggedright\arraybackslash}p{0.5\linewidth}@{}}\toprule
{\bfseries Change} & {\bfseries Coefficient} \\\midrule
Diagonal & $24(A-B)-8\sum_i z_i z_{i+1}$ \\
$x$ unit at $i\to i+2$ & $-16(1-z_{i+1})$ \\
$y$ unit at $i\to i+2$ & $16-32z_{i+1}$ \\
$x$ unit at $i\to i+4$ & $-4\prod_{k=1}^3(1-z_{i+k})$ \\
$y$ unit at $i\to i+4$ & $4\prod_{k=1}^3(1-z_{i+k})$ \\
\bottomrule\end{tabular}\par\endgroup
We now give the finite procedure used to construct the table. For an initial set $Z$ of occupied slots and a change $\delta$, decompose the coefficient $a_\delta(Z)$ as\par
\formula{}{
b_\delta(U)=\sum_{V\subseteq U}(-1)^{|U|-|V|} a_\delta(V),\qquad
 a_\delta(Z)=\sum_{U\subseteq Z} b_\delta(U)
}
By locality, $b_\delta(U)=0$ unless five consecutive slots contain both $U$ and all changed positions. Indeed, including or excluding an occupied slot outside the support of a local term gives canceling contributions. The empty set contributes zero. For nonempty $U$, it suffices to consider 32 choices, with the first position even or odd and an arbitrary subset of the next four positions. An entry removing a unit absent at the start is zero. For each $V$, compute the products in (3) as follows.\par
\par\begingroup\footnotesize\ttfamily
apply(F): Sum all moves of one unit from an occupied odd slot to either neighbor.\par apply(D): Do the same starting from an even slot.\par apply(T): Move one unit two slots either way only if the middle slot is empty.\par apply(C'): 2 apply(T) + apply(D) apply(F) - apply(F) apply(D)\par apply(A'): apply(D) apply(F) + apply(F) apply(D)\par row: Apply C' A' + A' C' - 2 D C' F - 2 F C' D from right to left.\par\endgroup
Intermediate configurations may have multiple occupations. On the diagonal, the surviving contributions are $-24,+24$ for a single even or odd position, respectively, and $-8$ for an adjacent pair. For moves by two slots, the source alone gives $-16,+16$ and including the middle slot gives differences $+16,-32$. For moves by four slots, the contribution is $\mp4(-1)^{|U|-1}$ only when $U$ contains the source and all its other elements lie in the three intervening slots. Summing gives the table. Since five slots do not wrap around the ring, the difference between the initial and final configurations of a product also determines the net number of units crossing the boundary.\par
\topic{C.7.4\quad Only a scalar and exchanges survive on the target space}
If the positions of the $x$ units change, \S1 leaves only a move of one unit by two $x$ indices. The intermediate $x$ slot is empty, and the move uses all five slots from source to destination. The $y$ slots between these two $x$ slots are empty both initially and finally. Indeed, moving the separator transfers these slots from one long interval to the other, while all $y$ slots outside the five slots are unchanged. Thus the transferred slots must be empty to keep one particle on each side. Only the coefficient $-4/16$ from the table is needed.\par
With $x$ fixed, the position of a single $y$ unit can change within a long interval. Changing two intervals simultaneously would require four distinct $y$ slots, which cannot fit within five consecutive slots. The table therefore contains all required entries. Within an interval a $y$ unit has no occupied slot along its path. The alternating signs give a negative multiplier for a move to the next $y$ slot and a positive multiplier for a move by two $y$ slots. Indeed, the corresponding initial and final states are those of one and two applications of $T_0$, respectively. Likewise, moving the separator by two $x$ slots has the same initial and final states as two applications of $T_1$.\par
Abbreviate $\phi_d=\phi_{d,1}$. When a separator moves by two to exchange lengths $d,d+2$, each particle retains its position measured from the stationary endpoint. Multiplying the overlaps for the two intervals gives\par
\formula{}{
J_{\rm ex}(d)=\left(\sum_{k=1}^{d-1}\phi_d(k)\phi_{d+2}(k)\right)^2 .
}
The diagonal contribution per $y$ unit, including the corrections for adjacent $x,y$ at both ends, is\par
\formula{}{
\tfrac32-2\cos(\pi/d)+\tfrac12\sum_{k=1}^{d-3}\phi_d(k)\phi_d(k+2)-\phi_d(1)^2
     =\tfrac14 e(d)^2-\tfrac12\phi_d(1)^2 .
}
The last equality uses the expectation $4\cos^2(\pi/d)$ of the square of the path adjacency matrix. We conclude that\par
\formula{4}{
\boxed{\displaystyle
 \Pi\widetilde K_4(0,0)\Pi=c_4 I-\tfrac14\,T_{\rm ex},\qquad
 c_4=-\tfrac32 B+\sum_i n_i\{\tfrac14 e(d_i)^2-\tfrac12\phi_{d_i}(1)^2\}.
 }
}
Here $T_{\rm ex}$ exchanges adjacent long intervals whose lengths differ by two, with weight $J_{\rm ex}(d)$. At this stage the exchange includes the physical motion of the separator. The formula remains valid in the presence of short intervals. The sign and coefficient of the off-diagonal term matter because we will take $\nu=-4\tau/L_R$.\par
\chaptertitle{8}{08}{Trace filtering at finite order}{A reflection-symmetric two-state construction}
\topic{C.8.1\quad Restrictions on the orders}
We use $H(t,\xi)$ from \hyperlink{ch5}{C.5, equation (7) for run lengths}. The exponent $l$ of a matrix power may be large, but the available coefficients of $t^k\xi^j$ must satisfy $B>30(k+j)+10$. Thus we cannot simply fix $\xi$ at a small real value and then use high powers. Estimating the required degree in $\xi$ from the total state count $2^N$ would not guarantee that this constraint holds. We first bound the {\bfseries number} of eigenvalues with small real part.\par
Use $p_*,S,g=S^{-p_*}$ from \hyperlink{ch6}{C.6 on the lower bound for singular values}. Assume $|\nu|\le S^8$ and take\par
\formula{}{
L_0=S^{2p_*+6},\qquad S^{2p_*+10}\le b\le 2S^{2p_*+10},
      \qquad b\ \text{even}.
}
Then $B=n+b,\ N\le 5B$. Constants may depend on the fixed $q$. We increase the lower bound on $S$ by a fixed constant as needed. All exponents here are constants independent of the input.\par
For real $\xi\in[S^{-10},2S^{-10}]$, $H_0(\xi)$ is zero on $\Pi$ and has smallest singular value at least $g$ on the complement. Since $\Pi H_1(\xi)\Pi=0$, the second-order matrix of the cluster at zero is\par
\formula{1}{
D_2(\xi)=\Pi H_2(\xi)\Pi-\Pi H_1(\xi)\bar\Pi
                 (H_0(\xi)|_{\bar\Pi})^{-1}\bar\Pi H_1(\xi)\Pi,
 \qquad \bar\Pi=I-\Pi .
}
This follows from \hyperlink{ch3}{C.3, graph formula (2)}. We want the trace of the $m$th power of this matrix continued to $\xi=0$ {\bfseries after compression}.\par
\topic{C.8.2\quad Numerical range and eigenvalue counts}
Set $\rho=B^{-20}$ and take $|t|\le\rho,\ |\xi|\le 8S^{-10}$, allowing both variables to be complex. By \hyperlink{ch5}{C.5, estimate (6) in a holomorphic basis} and \hyperlink{ch7}{C.7, equation (2) for the third-order scalar}, $H$ is holomorphic and satisfies\par
\formula{}{
H=H_0(\xi)+E,\qquad
 \|E\|\le C_1 B^{10}|t|\le \delta,\qquad \delta=g^2/10^5 .
}
The bounds $|\nu|\le S^8$ and $N\le5B$ ensure that $|s|=|t|\sqrt{|\nu|}$ lies in the range of (6). In particular, $\|H\|\le C_2 B$.\par
For a unit vector $u$, write $z=x+\mathrm i y=\langle u,Hu\rangle$ for the corresponding point in the numerical range. Since $L\ge2Q$, $E_*<1/100$, and $|\langle J\rangle|\le4(A+\langle h\rangle)$, we have\par
\formula{2}{
x\ge\langle h\rangle/2-1,\qquad
 |y|\le (1+\max(x,0))/50 .
}
For $v\ge0$, let $r_v$ count the eigenvalues with real part at most $v$, including algebraic multiplicities. Put these eigenvalues first in a Schur decomposition. Applying (2) to the first $r_v$ orthonormal vectors bounds the sum of the expectations of $h$ by $2(v+1)r_v$. Hence\par
\formula{3}{
r_v\le 2\operatorname{rank}\mathbf1_{\{h\le4(v+1)\}}
           \le\exp\{C_3(S+v+1)\log B\}.
}
Indeed, the number of basis words with $h=j$ is at most\par
\formula{}{
N\binom{M}{B-j}\binom{B-1}{j}\binom{M+A-1}{A}
}
We counted the positions of the positive $x$ slots, the distribution of their units, and the distribution of the $y$ units. The first binomial coefficient is $\binom{B+C}{C+j}$, and $A,C\le S$. For small real parts, the resulting upper bound on the logarithm of the count is less than the logarithm of the full dimension. We have assumed no orthogonality of the eigenvectors of a nonnormal matrix.\par
\topic{C.8.3\quad Filtering at real sample points}
Put $\psi(z)=z^2+\mathrm i z/8$ and set\par
\formula{}{
F(z)=z^m e^{-L_0\psi(z)},\qquad
                 R_m(\xi)=[t^{2m}]\operatorname{Tr}F(H(t,\xi))
}
First consider real samples $S^{-10}\le\xi\le2S^{-10}$. On the contour $|z|=g/2$, the resolvent of $H_0$ has norm at most $2/g$. Since $\|E\|\le\delta$, only the target cluster remains inside the contour. Its matrix is $t^2D_2+O(t^3)$, so its contribution to $R_m$ is exactly $\operatorname{Tr}D_2(\xi)^m$. This also holds for $m=0$.\par
For an eigenvalue outside the contour with $x<1/2$, we have $y\le2\delta$. Indeed, if $w$ is the $h>0$ component of a unit right eigenvector, then\par
\formula{}{
\tfrac13\langle w,h w\rangle
 \le\Re\langle w,(H_0-z)w\rangle
 \le \delta\|w\|.
}
Thus $\|w\|\le3\delta$. On $h=0$ the imaginary part of $-\mathrm i\xi^2J$ is nonpositive, and the contribution from $h>0$ has absolute value at most $4\xi^2(A\|w\|^2+\langle w,h w\rangle)\le\delta$. Adding the contribution of $E$ proves the claim.\par
Hence outside the contour,\par
\formula{4}{
\Re\psi(z)=x^2-y^2-y/8\ge
 \begin{cases}
    g^2/5 & x<1/2,\\
    x^2/2 & x\ge1/2 .
 \end{cases}
}
In the first case, if $y\le0$, then $|y|\le3/100$ gives $-y^2-y/8\ge y^2$. If $y>0$, use $|z|\ge g/2$ and $y\le2\delta$. In the second case (2) alone suffices.\par
The trace is the sum of $F$ over the eigenvalues. To count those with $x<1/2$ use (3) with $v=1$. For the bands $j/2\le x<(j+1)/2,\ j\ge1$, use $v=(j+1)/2$. Include the bound $|z|^m\le(C_2B)^m$ and the factor $\rho^{-2m}$ from Cauchy's estimate for extraction of $t^{2m}$. In these bands the exponent contains $-L_0 j^2/8$, which absorbs the growth in $v$ in (3). We obtain the uniform bound\par
\formula{5}{
|R_m(\xi)-\operatorname{Tr}D_2(\xi)^m|
     \le \exp\{O(S\log B)-c L_0 g^2\}
     \le e^{-S^4} .
}
We do not need a holomorphic labeling of individual eigenvalues. The cluster traces inside and outside the contour are separately holomorphic, and on the circle we estimated them using algebraic multiplicities.\par
\topic{C.8.4\quad Obtaining real samples from finitely many traces of powers}
We now compute $R_m$ on the left of (5). For complex $|\xi|\le 8S^{-10}$ we leave the target cluster in the full trace. The same decay holds for $x\ge1/2$, and even for $x<1/2$, (2) gives $\Re\psi\ge-1$. Thus\par
\formula{}{
|R_m(\xi)|\le \exp\{O(S\log B)+L_0\} .
}
Truncate the series in $\xi$ at degree $\lfloor B/100\rfloor$. At the real sample points, the remainder is bounded by $2\cdot 4^{-\lfloor B/100\rfloor}$ times the preceding bound, hence by $e^{-S^4}$. This choice satisfies $B>30(2m+\lfloor B/100\rfloor)+10$.\par
Next use the ordinary power series for the exponential in $F$ through $d_*= \lceil C_4 L_0 B^2\rceil$ terms. On $|z|\le C_2B$ we have $L_0|\psi(z)|\le C_5 L_0 B^2$, so for sufficiently large $C_4$ a factorial lower bound gives a remainder at most $e^{-c d_*}$. Even after multiplication by $2^N$, $(C_2B)^m$, and $\rho^{-2m}$, the error is at most $e^{-S^4}$. The same estimate holds on the circle in $\xi$, so truncating the error to a finite Taylor polynomial in $\xi$ costs at most a constant factor from a geometric series. These two truncations let us evaluate $R_m$ in (5) using the traces of powers supplied by \hyperlink{ch5}{C.5, equation (4) of the second cutting procedure}.\par
\topic{C.8.5\quad Setting $\xi=0$ after compression}
We make no claim that the inverse in (1) exists on the full complement at $\xi=0$. We need it only on an invariant subspace containing the range of $\bar\Pi H_1\Pi$. The operator $T_1$ moves one $x$ unit, and $K_3$ is supported on at most four slots per term. Hence the range lies in the orthogonal sum of the following two subspaces.\par
\point{$\bullet$}{The $h>0$ sector.}
\point{$\bullet$}{The orthogonal complement of $\Pi$ within the $h=0$ sector in which all distances between consecutive separators satisfy $\ell\le R+\max_i |p_i|+2$.}
In the latter sector, if an action through third order changes the final $x$ occupations, it can only move one unit between two adjacent $x$ slots. By \hyperlink{ch5}{C.5, equation (1) for run lengths}, $H_0(\xi)$ preserves this orthogonal sum. Throughout the complex disk $|\xi|\le S^{-5}$, the quadratic form bound on $J$ gives a real part of at least $1/2$ on the first subspace. On the second, if all $a\le1$, then $J=Q=0$ and the \hyperlink{ch6}{single-particle gap estimate in C.6} applies.\par
On the part of the second subspace with some $a\ge2$, each interval satisfies $d\le R+\max_i|p_i|+2+n$. Put $\epsilon=1/(100n)$. For each available mode, we have\par
\formula{}{
e_1(d)\ge(1-\epsilon)\pi^2/R^2,\quad
 e_j(d)\ge 4(1-\epsilon)\pi^2/R^2\quad(j\ge2).
}
For an interval with $a=1$, $L-Q=L$. For $a\ge2$, even using $L-Q\ge L/2$ leaves a bound of $(1+4(a-1))/2\ge 5a/4$ in units of $(1-\epsilon)\pi^2/R^2$. Thus the sum is at least $(n+1/2)(1-\epsilon)\pi^2/R^2$, separated by at least $c/R^2$ from $E_*\le n(1+\epsilon)\pi^2/R^2$. Since $J$ has norm at most $4n$ here, at least half of this lower bound survives the perturbation for $|\xi|\le S^{-5}$.\par
Thus (1) extends holomorphically using only the inverse on this orthogonal sum. Its norm is polynomially bounded in $B$. Since the dimension of $\Pi$ is bounded by the count for $h=0$ in (3),\par
\formula{}{
|\operatorname{Tr}D_2(\xi)^m|\le \exp\{O(S\log B)\}
                       \qquad (|\xi|\le S^{-5}).
}
Take $S^2+1$ equally spaced points in the real interval $[S^{-10},2S^{-10}]$. In Lagrange interpolation to zero, the sum of the absolute values of the weights is at most $(4\mathrm e)^{S^2}$, and the contour formula bounds the remainder by\par
\formula{}{
\exp\{O(S\log B)\}(4S^{-5})^{S^2+1}
}
Thus, even including the errors from (5) and both truncations, we recover $\operatorname{Tr}D_2(0)^m$ to within, for example, $e^{-S^{3/2}}$.\par
{\bfseries Arithmetic precision.} The quantities $d_*,B,S$ and the required bit precision are all polynomially bounded in the original input size. After truncating the exponential, we need powers of order at most $m+2d_*$. We can approximate $\nu,E_*,c_3$ and the scalar $c_4$ used later in polynomial time using $\pi$, square roots, real trigonometric functions, and rational arithmetic. For example, we can use the addition formula and a convergent series for $\arctan$ to compute $\pi$. For $\sqrt\nu$ we compute the value on the specified branch. To budget bits for rounding, it suffices to allow for the logarithm of an upper bound on the sum of absolute values of terms in each power. Bounds on the circles of holomorphy, multiplied by $\rho^{-2m}(8S^{-10})^{-\lfloor B/100\rfloor}$, bound the coefficients in $t,\xi$. For scalar substitutions and binomial expansions, the sum of absolute values is bounded by the product of $2^N$, this coefficient loss, and a polynomial in $B,S,L_0$ raised to the power $O(d_*+m+1)$. Derivatives with respect to the variables satisfy bounds of the same form. Thus polynomially many extra bits suffice to keep the arithmetic error in each sample below $e^{-S^4}$. The same procedure works for every nonnegative $j\le m$.\par
\chaptertitle{9}{09}{Removing the short intervals}{A reflection-symmetric two-state construction}
\topic{C.9.1\quad The matrix from two moves}
From $D_2(0)$ obtained in \hyperlink{ch8}{C.8, \S5 on trace filtering}, subtract the contribution of the \hyperlink{ch7}{fourth-order scalar in C.7, (4)}.\par
\formula{1}{
D_2(0)-\nu c_4 I
       =-\tfrac14\nu T_{\rm ex} +\Pi T_1 \mathcal R T_1\Pi,\quad
      \mathcal R=(E_*-L+Q-h)^{-1}.
}
We take $\mathcal R$ only on the required subspace outside $\Pi$. The terms $h,Q$ of $H_1(0)=-T_1-h+Q$ vanish at both ends. We now verify that the right-hand side of (1) is a sum of terms acting on just two adjacent symbols in the list of intervals.\par
Represent a long interval by its length $d$ and a short interval by $\circ$. When $T_1$ moves the separator between two adjacent intervals, their left and right lengths $\ell,\ell'$ become $\ell+\sigma,\ell'-\sigma$, where $\sigma=\pm1$. The move is forbidden if the slot lost on the shrinking side contains a $y$ unit. Hence the move preserves the $y$ counts. In a long interval the particle retains its coordinate measured from the fixed endpoint, with zero amplitude if it no longer fits. Shrinking a short interval with $\ell=1$ places its separator on top of the neighboring $x$ unit and gives $h=1$. The interval of length zero then has no degrees of freedom, and the growing side gains an empty slot. An enlarged short interval still contains no particle.\par
In the intermediate state each interval has at most one particle, so $Q=0$, and $\mathcal R$ leaves the separator positions fixed. The modes on all untouched intervals remain in their original eigenstates, so their energies cancel in the denominator. To return to the target space after the second $T_1$, we must either move the same separator back or move it farther in the same direction to exchange two long intervals whose lengths differ by two. This follows from the exclusion of unit changes in length in \hyperlink{ch7}{C.7, \S1 on allowed moves}. The same argument applies when separating coincident separators, using the order-preserving matching. For instance, moving out of the doubly occupied position on the opposite side would move two separators by one each and change the outer lengths by one each, which is forbidden.\par
Explicitly, for long intervals put\par
\formula{}{
O(d,h,k)=\sum_{\ell=1}^{\min(d,h)-1}\phi_{d,1}(\ell)\phi_{h,k}(\ell)
}
Let $d,f$ be the initial pair of symbols and $D,F$ the final pair. If both intervals are long, set $d'=d+\sigma,\ f'=f-\sigma$. The two applications of $T_1$ contribute\par
\formula{2}{
\sum_{k=1}^{d'-1}\sum_{l=1}^{f'-1}
 \frac{O(d,d',k)O(D,d',k)O(f,f',l)O(F,f',l)}
      {e(d)+e(f)-e_k(d')-e_l(f')} .
}
For a return, $(D,F)=(d,f)$ and we sum over both directions. For an exchange, $(D,F)=(d+2\sigma,f-2\sigma)=(f,d)$ and only one direction contributes. If either interval is short, only a return is possible. Replace the sum on the short side by one term with energy zero and overlap one. Subtract a further one from the denominator precisely when the short side shrinks. For instance, the diagonal entry for two short intervals is $-2$. This determines all nearest-neighbor entries independently of $b$. When separators coincide, the energy of the shrinking side disappears, and we must also include the cost $h=1$.\par
\topic{C.9.2\quad From the physical ring to a ring of symbols}
Consider the space of cyclic words of length $B=n+b$ with distinguished positions and fixed multiplicities $n_i$ and $b$. Let $D_b$ be the sum of the two-symbol actions above on this space, including the direct exchange coefficient $-\nu J_{\rm ex}(d)/4$. For $0\le j\le m$ we have\par
\formula{3}{
\operatorname{Tr}D_b^j
               =\frac{B}{N}\operatorname{Tr}(D_2(0)-\nu c_4 I)^j .
}
To verify this, consider closed walks. In the physical basis of the target space there are $B$ choices of a separator to mark. There are $N$ possible physical positions for the mark. Once we fix that position, the list of symbols determines the configuration. A diagonal term leaves the physical positions unchanged. An exchange moves just one separator by four physical sites and preserves the order of the separators. Since $j\le m<B$, some separator stays fixed throughout the walk. If the physical configuration returns to its initial state, counting from that fixed separator shows that every mark returns to its original separator. Conversely, if the list of symbols starting at the mark returns to its initial value, all separators have the same physical displacement, which is zero because one stayed fixed. This count works even for words of short period, without taking a quotient by rotations.\par
\topic{C.9.3\quad Polynomial dependence on the number of auxiliary intervals}
{\bfseries Lemma.} For $j\le m$, $\operatorname{Tr}D_b^j$ agrees on $b\ge0$ with a single polynomial of degree at most $n+j$. For small $b$, we define the matrix directly on the ring of symbols by the local rules above. We make no assumptions on the physical spectral gaps there.\par
At $j=0$ the trace is $(n+b)!/(b!\prod_i n_i!)$. For $j>0$, specify the edge used by the two-symbol action at each step, including diagonal steps. The union of used edges consists of $r\le j$ paths. Let $s\le2j$ be their total number of vertices. Since $n>2m$, the paths cannot cover the ring. Fix the cyclic order and lengths of the components, the position of each action within its component, the time order, and the initial symbols in the components. Start the cyclic ordering with the component containing the first step. The number of placements is\par
\formula{}{
B\binom{B-s+r-1}{r-1}
}
There are $B$ choices for the starting position of the first component, and we can distribute the remaining $B-s$ vertices freely among $r$ gaps. An empty gap corresponds to a single unused edge separating two components.\par
Suppose the affected vertices carry $u$ copies of $\circ$ and $a_i$ copies of each long symbol of type $i$. If $a_i\le n_i$, the number of arrangements outside these vertices is\par
\formula{}{
\frac{(B-s)!}{(b-u)!\prod_i(n_i-a_i)!}
        =\frac{\prod_{l=1}^{n-s+u}(b-u+l)}{\prod_i(n_i-a_i)!}.
}
We set the left-hand side to zero for $b<u$. Since $n\ge s$, the right-hand side also vanishes at every such nonnegative integer. The component weights and the closed-walk condition are independent of the exterior. Thus the overall degree is at most $r+n-s+u\le n+j$. This proves polynomiality. The algorithm does not enumerate components or configurations.\par
Take $n+m+1$ consecutive even values of $b$ in the range of \hyperlink{ch8}{C.8, \S1 on trace filtering}. Compute the left-hand side of (3) from the right-hand side and interpolate the polynomial to zero. Subtracting the contribution of $c_4$ uses the lower powers through $j$. Including the scalar binomial expansion, the amplification of sample errors is at most $\exp\{O((n+m)\log B)\}$. Thus the error $e^{-S^{3/2}}$ from \hyperlink{ch8}{C.8, \S5 on trace filtering} gives $\operatorname{Tr}D_0^j$ with error at most, for instance, $2^{-S}$. We can choose $S$ at the outset to include the desired precision.\par
\topic{C.9.4\quad Passing to the chain of lengths}
Set $L_R=6\pi^2/R^4$ and $\nu=-4\tau/L_R$, and multiply $D_0$ by $L_R$. The direct exchange with prefactor $-\nu/4$ becomes $\tau J_{\rm ex}(d)$, and (2) then {\bfseries agrees, including all intermediate modes,} with \hyperlink{ch10}{C.10, \S3, equation (2) for the chain of lengths}. We can now apply C.10, \S\S3--5, and \hyperlink{ch11}{C.11 on recovering the poles}. The argument neither uses direction-dependent actions nor assumes a free coefficient of $Y$ in selecting intervals.\par
The key steps are as follows. For each symbol $(i,a)$ use $d=R+u x_i+a$. Within each group all $a$ have the same parity. Space the integer samples $x_i$ so that lengths from different groups differ by at least three. Replace $\tau$ by $\tau/u$. For the two lowest modes the leading term of the denominator is\par
\formula{}{
L_R\{\sigma(u(x_j-x_i)+b'-a)-1\}
}
Here $b'$ is the coordinate of the partner symbol within its group. Multiplying by $u$ and taking the value at zero leaves only the direct exchange and returns between different groups with $|a-b'|=1$. Interpolating to zero in $1/R$ makes the overlap factors equal to one. The final action has exchange weight $\tau$ for a difference of two within a group and diagonal weight $(a-b')/(x_i-x_j)$ for a difference of one between groups.\par
All physical intervals have integer lengths. Following \hyperlink{ch11}{C.11, \S\S2--6 on recovering the poles}, we recover the result using, in order, the resolvent at one endpoint, Newton interpolation on a two-variable integer grid, interpolation in the positive and negative scale factors $u$, and interpolation in inverse length. The samples there satisfy $|\tau/u|\le m$ and thus $|\nu|\le S^8$. After choosing $R$ for a sample, we choose $S$ to include the required precision, and only then choose $b$ and the orders of the powers. Increasing $S$ does not require raising the lower bound on $R$. To meet the condition $n\ge1000(m+1)$ on the number of long symbols, it suffices to add at least this many inert long symbols in \hyperlink{ch10}{C.10, \S5 on the chain of lengths}. These long symbols have a different role from the short symbol $\circ$ already eliminated here.\par
Thus, for the above action on any fixed number of groups, we obtain traces of powers on open chains of arbitrary length {\bfseries exactly by clearing denominators and rounding}. The next stage is \hyperlink{ch12}{C.12 on selecting cells of lengths two and three}.\par

%% file: segments.tex
\chaptertitle{10}{10}{Length exchanges and poles for adjacent labels}{From interval exchanges to chains with free ends}
\topic{C.10.1\quad The target finite chain}
Take any {\bfseries fixed} number of groups. Each group $i$ has a set $S_i$ of distinct integers of the same parity. The alphabet consists of the symbols $(i,a),\,a\in S_i$. Specify the multiplicity of each symbol. Let $x_i,\tau$ be independent variables.\par
\point{$\bullet$}{Exchange adjacent symbols in the same group with coefficient $\tau$ if $|a-b|=2$.}
\point{$\bullet$}{For adjacent symbols $(i,a),(j,b)$ in different groups with $|a-b|=1$, add the following term to the diagonal.}
\formula{1}{
\frac{a-b}{x_i-x_j}
}
All other contributions vanish.\par
Given the data at the origin for a two-state Hermitian interaction, we compute the traces of powers of this matrix over all words in polynomial bit time. For the $m$th power on a ring, we assume that the length satisfies $B\ge1000(m+1)$. {\bfseries For an open chain we can drop this length constraint.} See \S5.\par
\topic{C.10.2\quad Relation to C.9}
From now on we count only long intervals. Write $B$ for their number, denoted by $n$ in C.9. An interval of length $d$ contains one particle on a path with $d-1$ vertices. Conjugation gave $T_1$ a minus sign, which cancels in a product of two such factors. The direct exchange from the fourth-order term has the following overlap factor.\par
\formula{}{
J(d)=J_{\rm ex}(d)=\left(\sum_{k=1}^{d-1}\phi_{d,1}(k)\phi_{d+2,1}(k)\right)^2
}
The coefficient multiplying this factor is $-\nu/4$. In the next section we multiply $D_0$ of C.9 by $L_R$. Below, $D,F$ denote interval lengths and should be distinguished from the operators that move runs.\par
\topic{C.10.3\quad Intermediate modes}
Set $L_R=6\pi^2/R^4$ and use $\nu=-4\tau/L_R$ in (1) of C.9. The direct exchange in \S2 thus becomes $\tau J(d)$. We now describe the effect of two applications of $T_1$. Let the two initial lengths be $d=R+p,\ f=R+r$, the intermediate lengths $d'=d+\sigma,\ f'=f-\sigma$, and the final lengths $D,F$. For a return, we have $D=d,F=f$, and for an exchange we have $D=d+2\sigma,F=f-2\sigma$. Define\par
\formula{}{
O(d,h,k)=\sum_{l=1}^{\min(d,h)-1}\phi_{d,1}(l)\phi_{h,k}(l).
}
Eliminating the first-order term on the complementary subspace to obtain the second-order block gives the following coefficient from the two intervals.\par
\formula{2}{
L_R \sum_{k=1}^{d'-1}\sum_{l=1}^{f'-1}
 \frac{O(d,d',k)O(D,d',k)O(f,f',l)O(F,f',l)}
 {e(d)+e(f)-e_k(d')-e_l(f')} .
}
We use a consistent convention for the particle coordinates relative to the moving separator, so there is no mixing of signs from the two differently oriented ends. The unchanged intervals share the same lowest modes throughout. For a diagonal return we sum over both values of $\sigma$. For an exchange we use just one.\par
For $k=l=1$ the denominator is\par
\formula{3}{
[e(d)-e(d+\sigma)]-[e(f-\sigma)-e(f)]
 = L_R(\sigma(r-p)-1)\{1+O((|p|+|r|+1)/R)\}.
}
This difference can be written as a double integral. The factor in braces is holomorphic and nonzero for complex $p,r$ of modulus at most $c_0R$, for a sufficiently small absolute constant $c_0>0$. An exchange has $\sigma(r-p)=2$. The diagonal term has a pole at $r=p+\sigma$. If at least one of $k,l$ is 2 or greater, the absolute value of the denominator is bounded below by a constant times $1/R^2$ for small real offsets, so no pole occurs.\par
\topic{C.10.4\quad Substitution for each symbol}
At the integer test points, assign to symbol $(i,a)$ the integer $p=P_i+a$. Choose a grid of integers $P_i$ so that the absolute differences between groups are all at least 3. Exchanges then occur only within groups. Introduce a new variable $\eta$ and formally set\par
\formula{}{
P_i=\eta x_i,\qquad \tau\ \longleftarrow\ \tau/\eta
}
Then multiply the matrix by $\eta$ and set $\eta=0$. Apart from the direct exchange involving $J$, only the $k=l=1$ return term in (2) for different groups with $|a-b|=1$ survives. By (3), the linear term of the denominator gives the sign in (1). At finite $R$, multiply (1) by the ratio of $O(d,d',1)^2 O(f,f',1)^2$ to the factor in braces in (3), evaluated at $r=p+\sigma$. For an exchange, the surviving term is $\tau J(R+\min(a,b))$. Both multiplicative factors are holomorphic in $1/R$ and equal 1 at zero. This follows directly by summing the sines via geometric series or by using product-to-sum identities.\par
We never define the original finite matrix at noninteger lengths. In practice we clear denominators in the traces at positive and negative integer values of the scale factor $\eta$ and interpolate to zero, as described in \hyperlink{ch11}{C.11 on recovering the poles}. Simply taking $R$ large and discarding the excited modes in (2) would fail to give exponential accuracy. We must first extract the pole coefficient and then set $1/R=0$ in the remaining holomorphic function.\par
\topic{C.10.5\quad Finite open chains}
Introduce $b\ge1000(m+1)$ copies of a new symbol that interacts with no other symbol in (1). It suffices to put the new symbol in its own group and choose its integer at least 3 units away from all the others. Let $F$ be the generating function for the traces of $e^{\lambda H}$ on open chains, with a separate variable recording the number of occurrences of each original symbol. The empty chain contributes 1. There are $b$ open chains between successive copies of the new symbol, so multiplying the ring trace by $b/B$ gives the corresponding coefficient of $F^b$. This counts configurations by marking the position of one copy of the new symbol. Truncate at the desired multiplicity of each symbol and at $\lambda^m$, then take the $b$th root with constant term 1 to obtain the trace for any open chain. The alphabet is fixed, and we can choose $b$ to be polynomially bounded.\par
\chaptertitle{11}{11}{The cost of recovering poles from integer lengths}{From interval exchanges to chains with free ends}
\topic{C.11.1\quad The interpolation problem}
Let $U(p,r)$ be the sum in \hyperlink{ch10}{C.10, equation (2) for the intermediate modes}, with the term $k=l=1$ omitted. Solely for the interpolation argument, we drop the exchange condition $r=p+2\sigma$ and define a function of two variables with $D=d+2\sigma,\ F=f-2\sigma$.\par
{\bfseries Lemma.} Consider the integer grid $|p|,|r|\le S$ and suppose that $R$ exceeds a sufficiently large fixed power of $S$. There is a bivariate polynomial that agrees exactly with $U$ on the grid and is bounded in modulus by $R^{O(1)}$ on $|p|,|r|\le R^{1/3}$. The exponent $O(1)$ is independent of $S$. We need never output this polynomial.\par
This bound is important for high-precision interpolation. A small bound on the terms without poles does not by itself guarantee accurate extrapolation beyond the grid.\par
\topic{C.11.2\quad Evaluating just one sum}
Let $h=d'$ and $\alpha=e(d),\beta=e(D)$. Subtracting the eigenvalue equations for matrices whose lengths differ by one gives\par
\formula{}{
O(d,h,k)=(h-d)\frac{\phi_{d,1}(1)\phi_{h,k}(h-1)}{\alpha-e_k(h)} .
}
Indeed, extending the shorter vector by a zero or truncating the longer vector by one entry leaves a discrepancy only in the last component of the equations. Thus, up to a sign and the factor $\phi_{d,1}(1)\phi_{D,1}(1)$, the product $O(d,h,k)O(D,h,k)$ equals\par
\formula{}{
\frac{(2/h)\sin^2(\pi k/h)}
 {(\alpha-e_k(h))(\beta-e_k(h))}.
}
Fix the integer on the $f$ side. Also fix $l$ and put $u=e(d)+e(f)-e_l(f')$. For the sum over $k$ we use the function\par
\formula{}{
G_h(s)=\sum_{k=1}^{h-1}\frac{(2/h)\sin^2(\pi k/h)}{s-e_k(h)}
       =-\frac{\sin((h-1)\theta)}{\sin(h\theta)},\qquad
       2-2\cos\theta=s .
}
The right-hand side is the diagonal entry of the resolvent at one end of the tridiagonal matrix. It follows from the two-term recursion for successive minors. For $l\ge2$ we take the second divided difference of $G_h$ at $\alpha,\beta,u$. For $l=1$ we first subtract the first-mode pole\par
\formula{}{
\frac{(2/h)\sin^2(\pi/h)}{s-e(h)}
}
and then take the second divided difference of the resulting function. In both cases repeated nodes are allowed. By partial fractions, the divided difference produces the reciprocal of the product of the three denominators, giving precisely the sum needed for $U$.\par
Now let $p$ be complex, with $|p|\le c_0 R$ for a sufficiently small constant $c_0$. Substituting $h=R+p+\sigma$ on the right gives a holomorphic extension.\par
\point{$\bullet$}{For $l=1$, each of $h^2\alpha,h^2\beta,h^2u$ equals $\pi^2+O(1/R)$. Measuring $s$ in units of $h^{-2}$, we find that the only pole of $G_h$ in the disk of radius 1 centered at $\pi^2$ is $e(h)$. Indeed, $h\theta=\sqrt{h^2s}+O(R^{-2})$. The residue still has the form given above for complex $h$. The sine in the denominator is uniformly bounded away from zero on the circle. Hence the integral for the divided difference after subtraction is bounded by $R^{O(1)}$.}
\point{$\bullet$}{For $l\ge2$, neighborhoods of $\alpha,\beta$ stay at distance at least a constant times $R^{-3}$ from $e(h)$, and $G_h$ and its required derivatives are polynomially bounded. This follows from $h=d\pm1=D\pm1$ and the identity $\sin(h\pi/d)=\pm\sin(\pi/d)$, with the sign immaterial. The point $u$ lies in a fixed narrow sector about the negative real axis, and $|u|\ge c\,l^2/R^2$. Even for the smallest index $l=2$ there is a gap corresponding to $(4-1-1)\pi^2$. Taking $\theta=i\,2\operatorname{arsinh}(\sqrt{-u}/2)$ gives $\Re(-ih\theta)\ge c' l$. Since $-u$ remains bounded for large $l$, the same estimate holds there. Thus the ratio of hyperbolic sines is uniformly bounded. Each of $\alpha,\beta$ is separated from $u$ by at least a constant times $R^{-2}$. Distinct $\alpha,\beta$ are also separated by a distance of order $R^{-3}$. At a repeated node we use the derivative.}
The overlaps $O$ on the fixed side have absolute value at most 1, and the sum has $O(R)$ terms. Thus for each integer $r$ we have a holomorphic extension in $p$ to a disk of radius $c_0R$ with modulus bounded by $R^{C}$. The same holds with the two sides interchanged. We have made no assumption of a jointly holomorphic extension in the two variables.\par
\topic{C.11.3\quad Newton interpolation on the integer grid}
Take $-S,\ldots,S$ on each axis. The contour integral on the circle of radius $c_0 R$ bounds the $i$th divided difference in $p$ by $2R^C(2/(c_0R))^i$. Taking a further $j$th divided difference in $r$ on the integer grid incurs a factor of at most $2^j$. We can also reverse the order. Hence the absolute values of the bivariate Newton coefficients are bounded by\par
\formula{}{
2R^C(C'/\sqrt R)^{i+j}
}
Here we use the contour integral on the axis corresponding to the larger of $i,j$. The Newton basis elements are bounded by $(2R^{1/3})^{i+j}$ for $|p|,|r|\le R^{1/3}$, so a geometric series bounds the whole polynomial. This proves the lemma. We may simply restrict the polynomial to $r=p$ for the diagonal or to $r=p+2\sigma$ for an exchange.\par
\topic{C.11.4\quad Moving all groups by a common scale factor}
Write $g$ for the number of groups and $q$ for the total number of symbols. Assign distinct integers to the coordinates of $x=(x_1,\ldots,x_g)$, separated pairwise by at least $2\max|a|+4$. The grid required in \S6 allows $|x_i|\le C(m+1)$ and $\tau=0,\ldots,m$. Here and below $C$ denotes a constant depending only on the fixed alphabet and its groups. It may vary from line to line.\par
Use a common scale factor $u$ for all $P_i$, setting $P_i=u x_i$. Replace $\tau$ by $\tau/u$. At all points $u=\pm1,\ldots,\pm s$ the lengths in different groups differ by at least 3, and the differences within each group are as prescribed.\par
After removing the scalar term and multiplying by $L_R$, write the matrix in \hyperlink{ch10}{C.10, \S\S2--3 on the chain of lengths} as $D(u)+(\tau/u)T(u)$. Here $T$ is the direct exchange and $D$ includes all terms from two applications of $T_1$. In $D$, the denominator from the two lowest modes is the product of a nonvanishing holomorphic factor and\par
\formula{}{
u(x_i-x_j)+a-b-\epsilon,\qquad \epsilon=\pm1
}
For distinct groups $i<j$ take the following product over all $a,b,\epsilon$.\par
\formula{}{
Q_x(u)=\prod_{a-b\ne\epsilon}
              \left(1+\frac{u(x_i-x_j)}{a-b-\epsilon}\right)
}
The index set of the product includes all $i<j$ and $a\in S_i,b\in S_j,\epsilon\in\{1,-1\}$ subject to the displayed restriction. We have $Q_x(0)=1$. This product clears the denominators that have no pole at the origin. A factor of $u$ clears any pole at the origin since it is at most simple. Differences within a group never equal $\pm1$. We therefore set\par
\formula{1}{
W_R(u)=\operatorname{Tr}\{Q_x(u)(uD(u)+\tau T(u))\}^{m} .
}
At each integer sample point this is exactly the recovered trace multiplied by $(u Q_x(u))^m$.\par
Set $S=C(s+1)(m+1)$ and replace the excited-mode contribution $U$ by the polynomial of \S3. For the direct exchange factor $J$ and the lowest-mode overlaps, express the sums of products of sines as geometric sums. The length difference is fixed at 1 or 2, and the upper limit of summation is the shorter length minus one. Use $\sin z/z$ as the arguments approach one another. These functions are holomorphic and polynomially bounded for $|p|,|r|<c_0R$. For sufficiently large $R$, the condition $|u|\le R^{1/4}$ implies $|u x_i+a|\le R^{1/3}$. Hence (1) gives samples of a function holomorphic on this disk, with\par
\formula{2}{
|W_R(u)|\le 2^{CB}\,(CBR^C)^m
}
Indeed, the dimension is at most $q^B$, each row has $O(B)$ nonzero entries, and $Q_x$ has fixed degree.\par
At the origin $uU=0$, so (1) gives the finite-$R$ answer of \hyperlink{ch10}{C.10, \S4 on the chain of lengths}, independently of the choice of extension. Even if two lengths coincide off the grid, we leave the transition rules unchanged. We keep the same alphabet and the same matrix positions as at the sample points.\par
\topic{C.11.5\quad Errors in the two interpolation steps}
Take $s$ to be a sufficiently large constant integer multiple of $B+m+3$ and set $R_0=(C_0s)^A$. Here $A,C_0$ are large positive integers determined by the alphabet and its groups, with $A\ge 400(q+2)$. For $R$ use the values\par
\formula{}{
R_j=R_0(1+j/s),\quad j=0,\ldots,s
}
All are integers, and the largest is twice the smallest. Since $K=100+B+\sum (|p|+1)=O((s+1)^2)$, we can satisfy the hypotheses of \hyperlink{ch6}{C.6, \S1 on selecting lengths} at every sample point.\par
{\bfseries First interpolation.} Recover $W_R(0)$ from the $2s$ values at $u=\pm1,\ldots,\pm s$. By (2), the bound for the interpolation remainder from the circle of radius $R^{1/4}$ is\par
\formula{3}{
2^{CB}(CBR^C)^m
                   \left(\frac{2s}{R^{1/4}}\right)^{2s} .
}
For each $\pm j,\ 1\le j\le s$ the absolute value of the Lagrange coefficient at zero is\par
\formula{}{
\frac{(s!)^2}{(s+j)!(s-j)!}\le1 .
}
Thus the sample errors are amplified by a factor of at most $2s$.\par
{\bfseries Second interpolation.} The resulting $W_R(0)$ is a value of a function holomorphic in $1/R$ near the origin. Only the lowest modes and direct exchanges for finitely many fixed offsets remain. For example, at $f=d+\sigma$ the derivative with respect to $f$ of the original denominator in \hyperlink{ch10}{C.10, equation (3) for the chain of lengths} is $e'(d+\sigma)-e'(d)$, which gives $\sigma+O(1/R)$ after division by $L_R$. The sine overlaps all have constant term 1. We can therefore use the bound $2^{CB}\{CB(m+1)\}^m$ on a circle of fixed radius. Interpolating to zero from the $s+1$ values at $1/R_j$ gives the remainder bound\par
\formula{4}{
2^{CB}\{CB(m+1)\}^m(C/R_0)^{s+1}.
}
The sum of the absolute values of the coefficients now satisfies\par
\formula{}{
\sum_{j=0}^s\frac{R_j^s}{\prod_{k\ne j}|R_j-R_k|}
    =\sum_{j=0}^s\frac{(s+j)^s}{j!(s-j)!}
    \le (4\mathrm e)^s .
}
The large integer values of $R$ need not be consecutive.\par
\topic{C.11.6\quad Recovering integers}
Put $\Delta(x)=\prod_{i<j}(x_i-x_j)$. Multiplying the trace of the $m$th power of the target matrix on words by $\Delta(x)^m$ gives a polynomial with integer coefficients. Its degree is at most $(g-1)m$ in each $x_i$ and at most $m$ in $\tau$. Thus, for each $x_i$ we can take $(g-1)m+1$ consecutive integers, leaving the required constant gap between intervals on different axes to meet the conditions of \S4. The magnitude of $\Delta(x)^m$ is at most $2^{O(m\log(m+2))}$. For $g=1$ the empty product is 1.\par
Obtain the integer value at each grid point, then interpolate over the rationals in the usual way. Both the bound (3) multiplied by $(4\mathrm e)^s$ and the bound (4) can be made less than, say, $1/20$ even after multiplying each by $|\Delta(x)|^m$. Indeed, $\log R_0=A\log(C_0s)$, and in the logarithm of (3) the negative term is $-s(\tfrac12 A-2)\log s+O(s)$ while the positive terms are $O(B+m\log B+Am\log(C_0s))$. First fix $A$, then choose $s/(B+m+3)$ and $C_0$ sufficiently large. The same argument applies to (4).\par
Allow a further amplification factor of $2s(4\mathrm e)^s|\Delta(x)|^m$ for rounding errors in $W_R(u)$ at the grid points. A final sample precision of $O(s\log(s+2))$ bits suffices. The number of extra bits needed to compute $Q_x$, subtract the scalar term, and convert the coefficients of powers is also polynomially bounded. In \hyperlink{ch8}{C.8 on recovering the second-order matrix} we need only $|\nu|\le 4m/L_R$. Choose the sample precision so that the amplified sampling error is also less than $1/20$. Together with the two interpolation remainders, this gives an error below $3/20$ in each integer value. Rounding to the nearest integer therefore recovers the value exactly. No error from this stage propagates to the subsequent computation. The number of grid points, the ring lengths, the required exponents, and the bit lengths are all polynomially bounded in $B,m$.\par
\topic{C.11.7\quad The effect of stopping interpolation too early}
On an open chain take one copy of each symbol from the two groups $\{-1,1\}$ and $\{0\}$. Set $x=(4,0)$ and $\tau=1$,
and multiply the matrix by the discriminant factor $\Delta(x)=4$.
The two words with 0 in the middle have eigenvalue 0. The other four split into two blocks according to whether 0 is at the left or right end.
The blocks are $\left(\begin{smallmatrix}-1&4\\4&1\end{smallmatrix}\right)$ and the matrix obtained by interchanging its two basis vectors.
Each block squares to $17I$, so the fourth-power trace is $4\cdot17^2=1156$.

To illustrate the errors, we use smaller group separations and shorter lengths than the uniform sufficient conditions in \S\S4--5 prescribe.
Keeping all intermediate modes, we interpolate to the origin from $u=\pm1,\ldots,\pm h$ for each $R=240,264,\ldots,480$
and then interpolate in $1/R$. A calculation with 88 decimal digits gives the following results.
\begingroup\small\setlength{\arraycolsep}{4pt}
\[
 \begin{array}{l|rrrrr}
 h&12&14&16&18&20\\
 \text{Nearest integer}&-24543&1154&1156&1156&1156\\
 \text{Absolute error before rounding}&2.57\,10^4&2.12&4.88\,10^{-10}&9.55\,10^{-12}&1.40\,10^{-13}
 \end{array}
\]
\endgroup
On a different grid $R=256,288,\ldots,512$, the error at $h=20$ was $2.59\,10^{-15}$.
In the second interpolation on the first grid, the sum of the absolute values of the weights reaches $2.56\,10^8$.
A small error in each sample gives no guarantee of recovering the final integer, which is why \S6 bounds the combined error of the two steps.
\chaptertitle{12}{12}{Cells of lengths 2 and 3}{From interval exchanges to chains with free ends}
\topic{C.12.1\quad Prescribing the period}
Fix any even integer $P\ge6$ and take indices modulo $P$. Let $s<t$ be integers. For a chain of length $t-s$ use the two end symbols $A,B$ and groups $U_i,V_i$. The target {\bfseries sequence of groups} is\par
\formula{1}{
A\ V_s\ U_{s+1}\ V_{s+1}\ U_{s+2}\cdots U_t\ V_t\ B .
}
Here $U$ denotes a two-letter cell and $V$ a three-letter cell. In each case there are two possible integer labels, given for signs $a=\pm1$ by\par
\formula{}{
U_i:\ 1+a,\qquad V_i:\ a.
}
Each $U_i$ contains one letter of each sign. Each $V_i$ contains one letter of sign $b_i=(-1)^i$ and two of the opposite sign. We call $b_i$ the minority sign. The ends $A,B$ each consist of a single letter, with integers $1-b_s,\ 1-b_t$, respectively. Each belongs to its own group. We compute the required total multiplicity of each letter from (1).\par
Write $w$ for the exchange coefficient in \hyperlink{ch10}{the symbol chain of C.10}. Only opposite signs in the same group can be exchanged. Two adjacent groups contribute to the diagonal only when one is $U$ or an end and the other is $V$. Initially take the arguments $x_D$ of the groups to be independent. On the corresponding edge $e$ use\par
\formula{2}{
r_e=x_U-x_V,\qquad J_e=1/r_e,\qquad
 J_e\,f(\sigma,\rho),\quad
 f=\begin{pmatrix}1&0\\-1&1\end{pmatrix}
}
The rows are indexed by the $U$ sign $\sigma$ and the columns by the $V$ sign $\rho$, both in the order $+,-$. For an end use the corresponding row. Reversing the order of the neighbors changes nothing. Equation (2) follows because the differences between the two integers are $1,-1,3$.\par
Write $c_e$ for the multiplicity of each adjacent pair of groups in (1). At $w=0$ select the cluster with eigenvalue\par
\formula{}{
E=\sum_e c_e J_e
}
The pole $x_U=x_V$ unique to each $J_e$ identifies its coefficient. This prescription alone allows cells of the same group to have different lengths and admits zero or negative contributions. We therefore also use the following sum.\par
\topic{C.12.2\quad Giving a group several names}
Make five distinct copies of each group $U_i$ and seven of each $V_i$. Give all copies of a group the same integers and the same argument. There is already no diagonal interaction between copies of the same type. Since the denominator $x_i-x_j$ occurs only between opposite parities, this substitution is regular. Exchanges are allowed only within a single copy.\par
Let $\zeta_d$ be a primitive $d$th root of unity. For copy $l=0,\ldots,d-1$ count each letter just once with the following weight.\par
\point{$\bullet$}{For a copy of $U_i$, use $\zeta_5^l$ for the positive sign and $\zeta_5^{-l}$ for the negative sign.}
\point{$\bullet$}{For a copy of $V_i$, use $\zeta_7^{2l}$ for the minority sign and $\zeta_7^{-l}$ for the majority sign.}
Sum over all multiplicities in the copies, keeping the prescribed totals fixed. The multiplicities determine the weights. Since the number of variables is fixed, the sum takes polynomially many operations. Interpret this sum in terms of the closed walks in the trace. Take the edges used at least once for an exchange and consider the connected components they form, counting each isolated site as a component. Exchanges leave the copy labels in place, so a single copy label must apply throughout each component. Distinct adjacent components may use the same copy.\par
For a component to give a nonzero sum, the difference between the positive and negative counts in $U$ must be a multiple of 5, and twice the minority count minus the majority count in $V$ must be a multiple of 7. A $U$ component has minimum length 2, attained with one of each sign. A $V$ component has minimum length 3, attained with one minority and two majority letters. The corresponding weights at these minima are 5 and 7.\par
\topic{C.12.3\quad Walks visiting a zeroth-order eigenvalue}
We make explicit how to interpret closed walks when using the zeroth-order projection. To compute the partial trace around $E$ for $H(w)=H_0+wT$, we can expand $(z-H(w))^{-1}$ in $w$ in a contour integral. In the diagonal basis, the factors attached to a walk are $(z-E')^{-1}$ at each vertex visited, the exchange coefficients, and the value of the inserted polynomial. A walk that never visits a vertex with eigenvalue $E$ has zero residue. In the actual computation we obtain the same partial trace by Hermite interpolation at all candidate values $E'$. We use a polynomial with value 1 at $E$ and 0 elsewhere, with all positive-order derivatives through the required order in $w$ vanishing at these nodes. Each $E'$ is given by differences of counts for a fixed number of edge types, so the number of candidates is polynomially bounded.\par
Let $K$ be the number of cells in (1), including the ends. The minimum component lengths and total counts give at most $K$ components for any walk surviving the sum over copies. Each component lies in one group, so at most $K-1$ boundaries can contribute to (2). On a visit to $E$, however, the sum of the entries of $f$ used at the boundaries is exactly $K-1$. Thus equality must hold throughout. Each component has minimum length and the prescribed composition, and each boundary joins a prescribed group pair with matching signs. The end symbols have prescribed degree one, so they occupy the two ends of the chain. Fix the orientation from $A$ to $B$ and divide by 2, since reversal gives a bijection between the two orientations for both matrices and walks.\par
At this point we obtain all sequences with {\bfseries the same counts of unordered adjacent group pairs} as in (1). Their order need not yet follow (1).\par
\topic{C.12.4\quad Inclusion--exclusion over the edges used}
The components above coincide with the cells if and only if every internal edge of each cell has been used at least once. Thus, after division by $5^{\#U}7^{\#V}$, the partial trace is exactly the sum obtained as follows.\par
\point{1}{Choose an allowed group sequence. Fix the composition of each cell and dispense with the copies.}
\point{2}{Assign $\eta_e\in\{0,1\}$ to each internal edge and replace the exchange coefficient $w$ by $\eta_e w$. Sum the partial traces for the cluster at $E$ with sign $(-1)^{\#\{\eta_e=0\}}$.}
\point{3}{Sum over all group sequences.}
Indeed, if even one edge is unused, the terms for its two values of $\eta$ cancel. We never enumerate the terms of this sum in the subsequent computation. Since the identity holds for the partial trace of any polynomial, it also applies to subtracting a scalar, dividing by $w$, and projecting onto the next cluster. We must wait until the second-order analysis is complete before setting $\eta_e=1$.\par
\chaptertitle{13}{13}{Second-order weights and independence}{From interval exchanges to chains with free ends}
\topic{C.13.1\quad Variables}
Consider the cluster at $E$ selected in \hyperlink{ch12}{C.12 on cells}. The possible neighbors of $U_i$ are $V_{i-1}$ and $V_i$. Let $p_i$ denote $r_e$ for the neighbor with minority sign $+$, and $m_i$ denote $r_e$ for the one with minority sign $-$. Starting from $U_i$, write $\pi(i)$ for the index of the next $U$ in the intended sequence across the $+$ side and $\mu(i)$ for its counterpart across the $-$ side. Each permutation is a product of transpositions. The necessary and sufficient condition for realizing $(p_i,m_i)$ as $x_U-x_V$ is\par
\formula{1}{
\ell=\sum_i(-1)^i(p_i-m_i)=0 .
}
Indeed, this is the condition that $x$ return to its initial value after one period, and we can solve successively along the period. Match the edges at the special ends $A,B$ to the same $r$ by treating $A$ as the $U_s$ side and $B$ as the $U_{t+1}$ side. We call these the {\bfseries indices assigned to the ends}. Specify the two ends using the independent variables before the substitution in this section.\par
For each $U_i$ define\par
\formula{2}{
D_{0i}=\frac{p_i m_i}{m_i+2p_i},\qquad
 D_{1i}=\frac{p_i m_i}{2m_i+p_i},\qquad
 h_i=D_{1i}-D_{0i}+\frac{p_i-m_i}{2}
        -\frac{p_{\pi(i)}}{2}-m_{\mu(i)} .
}
We want $h_i=0$. Starting in \S3 we prove the independence needed for these equations and explain their role.\par
\topic{C.13.2\quad First and second orders}
Start in a state with matching signs across every boundary. Each internal exchange necessarily creates a mismatch at one or both incident boundaries. Thus the first-order compression vanishes. Two exchanges cannot reach a different matching state. Indeed, reversing the orientation of a $U$ requires changing the $V$ cells on both sides as well, which takes at least three exchanges. If no $U$ changes, the signs at the ends of each $V$ and its composition determine its original state uniquely. The second-order matrix on the cluster is diagonal.\par
We say that the sequence {\itshape backtracks} at a $U$ or $V$ if its two neighbors have the same index. In the absence of backtracking at $U_i$, the two neighboring $V$ cells have opposite minority signs. The signs at the two boundaries are then either both minority signs of the respective neighbors or both majority signs. Set $n=1$ in the first case and $n=0$ in the second. The ends have $n=0$. Even at a $U$ where the sequence backtracks, we can determine minority status at each boundary separately.\par
For an edge $e$ on the $+$ side put $a_e=1$, and on the $-$ side put $a_e=2$. Set $b_e=3-a_e$, distinguished by its subscript from the minority sign $b_i$ of a $V$ cell. Changing just one side of a boundary gives a denominator determined by the difference of the entries of $f$ in C.12 (2). If only $U$ moves, the denominator is $a_e/r_e$ on the majority side and $b_e/r_e$ on the minority side. If only $V$ moves, these are reversed, giving $b_e/r_e$ on the majority side and $a_e/r_e$ on the minority side. Hence an exchange followed by its reverse contributes as follows. Disabling that exchange gives zero in each case.\par
\point{$\bullet$}{With no backtrack at $U_i$, the exchange contributes $D_{ni}$, the reciprocal of the sum of the two boundary denominators.}
\point{$\bullet$}{With a backtrack at $U_i$, the two neighboring $V$ cells have the same type. One boundary is on the minority side and the other on the majority side, giving $r_e/3$.}
\point{$\bullet$}{An exchange between one end of a $V$ cell and its middle contributes $r_e/a_e$ if that end has the minority sign, and $r_e/b_e$ if both ends have the majority sign. If the opposite end has the minority sign, this exchange is impossible.}
Now assume there are no backtracks and all exchanges are enabled. Let $K_0$ denote the second-order value when every $n=0$. The general second-order value is\par
\formula{}{
K_0+\sum_{U\ {\rm positions}}h_i\, n .
}
Indeed, setting $n=1$ changes the contribution of the exchange and its reverse in that $U$. In each of the two adjacent $V$ cells the contribution on the near side changes from $r_e/b_e$ to $r_e/a_e$, and the contribution on the far side disappears. Each $V$ contains only one minority sign, so two adjacent positions cannot both have $n=1$. The changes therefore add.\par
\topic{C.13.3\quad Independence for testing equality}
\formula{}{
p=\frac{-17+\sqrt{193}}8 .
}
At $p_i=p,\ m_i=1$, both (1) and $h_i=0$ hold. Indeed, $D_1-D_0=p(p-1)/((2p+1)(p+2))=3/2$ is equivalent to $4p^2+17p+6=0$. We use solutions of (1) and $h_i=0$ near this point.\par
{\bfseries Lemma.} At this point the differentials of (1) and all the $h_i$ are linearly independent. Consider the following functions on the solution set.\par
\formula{}{
\{\,D_{0i},p_i,m_i:\ i\bmod P\,\}
}
Their only linear relations with constant coefficients are multiples of (1). Taylor coefficients through degree three in local coordinates on the solution set suffice to test this assertion.\par
{\itshape Proof.} Put $f(a,b)=D_1(a,b)-D_0(a,b)+(a-b)/2$ and $u=\partial_a f(p,1)$. Writing $(\dot p_i,\dot m_i)=(p t_i+z_i,t_i)$ gives the differential of $h$ as\par
\formula{3}{
\dot h_i=\tfrac p2(t_i-t_{\pi(i)})+(t_i-t_{\mu(i)})
                         +u z_i-z_{\pi(i)}/2 .
}
The matrix acting on $t$ is the Laplacian of an even cycle with alternating weights $p/2,1$. Its kernel consists only of constant vectors. Indeed, a constant flow gives a total difference around the cycle equal to $P(2/p+1)/2$ times the flow, so the flow must vanish. Thus the image is the entire subspace of vectors with zero sum. Since $u-1/2\ne0$, the condition on $z$ for $\dot h=0$ to be solvable is that its entries sum to zero. Taking the alternating sum in (3) also gives\par
\formula{}{
(p+2)\sum_i(-1)^it_i+(u+1/2)\sum_i(-1)^i z_i=0 .
}
Hence $\dot\ell=0$ is equivalent to $\sum_i(-1)^i z_i=0$. Here we used $1-(p-1)(u+1/2)/(p+2)\ne0$. Both nonvanishing conditions follow from $f(a,1)=a(a-1)/((2a+1)(a+2))+(a-1)/2$, for example by using $-0.389<p<-0.388,\ -20<u<-18$. The differential thus has rank $P+1$. In the tangent space, $z$ ranges over all vectors whose entries sum to zero separately on the even and odd indices.\par
Now suppose that the sum of $\sum_i A_i D_{0i}$ and a linear form in $p_i,m_i$ vanishes through degree three on the solution set. By the differential calculation, we can subtract $\sum_i L_i h_i+L\ell$ so that the first differential vanishes on the entire ambient space. Evaluating the second differential of the remaining function on the tangent space gives\par
\formula{4}{
\sum_i\{A_i D_0''(p,1)-L_i f''(p,1)\}\,z_i^2=0 .
}
Primes denote derivatives in the first argument, and we have used homogeneity of degree one. Each parity contains at least three indices, so the $z_i^2$ are linearly independent on the corresponding zero-sum subspace. Indeed, placing $1,-1$ at two indices shows that each pair of coefficients sums to zero. All coefficients in braces in (4) therefore vanish, and the second differential of the remaining function vanishes on the entire ambient space as well.\par
At third order the same argument replaces the derivatives in braces by third derivatives and $z_i^2$ by $z_i^3$. The first and second differentials vanish, so the curvature of the solution set contributes nothing. For a function homogeneous of degree one, the coefficient of $t_i z_i^2$ in the cubic term is proportional to the corresponding expression in braces in (4) and hence also vanishes. The $z_i^3$ are linearly independent too. Placing $1,-1$ at two indices forces all coefficients to be equal, and placing $1,1,-2$ at three indices forces their common value to vanish. But for $D_0(a,1)=a/(1+2a)$ and $D_1(a,1)=a/(2+a)$ the ratios of the third derivative to the second are $-3/(p+1/2)$ and $-3/(p+2)$, respectively, which are distinct. Hence $A_i=L_i=0$. The remaining linear form is a multiple of (1).\par
{\bfseries Computation.} For example, choose $P-1$ free local coordinates and compute the others through degree three by an implicit-function calculation of constant order. A fixed field containing $\sqrt{193}$ suffices. Apart from equality testing, we need no high-precision approximations to these solutions. Even when later operations require higher orders, every nonzero difference is detected by degree three. To find a generic line on which finitely many nonzero differences remain nonzero, we can search a grid in a fixed number of coordinates. The number of trials is polynomial in the number of differences. A nonsingular submatrix of the Jacobian lets us solve for the formal series along this same line order by order in polynomial time. The solutions are holomorphic branches of fixed algebraic equations. For example, clear denominators and expand the implicit recursion into trees. Each coefficient is a sum of products in which the number of factors grows at most linearly with the order. The bit lengths are therefore polynomially bounded as well.\par
\topic{C.13.4\quad Sequences retained at second order}
On the solution set of $h_i=0$, select the cluster whose second-order value equals $K_0$. By \S3, each coefficient of $D_{0i}$ must first have the correct value. Equation (2) lets us rewrite $D_{1i}$ as $D_{0i}$ plus a linear form in $r$. Only a $U_i$ with no backtrack and with its internal exchange enabled contributes 1 to this coefficient. Thus every $U$ satisfies both conditions. It remains to consider backtracks at $V$ and the status of exchanges within $V$.\par
Let $N_i$ count the occurrences of $U_i$ with $n=1$. The ends are counted with their assigned indices but add nothing since they have $n=0$. Consider one type $V_j$ and the side incident to index $i$. Let $i'$ be the other index that should be incident to the same $V_j$. Denote by $L_{i,j}$ the number of times the $U$ actually on the opposite side of $V_j$ has $n=1$, preventing the exchange on the side under consideration. Even for a backtrack to the same index, count the actual opposite side. Let $d_{i,j}$ be the coefficient of $r_e$ in the contribution lost by disabling otherwise possible exchanges. This is a nonnegative sum of terms $1/a_e$ or $1/b_e$.\par
By (2), the coefficient of $r_e$ in the second-order value minus $K_0$ is\par
\formula{5}{
\frac{N_{i'}-L_{i,j}}{b_e}-d_{i,j} .
}
Indeed, the $N_i$ changes to minority status on side $i$ each add $1/a_e-1/b_e$, while $D_1-D_0$ contributes the opposite amount together with compensation for what should be lost on the opposite side. The same calculation works at an end because $r_e$ has the value for its assigned index.\par
By \S3 the coefficients in (5) must together give a multiple of (1). For each $V_j$ the two coefficients in (1) sum to zero. Also, $L_{i,j}+L_{i',j}=N_i+N_{i'}$ and $b_e$ has the same value on both sides. Hence all $d_{i,j}$ vanish. In other words, {\bfseries every edge on which an exchange is actually possible is enabled}. At this stage $\eta$ can take either value only on edges where the minority sign at the opposite end precludes an exchange. We have yet to rule out backtracks for which (5) gives a multiple of (1).\par
\chaptertitle{14}{14}{Flips when both neighbors are empty}{From interval exchanges to chains with free ends}
\topic{C.14.1\quad The target}
Fix an even integer $P\ge6$ and let $s<t$ be integers. Use as a basis the sequences $n_i=0,1$ on sites $s+1,\ldots,t$ with no adjacent ones. Let $P_i$ be the projector onto $n_i=0$ and $X_i$ the flip. Outside the ends set $P_s=P_{t+1}=1$. We obtain the matrix\par
\formula{1}{
H_{\rm c}=\sum_{i=s+1}^t
       \{P_{i-1}X_iP_{i+1}+\xi_{i\bmod P} n_i\}.
}
A flip is allowed exactly when both neighbors are zero. The $\xi_j$ are independent variables. From the two-state data at the origin we can compute the traces of powers of this open-chain matrix in polynomial time.\par
\topic{C.14.2\quad Three exchanges}
Use the cluster selected at $K_0$ in \hyperlink{ch13}{C.13, \S4 on the second-order selection}. Block diagonalization for the cluster at $E$, using denominators from different zeroth-order values, gives a vanishing first-order matrix and a diagonal second-order matrix. Hence after selecting the second-order cluster we obtain the third-order matrix simply by compressing the third-order term. No third-order terms pass through the zeroth-order cluster at an intermediate step, since the first-order compression vanishes.\par
Reversing the orientation of a $U_i$ requires at least one exchange inside it and one in each of the two adjacent $V$ cells. Changing two or more $U$ cells takes more than three exchanges. If no $U$ changes, every cell returns to its original state. The number of adjacent exchanges of opposite signs must then be even, so there is no third-order diagonal term.\par
Flipping $n$ at one position requires that both neighboring $U$ cells have $n=0$. Suppose the sequence backtracks at neither neighboring $V$. For $0\to1$, denote the denominators at the left and right boundaries when only $U$ changes by $a,b$, respectively, and those when only $V$ changes by $c,d$. The two orderings that move $U$ first contribute $(1/a+1/b)/(a+b)$, and the two that move it last contribute $(1/c+1/d)/(c+d)$. Including the two that move it in the middle gives\par
\formula{2}{
\frac1{ab}+\frac1{cd}+\frac1{cb}+\frac1{da}
 =\left(\frac1a+\frac1c\right)\left(\frac1b+\frac1d\right)
 =\frac94 p_i m_i=:g_i .
}
This is the value whenever all three required exchanges are enabled. The reverse flip gives the same value.\par
If the sequence backtracks at either $V$, however, the flip changes the coefficients involving $N_{i'}-L_{i,j}$ in \hyperlink{ch13}{C.13, equation (5)} on that side. The increment expected on the opposite side disagrees with the actual loss of an exchange on the side with the same index. The two changed components are nonzero with opposite signs. Contributions from the other $V$ cannot cancel them. The change affects at most two $V$ types and thus cannot be a multiple of \hyperlink{ch13}{C.13, equation (1)}, which involves the entire period. This contradicts the requirement that the initial and final states both have second-order value $K_0$. Hence {\bfseries a $U$ next to a backtrack never flips}. This test includes the indices of the special ends.\par
\topic{C.14.3\quad Freely adjustable fields}
First recover the coefficients in $w$ as rational functions of independent variables $x$. After selecting the cluster at $E$, take a solution $r^*$ from \hyperlink{ch13}{C.13, \S3 on the weights} and set\par
\formula{}{
r=r^*+w\,\dot r,\qquad \ell(\dot r)=0
}
To account for the dependence of $E$ on the parameters, subtract $E(r)$ at the outset. Next divide by $w^2$ and subtract $K_0(r)$ as well. For the states already selected at second order, the residual in \hyperlink{ch13}{C.13, equation (5)} is a multiple of $\ell$ in equation (1) of C.13. It therefore continues to vanish along $\ell=0$. Thus the diagonal at the next order is\par
\formula{}{
\sum_{\text{all }U_i} (\mathrm d h_i)(\dot r)\ n .
}
This realizes the independent fields required in (1), since \hyperlink{ch13}{C.13, \S3} established full rank of the differential.\par
Once we have extracted the terms through third order, we can specialize just the surviving coefficients back to $p_i=p,\ m_i=1$ while retaining the results of the cluster equality tests. All values in (2) then equal $g=9p/4\ne0$. Prescribe the differentials to be $g\xi_i$ and divide this matrix by $g$. Equivalently, we may take the constant term of a formal series. For zeroth-order denominators, first restrict to words consisting only of the group pairs needed in the arrangement (1) of C.12. The denominator for a boundary mismatch is then a sum of $1/p$ and 1 with nonnegative integer coefficients. These sums are nonzero since $p$ is irrational. For other denominators that may occur in higher-order projections, use the procedure of \S6.\par
\topic{C.14.4\quad Walks in which every position is empty at least once}
Carry out the inclusion--exclusion of \hyperlink{ch12}{C.12, \S4 on cells} to completion. Fix a closed walk in the trace of a power of the third-order matrix. Include walks using only diagonal entries and, for the zeroth power, the initial state alone.\par
If a $U$ remains at $n=1$ throughout, the internal exchange at the far end of a neighboring $V$ is always impossible. Switching $\eta$ on that edge between 0 and 1 leaves the second-order value, the flips used by the walk, and its third-order diagonal entries unchanged. Inclusion--exclusion therefore cancels this walk. Conversely, if each $U$ has $n=0$ at least once, each edge of each $V$ permits an exchange at least once. Thus \hyperlink{ch13}{C.13, \S4 on the second-order selection} forces $\eta=1$. All $U$ exchanges are already enabled. In this case the inclusion--exclusion weight is 1.\par
Consequently each $U$ adjacent to a backtrack remains zero. Under this condition the residuals in C.13 (5) vanish individually in every state. Neither neighbor of a backtrack adds anything to $N$ or $L$. Thus all the flips permitted by (1) occur at the remaining positions, and the diagonal is as prescribed.\par
\topic{C.14.5\quad Subtracting backtracks}
Let $F(s,t)$ be the series obtained from the trace of $e^{z H_{\rm c}}$ for (1) by restricting to walks in which {\bfseries every position is empty at least once}. The empty interval has value 1. Compute the series in order of increasing length for each starting phase.\par
For the target order of \hyperlink{ch12}{C.12, equation (1) on cells}, if there are no backtracks even when the assigned end indices are included, the resulting series is $F(s,t)$. Indeed, the left end $A$ has the role of $U_s$, and the next cell $V_s$ is prescribed. Without backtracking the only possible successor is $U_{s+1}$, and similarly thereafter. Thus fixing the orientation gives a unique sequence. This argument holds even when $V_s,V_t$ have the same type.\par
If there is any backtrack, at least one adjacent $U$ remains zero throughout. Removing all such positions splits the chain into shorter open intervals. Each is a contiguous part of the intended periodic sequence or its reversal. Read a reversed part from the other end. There is no interaction across a fixed zero. The contribution to the exponential series is the product of the series $F$ for these intervals. Indeed, the binomial coefficients counting time interleavings of the walks on the different parts cancel the factorials, and the condition of becoming empty applies independently to each part.\par
We can compute the total contribution of all sequences with backtracks in polynomial time. Read one group at a time from the left. Record the number of uses of each group pair, the last two groups, whether a backtrack has occurred, and the starting type, orientation, and length of the unfinished interval. Forbid backtracks at $U$. On detecting a backtrack at $V$, remove both neighboring $U$ cells and multiply by the value of the shorter interval just completed. For example, decide whether to keep the preceding $U$ only after reading the group that follows its right neighbor $V$. Remove each position at most once. At the final step use the prescribed end in the test as well. The number of entries in a record is a constant determined by the period. Add the contributions with identical records, using $F$ truncated to the required order. Subtracting this sum gives the desired $F(s,t)$.\par
Finally restore the set of positions occupied throughout. They form an independent set, and their neighbors are always zero. Multiply by $e^{z\xi_i}$ for each position in the set and by $F$ for each remaining open interval. A recursion choosing the permanently occupied positions from the left computes this sum. For example, choose the first such position $j$. Use $F$ for the interval to its left excluding $j-1$, and apply the same recursion to the interval to its right excluding $j+1$. Add $F$ for the entire interval in the case of no permanently occupied position. This gives the full trace of the exponential of (1) with the restriction on walks removed.\par
\topic{C.14.6\quad Polynomial cost}
\point{$\bullet$}{For powers through order $m$, recover both the coefficients in $w$ and the matrix powers in the exponential on the zeroth-order cluster. The first-order term vanishes there. After obtaining partial traces of powers of $(H(w)-E)/w^2$, use Hermite interpolation again on the candidate second-order values to select the cluster at $K_0$. The constant term in the $m$th power of $(H(w)-E-w^2 K_0)/w^3$ gives the corresponding power of the third-order matrix. For the second-order cluster we need terms through degree $m$ in $w$. For a power $j$ used there, including powers needed for the interpolation, degree $2j+m$ in the first cluster suffices.}
\point{$\bullet$}{Before specializing the coefficients of \S2, the candidate second-order values are sums of the finitely many types of local values in \hyperlink{ch13}{C.13, \S2 on the weights}. We may enumerate all count tables, even unrealizable ones. Merge equal values. Since the degrees and numbers of factors are polynomially bounded, rational expressions in the independent variables can be handled by multiplying by polynomially bounded powers of polynomially many candidate differences and local denominators. The number of variables is fixed.}
\point{$\bullet$}{Specialize $r$ immediately after extracting the cluster at $E$. If an apparent denominator vanishes, approach from a generic point using an auxiliary variable, then take the constant term. The argument for mismatch denominators in \S3 and the representation of the surviving clusters in \hyperlink{ch12}{C.12, \S4 on cells} exclude any genuine pole. The degrees of the numerator and denominator bound the order needed in the auxiliary variable. For the second-order cluster, choose a generic line in the local coordinates of \hyperlink{ch13}{C.13, \S3 on the weights}. Each nonzero difference then has leading degree at most three. The total loss of orders in all interpolation divisions is polynomially bounded. Only rational arithmetic and field extensions of fixed degree are needed.}
\point{$\bullet$}{The number of tables used by the interval recursions is polynomial in the interval length. Factorials clear the denominators of each coefficient of the truncated exponential series, and counting words and walks gives polynomial bounds on coefficient bit lengths. The traces of powers of (1) are polynomials with integer coefficients. None of these computations enumerates the exponentially many words or assignments of $\eta$.}
\chaptertitle{15}{15}{Open Ising chains of arbitrary period}{From interval exchanges to chains with free ends}
In \hyperlink{ch14}{C.14 on conditional flips} we can use dedicated groups $A,B$ for the two ends. This freedom lets us cut an Ising chain of any fixed period at arbitrary positions while correcting the fields at the ends. It also simplifies mode selection in a repeating chain.\par
\topic{C.15.1\quad Additional fields at the two ends}
In \hyperlink{ch14}{C.14, equation (1) for conditional flips}, in addition to the periodic fields $\xi_i$ we can use independent fields $\xi_L n_{s+1},\xi_R n_t$ at the first and last positions. For length one, use their sum.\par
{\itshape Proof.} In the substitution $r=r^*+w\,\dot r$, set the constant terms of the two $r$ values on the edges incident to $A,B$ according to the assigned end indices. Add independent values $l,r'$, respectively, at first order only. Subtract $E(r),K_0(r)$ with these new end specifications as well. The clusters through second order remain unchanged. The sign on the side of $V_s$ facing the end is always the majority sign. The internal exchange on that side contributes $r_e/b_e$ if the neighboring $U$ has $n=0$ and is impossible if $n=1$, in \hyperlink{ch13}{the notation for weights in C.13}. Hence after subtracting $K_0(r)$ the third-order residual on the left is $-l n/b_e$, with an analogous expression on the right. Regardless of the index of the end $U$, the cell $V_s$ adjacent to the left end is prescribed. Here $n$ is the occupancy of the actual neighboring $U$. Walks with $n$ always equal to 1 still cancel since the exchange at the opposite end remains unavailable. This gives two independent fields.\par
When splitting the chain into shorter intervals, retain an extra end field only on an interval that still contains its position. Interchange left and right upon reversal. The bivariate polynomials computed for the shorter chains suffice for this calculation as well.\par
\topic{C.15.2\quad General free ends}
For a chain of the desired length $L$, represent each position by a pair $L_i,R_i$, placing one $S_i$ in each gap between pairs and nowhere else. Give the flips a first-order perturbation coefficient $w$ and use the leading term\par
\formula{}{
\sum_{i=1}^L a_i(n_{L_i}+n_{R_i})-\sum_{i=1}^{L-1}C_i n_{S_i}
}
Let $a_i,C_i$ be positive independent periodic variables. For an odd period $p$ we may prescribe period $6p$ for the flip chain. The second-order effective matrix for the top cluster is\par
\formula{}{
\sum_{i=1}^L \frac{1+X_i}{a_i}
 +\sum_{i=1}^{L-1} \frac{(1+Z_i)(1-Z_{i+1})}{4C_i}
 +\sum_{i=1}^L b_i Z_i+\text{end corrections} .
}
Place $b_i Z_i$ at second order in the original chain with periodic $b_i$. By \S1 we can add independent fields confined to the first site $L_1$ and the last site $R_L$. We can thus cancel the fields arising from the expansion of the two-body term even at the ends. The scalar is also known. Recovering the result as a polynomial in $a_i^{-1},-1/(4C_i)$ lets us independently assign each variable a positive, negative, or zero value. Interchanging $X,Z$, we obtain traces of powers of the following open-chain matrix for any starting position and length.\par
\formula{1}{
H=-\sum_{j=1}^L h_j Z_j+\sum_{j=1}^{L-1} k_j X_jX_{j+1}
                          +\sum_{j=1}^L u_j X_j
}
The entries of $h,k,u$ are independent variables, each family having any prescribed fixed period. There are no couplings beyond the ends.\par
Explicitly, put $J_i=-1/(4C_i)$ and assign the periodic values $J_0,J_L$ to fictitious exterior edges as well. For desired longitudinal fields $v_i$ take $b_i=v_i+J_i-J_{i-1}$ and add $J_0 Z_1-J_L Z_L$ at the ends. For these extra terms use $Z_1=2n_{L_1}-1,\ Z_L=1-2n_{R_L}$ and adjust the constant. The scalar to subtract is then $\sum_{i=1}^L 1/a_i-\sum_{i=1}^{L-1}J_i$.\par
Select the cluster with one occupied site in each pair and all intervening sites empty. A single flip cannot return to this cluster. Two flips can either empty a pair temporarily and refill it or occupy one vacant intervening site and empty it again. For the desired $j$th power, projection through order $2j$ suffices. The candidate leading values are determined by a table of counts for each type, and the number of types is fixed.\par
To add independent fields $\theta_L Z_1+\theta_R Z_L$, simply change the extra coefficients above to $J_0+\theta_L,-J_L+\theta_R$. These are longitudinal fields before the interchange of axes. In (1), after the interchange, they become $\theta_L X_1+\theta_R X_L$. For $L=1$ the sum of the two is still available. This freedom allows us to use the open chain in \hyperlink{ch16}{C.16 on products of single-letter projectors} without unwanted end fields.\par

%% file: encoding.tex
\chaptertitle{16}{16}{Encoding one letter in three intervals}{Arbitrary alphabets and the embedding of computation}
We give a short construction for free ends when transverse fields, longitudinal fields, and couplings can each be prescribed with an arbitrary fixed period. It avoids a free-fermion transformation and requires perturbation theory only through second order at each stage.\par
\topic{C.16.1\quad The resulting matrix}
From the traces for \hyperlink{ch15}{the open chain in C.15, equation (1)}, we obtain traces of arbitrary powers of the following finite open chain. Alternate the two parity types $A,B$, ending with either type. The local dimensions $d_A,d_B\ge2$ of the two types can be arbitrary fixed constants.\par
\formula{1}{
\sum_i S_i+\sum_i \gamma_i D_i\otimes D_{i+1}.
}
Here $S_i$ is any matrix symmetric under transposition, $D_i$ any diagonal matrix, and $\gamma_i$ any scalar, each chosen independently for each type. Use the type at the left end of the edge for $\gamma_i$. The variables may be complex. All running-time claims refer to polynomial bit time in the open-chain length and the desired power.\par
Replace each position by three short intervals, left, middle, and right. Below, $d$ denotes the local dimension at a single position.\par
\topic{C.16.2\quad A single interval}
Replace an $l$-letter register by an interval of $l-1$ spins. Use as the initial field a diagonal term assigning $-1$ to each occurrence of $01$ in the interval. This can be written using a constant, longitudinal fields, and nearest-neighbor $ZZ$ terms. The top cluster consists of the states\par
\formula{}{
1^a 0^{\,l-1-a},\quad a=0,\ldots,l-1 .
}
Within this cluster, flipping site $a$ connects the states labeled $a-1$ and $a$ with equal amplitudes in both directions. A sum of site-dependent longitudinal fields can prescribe the differences between consecutive diagonal values independently. Including a scalar therefore realizes any diagonal. The projectors onto the states with first spin 0 and those with last spin 1 become the single-letter projectors onto the first and last letters of the register, respectively. Thus first-order compression gives the following terms.\par
\point{$\bullet$}{An arbitrary real symmetric tridiagonal matrix on each register.}
\point{$\bullet$}{Across adjacent registers, the product of the projector onto the last letter of the preceding register and the projector onto the first letter of the next register, with a coefficient specified at each boundary.}
All these coefficients are prescribed within a fixed period. To handle the one-body terms from the exterior edges cut at the two ends of the chain, use the end fields of \hyperlink{ch15}{C.15, \S1 on open chains}. More precisely, this issue arises only for the products of single-letter projectors {\bfseries between positions} used from \S3 onward. Since there is no register outside either end, leaving the periodic terms linear in the single-letter projectors unchanged would introduce end contributions. The precise end corrections are given in \S7.\par
\topic{C.16.3\quad The two ends of a tridiagonal matrix}
Let $E_a$ be distinct real numbers and $p_a$ positive weights with $\sum p_a=1$. We can choose a real symmetric tridiagonal matrix with positive subdiagonal entries and eigenvalues $E_a$ so that the unit vector at one end has squared components $p_a$ in the eigenbasis. Indeed, orthonormalize $1,x,\ldots,x^{l-1}$ with positive leading coefficients for the discrete measure with weights $p_a$, then represent multiplication by $x$ in this basis. Put the specified end first, reversing the order if necessary.\par
Let $T$ be this matrix, $P(z)=\prod_a(z-E_a)$, and $\chi$ the product of its subdiagonal entries. Write $u_a$ for the components at the specified end and $v_a$ for those at the opposite end. The cofactor formula for the end-to-end entry of the inverse gives\par
\formula{2}{
\sum_a\frac{u_a v_a}{z-E_a}=\frac{\chi}{P(z)},\qquad
 u_a v_a=\frac{\chi}{P'(E_a)},\qquad
 v_a^2=\frac{1/(p_a P'(E_a)^2)}
             {\sum_b 1/(p_b P'(E_b)^2)} .
}
In particular, $\chi^2$ is the reciprocal of the last denominator. All components at both ends are nonzero. We may choose the order of the distinct eigenvalues and the signs of the components at the specified end.\par
\topic{C.16.4\quad Opposite energies on a pair of registers}
The left and right registers each have $d$ letters. Give the left register eigenvalues $E_a$ and the right register eigenvalues $-E_a$. Choose the nonzero differences $E_a-E_b$ to be distinct for all ordered pairs $(a,b)$ and to avoid the differences for the neighboring type. For instance, use $2^a$ for $A$ and $2^{d_A+1}2^a$ for $B$, with $a=0,\ldots,d-1$. Removing powers of 2 from a positive difference leaves a number of the form $2^j-1$. In both registers take the components at the inward-facing ends to be the same $\sqrt{p_a}$. By (2) the squared components at the outward-facing ends also agree, with common value $q_a$.\par
The middle auxiliary register has eigenvalues $0,\nu_1,\ldots,\nu_K$. It suffices to take $K=2\binom d2+2$. The $\nu_k$ are distinct positive numbers, treated for now as generic independent variables. Denote the components at the left and right ends by $l_k,r_k$, respectively, including index zero. For example, we may take all weights at the left end equal to $1/(K+1)$. Let $z Q(z)$ be the characteristic polynomial of the auxiliary register and $\chi$ the product of its subdiagonal entries.\par
Take the cluster in which the sum of these eigenvalues over the entire chain is zero. Every auxiliary register is in level zero. Indeed, for each type the coefficients of the $\nu_k$ are nonnegative integers, so a sum with any positive coefficient cannot vanish identically. At this stage the left and right indices need not agree at each position. For instance, opposite differences at different positions are allowed.\par
Let $P_U,P_V$ be the projectors at the inward-facing ends of the left and right registers, respectively, and $P_l,P_r$ the projectors at the left and right ends of the middle register. Use the following first-order perturbation at one position.\par
\formula{3}{
P_U(P_l-l_0^2 I)+\frac{Q(0)}{\chi^2}\,(P_r-r_0^2 I)P_V
}
Each product involves distinct registers. The two prescriptions of \S2 suffice. The perturbation vanishes when compressed to level zero of the middle register. Returning to the original cluster requires two applications at the same position.\par
\topic{C.16.5\quad Second-order cross terms}
Write $w$ for the perturbation coefficient. If the left and right eigenvalue indices are initially $(a,b)$ and finally $(c,e)$, then\par
\formula{}{
E_a-E_b=E_c-E_e .
}
This follows because all other positions are unchanged. By uniqueness of the nonzero differences, either the pair is unchanged or $a=b,\ c=e$.\par
With $z=E_a-E_c$, the contribution from using each side of (3) once is\par
\formula{}{
\sqrt{p_a p_b p_c p_e}\ T(z),\qquad
 T(z)=\frac{Q(0)}{\chi^2}l_0r_0
        \sum_{k=1}^K l_k r_k
        \left(\frac1{z-\nu_k}+\frac1{-z-\nu_k}\right).
}
Changing the left side first gives denominator $z-\nu_k$, while changing the right side first gives $-z-\nu_k$. By (2), $l_0r_0=\chi/Q(0)$, and the two terms with $k=0$ cancel. Thus\par
\formula{4}{
T(z)=\frac{1}{zQ(z)}-\frac{1}{zQ(-z)},\qquad
 T(0)=-\frac{2Q'(0)}{Q(0)^2}.
}
The two expressions agree even at the removable singularity.\par
Using the same side twice gives only the following diagonal contributions for the left and right sides, respectively.\par
\formula{}{
\begin{aligned}
 L(a)&=\sum_{c=0}^{d-1}\sum_{k=1}^K
         \frac{p_a p_c\, l_0^2 l_k^2}{E_a-E_c-\nu_k},\\
 R(b)&=\left(\frac{Q(0)}{\chi^2}\right)^2
        \sum_{e=0}^{d-1}\sum_{k=1}^K
         \frac{p_b p_e\, r_0^2 r_k^2}{E_e-E_b-\nu_k}.
 \end{aligned}
}
We can subtract both values and add arbitrary independent diagonal terms on the left and right at second order. Indeed, in the tridiagonal matrices of \S3, vary the eigenvalues at order $w^2$ while keeping the weights at the specified end fixed. The expectation of the second-order coefficient in an eigenvector equals the prescribed change in its eigenvalue. Accounting for the eigenvector changes in (3) would affect only third and higher orders and is unnecessary. Before compression the modification is tridiagonal, and compression removes the off-diagonal entries that change just one side.\par
Introduce the coupling {\bfseries between positions} only at order $w^2$. Assign coefficient $\lambda_i$ to the product of the right outer projector at one position and the left outer projector at the next. Since the two types have disjoint sets of nonzero differences, only the diagonal remains after compression to the zeroth-order cluster. Its entry is $\lambda_i q_{i,b}q_{i+1,a'}$, where $a'$ is the left index at the next position.\par
\topic{C.16.6\quad Independent coefficients and matching left and right indices}
Let $\Delta$ be the set of distinct positive differences $|E_a-E_c|$. Since $Q$ is monic, there is an invertible affine map from its $K$ lower coefficients to the values\par
\formula{}{
Q(0),\quad Q'(0),\quad
                       Q(\delta),Q(-\delta)\quad(\delta\in\Delta)
}
Indeed, if two such polynomials agree at the listed values, their difference has at least $K$ zeros counted with multiplicity and degree less than $K$. The monic polynomials with simple positive roots contain an open set in real coefficient space. It follows that $T(0)$ and the $T(\delta)$ in (4) are algebraically independent. In fact, we can vary the first value through $Q'(0)$ and each remaining value independently through its own $Q(\delta)$.\par
There are two distinct cluster selections. In the zero-sum cluster of \S4, an energy difference between left and right at one position may cancel a difference at another position. Within this cluster we form the second-order matrix and select the states with matching indices at every position. We specialize to the target diagonal only after this second selection.\par
After subtracting $L,R$, keep the arbitrary extra diagonal terms and $\lambda_i$ as variables. The trace of the $j$th power of the second-order matrix is a polynomial of degree at most $j$ in $T(0),T(\delta)$. Thus we may first recover the polynomial itself and then substitute any desired values. There is no need to construct a real auxiliary register producing those values.\par
Now set $T(0)=2$ for each type and put $-p_a^2$ on the left and $-p_b^2$ on the right. Introduce a further variable $y$ and set\par
\formula{}{
T(|E_a-E_c|)=\frac{y(S_i)_{ac}}{p_a p_c}\quad(a\ne c),\qquad
 \text{extra left diagonal}=y(S_i)_{aa},\qquad
 \lambda_i=y\gamma_i
}
At $y=0$ the leading term at each position is\par
\formula{}{
-(p_a-p_b)^2 .
}
Choose the weights to be distinct positive numbers. Then the top cluster at zero consists exactly of the states whose left and right indices agree at every position. These states also satisfy the zero-sum condition of \S4. At first order in this cluster the off-diagonal entry between $(a,a)$ and $(c,c)$ is $p_a p_c T(|E_a-E_c|)/y$, giving exactly $S_i$ in (1). The diagonal matrix $D_i$ in the coupling is $\operatorname{diag}(q_{i,a})$.\par
Applying the transformation $p\mapsto q$ in (2) a second time recovers $p$. Thus we obtain the traces of powers of (1) on an open subset of $\sum q_a=1$, which determines the relevant polynomials. For each type absorb an overall scale of the diagonal into $\gamma_i$ to realize any diagonal with nonzero sum. Polynomial continuation covers diagonals with zero sum as well. In this order of operations, the final $q_a$ may repeat or vanish.\par
\topic{C.16.7\quad End corrections and cost}
With $Z=+1$ denoting spin 0, the product of projectors at a boundary is $(1-Z_j)(1+Z_{j+1})/4$. Give it coefficient $\kappa_j$. When we include a scalar, a two-body term, and two longitudinal fields for each interior edge, the only periodic longitudinal fields that may remain from the fictitious exterior edges are $+\kappa_0 Z_1/4$ and $-\kappa_L Z_L/4$. Add their negatives and count scalars for actual edges only. In \hyperlink{ch15}{C.15, \S2 on open chains} we can include these corrections in the extra fields at the first and last sites. All projectors come from the preceding compression, so we can specify the required fields coefficient by coefficient.\par
We now specify the orders required in both cluster selections to recover the trace of the $j$th power of (1).
For each type, choose distinct positive rational weights $p_a^0$ summing to 1 and let $q_a^0$ be their images under (2).
Let $l$ be the number of positions and $D_*$ the largest $|E_a-E_b|$ over both types. Take the initial positive levels of the central register to be $\nu_k^0=1+lD_*+k$. A single excited central register then makes the total energy positive. All the candidates in \S4 are integers of magnitude $O((l+1)^2)$.\par
\lead{Continuation to the target diagonal}
We first determine the orders for the second selection. Suppressing the type index, for a target diagonal $D$ put
\formula{}{
 x_a(v)=(1-v)q_a^0+vD_{aa},\qquad Z(v)=\sum_a x_a(v),\qquad
 p_a(v)=\frac{1/(x_a(v)P'(E_a)^2)}{\sum_b 1/(x_b(v)P'(E_b)^2)}
}
At $v=0$ we have $p_a=p_a^0$ and all denominators are nonzero. The outer weights are $x_a(v)/Z(v)$, so in \S6 replace $\lambda_i$ by $y\gamma_i Z_i(v)Z_{i+1}(v)$.
At $y=v=0$ the leading term is $-\sum_i(p_{i,a_i}^0-p_{i,b_i}^0)^2$. Its zero cluster consists precisely of the states with matching indices at every position.
On this cluster the term at $y=0$ vanishes identically in $v$. Thus the trace obtained as the coefficient of $y^j$ is the trace of the $j$th power of (1) with diagonals $x(v)$ and has degree at most $2j$ in $v$.\par
Let $\ell_p$ be the number of distinct candidate leading eigenvalues. As the initial weights are fixed rationals for each type, $\ell_p=O(l+1)$. By \hyperlink{ch3}{C.3.1}, recovering the coefficient of $y^jv^a$ for $0\le a\le 2j$ requires traces of powers of the second-order matrix only through $J=H(j,3j,\ell_p)$. We evaluate the recovered polynomial at $v=1$. This keeps the cluster dimension unchanged even for repeated or zero diagonal entries of $D$.\par
\lead{Deforming the central levels}
We now obtain the traces of powers up to order $J$ from the first selection. Denote the target values of $T(0),T(\delta)$ in \S6 by $T_0^*,T_\delta^*$. Write $Q_0$ for the polynomial of the initial levels and $T_0^0,T_\delta^0$ for the corresponding initial values in (4). Define a monic polynomial $Q_t$ with formal power series coefficients by
\formula{}{
 \begin{aligned}
 Q_t(0)&=Q_0(0),& Q_t(-\delta)&=Q_0(-\delta),\\
 Q_t'(0)&=-\tfrac12 Q_0(0)^2\bigl(T_0^0+t(T_0^*-T_0^0)\bigr),\\
 1/Q_t(\delta)&=1/Q_0(\delta)+t\delta(T_\delta^*-T_\delta^0)
                  &&(\delta\in\Delta)
 \end{aligned}
}
Taking the reciprocal of the last expression gives the remaining conditions on the values of $Q_t$. Together the $K$ conditions of \S6 determine $Q_t$ uniquely.
Expand each root from the simple root $\nu_k^0$, dividing at each order by $Q_0'(\nu_k^0)\ne0$. The values in (4) interpolate linearly in $t$ between the initial and target values. After subtracting the contributions from using the same side twice in \S5, the trace of the $k$th power of the second-order matrix therefore has degree at most $k$ in $t$.\par
On the zero cluster of \S4, the coefficients of $w^0$ and $w^1$ vanish identically in $t,y,v$. Thus for $k\le J$ the required monomials are
\formula{}{
 w^{2k}t^b y^c v^a,\qquad 0\le b\le k,\quad 0\le c\le j,\quad 0\le a\le 2j .
}
With $\ell_E$ candidates in \S4, the highest power needed is at most $H(J,3J+3j,\ell_E)$.
Set $t=1$ in the recovered polynomials, compress to first order in $y$ as above, and finally set $v=1$. We never need the roots of $Q_t$ at the target.
The number of variables is fixed, as is the number of initial square roots per type in the tridiagonal construction. We bound the bit lengths at the end of \hyperlink{ch18}{C.18}.\par
\chaptertitle{17}{17}{From diagonal couplings to arbitrary two-site matrices}{Arbitrary alphabets and the embedding of computation}
\topic{C.17.1\quad An auxiliary register distinguishing all diagonal entries}
In \hyperlink{ch16}{C.16, equation (1) for three intervals}, insert an auxiliary register with $d^2+1$ letters between each pair of successive $d$-letter data registers. For $L$ data registers the total length is $2L-1$. Both ends are data registers. Take $D$ on the data registers to be $\operatorname{diag}(0,\ldots,d-1)$ and $D$ on the auxiliaries to be $\operatorname{diag}(0,1,\ldots,1)$. Assign coefficient $-1$ to the edge on the left of each auxiliary and $-d$ to the edge on its right. Use the following one-site diagonal on the auxiliary.\par
\formula{}{
0,\ -\delta_1,\ldots,-\delta_{d^2}
}
Here the $\delta_j$ are distinct positive integers. All leading terms commute. When the two neighbors are $a,b$, the energy of auxiliary state $j>0$ is $-(\delta_j+a+db)$. In the top cluster at zero, all auxiliary registers are in state zero and the data are unrestricted.\par
At first order put the matrix element $v_j$ in both directions between auxiliary state zero and each $j>0$. First-order compression vanishes, and at second order only terms using the same auxiliary twice survive. The value for each data pair is\par
\formula{1}{
F_{ab}=\sum_{j=1}^{d^2}
                           \frac{v_j^2}{\delta_j+a+db}.
}
The quantity $a+db$ takes each value $0,\ldots,d^2-1$ exactly once. This Cauchy matrix is invertible. Indeed, clearing denominators in a vanishing linear combination gives a polynomial of degree at most $d^2-1$ with $d^2$ distinct zeros. Computing residues at all poles then shows that every coefficient is zero. The traces of powers are even in each $v_j$, so we need only rewrite them in terms of $v_j^2$ and use the inverse matrix. This gives {\bfseries any diagonal on an ordered pair of sites}. Any one-site matrix introduced at second order also survives if it is symmetric under transposition.\par
\topic{C.17.2\quad Tensor products of matrices symmetric under transposition}
Let $r$ be the required dimension. Set $d=r^2$ and form a $d\times r$ matrix $W$ from the following $d$ row vectors, multiplying each by $1/\sqrt{2r-1}$.\par
\formula{}{
e_i^{\mathsf T}\ (1\le i\le r),\qquad
       (e_i+e_j)^{\mathsf T},\ (e_i-e_j)^{\mathsf T}\ (i<j).
}
We have $W^{\mathsf T}W=I$. Moreover, $W^{\mathsf T}\operatorname{diag}(b)W$ can be any matrix symmetric under transposition. The single-coordinate rows supply the diagonal, and the difference of the outer products for the plus and minus rows of a given pair gives $2(e_i e_j^{\mathsf T}+e_j e_i^{\mathsf T})/(2r-1)$.\par
On each data site of \S1 put $WW^{\mathsf T}-I$ at leading order. The top cluster at zero is the tensor product of the images of $W$. Under first-order compression to this cluster, the two-site diagonal and one-site symmetric matrix of \S1 yield arbitrary expressions of the respective forms\par
\formula{}{
\sum_\ell A_\ell\otimes B_\ell,\qquad A
}
Here $A_\ell,B_\ell,A$ are all symmetric under transposition. Indeed, sum the tensor products of the two diagonals realizing $A_\ell,B_\ell$ as above. Complex coefficients are allowed.\par
\topic{C.17.3\quad Arbitrary matrices}
The number of parameters is a constant independent of the chain length.\par
Start with $m$ original letters and add as many auxiliary letters $l_\ell,r_\ell$ as needed, taking the total as the dimension $r$ in \S2. All auxiliary letters are distinct. Give the original letters energy zero and the auxiliary letters energy $-1$. Only original letters remain in the top cluster. On each edge use the first-order term\par
\formula{}{
\sum_{\ell,a,b} t^{(\ell)}_{ab}
       (|l_\ell\rangle\langle a|+|a\rangle\langle l_\ell|)
 \otimes(|r_\ell\rangle\langle b|+|b\rangle\langle r_\ell|)
}
Here $a,b$ are original letters. First-order compression vanishes. To return at second order, we must use the same edge and the same $\ell$. Viewing $t^{(\ell)}$ as a column vector indexed by letter pairs, we obtain at second order\par
\formula{}{
\tfrac12\sum_\ell t^{(\ell)}(t^{(\ell)})^{\mathsf T}
}
This can be any two-site matrix symmetric under transposition. For example, for a desired coefficient $c$ and two basis vectors $u,v$, taking the two vectors $u+cv,\ \mathrm i(u-cv)$ gives $c(uv^{\mathsf T}+vu^{\mathsf T})$. Halve the coefficient if $u=v$. For the one-site term we can also put any symmetric matrix on the original letters at second order.\par
Finally take $m=2D$ and split each letter into a two-state factor and a $D$-letter factor. On the two-state factor define\par
\formula{}{
R=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 P_\pm=(I\pm\mathrm i R)/2
}
This gives complementary rank-one projectors satisfying $P_\pm^{\mathsf T}=P_\mp$. Putting $P_+\otimes P_++P_-\otimes P_-$ on every edge forces all signs to agree in the top cluster at leading order. For a two-site matrix $h$ and a one-site matrix $a$ use the respective first-order terms\par
\formula{}{
\begin{aligned}
 &(P_+\otimes P_+)\otimes h + (P_-\otimes P_-)\otimes h^{\mathsf T},\\
 &P_+\otimes a+P_-\otimes a^{\mathsf T}
 \end{aligned}
}
Order the factors by site. Both expressions are symmetric under transposition of the full matrix. The top cluster contains one copy of the original matrix and one of its transpose, so we need only divide the trace by 2. Thus for any fixed $D$ and any $L\ge2$ we obtain\par
\formula{2}{
\operatorname{Tr}\left(\sum_{i=1}^{L-1} h_{i,i+1}
                         +\sum_{i=1}^{L}a_i\right)^j
}
We can recover this as a polynomial in the entries of $h,a$.\par
At each stage the leading term is a diagonalizable sum of commuting terms. The eigenvalues depend only on counts of finitely many types of values. Use Hermite interpolation to isolate the desired cluster and extract the first- or second-order coefficient. The number of such steps is constant. Fixing the verifier determines all matrix sizes for inversion and all local alphabet sizes. Thus the entire computation takes polynomial bit time in $L,j$.\par
\chaptertitle{18}{18}{Verification and existence testing on finite open chains}{Arbitrary alphabets and the embedding of computation}
Once we have passed from data at the origin for the infinite chain to finite open chains of arbitrary {\bfseries fixed} local dimension, we can proceed directly to counting. There is no need to reconstruct the thermodynamic-limit pressure for a small alphabet. The route below uses neither the four-state construction nor the three-state arrangement.\par
\topic{C.18.1\quad What we can prescribe on a finite open chain}
By \hyperlink{ch16}{C.16 on three intervals} and \hyperlink{ch17}{C.17, \S3 on the construction from diagonals}, we can carry out the following construction for any fixed local dimension $D$. For any two-site matrix $h$ put\par
\formula{}{
(P_+\otimes P_+)\otimes h + (P_-\otimes P_-)\otimes h^{\mathsf T}
}
on every edge. Similarly, for a one-site matrix $a$ we can use $P_+\otimes a+P_-\otimes a^{\mathsf T}$. The full matrix is symmetric under transposition. The top cluster with matching signs yields two identical traces.\par
Thus for an open chain of any length $L\ge2$ we obtain\par
\formula{1}{
\operatorname{Tr}\left(\sum_{i=1}^{L-1}h_{i,i+1}
                              +\sum_{i=1}^{L}a_i\right)^j
}
Here $h,a$ are arbitrary complex matrices, and the computation takes polynomial bit time in $j,L$. The number of variables is fixed. The physical oracle still receives only Hermitian inputs.\par
Below we use only $L=64n-4$.\par
\topic{C.18.2\quad Reading the unary input length}
Fix any $F\in\#\mathrm P_1$. On input $1^s$, take a machine that writes a bit string of known polynomial length one bit at a time and verifies it deterministically. The number of accepted strings is $F(1^s)$. For a nondeterministic computation of variable length, the verifier can require all unused choice bits to be zero. A standard single-tape simulation with a fixed finite alphabet suffices.\par
Put $n=(s+2)^a$. Choose the fixed integer $a$ large enough that $L-2$ tape cells provide all the workspace needed for verification. Count the length between the two end markers in binary and recover $s$ from $n=(L+4)/64$ by integer arithmetic. For example, place a counter at the start of an additional finite track, mark the current scan position, and return to increment the counter once for each cell. We can impose a known polynomial time bound $T(s)$ on every branch, including verification. The machine and $a$ may depend on $F$ and are independent of $s$.\par
\topic{C.18.3\quad The machine and separators on an open chain}
The alphabet consists of a left marker $\lhd$, a right marker $\rhd$, tape symbols $b$, and tape symbols $(q,b)$ carrying the head. Encode the finitely many tracks in the tape symbols. The markers never move. Use one-site diagonals to count each kind of marker and the heads. Add a diagonal recording the number of edges with $\lhd$ on the right plus the number with $\rhd$ on the left. Select the cluster with one marker of each kind, one head, and zero for this last sum. The markers then occupy the two ends, with the tape confined to the interior. All transitions below preserve these counts. Even a transition conditioned on either marker leaves it unchanged.\par
For example, a step to the right uses the rule\par
\formula{}{
(q,b)\,c \ \longrightarrow\ b'\,(q',c)
}
for each tape symbol $c$. Use the analogous rule for a step to the left. A stationary rewrite requires only a one-site term. Use an edge term involving the marker to test whether the head is at an end. For example, a rightward scan moves if the symbol on the right is ordinary and reverses direction by a dedicated rule if that symbol is a marker. With finitely many substates including the end tests, exactly one prescribed move is available in each deterministic step. Allow two choices only when branching on a witness bit, adding multiplicities when transitions coincide. No rule crosses a marker or requires two heads.\par
Write $V(z)$ for the sum of these transitions and mark one special start transition with $z$. A start is possible only on the pair consisting of the left marker and the adjacent head in a waiting state reading a blank. After starting, proceed as follows.\par
\point{1}{First erase every cell and return to the left end. This makes the computation independent of the contents of cells not inspected at the start. The head cannot enter any other part of the computation until this sweep ends.}
\point{2}{Read $s$ as in \S2, choose the witness bits, and verify them. On rejection enter a dedicated state with no outgoing edge.}
\point{3}{On acceptance, go to the right end, erase everything on the way back to the left end, and enter the waiting state. The only incoming edge of the waiting state is the last step of this procedure, and its only outgoing edge is the marked start.}
For each closed walk that uses the mark exactly once, cut the walk just before the marked step. Closure and the final erasure imply that, in the waiting state before the start, all cells beyond the leftmost cell were blank as well. The initial erasure prevents verification from depending on invalid initial tape contents or reaching the end erroneously from an intermediate state. Thus the cut walks are in bijection with accepted witnesses.\par
\topic{C.18.4\quad Traces and existence}
Denote the prescribed counts by $P$. Add the count diagonals to (1) and select the corresponding cluster to obtain\par
\formula{}{
A_j=\frac1j[z]\operatorname{Tr}_P V(z)^j
}
The joint projector for the commuting counts can be written using polynomials on the values $0,\ldots,L$ of each count. Obtain the corresponding mixed moments by dividing coefficients in the variables of (1) by multinomial coefficients. We divide by $j$ because the trace counts each length-$j$ walk with a unique start $j$ times. The single marked start precludes repetition with a shorter period. Walks may have different lengths. Including the erasures in the time bound gives\par
\formula{}{
\sum_{1\le j\le T(s)} A_j = F(1^s).
}
We need no external condition isolating the blank state in its own eigenspace, nor do we need to compute all matrix entries.\par
\lead{Projecting the signs and counts together}
To count the powers needed, return to the sign selection in \hyperlink{ch17}{C.17.3}.
Write $\widetilde V(z)$ for the transition matrix with sign registers and let $C_0$ count edges on which neighboring signs agree. Let $C_1,\ldots,C_4$ count left markers, right markers, heads, and markers at forbidden positions, respectively. These four operators act trivially on the signs. Both a transition and its transpose preserve all signs, all marker positions, and the total number of heads. Hence all five counts commute with $\widetilde V(z)$.
For the joint projector $P_*$ onto $(C_0,\ldots,C_4)=(L-1,1,1,1,0)$ we have
\formula{}{
 A_j=\frac{1}{2j}[z]\operatorname{Tr}\bigl(P_*\,\widetilde V(z)^j\bigr).
}
Indeed, the two sectors with constant signs give $V(z)$ and $V(z)^{\mathsf T}$, and transposition preserves the mark $z$.
The values of $C_0$ lie in $0,\ldots,L-1$ and those of the other four counts in $0,\ldots,L$. The product of the five Lagrange projectors defining $P_*$ thus has total degree at most $5L-1$. For each monomial $C^\alpha$ in the product we use
\formula{}{
 [x^\alpha]\operatorname{Tr}\Bigl(\widetilde V(z)+\sum_{i=0}^4 x_i C_i\Bigr)^{j+|\alpha|}
 =\frac{(j+|\alpha|)!}{j!\prod_i\alpha_i!}
   \operatorname{Tr}\bigl(C^\alpha\widetilde V(z)^j\bigr)
}
Thus powers through $T(s)+5L-1$ suffice at the stage of the transpose-symmetric matrix with signs.\par
To decide existence, test whether there is a walk using the mark, equivalently whether this sum is positive. For a language in $\mathrm{NE}$, encode the input $x$ by $s=\operatorname{int}(1x)$. An accepting path of an exponential-time machine can then be verified in time polynomial in the unary length $s$. The sum is zero on rejection and at least one on acceptance. Thus an absolute error strictly below $1/3$ in the final sum suffices. This consequence requires no separation assumption specific to unary counting. High precision is still needed in the intermediate coefficient recovery.\par
\topic{C.18.5\quad Existence testing at one order on the prescribed subspace}
If we only need to decide existence, we can dispense with counting accepting paths and recovering the separate coefficients for each $j$. Compare two versions of the machine in \S3, one allowing a start from the waiting state and the other forbidding it. Let $P$ specify the markers and head, and let $T=T(s)$ be a sufficient polynomial time bound including the start and all erasures. On $P$ we can arrange for each column to have at most two outgoing edges counted with multiplicity. To prevent overlapping transitions on invalid states, let each substate either update one site, test the right neighbor, or test the left neighbor.\par
\formula{}{
M_1=(I+V(1))/3,\qquad M_0=(I+V(0))/3,\qquad
  \mathcal D=\operatorname{Tr}_P M_1^{T}-\operatorname{Tr}_P M_0^{T} .
}
Here the superscript $T$ denotes a power. An identity step allows the computation to wait at any point. Adding $I/L$ to the one-site term supplies the global identity. Both matrices are nonnegative, and each column sum is at most 1.\par
\point{$\bullet$}{On rejection no closed walk uses the start, and $\mathcal D=0$. Indeed, after a start the only way to reach the waiting state again is to complete the initial erasure and then pass verification. This also applies to walks using the start more than once. All closed walks without a start cancel.}
\point{$\bullet$}{If an accepting witness exists, we can follow a closed walk from the blank waiting state through the marked start and fill the remaining steps with identity moves. Hence $\mathcal D\ge3^{-T}$.}
Thus it suffices to know both traces to absolute error at most $3^{-T}/8$ and compare their difference with $3^{-T}/2$. The output requires $O(T)$ bits of precision. A single order $T$ suffices for the comparison of the two nonnegative matrices restricted to $P$. Obtaining these moments from unrestricted traces still requires the extra orders for the count projection in \S4.\par
\lead{Conclusion for Reduction R}
Fix a verifier and work backward to determine the required orders, keeping the unary length $s$ fixed throughout.
The bound $T(s)+5L-1$ of \S4 is polynomial in $s$. The auxiliary alphabets and periods of \hyperlink{ch17}{C.17} and \hyperlink{ch16}{C.16} are fixed, so the chain lengths grow by at most a constant factor.
Each compression requires powers only through $H(j,k,\ell)$ of \hyperlink{ch3}{C.3.1}. Both $k$ and the number $\ell$ of candidates are polynomial in the requested order and the length at that stage, and the number of compressions is fixed. On passing back to shorter intervals in C.12--15, the exponential series for each interval can be truncated at the same order. Thus both the word lengths and the powers needed in C.11 are polynomial in $s$.\par
Once we choose the precision for integer recovery in C.11.6, the selections in C.8--9 require only polynomially bounded ring lengths and truncation orders. The insertion order $J$ for the change of cut in C.5 is therefore polynomial in $s$ as well. With $D=2D_0+2$ of \hyperlink{ch4}{C.4.3}, order $(D+1)^2-1$ suffices on each of the two field axes. The total degree required in the five-variable pressure, including mixed field coefficients, is at most
\formula{}{
 J+2\bigl((D+1)^2-1\bigr)=O\bigl((J+2)^{12}\bigr).
}
\lead{Exact arithmetic after integer recovery}
Once we round the grid values to integers in C.11.6, all remaining arithmetic is exact. Intermediate computations use fifth and seventh roots of unity in C.12, $\sqrt{193}$ in C.13, and square roots for the tridiagonal construction in C.16. We reuse the same initial square roots at every position of a given type, so the extension degree is bounded independently of the chain length.
By \hyperlink{ch3}{C.3.4}, for each Hermite projector we can clear the denominators with the $(2k+1)$st power of each candidate difference. In the tables for short intervals, $j!$ is a common denominator for the terms of the exponential series at order $j$, since each product of the relevant factorials divides $j!$.\par
For the formal expansion of a reciprocal or a simple root, subtract the constant term from the fixed-degree equations and solve for the invertible linear part. Every remaining term contains either a parameter of positive degree or at least two unknown series with zero constant term.
In any product obtained by recursively expanding a coefficient of total degree $k$, steps of the first kind consume degree and those of the second kind introduce branches. Each kind of step therefore occurs only $O(k)$ times. Raising the product of the base-point denominators to an exponent of size $O(k+1)$ gives a common denominator. The logarithm of the number of terms is polynomially bounded as well.
We compute the coefficients of the truncated series in order of increasing degree, with the number of variables fixed. All intermediate bit lengths are thus polynomial in $s$.
The final coefficients extracted in \S4 are rational. Divisions by the multinomial coefficients and by $2j$ are exact. Summing the resulting $A_j$ gives $F(1^s)$, proving Reduction~R of \namerefsec{sec:cost}.\hfill$\square$

%% file: spectral.tex
\section{Finite-chain spectra and prediction of time evolution}\label{app:spectral}
\subsection{Enumeration and local conserved quantities for the multicolor chain}\label{app:colors}

We use $K=(2d+1)H_L$ from \namerefsec{sec:enum}. We first compute the distinct energy levels and their multiplicities without expanding the full list.
We then prove the absence of nontrivial local conserved quantities.

\subh{A dimension bound independent of the number of colors}
For diagrams representing color sums and equality of adjacent colors, see also the Potts model literature \cite{pottsDiagrams}.

Place $L$ points on each of the two boundary circles of a cylinder, with outputs at the top and inputs at the bottom. A set partition $\pi$ defines a matrix $A_\pi$
whose entries are $1$ if the colors agree within every block and $0$ otherwise. Distinct blocks may have the same color.
Vertical lines joining corresponding points represent the identity matrix. The operator $F_i$ cuts one vertical line, leaving two isolated points.
The first term of $B$ replaces two neighboring vertical lines by one horizontal line at the top and another at the bottom. Its second term joins all four points in one block.
All these diagrams can be drawn on the cylinder without crossings between different blocks. Stacking two diagrams gives a factor $d$ for each connected component
that does not meet the outer boundaries, leaving only the induced partition of the outer points.

The number of such partitions is at most $N=(1+L^2)64^L$. If no block joins the top to the bottom,
the number of noncrossing partitions on each boundary is a Catalan number, giving at most $4^{2L}$ choices in total.
Otherwise, record the point set of one block joining the boundaries and one endpoint of this block on each boundary.
Cut the cylinder along a simple arc within the block connecting these endpoints, then remove the block.
What remains is a noncrossing partition on the boundary of a disk, with cyclic order determined by the chosen endpoints. Thus there are at most
$2^{2L}L^2 4^{2L}$ choices. The span of the powers of $K$ has dimension at most $N$.
Since $K$ is real symmetric, the number $r$ of distinct eigenvalues is also at most $N$.

\subh{Recovering levels and multiplicities}
Start with $I$. At each step, distribute the $3L$ terms of $K$ over the current sum and add the integer coefficients of identical partitions.
If identifying corresponding top and bottom points leaves $v$ blocks, then $\Tr A_\pi=d^v$.
This gives $m_j=\Tr K^j$ for $0\le j\le2N$. The sum of the coefficients is at most $(3Ld^L)^j$, so
$\poly(N,L,\log d)$ time suffices. To store and compare partitions, record the block number of each point.

Let $\lambda_t$ denote the distinct eigenvalues and $M_t$ their multiplicities.
Set $G_n=(m_{i+j})_{0\le i,j<n}$ and $T_n=(m_{i+j+1})_{0\le i,j<n}$.
Then $G_N$ is the Gram matrix of a Vandermonde matrix with positive weights $M_t$, hence has rank $r$.
Setting $V_{it}=\lambda_t^i$ for $0\le i<r$ gives
\[
 T_r-xG_r=V\operatorname{diag}(M_t(\lambda_t-x))V^{\mathsf T}.
\]
The number of negative eigenvalues on the left equals the number of distinct levels below $x$. Apply rational elimination by congruence at dyadic $x$
and locate each distinct level by bisection on $[-R,R]$, where $R=(2d+1)L$. If every diagonal pivot vanishes,
use a two-by-two pivot containing a nonzero off-diagonal entry. The entries of intermediate Schur complements are ratios of minors,
so their bit lengths after reduction are polynomial in the input size.

For $r=1$ the multiplicity is $d^L$. For $r\ge2$, the monic square-free part of the characteristic polynomial of the integer matrix $K$
has integer coefficients and a positive integer discriminant. Since all root differences have magnitude at most $2R$, the minimum root separation is at least
$\Delta=(2R)^{-r(r-1)/2}$. Approximate the roots to error $\eta\le\Delta/4$,
form $\widetilde V$ from these approximations, and solve $\widetilde V\widetilde M=(m_i)_{0\le i<r}$.
Bounding the sums of absolute coefficients of the Lagrange basis polynomials and the differences of corresponding powers gives, in the maximum row-sum norm,
\[
 \|\widetilde V^{-1}\|_\infty\le(2(R+2)/\Delta)^{r-1},\qquad
 \|\widetilde V-V\|_\infty\le r^2(R+1)^r\eta .
\]
Choose $\eta$ so that the product of these bounds times $d^L$ is less than $1/2$. Rounding each entry to an integer then recovers $M$ exactly.
Even imposing $\eta\le 2^{-s-2}$ requires only $\poly(N,L,s,\log d)$ bisection steps.
Store an approximation to $\lambda_t/(2d+1)$ and its multiplicity in each row, using $O(s+\log L)$ bits for the level value.
The degrees of the polynomials above are independent of $d$, so constructing the table takes $C^L\poly(L,s,\log d)$ time.

\subh{Ruling out short conserved quantities}
Assume $d\ge3$ and $L\ge8$. At each site split the operator space into scalar and traceless parts. Measure support length using components with traceless factors at both ends.
Both partial traces of $B$ are $2I$, so its strictly two-site part is $g=B-(2/d)I\otimes I$.
In matrix units $e_{ab}$, we have $B=\sum_{a,b}e_{ab}\otimes e_{ab}+\sum_a e_{aa}\otimes e_{aa}$.
Thus the coefficient matrix of $g$ acts by multiplication by $1$ on the off-diagonal subspace and by $2$ on the traceless diagonal subspace.
We can therefore write $g=\sum_\alpha x_\alpha\otimes y_\alpha$ with a basis of $\mathfrak g=\mathfrak{sl}_d(\mathbb C)$
on each side. The only single-site matrices commuting with $g$ on either side are scalars.

Suppose the commutator of a sum of strictly two-site terms $T_i$ with $K$ has no three-site component.
Write two adjacent terms as $\sum_\alpha x_\alpha\otimes M y_\alpha$ and
$\sum_\alpha N x_\alpha\otimes y_\alpha$. Comparing coefficients in the bases at both ends gives
$[Mu,v]=[u,Nv]$ for all $u,v\in\mathfrak g$.
With $A_u=\operatorname{ad}_u$, we have $A_{Mu}=A_uN$ and $A_{Nu}=A_uM$.
For the Killing form $\kappa$,
\[
 \kappa(Mu,v)-\kappa(Mv,u)=\Tr(N[A_v,A_u])=\Tr(A_{M[v,u]})=0 .
\]
Thus both $M$ and $N$ are symmetric with respect to $\kappa$. Skew-symmetry of $A_u$ gives $NA_u=A_uN$.
Irreducibility of the adjoint representation and triviality of the center imply that $M,N$ act by the same scalar.
Applying this to every adjacent pair shows that $\sum_i T_i$ must be a multiple of $\sum_i g_{i,i+1}$.

Subtracting the $K$ and $I$ components from a conserved quantity of length at most two leaves a sum of traceless single-site terms $\sum_i X_i$.
Since $[X_i\otimes I+I\otimes X_{i+1},B]=0$, the first operator in the commutator preserves the image
$\operatorname{span}\{|aa\rangle\}$ of $B$. The two terms produce disjoint sets of unequal-color pairs from $|aa\rangle$, so
$X_i$ is diagonal. Then $[X_i,F]=0$ gives $X_i=0$.

\subh{The three-site obstruction}
We have verified both of Hokkyo's hypotheses \cite[Eqs.~(4) and~(6)]{hokkyo}. By Theorems~1 and~2 of that work,
if a conserved quantity has length between $3$ and $\lfloor L/2\rfloor$, there exists an operator with three-site part
$C_3=\sum_i[B_{i,i+1},B_{i+1,i+2}]$ whose commutator with $K$ has length at most two.
The operator $C_3$ is invariant under translation and simultaneous color permutations at all sites, and odd under reflection. Projecting onto this symmetry sector,
we may take the two-site correction to be a sum of translates of a common density $D$ invariant under simultaneous color permutations and odd under site exchange.

Set $A=B_{12},\,B'=B_{23},\,V=F_1+F_2+F_3$. The four-site terms cancel by the Jacobi identity.
Consider the remaining three-site expression
\[
 [A+B'+V,[A,B']]+[A,D_{23}]+[B',D_{12}]
\]
and take its matrix element $\langle001|\,\cdot\,|120\rangle$. The colors differ at all three sites, so shorter terms cannot contribute.
Both $A$ and $B'$ annihilate $|120\rangle$, and $\langle001|B'=0$.
The remaining correction $\langle11|D|20\rangle$ vanishes by symmetry under interchange of colors $0,2$ and antisymmetry under site exchange.
The only terms of $V|120\rangle$ that reach $|001\rangle$ via $AB'$ are $|100\rangle$ and $|122\rangle$,
each with coefficient $1$. Thus the matrix element is $-2$, a contradiction.

\subsection{Quantum-number labels and one-particle cycles}\label{app:labels}

For $h(b,t)$ in \namerefsec{sec:index}, we construct a unitary $U$ that is independent of both the chain length and the input.
Each time a particle goes around the chain, the internal degrees of freedom are updated. We arrange for the eigenvalues to distinguish
how often specific events occur before the system returns to its initial state.

\subh{The one-particle band}
In a configuration with $r$ copies of $X$, at most $2\min(r,L-r)$ exchanges are possible. Thus the spectrum lies in
the interval centered at $2br$ with half-width $2t\min(r,L-r)$. This follows from a block row-sum bound over configurations.
Since $b>3t$, a constant gap separates the one-particle band $[2b-2t,2b+2t]$ from zero and the bands with $r\ge2$.
Take $U$ to be a permutation of the basis with a phase attached to each input. For each cycle of the permutation part of the one-particle right shift $S$,
write $T$ for its length and $\Phi$ for the product of its phases. Then $T$ is a multiple of $L$ with $T\le d^L$, and the levels from this cycle are precisely
\[
 2b+2t\operatorname{Re}z,\qquad z^T=\Phi .
\]
We use the true quantified Boolean formula problem, TQBF \cite{tqbf}.

\subh{Traversing machine configurations}
For a formula $x$, set $m=p(|x|)$ and $L=m+2$, where $p$ is a sufficiently large fixed polynomial.
Put end markers at both ends of a tape of length $L$ and write
$\eta=1^{|x|}0\,x\,0^{m-2|x|-1}$ on a read-only track in the interior. Let $v(\eta)$ denote the integer represented by this binary word.
All inputs of the same length coexist on one chain, so we will need to identify the desired input later.

Equip a fixed deterministic single-head machine with the following two start states. Neither is used during ordinary computation.
\begin{enumerate}[label=(\alph*)]
\item In state $q_0$, check that the head is at the left end, the entire work area is blank, and the static input has the prescribed format.
If any check fails, halt and reject. Otherwise, evaluate the formula by depth-first traversal. Accept if the formula is true and reject if it is false.
\item In state $q_{\rm tag}$, starting at the left end, check that a dedicated track holds a word $y$ of exactly $m$ bits and
that the rest of the work area is blank. If the checks pass and $v(y)<v(\eta)$, erase the work area and
enter the canonical $q_0$ configuration. Otherwise, halt and reject.
\end{enumerate}
Distinguish $0,1$ from the blank symbol and implement each initial check by a scan that halts for any initial tape contents.
Choose $p$ to provide enough space for the format checks and formula evaluation. The machine never moves past either end, and every nonhalting configuration
has outdegree one. We do not require the machine to halt from every intermediate configuration.

Any weakly connected component of the configuration graph containing a halting vertex is a tree rooted at that vertex, since the computations from the two endpoints of each edge
merge. Following the tree traversal of Lange, McKenzie, and Tapp \cite{lmt},
place a pair of marks $O_e,I_e$ for each transition rule $e$ at every vertex.
Include the symbol read and the control state before rewriting in the rule. For every transition $v\to w$, transpose $(v,O_e)$ and
$(w,I_e)$, leaving unused marks fixed. For a fixed rule, there is at most one predecessor, so
the transpositions are disjoint. Let $E$ be their product and $R_0$ the permutation that cycles through all marks at each vertex in the same order.
On a tree, $R_0 E$ is a single cycle through all the marks. Indeed, as we multiply $R_0$ on the right by the edge transpositions one at a time,
each transposition joins the cycles of two distinct components of the forest.

Designate one mark. For visits to the left end with that mark, keep separate counts for states $q_0$ and $q_{\rm tag}$.
A traversal that visits $q_0$ but no rejecting halt must lie in an accepting component with a valid input.
This component contains one canonical $q_0$ configuration and exactly
$v(\eta)$ configurations in state $q_{\rm tag}$ that reach it. Thus the ratio of the latter visit count to the former is exactly $v(\eta)$.

\subh{Implementation by adjacent swaps}
Each cell carries a stationary symbol $c$ and left- and right-moving signals $\ell,r$. The stationary symbol contains the boundary type, static input,
work symbol, and a slot for a stationary head. A head occupies either the stationary slot or one of the two signals
and carries a control state, a mark, and a stage. Three times in succession, apply a local map $F$ and then move each signal one cell in its direction.
A cell with more than one head is invalid. A cell without a head preserves its symbol.

\begin{enumerate}[label=\arabic*.]
\item At stage~$0$, read all heads from stationary slots. Write $\delta_e\in\{-1,0,1\}$ for the displacement of rule $e$.
Send only $I_e$ in direction $-\delta_e$, leaving $O_e$ in place. If $I_e$ would cross an end, flag it and keep it in place.
\item At stage~$1$, process both marks at the source cell of the transition. For a rule
$e:(q,a)\mapsto(q',a',\delta_e)$, if the destination exists,
interchange $(O_e,q,a)$ and $(I_e,q',a')$. Include the static type in the symbol.
Leave unmatched tuples and flagged marks held at an end unchanged.
After the interchange, send $I_e$ in direction $\delta_e$, keeping $O_e$ and any mark held at an end in place.
\item At stage~$2$, check and clear the flag indicating that a mark was held at an end, apply $R_0$, and return to the stationary slot at stage~$0$.
\end{enumerate}

Use the stationary slot for zero displacement. The current stage and mark determine the required input slot. A mismatch is invalid.
At stage~$2$ we can tell whether $I_e$ was held at an end by checking whether it can move from its current position in direction $-\delta_e$.
Thus each stage is injective on allowed inputs. Flag a rejecting halt as invalid at stage~$0$.
For both signals introduce a boundary symbol $\perp$ distinct from the empty symbol.
Require $r=\perp$ and $\ell'=\perp$ precisely at the left end, and $\ell=\perp$ and $r'=\perp$ precisely at the right end.
Primes denote outputs of $F$. Since boundary types are preserved, this rule also preserves injectivity.

Let $\mathcal C$ be the set of stationary symbols and $\mathcal D$ the common signal alphabet.
Use $\mathcal C\times\mathcal D^2$ as the internal basis for both $X$ and $Y$.
Extend $F$ to a permutation of the finite set and flag the added cases as invalid.
Writing $F(c,\ell,r)=(c',\ell',r')$, define the rightward swap rule by
\[
 (u,v,w)_X\,(c,\ell,r)_Y \longmapsto
 (u,\ell',w)_Y\,(c',r',v)_X .
\]
This is the composition of $F$ with a coordinate permutation. Write $(c_j,\ell_j,r_j)$ for the value of $Y$ read
at physical step $j$. Tracing back the two preceding steps shows that the value of
$X$ at that step is $(c'_{j-1},r'_{j-1},r'_{j-2})$. The emitted $Y$ is read again $L-1$ steps later, so
\[
 c_{j+L}=c'_j,\qquad \ell_{j+L-1}=\ell'_j,\qquad r_{j+L+1}=r'_j .
\]

In the absence of invalid events, the static type repeats every $L$ steps. If the left end occurs with frequency $1/L$, it occupies
exactly one residue class. Take this class as the origin and write $j=\tau L+i$, $0\le i<L$.
The boundary-symbol conditions force the right end to occur precisely at $i=L-1$. Signals crossing the boundary are always $\perp$,
and the others reach their left or right neighbors in the next row. Thus each row represents one stage on an open tape.
Since the total number of heads per row is constant, a head-reading frequency of $1/L$ implies exactly one head in each row.
Conversely, list a periodic single-head history row by row starting at the left end. Place the $X$ determined by the two preceding steps and
the copies of $Y$ corresponding to the inputs of the first $L-1$ steps. The recurrences above then reproduce the history.
After one period of rows, both the physical position and the internal symbols return to their initial values. A shorter minimal period leaves all event frequencies unchanged.

\subh{Phases and precision}
At each step, check for five events, namely (1) an invalid input or transition, (2) the left end, (3) the presence of a head, (4) $q_0$ at the left end with the designated mark at stage~$0$,
and (5) $q_{\rm tag}$ under the same conditions. For each event $j$ that occurs, multiply by the phase
\[
 \zeta_j=\pi_j/\overline{\pi_j},\qquad
 (\pi_1,\ldots,\pi_5)=(2+i,3+2i,4+i,5+2i,6+i).
\]
This defines $U$. The norms are the distinct primes $5,13,17,29,37$,
and no $\pi_j$ is an associate of its conjugate. By unique factorization in the Gaussian integers,
$\prod_j\zeta_j^{k_j}=1$ for integers $k_j$ implies that all $k_j$ vanish.
If $a_j$ counts occurrences of event $j$ during a cycle, then $\Phi=\prod_j\zeta_j^{a_j}$.

It follows that the formula $x$ is true if and only if there exists a cycle satisfying
\[
 a_1=0,\qquad L a_2=L a_3=T,\qquad a_4>0,\qquad a_5=v(\eta(x))a_4 .
\]
The last ratio and the fixed input length uniquely determine the static input, so a different true formula cannot serve as a substitute.

The verifier guesses candidate integers $1\le T'\le d^L$, $0\le a'_j\le T'$ satisfying these conditions, together with $0\le k<T'$,
and forms $w=\exp(i(\sum_j a'_j\arg\zeta_j+2\pi k)/T')$.
If the formula is false, no root $z$ of any actual cycle can equal either $w$ or $\overline w$.
Indeed, raising to the power $TT'$ and using independence of the phases shows that equality would require $T'a=Ta'$ or $T'a=-Ta'$.
In the first case the actual cycle would satisfy the conditions. The second case contradicts nonnegativity of the left-end count.

By the Baker--W\"ustholz bound for linear forms in logarithms of fixed algebraic numbers \cite{bw}, there exists a constant $C_0$ such that every nonzero integer vector
$k$ satisfies $|1-\prod_j\zeta_j^{k_j}|\ge\max(3,\|k\|_\infty)^{-C_0}$.
Indeed, subtract the nearest integer multiple of $2\pi i$ from the linear combination of logarithms by including one more term involving $\log(-1)$.
The absolute values of $T'a_j\mp Ta'_j$ are at most $2d^{2L}$, and raising points of the unit circle to the power $TT'$ increases distances by
a factor of at most $TT'$. Hence
\[
 |\operatorname{Re}z-\operatorname{Re}w|
 =\tfrac12|z-w|\,|z-\overline w|\ge2^{-O(L)} .
\]
The other particle-number bands are a constant distance away. For a false formula, every candidate value $2b+2t\operatorname{Re}w$
is therefore at least $2^{-CL}$ away from every level of the full spectrum.

If (ii) were possible, we could use the integers above and a single label as a witness. Compute both the candidate value and the output for that label
to precision $s=L^2$ and accept if the absolute value of their difference is at most $3\cdot2^{-s}$.
Approximating the fixed angles, performing the integer arithmetic, and computing the cosine all take polynomial bit time.
For a true formula, a corresponding root and label exist. For a false formula, the verifier always rejects once $L$ is sufficiently large. The finitely many small inputs
can be decided directly. Thus $\mathsf{TQBF}\in\mathsf{NP}$, implying $\mathsf{NP}=\mathsf{PSPACE}$.

%% file: readout.tex
\subsection{Readout probability for the Nagaj--Wocjan chain}\label{app:readout}
In the chain of local dimension $10$ introduced by Nagaj and Wocjan \cite[Sec.~II, Eqs.~(18)--(21) and~(26)--(32)]{nw},
gate positions correspond to sites occupied by free fermions on a path.
We bound the completion probability needed for the decision problem in \namerefsec{sec:nw} directly from the one-body density matrix.
For a circuit of width $N$ with $r$ layers, set $M=rN$ and $L=24M$.
As in Eq.~(18) of the cited work, add $21M$ blanks on the left and $M$ identity gates on the right.
Initially the rightmost $2M$ sites are occupied, and the work qubits occupy positions $22M+1,\ldots,22M+N$.
When gate $g$ of layer $k$ ($1\le g<N$) meets the $h$th pointer from the right,
the left site of the pair is $22M+(k-h)N+g$, since the symbols of each type preserve their relative order.
Thus the gate acts on the work qubits only when $k=h$. The initial identity gate in each layer acts trivially even when it straddles the boundary, and all other gates preserve the ancilla state $|00\rangle$.
Let $X$ be the particle count measured on the leftmost $22M$ sites.
If $X>M$, the $M$th gate lies at or to the left of site $22M$. For $m\le M$ the $m$th gate thus lies at or to the left of site $21M+m$, with at most $21M$ nongate symbols to its left. These can only be the blanks added on the left. Hence all of the first $M$ gates have passed every pointer. The sorting argument of \namerefsec{sec:index} ensures that the program configuration determines the data state even when exchanges are reversed. The computation is therefore complete.

Let $A$ be the negative of the adjacency matrix of the path and $P$ the one-particle projection onto the initially occupied sites.
The expectation of $X$ averaged over $[0,T]$ is
\[
 \mu_T=\frac1T\int_0^T \Tr\bigl((I-P)e^{-itA}Pe^{itA}\bigr)\,dt .
\]
With $D=L+1$, the eigenvalues and eigenvectors of $A$ are
$\lambda_j=-2\cos(j\pi/D)$ and $\phi_j(x)=\sqrt{2/D}\sin(jx\pi/D)$.
The eigenvalues are distinct, and the product-to-sum identity for sines gives
\[
 \sum_{j=1}^L |\phi_j(x)|^2|\phi_j(y)|^2
 =\frac{1+(\mathbf1_{\{x=y\}}+\mathbf1_{\{x+y=D\}})/2}{D}.
\]
Summing over $x\le22M<y$ gives the infinite-time average
$\mu_\infty/M=(44M+1)/(24M+1)\ge9/5$.

Write $P_{jk}$ for the entries of $P$ in the eigenbasis. For $j\ne k$ we have
$(I-P)_{kj}P_{jk}=-|P_{jk}|^2$, so
\[
 |\mu_T-\mu_\infty|
 \le\sum_{j\ne k}|P_{jk}|^2
          \min\left(1,\frac{2}{T|\lambda_j-\lambda_k|}\right).
\]
Put $K=\lfloor M/1024\rfloor$. Terms with either $j$ or $k$ among the $K$ indices at either end of the spectrum
contribute at most $4K$ in total, since $\sum_k|P_{jk}|^2=P_{jj}\le1$. For the remaining terms,
\[
 |\lambda_j-\lambda_k|
 =4\sin\frac{(j+k)\pi}{2D}\sin\frac{|j-k|\pi}{2D}
 \ge \frac{8(K+1)}{D^2}.
\]
Since $\sum_{jk}|P_{jk}|^2=2M$, taking $T=2^{22}D$ gives
\[
 \frac{|\mu_T-\mu_\infty|}{M}
 \le\frac{4K}{M}+\frac{D^2}{2(K+1)T}\le\frac{57}{8192}.
\]
As $X\le2M$, the completion probability satisfies $p_{\rm done}\ge\Pr(X>M)\ge\mu_T/M-1>19/24$.
The program words of completed configurations are orthogonal to those of all remaining configurations.
Thus, for a circuit with error probability at most $1/3$, the time-averaged acceptance probability for the output-qubit measurement defined by $Q=(I+Z)/2$
is at least $19/36$ on yes instances and at most $17/36$ on no instances.
This proves BQP-hardness for $\delta=1/36$.\hfill$\square$

%% file: wall.tex
\section{A three-state chain with walls and no regular transfer matrix}\label{sec:wall}

\subsection{Summing over open intervals and computing local states}

In spin chains with holes and in models that decompose into clusters, one can sum the statistical weights of open intervals over configurations of the degrees of freedom that divide the chain \cite{yangHoles,hidaClusters}. Suppose that once we specify the interval lengths, we are left with independent open chains. Once we know the spectrum for each interval length, we still need to sum over all possible arrangements of intervals. We give an example in which a single generating function yields both the probability of finding a wall and the distribution of interval lengths.

Write the single-site basis as $f,u,d$ and call $d$ a wall. In this section alone, $d$ labels a basis state. Take the nearest-neighbor interaction to be
\begin{equation}\label{eq:wall}
 h=(|uf\rangle-|fu\rangle)(\langle uf|-\langle fu|)
                    +2|uu\rangle\langle uu|.
\end{equation}
We supplement the exchange term of a minimal Motzkin model \cite[Eq.~(58)]{motzkin} with a diagonal term for adjacent pairs of $u$'s. The coefficient 2 of the latter term cancels the density-density interaction within each open interval. Every bond term that touches a wall vanishes, and $|d\rangle\langle d|$ is conserved at each site.

\resultitem{Proposition}{prop:wall}{A three-state chain with walls}{
For the interaction \eqref{eq:wall}, both $f_\beta$ and $\rho_k$ on any fixed interval are easy to compute. Although the number of sectors specified by the positions of all the walls grows exponentially, open intervals of length at most $O(s+k+1)$ suffice for the approximation.}

\lead{The weight of a single interval}
Let $w_l$ be the partition function of an open chain of length $l$ with no walls, and set $w_0=1$. In terms of $n=|u\rangle\langle u|$ and $s^+=|u\rangle\langle f|$, the interaction on an active bond is $n_1+n_2-s^+_1s^-_2-s^-_1s^+_2$. The Jordan--Wigner transformation gives the second quantization of the Laplacian of a path graph. Hence
\[
 w_l=\prod_{j=0}^{l-1}\bigl(1+e^{-\beta(2-2\cos(\pi j/l))}\bigr).
\]
For example, $w_1=2$ and $w_2=2(1+e^{-2\beta})$. Since $\log w_l$ is a Riemann sum for a smooth function, we have $\log w_l=l\log\lambda+O(1)$ for some $\lambda>0$. Set $W(z)=\sum_{l\ge0}w_l z^l$. Since $zW(z)$ increases strictly from zero to infinity on $[0,1/\lambda)$, there is a unique $t$ satisfying
\begin{equation}\label{eq:renewal}
             tW(t)=1,\qquad 0<t<1/\lambda.
\end{equation}

\lead{Summing over the number of walls}
Let $A_L$ be the partition function of the open three-state chain of total length $L$. Cutting at the first wall gives $A_L=w_L+\sum_{l=0}^{L-1}w_l A_{L-l-1}$, so the generating function is $W(z)/(1-zW(z))$. The denominator has a simple zero at $z=t$. At every other point of the same modulus, the triangle inequality is strict because $w_0,w_1>0$. Subtracting the principal part at the pole and applying Cauchy's estimate to the analytic remainder gives, for some $0<\theta<1$,
\[
 A_L=t^{-L}\{(t\mu)^{-1}+O(\theta^L)\},\qquad
 q_l=t^{l+1}w_l,\qquad \mu=\sum_{l\ge0}(l+1)q_l=1+t^2W'(t).
\]
Indeed, the coefficient of $1/(1-z/t)$ at $z=t$ is $W(t)/[t(W(t)+tW'(t))]=1/(t\mu)$. For example, at $\beta=0$ we have $w_l=2^l$, $t=1/3$ and $\mu=3$, in agreement with $A_L=3^L$. Closing the chain by adding one bond leaves the limiting pressure unchanged. Thus $f_\beta=\beta^{-1}\log t$.

\lead{Locating the observation window among the intervals}
In the bulk of an open chain, consider the event that a wall occurs at a specified site and the successive runs of active sites between walls to its right have lengths $l_1,\ldots,l_a$. Its probability is the product of the partition functions of the two exterior open chains and $\prod_i w_{l_i}$, divided by $A_L$. Counting the walls at both ends, the specified segment has length $1+\sum_i(l_i+1)$. Thus, as the lengths on both sides tend to infinity, the probability tends to
\[
             \frac{t^{1+\sum_i(l_i+1)}}{t\mu}\prod_i w_{l_i}
                   =\frac{1}{\mu}\prod_i q_{l_i}.
\]
The probability of a wall at a given site is therefore $1/\mu$. Conditional on this wall, the lengths of successive active intervals to its right are independent with common distribution $q$. By uniqueness in one dimension \cite[Sec.~6]{bluhm}, the local limit on the infinite chain coincides with \eqref{eq:rho}.

Take the window to be $1,\ldots,k$. Specify the last wall at or to the left of site 0 and the first wall at or to the right of site $k+1$. Also choose a configuration of walls inside the window. The conditional state is a product of the wall projectors and the open-chain Gibbs states of the active intervals, each restricted to the window. Off-diagonal matrix elements between distinct wall configurations vanish. Truncating the weighted sum at exterior distances $M$ on both sides incurs an error of at most $2\mu^{-1}\sum_{l\ge M}(l+1)q_l$, since there are at most $l+1$ ways to place an interval of length $l$ so that it contains a given site. As $q_l=O((t\lambda)^l)$, it suffices to take $M=O(s+k+1)$. Sectors with an exterior wall at infinity have zero weight.

\lead{Bit complexity}
Choose a fixed interval with rational endpoints containing $t$ in its interior and lying inside $(0,1/\lambda)$. On this interval the tail of the series is uniformly exponentially small and $(zW(z))'\ge1$. If interval arithmetic leaves the sign undetermined, we can bound the error in the root by the magnitude of the residual itself. Thus truncation after $O(s+1)$ terms and bisection suffice.

Let $K_l$ denote the path Laplacian. The one-particle correlation matrix on each active interval is $(I+e^{\beta K_l})^{-1}$. The eigenvalues of $K_l$ lie in $[0,4]$, and each matrix entry can be computed to $s+O(\log(s+2))$ bits in polynomial time. Wick's rule reduces even-parity correlations within an interval to determinants or Pfaffians of fixed size. Odd-parity components vanish. Even when $w_l$ grows exponentially, its integer part takes only $O(l)$ bits. There are $2^k O(M^2)$ choices of the configuration inside the window and the two endpoints. The bit complexity is therefore polynomial, including the guard bits needed for the sums and products.

In this example, the conserved labels specify the boundaries of the open intervals, and \eqref{eq:renewal} then eliminates those labels. Without this second step, knowing the eigenvalues in each sector would still leave us without an algorithm for computing the free energy density.

%% file: obstruction.tex
\subsection{Reflection at a wall rules out every block size}\label{app:exclude}

\resultitem{Proposition}{prop:obstruction}{Obstruction to a regular transfer matrix}{
The periodic sum of the interaction \eqref{eq:wall} cannot satisfy \eqref{eq:fund} for any fixed block size $b$.}

\lead{Propagation near the regular point}
Assume \eqref{eq:fund} and set $A=T(0)^{-1}T(u)$ and $Q_n=[u^n]\log A$. Since the transfer matrices commute, each $Q_n$ commutes with $H$. Throughout the argument, we first fix the order in the formal power series and then take the ring sufficiently large compared with that order. Each $Q_n$ is a sum of densities supported on at most $n+1$ consecutive blocks. Moreover, for a local operator $O$, the support of each coefficient of $AOA^{-1}$ extends at most one block to the left of the support of $O$, and that of each coefficient of $A^{-1}OA$ extends at most one block to the right. We choose left and right according to the direction of transfer.

To see both facts, introduce an independent variable at each vertex and cut the ring at a distant vertex whose variable is absent from the monomial under consideration. At that vertex $R=P$, so after removing the translation we can write the product as $G_{N-1,N}\cdots G_{1,2}$ with $G=PR=I+O(u)$. Products on separated sets of edges commute, so only monomials with connected support survive in the logarithm. In the conjugation, by the time the support reaches the block immediately to the left of the original support, the factors farther to the left have already acted. Reversing the order interchanges left and right. At each order we can choose an unused vertex sufficiently far away, so the choice of cut does not affect the result.

\lead{Restriction to the one-particle subspace}
On a ring without walls, consider the vacuum $\Omega=f^{\otimes L}$ and the one-particle states $|j\rangle=s_j^+\Omega$. Invariance of the one-particle subspace under $H$ alone does not suffice to apply the conjugation property above. We show that if a sum $Q$ of local terms of fixed range commutes with $H$, then it preserves this subspace.

First, put $D_i=|d\rangle\langle d|_i$. Then $[D_i,Q]$ has finite support and commutes with $H$. Let $W$ be its component mapping the sector without walls into a fixed sector with a wall at $i$. In $H_{\rm out}W=WH_{\rm in}$, compare the coefficients of $s^\pm$ at the site immediately to the left of the support. If the leftmost site of the support is active, $W$ intertwines both $s^\pm$ there. Since these generate the full matrix algebra on a two-dimensional space and act irreducibly, we can factor out the identity at that site. Continuing up to the first output wall, we find that the hopping term on the output side vanishes there. Hence $Ws^+=Ws^-=0$, which implies $W=0$. Applying the argument at every $i$ and also to $Q^\dagger$ shows that the sector without walls is a reducing subspace for $Q$.

On a ring without walls, the momenta after the Jordan--Wigner transformation satisfy $e^{\mathrm iqL}=(-1)^{p-1}$ in the sector with $p$ particles. The energy is a sum of $2-2\cos q$ over distinct modes, so the kernel is spanned by $\Omega$ and $v=\sum_j|j\rangle$. Write $Q\Omega=c\Omega+\gamma v$. For sufficiently distant sites $i,j$, locality gives $\langle i,j|Qv\rangle=2\gamma$. Since $Qv$ also belongs to the kernel, $\gamma=0$. The same argument for the adjoint rules out transitions to the vacuum.

After subtracting $cI$ from $Q$, we have $Q|j\rangle=[Q,s_j^+]\Omega$, so all output particles lie within a fixed distance of $j$. Let $W_p$ denote the component mapping one particle to $p\ge2$ particles. Among its nonzero matrix elements choose one that maximizes the distance between the leftmost and rightmost output particles. Among those attaining this maximum, minimize $a-j$, where $a$ is the leftmost output position and $j$ is the input position. Compare the two sides of $H_pW_p=W_p H_1$ at the output obtained by moving the leftmost particle one step farther left. The right-hand side vanishes by maximality of the distance, while the chosen matrix element gives a nonzero contribution on the left. The only other possible contribution comes from moving the rightmost particle of this new configuration one step inward. Its leftmost particle would be at $a-1$, contradicting minimality. Thus $W_p=0$. The same holds for the adjoint, so the one-particle subspace reduces every $Q_n$.

\enlargethispage{\baselineskip}
\lead{The contradiction from reflection}
Compress $Q_n$ to the subspace with one particle in a long open interval and walls everywhere outside it. Since the corresponding projection commutes with $H$, the compression commutes with the path Laplacian. The latter is real symmetric with simple spectrum, so the compression is symmetric under transposition. By locality, matrix elements between distinct sites far from both ends agree with those on the ring without walls. Since we can place the two ends arbitrarily, each $Q_n$ is symmetric under transposition on the one-particle subspace of the ring without walls as well.

This banded matrix is also translation invariant because it commutes with the periodic one-particle Laplacian. Indeed, if the outermost diagonal is at distance $r$, the entries of the commutator at distance $r+1$ are differences of consecutive entries along that diagonal. The diagonal is therefore constant. Subtracting it as a multiple of a power of the shift and proceeding by induction proves the claim. Consequently, the one-particle restriction $A_1$ and its inverse $A_1^{-1}$ are both symmetric and translation invariant at each order.

The position projector $|j\rangle\langle j|$ is the compression of the local operator $n_j$. The $(i,j)$ entry of $A_1|j\rangle\langle j|A_1^{-1}$ is $(A_1)_{ij}(A_1^{-1})_{jj}$, and the second factor has constant term 1. The bound on leftward propagation thus gives $(A_1)_{ij}=0$ for $i$ sufficiently far to the left of $j$. Symmetry and translation invariance give the same bound to the right. The same reasoning applies to the inverse. Now divide $A$ by its eigenvalue on the vacuum. After we subtract the vacuum expectation of each $Q_n$, its one-particle matrix is determined by $[Q_n,s_j^+]\Omega$ and is therefore independent of the ring length at each order.

Thus, on the infinite line, $A_1$ and its inverse are Laurent polynomials in $\mathbb C[[u]][z,z^{-1}]$ whose product is 1. Since the coefficient ring is an integral domain, the difference between the highest and lowest degrees is additive under multiplication. Both polynomials must therefore be monomials. As $A_1(0)=I$, the exponent of the shift is zero. Yet by \eqref{eq:fund} the first-order coefficient is a nonzero multiple of $2-z-z^{-1}$ plus a scalar. This is a contradiction.\hfill$\square$

%% file: colour.tex
\section{Single-site thermal averages in isospectral chains}\label{app:colour}

\subsection{Measurements that erase or retain the sign of a cycle}

\resultitem{Proposition}{prop:colour}{Two fixed chains with two colors}{
There exist two translation-invariant, real symmetric nearest-neighbor interactions of local dimension $737$ and a common diagonal single-site operator $O$ with the following properties. The two energy spectra agree, including multiplicities, on every finite open chain. At $\beta=1$, the common free energy density is easy to compute. For one chain, $\langle O\rangle$ is easy to compute. For the other, it is easy to compute if and only if $\#\mathrm P_1\subseteq\mathrm{FP}$.}

We first explain where counting enters the argument and then construct the two-site rules. Throughout, we measure the length of a path or cycle by its number of vertices. Set $g=1/4$ and let $A_l^\pm$ denote the signed adjacency matrix of a cycle of length $l$. The superscript is the product of the edge signs around the cycle. By changing the phases at the vertices, we can concentrate the sign on a single edge. Write $C_l^\pm=\Tr\exp(g A_l^\pm)$ and $\Delta_l=C_l^+-C_l^-$.

\resultitem{Lemma}{lem:counting}{Construction}{
There is a chain with one wall state, 168 data states, and 284 head states per site. A pair of adjacent walls has energy $-1$, and local moves have transition amplitudes $\pm1/4$. Between walls, mismatched bonds further divide the chain into independent intervals. Each connected component of the configuration graph of an interval is an isolated vertex, a path or a cycle. Each component that admits a move contains one head. Every cycle occupies the entire interval between two walls and traverses the edge joining the starting points of two copies exactly once. When there are $m$ sites between the walls, the cycles have length $L_m=4m^2+2m$, and the products of the edge signs of $-4H$ satisfy
\[
 \sum_{\gamma\ {\rm cycle}}\epsilon_\gamma=4^{m-1}c_m,\qquad 0\le c_m\le7^{m-1}.
\]
The function $1^m\mapsto c_m$ belongs to $\#\mathrm P_1$, and the value of any counting function in this class on a unary input can be recovered in polynomial time from a polynomial number of initial terms of this sequence. Ignoring signs, we can count the paths and cycles of each length in polynomial time for each choice of boundary conditions on the interval.}

Assign each head a color $a=\pm1$ that it retains in every transition. Only heads carry a color. The local dimension is then $1+168+2\cdot284=737$. Let $O$ take the value $a$ on a head and zero elsewhere. In the counting chain we retain the original edge signs, and in the comparison chain we make all signs positive. In both chains, we then multiply the sign by $a$ only on the edge at the left wall that joins the starting points of the two copies. On paths, all signs can be removed. On a cycle the two colors give sign products $\{\epsilon_\gamma,-\epsilon_\gamma\}$ in one chain and $\{1,-1\}$ in the other. Thus the spectra agree, including multiplicities, on each interval. They continue to agree when we sum the Hamiltonians on independent intervals and take the direct sum over all partitions. An interval touching an outer endpoint with no actual wall cannot contain a cycle, so this conclusion holds for open chains of every length.

\subsection{The color difference in the thermodynamic limit and recovery of the integers}

Introduce an auxiliary field $-u\sum_i O_i$. For a single cycle, the two colors contribute
\[
 e^{u} C_{L_m}^{\epsilon_\gamma}+ e^{-u} C_{L_m}^{-\epsilon_\gamma}
  =\cosh u\,(C_{L_m}^++C_{L_m}^-)+\epsilon_\gamma\sinh u\,\Delta_{L_m}.
\]
A path contributes $2\cosh u$ times its trace. Components without a head are unchanged. Let $B_m(u)$ be the sum for the segment between walls obtained by retaining only the even terms in $u$ on every independent interval, and set $B_0=1$. If a cycle occurs, its interval occupies the entire segment between the walls. There are therefore no products of odd terms, and the sums between walls for the two chains take the form
\[
 B_m(u)+b_m\sinh u\,\Delta_{L_m},\qquad
 b_m=4^{m-1}c_m\ \text{or}\ 4^{m-1}r_m\quad (m\ge1),
\]
respectively. Here $r_m$ is the number of words of length $m-1$ accepted by the automaton described below. It can be computed from a power of the transition matrix.

Set $B(z,u)=\sum_{m\ge0}B_m(u)z^m$ and $S(z)=\sum_{m\ge1} b_m\Delta_{L_m}z^m$. Including the weight $e$ for adjacent walls, the generating function for the segment up to the next wall is
\[
 K(z,u)=z\bigl(e-1+B(z,u)+\sinh u\,S(z)\bigr).
\]
The pressure is $-\log t(u)$, where $t(u)$ is the smallest positive root of $K(t(u),u)=1$. Indeed, for a periodic chain with at least one wall, the generating function for the partition function divided by the chain length is $\sum_{k\ge1}K^k/k$. For a configuration with $k$ walls, there are $k$ choices of a distinguished wall, and the number of possible positions of that wall equals the chain length. Conventions for short rings affect only finitely many terms.

Let $\lambda$ be the exponential growth rate of the partition function of an open chain without walls at zero field. Cutting one bond changes the logarithm of the partition function by at most 1. Concatenating copies of a chain of length $m$ and taking the limit shows that the partition function of one copy lies between the bounds $e^{\pm1}\lambda^m$. Even after adding the bonds to the two walls, we have $e^{-3}\lambda^m\le B_m(0)\le e^3\lambda^m$. Hence $t=t(0)<1/\lambda$. The root is simple, and there is no other root of the same modulus because the weights of lengths 1 and 2 are both positive. The contribution from configurations without walls has a radius of convergence greater than this root. For small complex fields, the weights grow by a factor of at most $e^{m|u|}$. Thus, after factoring out the zero, the logarithm of the remaining factor is analytic on a common disk of slightly larger radius. This also justifies interchanging differentiation and the limit. Using $B_u(z,0)=0$, we obtain
\begin{equation}\label{eq:colour}
 \langle O\rangle=-t'(0)/t=\frac{S(t)}{t^{-1}+t B_z(t,0)} .
\end{equation}

At zero field, $B$ suffices for both chains. In the counting procedure below we include a factor of 2 in the weight of each component with a head. Near the root, the tails of $B,B_z$ decay geometrically, so $O(s+1)$ terms suffice. The truncated series for $K$ has positive coefficients and slope at least $e$, so bisection yields the root. The series $S$ for the comparison chain is likewise easy to evaluate. If $\#\mathrm P_1\subseteq\mathrm{FP}$, the same holds for the counting chain.

Conversely, if $\langle O\rangle$ is easy to compute for the counting chain, we can compute the denominator independently to obtain $S(t)=\sum_m c_m W_m$, where $W_m=4^{m-1}t^m\Delta_{L_m}$. Lifting closed walks on the cycle to the line shows that only odd winding numbers contribute to the difference between the two signs. The shortest walks winding once give a lower bound. Counting all walks ending at $ql$ gives an upper bound. Thus
\[
 4l\,\frac{g^l}{l!}\ \le\ \Delta_l
 =4l\sum_{\substack{q\ge1\\q\ \mathrm{odd}}}\sum_{j\ge0}
 \frac{g^{ql+2j}}{j!(ql+j)!}
 \ \le\ 4l\,e^{g^2+g}\frac{g^l}{l!}.
\]
Since $L_{m+1}-L_m=8m+6$, we have $\sum_{j>m}7^{j-1}W_j<W_m/8$ for all sufficiently large $m$. Compute the finitely many initial counts directly. At each subsequent step, subtract the terms already recovered, divide by $W_m$, and round to the nearest integer. The smallest weight for $m\le M$ is at least $2^{-O(M^2\log(M+2))}$. Rounding is unambiguous if we recompute the residual at the original precision at every step and keep the error in each weight below $1/(64M7^M)$ times the smallest weight. Since $\sum_m7^{m-1}|W'_m|$ converges in a fixed neighborhood of the root, $O(M^2\log(M+2))$ bits of precision suffice. This proves the proposition assuming the construction lemma. We now prove the lemma.

%% file: counting.tex
\subsection{The language of rows}

We describe the construction before introducing the two head colors. For an earlier use of chain length to encode a unary input, see \cite{gottesmanIrani}. Here the number of sites between walls specifies the area of a computation tableau. A single scan checks the conditions within rows, and a sum over signs checks the conditions between adjacent rows.

\subh{Words and the vertical condition}

Let the interval have length $m\ge1$, and put $n=m-1$. Place $\#$ at a virtual position 0 and letters from the alphabet
\[
 \mathcal A=\{00,01,10,11,U,\#, !\}
\]
at the subsequent positions $1,\ldots,n$. Each letter has a top color $x$ and a bottom color $y$, both in $\mathbb F_2^2$. The delimiters $\#, !$ have color $00$ on both sides, and $U$ has color $11$ on both sides. The digit 0 has color $01$ and the digit 1 has color $10$. For example, the letter $10$ has the color of the digit 1 on top and that of the digit 0 on the bottom.

A row runs from one delimiter up to but excluding the next. The first row begins with the virtual $\#$, and the intermediate rows begin with $\#$. The last row, and only that row, begins with $!$. Let $w$ be the width of the last row, including its delimiter. We give the conditions within a row below. The vertical condition is
\[
 y_i=x_{i+w\bmod m}\qquad(0\le i<m). \tag{F.1}
\]
This condition automatically forces all rows to have width $w$. Indeed, rotation by $+w$ preserves the set of delimiters and sends the last delimiter to its immediate successor at position 0. Since the rotation preserves cyclic order, it sends every delimiter to its successor. The same reasoning aligns the positions of $U$ in all rows. Let $c_m$ be the number of words satisfying both the conditions within rows and the vertical condition.

\subh{What a row represents}

After the initial delimiter, each side of a row has the format
\[
 (a_1p_1)\cdots(a_kp_k)\ U\ j_2j_1j_0 b\ (u_1v_1)\cdots(u_tv_t).
\]
The width is $w=2k+6+2t$, with $t\ge1$. The counter $a$ and the cyclic program $p$ are both written least significant bit first. The instruction state $j\in\{0,\ldots,7\}$ is written in three bits, most significant bit first, and $b$ is a register. The cyclic order of the tape is $u_1\cdots u_t v_t\cdots v_1$, with $u_1$ the read/write position. We allow $j=7$ only when $b=0$. A dummy string has all digits set to 0 with $U$ left in place.

\begin{itemize}
\item \emphjp{First row.} The top is a dummy string. On the bottom, $a_i=p_i$, $a_1=0, a_k=1$ and $k\ge2$. The control, register and tape are all zero.
\item \emphjp{Intermediate rows.} The top is the input and the bottom is the output. Decrement the counter by 1, forbidding underflow. Extract $z=p_k$ and set the program on the bottom to $(z,p_1,\ldots,p_{k-1})$. Process this one instruction bit as described below.
\item \emphjp{Last row.} On the top, the counter is 1 and the control satisfies $j=7,b=0$. The program and tape are arbitrary. The bottom is a dummy string.
\end{itemize}

The top and bottom of each row have the same format, with $U$ in the same position. Before imposing the vertical condition, we allow $k=1$ for both intermediate and last rows.
The minimum widths of the first and last rows are 12 and 10, respectively. When both rows have minimum width, only one program bit and two tape bits in the last row are free. Thus $r_{22}=8$ for the comparison chain.
In a tableau satisfying the vertical condition, every row inherits $k\ge2$ from the first row.

If $j=7$, leave the control and tape unchanged. Otherwise, if $z=1$, increment $j$ by 1, forbidding an increment from $j=6$. If $z=0$, perform the operation in the table and reset $j$ to 0 unless the computation accepts. For example, $j=6,b=1,z=0$ yields $j=0,b=1$. All unspecified quantities remain unchanged.

\begin{center}\small\begin{tabularx}{.9\linewidth}{@{}llX@{}}\toprule
$j$ & Bits consumed & Operation\\
\midrule
0 & 0 & Rotate the tape one position to the left\\
1 & 10 & Rotate the tape one position to the right\\
2 & 110 & $b\gets 1-bu_1$\\
3 & 1110 & $u_1\gets b$\\
4 & 11110 & Set $b$ freely to 0 or 1\\
5 & 111110 & If $b=1$, rotate the tape one position to the right\\
6 & 1111110 & If $b=0$, enter $j=7$ and accept\\
\bottomrule\end{tabularx}\end{center}

A tableau of $r$ rows has $r-2$ intermediate rows, so the initial counter is $r-1$. Thus $r$ is odd, and the program reads the ordinary binary expansion of $r-1$ cyclically, starting with the most significant bit. Padding with leading zeros is forbidden.

\subh{Size of the finite automaton}

The physical rules use a deterministic partial automaton $\mathcal M$ that reads the word in this order, omitting the virtual first letter. It has initial state $s_0$ and a unique accepting state $f_0$. We generate its finite transition table as follows.

\begin{itemize}
\item For the first and last rows, check the prescribed constants at each position, the program and counter pairs, and the parity of the tape length.
\item In the counter of an intermediate row, given a borrow $k_0\in\{0,1\}$, the next value of a digit $x$ is $x\oplus k_0$ and the new borrow is $k_0(1-x)$. Start with borrow 1 and end with borrow 0. To check the rotation of the program, it suffices to remember its first output bit and the preceding input bit.
\item Enumerate the four control bit pairs and the first $u$ pair using the table above. Share branches that admit the same set of suffixes. When the tape stays in place, including during a write or a read, compare all bits after the first $u$ directly.
\item For a left rotation, check $v'_1=u_1$, $u'_i=u_{i+1}$, $v'_{i+1}=v_i$ and $u'_t=v_t$. For a right rotation, exchange input and output. Thus only two bits need to be carried over to the next pair.
\end{itemize}

Read each control word most significant bit first. In the prefix tree for the four control bit pairs and the first tape bit pair, merge isomorphic subtrees with identical transition targets, working from the leaves upward. The resulting automaton has 92 states and 188 edges, with two states of indegree 10. In one of these states, the transitions for the first tape bit pairs $00,11$ both lead to the state $V$ that checks the remaining tape for equality. First split the source of these two transitions. Duplicating its outgoing edges increases the indegree of $V$ from 10 to 12. Then split $V$. In each split, fix an arbitrary order on the incoming edges and leave only the first 5 at the original state. Distributing the incoming edges and copying the outgoing edges to both states preserves the language and the uniqueness of the path for each input. The result has \emphjp{94 states, 192 edges and maximum indegree 7}. Index the edges entering each state by distinct letters $g$ of $\mathcal A$.

\subsection{What computations can the tableau encode?}

\subh{Separating the contributions of the divisors}

For any odd $H$, take $2^p$ to be the smallest power of 2 greater than or equal to $64(H+1)$. Use the same $p$ for all odd divisors $J\mid H$. Since the number of rows in a tableau of area $m=2^p J$ is odd, $r\mid J$. For each $r\ge3$ this determines $w=m/r$, $k=\operatorname{bits}(r-1)$ and $2t=w-2k-6$. The tape is initially all zero, and the computation can move at most $r-2$ steps. When the tape length satisfies $2t>2H+2$, the regions visited in the two directions around the cyclic tape cannot meet. Even the distant positions are uniquely determined in every row. The number $B(r)$ of accepting computations is therefore independent of the width. Put $B(1)=0$. Thus
\[
 c_{2^p J}=\sum_{r\mid J} B(r),\qquad
 B(H)=\sum_{J\mid H}\mu(H/J)c_{2^p J}. \tag{F.2}
\]
To implement this inversion, it suffices to process the divisors in increasing order and subtract previously computed contributions. This takes time polynomial in the value of $H$. We will choose $H$ to be polynomial in the original unary input length.

\subh{Short cyclic programs}

We explain how one pass through a program of constant length can simulate one transition of a fixed tape machine with binary branching. The binary program in the tableau depends on the machine. The local rules are common to all machines.

Represent a blank by the all-zero string and the input symbols 0 and 1 by distinct nonzero codes. Divide the tape into blocks of $b_0$ bits each. Each block contains the machine's tape symbol, the state to be read when the head arrives, workspace and a field that always holds 0. Unconditional moves let us visit a specified relative position, perform an operation and return. Applying NAND to the permanent zero gives $b=1$. Writing this bit to the workspace provides a constant 1. Starting with $b=1$ and applying NAND first with $x$ and then with the constant 1 gives $b=x$. Thus NAND and write operations suffice to execute any fixed Boolean circuit. The two outcomes of the random-bit instruction produce distinct tableaux.

In one pass, compute the new symbol, state and direction from the current state, symbol and choice bit, storing the results in temporary fields. Write the new symbol at the current position and the new state in the state fields of both neighboring blocks. The value on the unused side has no effect because the state is always overwritten just before a visit. Handle halting and acceptance, then load the direction into $b$. Moving left $b_0$ times unconditionally and then right $2b_0$ times conditionally brings us to the start of one of the two neighboring blocks. Here we name the directions after the tape rotation instructions. Before the simulation, replace each stationary transition by two moves.

To embed an input $x$, reserve the all-zero state field for the initial visit only and give all actual transition targets nonzero codes. On every pass, visit $|x|$ successive blocks starting at the current position, propagate a flag indicating the first pass to the workspace of the next block, and return to the current position. Write the bits of $x$ into the symbol fields only on the first pass. Recompute the flag at the start of every pass. Set each workspace field before reading it, leaving all other information intact. Since each block requires only a constant number of instructions, one pass has bit length $O(|x|+1)$.

Prepend as many identity operations $100$ (right, left) as needed. Since every instruction ends in 0, the resulting program represents a binary integer $P$ with most significant bit 1 and least significant bit 0. Setting $H=P+1$ gives an execution time of $H-2$ bit steps. After acceptance the machine enters an absorbing state. After rejection it enters a state from which it can never accept. Adding a number of identity operations linear in $|x|$ allows us to accommodate any prescribed bound of $2^{O(|x|)}$ steps, even accounting for the length of a pass. Encoding the program requires no change to the physical parameters.

\subh{Normalizing the count}

For any $F\in\#\mathrm P_1$, convert the computation on input $1^n$ to a deterministic verification of a witness of fixed length $\ell(n)$. In the event of early termination, require the unused bits to be zero. Use a fixed machine that takes $x=\operatorname{bin}(n)$ and generates $1^n$.

We can arrange for the machine to reach a decision at the same time for every witness. For example, compute a polynomial bound from the input length, allocate a tape region of fixed length and record one choice bit at each of $\ell(n)$ positions. Then implement each transition of the verifier by a fixed number of sweeps back and forth over the entire region. Each sweep can read the old local information and write a radius-one update on another track. After halting, use an update that simply copies the previous contents. The choice of boundaries, the distance of each sweep and the counter updates are independent of the witness. Incorporate local branching into the state transition table, equalizing the lengths of the branches. The running time remains polynomial in $n$.

On every pass up to and including acceptance, execute the choice instruction exactly once before the acceptance test. Use its value only on passes that need it. Every accepting history enters the absorbing state after the same number $G(n)$ of choices. To compute $G(n)$, run the same computation with the all-zero witness and count the choices up to the decision time. The decision time is known even if the machine rejects. Consequently,
\[
 B(H)=2^{G(n)-\ell(n)}F(1^n),\qquad H=\mathrm{poly}(n). \tag{F.3}
\]
Each extra choice appears as $b$ in a distinct row, so it contributes to the number of tableaux even if later erased. By (F.2) and (F.3), it suffices to know $c_1,\ldots,c_M$ for $M=\mathrm{poly}(n)$. Conversely, $1^m\mapsto c_m$ itself belongs to $\#\mathrm P_1$. Simply guess each letter using a unique fixed-length code, reject unused codes and check the within-row rules and (F.1).

\subsection{Complete rules for the two-site Hamiltonian density}

\subh{Basis}

Each site is a wall $\star$, a data cell $D$ or a head. Each symbol on the two tracks has a left and a right endpoint bit. On the head track, the symbol $l$ to the left of the head has bits 11, the head has 10 and the symbol $r$ to its right has 00. On the pointer track, the symbols $1,*,0$ have bits 11, 10 and 00, respectively. The pointer symbol $*$ is distinct from the wall $\star$.

\begin{center}\small\begin{tabularx}{.96\linewidth}{@{}lXr@{}}\toprule
Type & Information stored & States\\
\midrule
Wall & One type & 1\\
$D$ & $l/r$, one of 3 pointers, one of 7 letters, mask $u\in\mathbb F_2^2$ & 168\\
$R$ & Copy $c\in\{0,1\}$, one of 94 automaton states, pointer fixed at 1 & 188\\
$T$ & Copy, pointer 1 or 0, flag $b$, carried mask $v$ & 32\\
$L$ & Copy, one of 3 pointers, flag, carried mask & 48\\
$F$ & Copy, pointer fixed at 0, flag, carried mask & 16\\
Total &  & \emphjp{453}\\
\bottomrule\end{tabularx}\end{center}

The flag $b$ on the physical head is independent of the register bit in the tableau. The following rules specify arrows between two-site basis states. With signs $\epsilon=\pm1$, the interaction is
\[
 h=-|\star\star\rangle\langle\star\star|
 -\frac14\sum_{X\to Y}\epsilon(X,Y)
 (|Y\rangle\langle X|+|X\rangle\langle Y|). \tag{F.4}
\]
List each undirected edge only once. Information omitted from an arrow is preserved, and the default sign is $+1$. A move to the right always has the form $(\text{head},D_r)\to(D_l,\text{head})$ and a move to the left has the form $(D_l,\text{head})\to(\text{head},D_r)$. The data cells retain their relative order as the head moves. A turn at a wall changes only the head.

\subh{Four types of motion and turns at walls}

\emphjp{$R$ builds the word as it moves right.} For an edge $i\xrightarrow{a}j$ of $\mathcal M$, let $g$ be its index among the edges entering state $j$. Both pointers are 1. The rule is
\[
 R(j)D_r(g,u)\longrightarrow D_l(a,u)R(i),
 \qquad \epsilon=(-1)^{c\,u\cdot y(a)} .
\]
Compute the exponent of the sign modulo 2. At the right wall, $R(s_0)\star\to L(*,0,0)\star$. The arguments of $L$ are ordered as $L(p,b,v)$.

\emphjp{$L$ carries a mask to the left.} Exchange the roles of head and data while keeping the pointer symbol fixed at each physical position. The only allowed pairs of pointers on the data cell to the left and the head to the right are
\[
 (0,0),\quad(*,0),\quad(1,*),\quad(1,1).
\]
If $b=1$, exchange the masks of the data cell and the head. If $b=0$, each moves with its own mask. At the left wall,
\[
 \star L(1,b,v)\to\star T(1,b,v),\qquad
 \star L(*,b,v)\to\star F(0,b,v).
\]

\emphjp{$T$ advances the pointer as it moves right.} In physical order from left to right, the pointer pairs on the head and data cell change as follows.
\[
 (1,1)\to(1,1),\quad (1,*)\to(*,0),\quad(0,0)\to(0,0).
\]
In the middle rule, flip $b$ exactly when the letter passed is $!$. Each mask moves with its head or data cell. At the right wall, $T(0,b,v)\star\to L(0,b,v)\star$.

\emphjp{$F$ applies the final sign as it moves right.} Both pointers are 0. For a data cell with letter $a$ and mask $u$, the sign is $\epsilon=(-1)^{c\,u\cdot x(a)}$. Nothing else changes.

\emphjp{Connections between copies.} At the left wall, connect copies 0 and 1 of $\star R(f_0)$. At the right wall, for each fixed pair $b,v$, connect copies 0 and 1 of $F(0,b,v)\star$. This completes the rules.

The resulting table contains $2\cdot192\cdot4+2\cdot8\cdot28(3+4+1)+2+2\cdot8\cdot3+9=5179$ undirected edges. Each two-site word occurs on at most one edge. The direction of motion and the symbols $l,r$ distinguish incoming from outgoing moves. Determinism for $i,a$ makes the reverse $R$ move unique, and the incoming edge index makes the forward move unique. The side of the wall and the phase of the head distinguish the edges at walls. Thus the off-diagonal part has norm $1/4$ and $\|h\|=1$. Moreover,
\[
 h+I\succeq \tfrac34(I-|\star\star\rangle\langle\star\star|).
\]
Every open chain of length at least 2 has the all-wall product basis state as its unique ground state and a gap of at least $3/4$.

\subsection{What the count includes, even for invalid configurations}

\subh{Matched intervals}

The wall positions are fixed. Call a bond between two cells \emph{matched} if, on both tracks, the right endpoint bit of the left cell agrees with the left endpoint bit of the right cell. All moves between cells occur only on matched bonds and preserve both the match and the outer endpoint bits of the pair of cells. The positions of mismatches and the endpoint bits facing each mismatch are invariant, and the interaction across each such bond vanishes. We leave the outer endpoint bit of a pointer facing an actual wall free, since it can change during a turn.

In a maximal matched interval, the endpoint bits on each track are nonincreasing from left to right. The head track either contains no head and consists entirely of $l$'s or entirely of $r$'s, or has the form $l^{j-1}\text{head}\,r^{m-j}$. Likewise, the pointer track is all 1's, all 0's or a run of 1's and a run of 0's separated by a single $*$. The Hamiltonian vanishes if there is no head. When there is a head, the following argument applies.

\subh{A single copy consists entirely of paths}

Temporarily remove the connections between copies. Each vertex then has indegree and outdegree at most 1. In particular, the $T$ move $(1,*)\to(*,0)$ can be recognized by the left symbol $*$ on the output side. A turn at a wall and an ordinary move cannot compete, since the same side cannot hold both a wall and a data cell.

The phases $R,F$ move only to the right. No arrow returns to phase $R$, and no turn leads out of phase $F$. During $L$ the pointer stays at the same physical position. Each time $T$ passes $*$, that symbol moves one position to the left. This move is necessary to complete a round trip in phases $L,T$ and begin another. If all pointers are 1, $T$ stops at the right wall. If all are 0, $L$ stops at the left wall. Thus there are no directed cycles, and every component is a path with $O(m^2)$ vertices. For example, $4(m+1)^2$ is an upper bound on its length.

A path can have both connections between copies only if it starts at $R(f_0)$ next to the left wall and reaches $F$ at the right wall. Thus both ends must be actual walls, with no mismatch in between. Since $R$ encounters all the data, every pointer must initially be 1. Number the data cells $1,\dots,n$ from the physical right end to the left. As $R$ visits the data from $n$ down to 1, it follows the incoming edges backward. Thus the sequences of incoming edge indices that allow passage from start to finish are in bijection with the words accepted by $\mathcal M$. Every mask sequence is available independently for each word.

At the right wall the first $L$ sweep begins, and $*$ appears at the right end. The first leftward sweep puts it on data cell 1. The subsequent $T$ sweeps pass data cells $1,2,\ldots,n$ in this order at the pointer position, one per sweep. Finally, $L(*)$ becomes $F$ at the left wall. There is one $R$ sweep, $m$ sweeps in phase $L$, $m-1$ in phase $T$ and one in phase $F$, each with $m$ vertices. The path length in one copy and the cycle length after joining the two copies are therefore
\[
 p_m=(2m+1)m,\qquad L_m=2p_m=4m^2+2m. \tag{F.5}
\]
With neither connection, the two paths remain separate. With just one connection, they form a single path of twice the length. By choosing a phase $\pm1$ at each vertex, we can remove every sign from a path. On a cycle only the product of signs remains.

\subh{Summing over masks}

Regard the carried mask as occupying virtual position 0, with initial value $u_0=0$. An $L$ sweep with $b=1$ exchanges the carried mask with the masks at positions $1,\ldots,n$ in succession, cyclically shifting all masks by $i\mapsto i+1\pmod m$. The letter $!$ is at position $m-w$, and $b$ flips just once, when the pointer passes that data cell. Exactly $w$ sweeps in phase $L$ remain, including the one in that round. Thus the product of signs around the cycle through both copies is
\[
 \epsilon_{\rm loop}=(-1)^{\sum_{i=1}^{m-1} u_i\cdot (y_i\oplus x_{i+w\bmod m})}. \tag{F.6}
\]
The value left in the carried mask at the end is paired with $x_0=00$ at the virtual position. The initial value $u_0$ is fixed, so the comparison at $i=0$ is missing. But the top and bottom strings contain the same number of occurrences of the delimiter color. If all other comparisons agree, $y_0$ and $x_w$ must both have the delimiter color. Hence
\[
 \sum_{u_1,\ldots,u_{m-1}}\epsilon_{\rm loop}
   =4^{m-1}\mathbf 1_{\text{vertical condition (F.1)}}. \tag{F.7}
\]

\subh{Trace on an interval}

The quantity $\widehat B_m$ below refers to the construction before we introduce the two head colors. To obtain $B_m(0)$ of Appendix~F.2, double the background contribution of each independent component containing a head.

Set $g=1/4$. Write $P_l$ for $\operatorname{Tr}\exp(g\,\mathrm{Adj})$ on a path with $l$ vertices and $C_l^\pm$ for the corresponding trace on a cycle with $l$ vertices and sign product $\pm1$. To compute the \emph{background}, sum the contributions after replacing the trace of every cycle, regardless of its sign product, by the average $\bar C_l=(C_l^++C_l^-)/2$. This amounts to decomposing the two possible values of the actual trace as
\[
 C_l^\epsilon=\bar C_l+\epsilon\,\Delta_l/2,
 \qquad \Delta_l=C_l^+-C_l^-.
\]
Let $Z_m$ be the partition function of the $m$ sites between two walls and $\widehat B_m$ its background. Set $Z_0=\widehat B_0=1$ and count the weight of adjacent walls separately. Since an interval containing a cycle occupies the entire segment between walls, (F.7) gives
\[
 \boxed{Z_m=\widehat B_m+\frac{4^{m-1}}2 c_m\Delta_{L_m}.} \tag{F.8}
\]
Cancellation of signs occurs only in the coefficient of $\Delta$. The full positive partition function remains intact.

\subsection{Computing the background in polynomial time}

\subh{Counting paths by length in a matched interval}

For a single copy, specify whether there is an actual wall at each end. At each end without a wall, specify the outer endpoint bits of the two tracks. To count words without a head, enumerate the shapes of the tracks and include a factor of $7\cdot4=28$ for each data letter.

For words with a head, let $V_k$ be the total number of directed subpaths with $k$ vertices. Let $A_k$ count those whose first vertex has a connection between copies at the start, $D_k$ those whose last vertex has such a connection at the finish, and $J_k$ those satisfying both conditions. The total number of maximal paths of length $k$, the number with both connections and the number with exactly one connection are, respectively,
\[
 \begin{gathered} t_k=V_k-2V_{k+1}+V_{k+2},\qquad
 d_k=J_k,\\
 e_k=A_k-A_{k+1}+D_k-D_{k+1}-2J_k.\end{gathered}
\]
Indeed, a maximal path with $l$ vertices contains $\max(0,l-k+1)$ subpaths with $k$ vertices. Connections occur only at the ends of maximal paths. Thus the contribution to the background from words with a head is
\[
 \sum_k\big[2(t_k-d_k-e_k)P_k+e_k P_{2k}+d_k\bar C_{2k}\big]. \tag{F.9}
\]

We can obtain these counts by following paths forward. There are polynomially many choices for the initial head position, phase and pointer configuration. For a path starting in one of the phases $L,T,F$, neither the distance it can travel nor the presence of a connection at the finish depends on the data, flag or masks. Indeed, at the right wall every $F$ state has a connection for every flag and carried mask. These degrees of freedom contribute a factor $8\cdot28^{m-1}$.

For a path starting in $R$, keep track of the number of possible sequences of incoming edge indices for each state after reading $i$ letters. Initially set the count to 1 for every state. When counting paths with a connection at the start, initialize only $f_0$ to 1 with the head in the first position next to the left wall. The update is
\[
 v_{i+1}(q)=\sum_{q\xrightarrow{a}q'}v_i(q').
\]
The unread indices and all masks contribute a factor $7^{m-1-i}4^{m-1}$. For paths leaving phase $R$ at the right wall, retain only the component at $s_0$. Thereafter the data cannot affect where the path stops. This avoids having to decide separately for each mask whether a backward move into $R$ is possible.

\subh{Summing over mismatches and bounding the bit length}

For the background of a matched interval, label each end by $\bot$ if it has an actual wall and by its pair of endpoint bits otherwise. The first interval has left label $\bot$, and the last interval has right label $\bot$. In the interior, multiply successive contributions only when the preceding right label and the next left label are distinct bit pairs. Sum the products over all partitions with total length $m$. To do so, keep the length already used and the preceding right label as the state, then enumerate the length and both labels of the next interval and add the contributions. The partition into maximal matched intervals is unique, and for each fixed partition the Hamiltonian acts separately on the tensor factors.

Each path or cycle has an adjacency matrix of size $O(m^2)$ and maximum vertex degree 2. For $l$ vertices, the error in the trace from truncating the exponential series at order $K$ is bounded by $l\sum_{j>K}(2g)^j/j!\le l2^{-K}$. We can compute the traces of matrix powers using integers. For the average over cycle signs, it suffices to count closed walks with even winding number. Both the path trace and the average cycle trace are at least $l$, and each product has at most $m$ factors. We take the differences in integer arithmetic before forming sums of nonnegative products, so the relative error is at most $m2^{-K}$. The norm of each bond and the local dimension are fixed, so the total weight of the components is bounded by an exponential in the length. Thus $K=O(b+m+1)$ suffices for absolute error $2^{-b}$. We can use $(2\cdot4^K K!)^m$ as a common denominator, and the total bit length is polynomial. Hence we can compute $\widehat B_m$ in time $\mathrm{poly}(m,b)$.

Finally, if we ignore signs, the $R$ sweep succeeds precisely on the words accepted by $\mathcal M$. Since the masks are free, the number of cycles is $4^{m-1}r_m$. By (F.7), only the signed sum gives $4^{m-1}c_m$. This proves all the claims of the construction lemma.\hfill$\square$

%% file: fragmentation.tex
\section{Hilbert space fragmentation and local measurements}\label{app:fragmentation}

\subsection{Choice of local terms}

Let $H_L=\sum_i h_i$ be the Hamiltonian of a periodic chain. For a specified family of local terms, Moudgalya and Motrunich \cite[Sec.~II]{fragmentation} asked whether the dimension of the common commutant
\[
 \mathcal C_L=\{O:[O,h_i]=0\ \text{for all }i\}
\]
grows exponentially with the chain length. This formulation is natural when we seek a decomposition that survives independent variations of the coefficients of the terms.

The answer can depend on how we decompose a given Hamiltonian into local terms. For $H_L=\sum_i Z_i$, taking $h_i=Z_i$ gives the algebra $\mathcal C_L$ of all matrices diagonal in the computational basis. This algebra has dimension $2^L$. The choice
\[
 h_i'=Z_i+X_i-X_{i+1}
\]
gives the same periodic sum. For $L\ge3$, we have $[h'_{i-1},h'_i]=2\mathrm iY_i$ and $[h'_{i-1},Y_i]=-2\mathrm iZ_i$. Thus any operator commuting with every $h_i'$ must commute with all the Pauli matrices at every site. The commutant now has dimension 1.

\subsection{A definition in terms of the full Hamiltonian and local measurements}

Even if we consider only the time evolution generated by a fixed $H_L$, allowing an arbitrary basis would let us decompose every model into one-dimensional invariant subspaces simply by choosing an energy eigenbasis. We therefore require the measurements that specify the basis to be local.

\lead{Definition}
Fix the tensor product structure of the sites. We say that a model exhibits fragmentation, and write $H\in\mathcal D$, if there exist $r,L_0\in\mathbb N$ and $c>0$ such that for every $L\ge L_0$ we can choose a finite family of Hermitian operators $\{Z_{L,a}\}_a$ satisfying the following conditions.
\begin{enumerate}[label=(\roman*)]
 \item The support of each $Z_{L,a}$ lies within at most $r$ consecutive sites. Different supports may overlap.
 \item The operators commute pairwise, and every joint eigenspace is one-dimensional.
 \item The following space has exponentially growing complex dimension.
 \[
  \mathcal R_L=\{O:[O,H_L]=0,\ [O,Z_{L,a}]=0\ \text{for all }a\},
  \qquad \dim_{\mathbb C}\mathcal R_L\ge e^{cL}.
 \]
\end{enumerate}

The measured operators $Z_{L,a}$ need not themselves be conserved quantities. Each conserved quantity in this space is a function of the measurement outcomes and may depend on outcomes along the entire chain. We require neither translation invariance of the family of measurements nor an efficient procedure for constructing it from the chain length.

\subsection{Characterization by the configuration graph}

\resultitem{Proposition}{prop:components}{Number of connected components}{
Let $\{|x\rangle\}_x$ be the joint eigenbasis of a family satisfying (i) and (ii) above. Form an undirected graph by joining distinct vertices $x,y$ if and only if $\langle x|H_L|y\rangle\ne0$. The number of connected components of this graph equals $\dim_{\mathbb C}\mathcal R_L$.}

\lead{Proof}
By (ii), every operator commuting with all the $Z_{L,a}$ has the form $O=\sum_x o_x|x\rangle\langle x|$. Since
\[
 \langle x|[O,H_L]|y\rangle=(o_x-o_y)\langle x|H_L|y\rangle,
\]
we have $[O,H_L]=0$ if and only if $o_x$ is constant on each connected component. The projectors onto the components form a basis of $\mathcal R_L$.\hfill$\square$

The span of each connected component is invariant under time evolution. Conversely, if the span of a subset of basis vectors is invariant under time evolution at all times, differentiation at time zero shows that the matrix elements connecting this subset to its complement vanish. Thus the connected components are the minimal nonempty subsets of the basis whose spans are invariant in this sense.

For the models in Appendices~\ref{sec:wall} and~\ref{app:colour}, take a product basis that distinguishes the wall from all other symbols at each site. Every wall configuration occurs, and no edge joins two vertices with different wall configurations. Hence there are at least $2^L$ connected components. Moreover, the projector onto the subspace in which three consecutive sites are walls is a conserved quantity of length three. In each example, conservation of the wall positions implies membership in both $\mathcal D$ and $\mathcal L$.

\subsection{A fragmented chain satisfying injectivity}\label{app:nw-fragmentation}

Consider the periodic sum of the Nagaj--Wocjan interaction $h=-J_U$ of \namerefsec{sec:nw}. Use the product basis that resolves the program symbol and data bit at each site. Every bond term annihilates all words consisting entirely of symbols of species $X$ or entirely of symbols of species $Y$. Thus at least $4^L+6^L$ vertices of the configuration graph are isolated, so the chain belongs to $\mathcal D$.

Since $h$ changes the program symbols on both sites, both partial traces vanish and $h$ is purely two-body.
If $[A\otimes I,h]=0$, then $A\otimes I$ also commutes with $h^2=P_{\ne}$, so $A$ preserves $X$ and $Y$ separately.
Write $V_{xg}$ for the gate on the data qubits when $x\in\{a,p\}$ and $g\in\{W,S,I\}$ exchange places.
On input $x,g$, applying $A$ on the first site before the exchange produces symbols $g,x'$, while applying it afterward produces $g',x$. Since the results agree and every gate is invertible, all blocks of $A$ between distinct symbols vanish. The remaining two-dimensional blocks $A_s$ satisfy
\[
 (A_g\otimes I)V_{xg}=V_{xg}(A_x\otimes I).
\]
As $V_{ag}=V_{pI}=I$, all five blocks coincide. Denote their common value by $B$. The gate $V_{pS}$ swaps the data qubits, so $B\otimes I=I\otimes B$ and $B$ is scalar.
For $[I\otimes A,h]=0$, the same argument uses $(I\otimes A_x)V_{xg}=V_{xg}(I\otimes A_g)$. Thus Hokkyo's injectivity condition \cite[Eq.~(4)]{hokkyo} holds at both ends of the bond.